\documentclass[11pt,reqno]{amsart}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,left=29mm,right=29mm,top=30mm,bottom=30mm]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,booktabs,enumitem,array,tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage{graphicx}
\usepackage[hyphens]{url}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,pdfauthor={Santiago Pineda Montoya},bookmarksnumbered=true]{hyperref}

\newtheorem{central}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{hyp}[theorem]{Hypothesis}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\date{December 14, 2026}

\title[Arithmetic monodromy of rational mirror quintics]{Simultaneous arithmetic monodromy and Tate classes\\ for rational mirror quintics}
\hypersetup{pdftitle={Simultaneous arithmetic monodromy and Tate classes for rational mirror quintics},bookmarksdepth=2}
\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\briefhead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\qref}[2]{\hyperref[#2]{#1~\ref*{#2}}}
\tikzset{qbox/.style={rectangle,draw=black!70,line width=.45pt,align=center,inner xsep=1.15mm,inner ysep=1.35mm,minimum height=12mm,font=\footnotesize,fill=white},
qmain/.style={qbox,fill=black!7},qassume/.style={qbox,dashed},qedge/.style={line width=.48pt,black!90,-{Stealth[length=1.7mm,width=1.35mm]},shorten >=.25mm,shorten <=.15mm},qline/.style={line width=.48pt,black!90}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\qb}{\overline{\mathbb Q}}

\newcommand{\Ga}{\Gamma}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\GSp}{\mathrm{GSp}}
\newcommand{\s}{\mathfrak{sp}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\td}{\operatorname{trdeg}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\htw}{\mathrm{HT}}
\newcommand{\U}{\mathbf G_m}
\newcommand{\A}{\mathbf A}
\newcommand{\cl}{\overline}

\newcommand{\Jsp}{J_{\mathrm{sp}}}

\allowdisplaybreaks[3]
\begin{document}
\begin{abstract}
For any $r$ distinct rational parameters different from $0$ and $1$,
the joint algebraic monodromy group on the third cohomology of the
mirror quintics is the subgroup of $\mathrm{GSp}_4^r$ with common
multiplier. This holds at every coefficient prime and over every
number field. We prove the rational Tate conjecture in all codimensions
for arbitrary products of powers of these threefolds. Divisors and
diagonals between copies of the same fibre generate the Tate algebra.
We exclude quadratic twists between distinct fibres by recovering
the parameter from the polarized filtered Frobenius modules with
monodromy at $11$. Under a period-orbit hypothesis the same cycles
generate the rational Hodge classes, the period matrices have joint
transcendence degree $10r+1$ over $\overline{\mathbb Q}$, and the
hypergeometric period and its first three Euler derivatives give
$4r$ algebraically independent values even over the field generated
by periods of curves, surfaces and abelian varieties.
In particular, under the same hypothesis the $999\,999$ power series
values of the normalized mirror period at $m^{-5}$ for $2\le m\le10^6$ are algebraically independent.

\end{abstract}
\maketitle
\raggedbottom
\setlength{\abovedisplayskip}{7.75pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7.75pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 2pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}
\setlength{\jot}{3pt}
\setlist[enumerate]{topsep=4pt,itemsep=3pt,parsep=0pt,partopsep=0pt}
\setcounter{tocdepth}{1}
\begingroup
\small
\setlength{\parskip}{0pt}
\renewcommand{\baselinestretch}{.94}\selectfont
\tableofcontents
\endgroup

\section{Introduction}\label{sec:main}
The third cohomology of a mirror quintic carries an alternating
pairing with values in a Tate line. For several fibres defined over
the same field the Galois action scales all these pairings by the
same character. Are there any further algebraic relations between
the actions on distinct rational fibres? A relation already on two
fibres would give an extra invariant tensor on their product. The
answer thus controls both the joint image and the cycles needed to
account for its invariants.

The periods of the quintic and its mirror were studied by Candelas,
de la Ossa, Green and Parkes \cite{COGPdisc}. The point counts and
zeta functions of the pencil were related to its periods by Candelas,
de la Ossa and Rodriguez Villegas \cite{CdORV,CdORV2}. Katz
\cite[Theorem~5.3 and \S8]{KatzDwork} identifies the hypergeometric
systems in the primitive cohomology. For the corresponding
complex equation the Zariski closure is symplectic by
Beukers--Heckman \cite{FroBH}. Brav and Thomas
\cite[Theorem~1 and the table in \S1]{BravThomas} determine the
free product structure in the mirror quintic case. These results
describe variation in the parameter. Here the parameter is fixed
in each factor and the acting group is the absolute Galois group
of a number field.

\subsection{The family and its arithmetic monodromy}
Fix an algebraic closure $\qb\subset\C$ of $\Q$. For a number field $K\subset\qb$ let $\Ga_K=\Gal(\qb/K)$. Write $\U$ for the multiplicative group, and normalize the valuation $v_p$ by $v_p(p)=1$, with $v_p(0)=+\infty$. Write $\F_q$ for a field of $q$ elements and $\Z_p,\Q_p,\overline{\Q}_p$ for the $p$-adic integers, the $p$-adic field and a fixed algebraic closure. We use the same normalization of $v_p$ on algebraic extensions. For $a/b\in\Q$ in lowest terms with $b>0$ define
\[
 H(a/b)=\max(|a|,b),\qquad \operatorname{den}(a/b)=b,\qquad
 [w]=w\,\Q^{\times2}\quad(w\in\Q^\times).
\]
The square class $[w]$ retains the sign. A square root of a square class in a field expression means the square root of any representative, giving the same quadratic extension. Put $\mathcal X_\Q=\Q\setminus\{0,1\}$.
For $\psi\in\mathcal X_\Q$ let $W_\psi$ be the smooth projective toric compactification constructed in Section~\ref{sec:toric} of
\[
 U_\psi=\{(x_i)\in\U^4:x_1+x_2+x_3+x_4+(x_1x_2x_3x_4)^{-1}=5\psi\}.
\]
The same model exists at $\psi=0$, which we use for local comparison. The symbol $x$ or $y$ without a subscript will also denote a parameter. We work with the degree-three cohomology of the resolved mirror. Its dimension is four by Section~\ref{sec:toric}. Lemma~\ref{lem:fermat-quot} compares it with an invariant summand on the projective Dwork quintic.

For a prime $\ell$, let $\chi_\ell$ be the cyclotomic character, defined by the action on $\ell$-power roots of unity. Write $\Q_\ell(a)$ for the line of character $\chi_\ell^a$ and $V(a)=V\otimes\Q_\ell(a)$. Our geometric Frobenius at $p\ne\ell$ acts on $\Q_\ell(-1)$ by $p$, and its Hodge--Tate weight is one. Write $\operatorname{GL}(V)$ for the linear automorphism group of $V$. For a space $V$ with a perfect alternating pairing $\langle\, ,\,\rangle$ valued in a line, set
\[
 \GSp(V)=\{g\in\operatorname{GL}(V):\ \langle gv,gw\rangle
   =\nu(g)\langle v,w\rangle\text{ for all }v,w,\ \nu(g)\ne0\},
 \qquad \Sp(V)=\ker\nu.
\]
Here $\nu$ is the multiplier. A subscript on $\Sp$ or $\GSp$ gives the dimension of the defining space in a symplectic basis. Write $\Lie$ for the Lie algebra functor, $\s(V)=\Lie(\Sp(V))$ and $\s_4=\Lie(\Sp_4)$. For an algebraic group $H$, write $H^\circ$ for its identity component and $H^{\rm der}$ for its derived group. The cup product followed by trace gives such a pairing valued in $\Q_\ell(-3)$ on
\[
 V_{\psi,\ell}=H^3_{\et}(W_{\psi,\qb},\Q_\ell),\qquad
 \rho_{\psi,\ell}:\Ga_\Q\longrightarrow\GSp(V_{\psi,\ell}),\qquad
 \nu\circ\rho_{\psi,\ell}=\chi_\ell^{-3}.
\]
This is Poincar\'e duality for a smooth projective threefold \cite[\S24]{MilEt}. For a finite nonempty $S\subset\mathcal X_\Q$ put $r=|S|$. Define
\[
 \begin{aligned}
 G_{S,\ell}&=\overline{(\rho_{\psi,\ell})_{\psi\in S}(\Ga_\Q)}^{\,\rm Zar},\\
 M_{S,\ell}&=\{(g_\psi)\in\textstyle\prod_{\psi\in S}\GSp(V_{\psi,\ell}):
       \nu(g_\psi)=\nu(g_\phi)\text{ for all }\psi,\phi\in S\},\\
 D_{S,\ell}&=\textstyle\prod_{\psi\in S}\Sp(V_{\psi,\ell}).
 \end{aligned}
\]
The bar with superscript $\mathrm{Zar}$ denotes Zariski closure. Section~\ref{sec:joint} records why $M_{S,\ell}$ is connected of dimension $10r+1$ with derived group $D_{S,\ell}$. An individual or joint group is called full when it equals the indicated common-multiplier group. Unless another prime is fixed, omission of the coefficient index means $\ell=2$, so for example $V_\psi=V_{\psi,2}$ and $G_S=G_{S,2}$. A sign twist is a tensor product with a continuous character taking values in $\{\pm1\}$, possibly trivial.

\begin{central}[Simultaneous arithmetic monodromy]\label{th:all-ell}
For every finite nonempty $S\subset\mathcal X_\Q$, every prime $\ell$ and every number field $K\subset\qb$,
\[
 \overline{(\rho_{\psi,\ell})_{\psi\in S}(\Ga_K)}^{\,\rm Zar}
     = M_{S,\ell}.
\]
In particular each individual group is $\GSp_4$ in a symplectic basis.
\end{central}

The derived group on $r$ fibres is
$\Sp_4^r$, and the dimension of the joint group is $10r+1$.
The assertion for a single fibre gives absolute irreducibility
over every finite extension of the base field. The assertion for a pair excludes
a projective identification after \emph{any} such extension.
For instance, the discriminant class $d_\psi=[5(1-\psi^5)]$ takes
the same value at $4$ and $26/11$, since
\[
 \frac{1-4^5}{1-(26/11)^5}=\left(\frac{1331}{355}\right)^2 .
\]
The derived group on this pair has dimension $20$. Thus even a
collision of discriminant classes permits independent symplectic
actions on the two summands.

For the mirror summand Tsuzuki and Yamauchi \cite[Theorem~1.1]{TY}
relate the residual representation at two to a quintic trinomial
under an irreducibility assumption. Yamauchi
\cite[Theorems~1.4, 1.6 and Remark~1.7]{Yam} studies the residual
monodromy in even characteristic and gives automorphy and
irreducibility results under additional hypotheses. In
Theorem~\ref{th:all-ell} the parameters are arbitrary in
$\mathcal X_\Q$, including the integral specialization at $51$ where
the residual quintic is reducible. The parameter field matters.
Multiplication of a parameter by a fifth root of unity is induced
by scaling the torus coordinates, so distinct algebraic parameters
may be geometrically isomorphic.

\subsection{Cycles on products}
For positive integers $m_\psi$ write
\[
 X=\prod_{\psi\in S}W_\psi^{m_\psi},\qquad
 \mathcal T^a_{K,\ell}(X)=
 H^{2a}_{\et}(X_{\qb},\Q_\ell(a))^{\Ga_K}.
\]
Here $X_K$ denotes base change to $K$, and $\mathrm{CH}^a$ is the
group of codimension-$a$ cycles modulo rational equivalence.
The following theorem gives the surjectivity assertion of the Tate conjecture
\cite{CyTate} for this collection of varieties.
\begin{central}[Rational $\ell$-adic Tate classes]\label{th:tate}
For every number field $K$, every prime $\ell$ and every integer $0\le a\le\dim X$ the cycle map
\[
 \mathrm{CH}^a(X_K)\otimes_{\Z}\Q_\ell\longrightarrow
 \mathcal T^a_{K,\ell}(X)
\]
is surjective. The graded algebra of these classes is generated by pullbacks of boundary divisors, one ample divisor on each factor, and diagonals between copies of the same fibre. All the generators can be chosen over $\Q$.
\end{central}

The distinction between equal and distinct factors is visible in
codimension three. For two copies of a fibre the middle component
of the diagonal spans the invariant line in the tensor square with
twist three. For two distinct parameters the corresponding space
vanishes. In higher powers the first fundamental theorem for
symplectic invariants \cite{CyWeyl,RW} accounts for all contractions
between copies. Corollary~\ref{cor:tatecount} computes the dimension
in each codimension, including the relations among those contractions.

\subsection{Auxiliary factors}
Consider a collection of representations on which the geometric
variation of a mirror factor could in principle be detected.
Connected monodromy means the identity component of the algebraic
monodromy group. A representation is Hodge--Tate if, after extending
scalars to the completed algebraic closure of the local field, it
splits semilinearly into Tate lines. Weight $i$ corresponds to
twist $-i$.
\begin{central}[Relative action]\label{th:rel}
Fix $S,K,\ell$ as in Theorem~\ref{th:all-ell}. Let $A$ be a finite collection of continuous finite-dimensional $\ell$-adic representations of $\Ga_K$. Allow a common finite coefficient extension. Suppose each member satisfies at least one of the following conditions.
\begin{enumerate}
\item It is Hodge--Tate at a fixed common place above $\ell$, with all weights in an interval of length at most two.
\item Its dimension is at most three.
\item Its connected algebraic monodromy group is solvable.
\end{enumerate}
We may also include representations with finite stable filtrations whose graded pieces are subquotients of tensor constructions on members of this list and their duals. The connected joint algebraic monodromy on $(V_{\psi,\ell})_{\psi\in S}$ and $A$ contains $D_{S,\ell}$ acting trivially on $A$.
\end{central}

Thus the derived group of the mirror factors can act independently
of the auxiliary cohomology. For example, Corollary~\ref{cor:aux}
allows a product $Y$ of curves, surfaces and abelian varieties.
Theorem~\ref{th:relative-tate} identifies the Tate algebra of
$X\times Y$ with the graded tensor product of the two Tate algebras.
Consequently adjoining the mirror factors preserves the question of
surjectivity of the cycle map for $Y$.

\subsection{Periods and Hodge classes}
We use compatible presentations in the sense of \cite[\S8.1]{MP}. Start with Tate objects and cohomology of smooth quasi-projective varieties or pairs with a smooth divisor. Use finite sums, tensor products and subquotients with the following data on a common model over a base of finite type. Betti subobjects are rational subvariations of mixed Hodge structure. Their de Rham counterparts are horizontal algebraic subbundles (stable under the connection), and the corresponding $2$-adic subsystems are arithmetic. All three must correspond under comparison on the same model, after refinement if necessary. In particular a subspace in a single realization does not suffice. In rational Betti and algebraic de Rham bases let $P$ be the complex matrix from de Rham to Betti. Its entries are the periods. This convention makes $P=c_U^{-1}$ for the Betti-to-de Rham comparison $c_U$ of a system $U$ in \cite{MP}.

\begin{hyp}[Period orbit]\label{hyp:mp}
For each finite sum used in a conditional assertion, take a common field of definition and assume the following part of \cite[Theorem~7.3]{MP}. In the Betti marking the identity component of the arithmetic $2$-adic algebraic monodromy descends to a group $G^\circ$ over $\Q$. Thus its extension to $\Q_2$ equals that component in the specified bases, and $G^\circ(\C)$ refers to the same rational group. For every polynomial $f$ in the entries of $P$ over $\qb$ assume
\[
 f(P)=0\quad\Longrightarrow\quad f(gP)=0\quad\text{for all }g\in G^\circ(\C).
\]
\end{hyp}
For the rest of the period statements take a finite nonempty $S\subset\mathcal X_\Q$ and $r=|S|$. Let $B$ be the algebraic closure inside $\C$ of the field generated over $\qb$ by $\tau=2\pi i$ and the periods of any chosen family of such comparison systems whose $2$-adic realizations satisfy Theorem~\ref{th:rel}. The condition is imposed on each finite subfamily over a common number field. Corollary~\ref{cor:aux} includes curves, surfaces and abelian varieties. Put
\[
 F(z)=\sum_{n\ge0}\frac{(5n)!}{(n!)^5}\left(\frac z{5^5}\right)^n,\qquad
 \theta=z\,\frac d{dz}.
\]
For each distinct $\psi$ choose one continuation of the germ from a small punctured neighborhood of zero to $z_\psi=\psi^{-5}$ along a path avoiding $0,1,\infty$. The value and its first three Euler derivatives at that parameter use the same branch. In particular the statement at $-1$ uses analytic continuation of derivatives.

\begin{central}[Hypergeometric values under the period hypothesis]\label{th:values}
Under Hypothesis~\ref{hyp:mp}, the $4r$ numbers
\[
 (\theta^jF)(z_\psi),\qquad 0\le j\le3,\quad\psi\in S,
\]
are algebraically independent over $B$. The full third-cohomology period matrices have joint transcendence degree $10r$ over $B$ and $10r+1$ over $\qb$. The independence assertion extends to one such tuple at every parameter of $\mathcal X_\Q$.
\end{central}

\begin{cor}[Independent values of convergent factorial series]\label{cor:factorial-values}
Under Hypothesis~\ref{hyp:mp} for the systems of Theorem~\ref{th:values},
the $999\,999$ real numbers
\[
 F(m^{-5})=\sum_{n=0}^{\infty}
       \frac{(5n)!}{(n!)^5(5m)^{5n}},
       \qquad m=2,3,\ldots,10^6,
\]
are algebraically independent over $B$. Together with $\pi$ they form
a family of one million algebraically independent real numbers over
$\qb$. More generally, for each integer
$N\ge2$ the $4(N-1)$ real numbers
\[
 \sum_{n=0}^{\infty}\frac{n^j(5n)!}{(n!)^5(5m)^{5n}},
 \qquad 2\le m\le N,\quad 0\le j\le3,\qquad 0^0=1,
\]
are jointly algebraically independent over $B$. In particular the four
series at each of the indicated $999\,999$ arguments give $3\,999\,996$
independent values.
\end{cor}
The \hyperlink{proof.factorial-values}{proof in Section~\ref*{sec:rows}}
uses Lindemann's theorem on the transcendence of $\pi$ \cite{LindemannPi}.

The number $4r$ concerns one branch at each parameter, with all
four entries of its Euler jet. The larger number $10r$ over $B$
is attained by choosing four continuations and retaining respectively
four, three, two and one entries. Corollary~\ref{cor:tenbranches}
also gives generation of the full field over $B$. The difference
between $10r$ and $10r+1$ comes from the common Tate period.
Hypothesis~\ref{hyp:mp} is the additional input for these assertions
and for the following application to the Hodge conjecture
\cite{CyHodge}. Write $X_\C$ for the complex variety obtained
from $X$ using the fixed embedding. A rational Hodge class of
codimension $a$ is a class in $H^{2a}(X_\C,\Q)$ of type $(a,a)$.
\begin{central}[Hodge classes on mirror products]\label{th:hodge}
Assume Hypothesis~\ref{hyp:mp} for the mirror systems of $S$ and the Tate line. Every rational Hodge class on $X_\C$ is a rational linear combination of products of the algebraic classes in Theorem~\ref{th:tate}.
\end{central}

In particular the same list of cycles accounts for the invariants
in both realizations under the indicated hypothesis. The relative
version in Theorem~\ref{th:relative-hodge} describes exactly which
classes can come from an auxiliary factor. The comparison used here requires the general period-orbit
statement in \cite[Theorem~7.3]{MP}, beyond the restricted formal
targets described in \cite{Scope382}.

\subsection{Proof strategy and dependencies}\label{sec:strategy}
The first step treats integral parameters at the coefficient prime $2$.
\begin{theorem}[Integral parameters at two]\label{th:main}
For every finite nonempty $S\subset\Z\setminus\{0,1\}$ one has
$G_S=M_S$, also on restriction to $\Ga_K$ for every number field $K$.
\end{theorem}

\step{The obstruction for a pair}
Write $g_\psi(X)=X^5-5\psi X+4$, let $L_\psi$ be its splitting field
over $\Q$ and put $d_\psi=[5(1-\psi^5)]$. The trinomial is reciprocal
to the polynomial in \cite{TY}. Proposition~\ref{prop:trace} connects the trace
to the action on its roots. The argument for individual
fibres requires a separate calculation at $51$, where two Frobenius
polynomials suffice. Once both individual groups are full, a proper
subdirect Lie algebra of two copies of $\mathfrak{sp}_4$ is the
graph of an automorphism. Its normalizer and the common multiplier
leave only the possibility
\[
 V_{y,2}\simeq V_{x,2}\otimes\epsilon,\qquad \epsilon^2=1 .
\]
Proposition~\ref{pr:transfer} carries the relation to $11$.
The compositum of the quadratic extensions of $\Q_{11}$ kills the
sign. The resulting filtered isomorphism commutes with Frobenius
and monodromy and preserves the pairing up to scale.
\begin{figure}[!htbp]\centering
\begin{tikzpicture}[x=1mm,y=1mm]
\node[qbox,text width=43mm,minimum height=15mm] (a) at (23,0) {Toric trace formula\\\qref{Proposition}{prop:trace}};
\node[qbox,text width=43mm,minimum height=15mm] (b) at (75,0) {Two Frobenius polynomials\\\qref{Lemmas}{lem:counts} and \ref{lem:powers}};
\node[qbox,text width=43mm,minimum height=15mm] (c) at (127,0) {Purity and four weights\\\qref{Lemma}{lem:allsemi}};
\node[qbox,text width=43mm,minimum height=15mm] (d) at (23,-23) {Integral $x\ne51$\\\qref{Propositions}{prop:negative} and \ref{prop:generic}};
\node[qbox,text width=43mm,minimum height=15mm] (e) at (75,-23) {The fibre at $51$\\\qref{Proposition}{prop:51}};
\node[qbox,text width=43mm,minimum height=15mm] (f) at (127,-23) {Transfer of sign twists\\\qref{Proposition}{pr:transfer}};
\node[qbox,text width=70mm,minimum height=15mm] (g) at (49,-46) {Full factors and the pair obstruction\\\qref{Lemma}{lem:pair}};
\node[qbox,text width=43mm,minimum height=15mm] (h) at (127,-46) {Local separation at $11$\\\qref{Figure}{fig:local}};
\node[qmain,text width=116mm,minimum height=15mm] (i) at (75,-69) {\textbf{\qref{Theorem}{th:main}}. Integral parameters at $2$\\Pairwise fullness gives joint fullness by \qref{Proposition}{prop:joint}.};
\draw[qedge] (a)--(b);
\draw[qedge] (a)--(d);
\draw[qedge] (b)--(e);
\draw[qedge] (c)--(f);
\draw[qedge] (d.south)--(d.south|-g.north);
\draw[qedge] (e.south)--(e.south|-g.north);
\draw[qedge] (f)--(h);
\draw[qedge] (g.south)--(g.south|-i.north);
\draw[qedge] (h.south)--(h.south|-i.north);
\end{tikzpicture}
\caption{Integral parameters. The left branches give individual fullness. The right branch excludes the only possible identification of two factors.}\label{fig:integers}
\end{figure}

\step{The four local comparisons}
Write $s=(5\psi)^{-1}$, $q=s^5$, $\mu=5^5$, $z=\mu q=\psi^{-5}$,
$t=1-z$ and $\theta=q\,d/dq=z\,d/dz$. In point counts $q$ instead
denotes the cardinality of the residue field. At $11$ there are only
two nonzero fifth powers in the residue field. If $v_{11}(\psi)\ge0$,
the possibilities for $\psi^5\bmod11$ are $0,-1,1$. Negative valuation
gives the fourth case. The nilpotent monodromy operator $N$ in
semistable comparison has respective ranks $0,0,1,3$. For the
two smooth types the squared Frobenius traces already differ
modulo $11$. Within one type the argument uses the line
$\mathrm{Fil}^3$ and the plane $\mathrm{Fil}^2$ of the Hodge filtration.
\begin{figure}[!htbp]\centering
\begin{tikzpicture}[x=1mm,y=1mm]
\node[qbox,text width=144mm,minimum height=15mm] (a) at (75,0) {Different types are separated by squared traces and $\operatorname{rank}N$\\\qref{Proposition}{prop:different11}, \qref{Lemmas}{lem:hk11} and \ref{lem:mum}};
\node[qbox,text width=32.5mm,minimum height=15mm] (b) at (18,-23) {Fermat\\$\psi^5\equiv0$\\\qref{Lemmas}{lem:fermat-series}--\ref{lem:split-flag}};
\node[qbox,text width=32.5mm,minimum height=15mm] (c) at (56,-23) {Smooth\\$\psi^5\equiv-1$\\\qref{Proposition}{prop:rigid11}};
\node[qbox,text width=32.5mm,minimum height=15mm] (d) at (94,-23) {Ordinary node\\$\psi^5\equiv1$\\\qref{Lemmas}{lem:log-central}--\ref{lem:hk11}};
\node[qbox,text width=32.5mm,minimum height=15mm] (e) at (132,-23) {Infinity\\$v_{11}(\psi)<0$\\\qref{Lemma}{lem:mum}};
\node[qbox,text width=32.5mm,minimum height=15mm] (f) at (18,-46) {Ratios on the\\Hodge line\\\qref{Lemma}{lem:fermat-hom}};
\node[qbox,text width=32.5mm,minimum height=15mm] (g) at (56,-46) {Two minors of\\the flag\\\qref{Lemma}{lem:good-minors}};
\node[qbox,text width=32.5mm,minimum height=15mm] (h) at (94,-46) {Boundary matrix\\and splitting\\\qref{Proposition}{prop:cone11}};
\node[qbox,text width=32.5mm,minimum height=15mm] (i) at (132,-46) {Quotient of\\flag vectors\\\qref{Section}{sec:mum-flag}};
\node[qmain,text width=32.5mm,minimum height=15mm] (j) at (18,-69) {Fifth power\\\qref{Proposition}{prop:cm11}};
\node[qmain,text width=32.5mm,minimum height=15mm] (k) at (56,-69) {Separation\\\qref{Proposition}{prop:good11}};
\node[qmain,text width=32.5mm,minimum height=15mm] (l) at (94,-69) {Complete line\\\qref{Proposition}{prop:allcone}};
\node[qmain,text width=32.5mm,minimum height=15mm] (m) at (132,-69) {Injectivity\\\qref{Proposition}{prop:mum-pair}};
\draw[qedge] (b.north|-a.south)--(b.north);
\draw[qedge] (c.north|-a.south)--(c.north);
\draw[qedge] (d.north|-a.south)--(d.north);
\draw[qedge] (e.north|-a.south)--(e.north);
\draw[qedge] (b)--(f);
\draw[qedge] (c)--(g);
\draw[qedge] (d)--(h);
\draw[qedge] (e)--(i);
\draw[qedge] (f)--(j);
\draw[qedge] (g)--(k);
\draw[qedge] (h)--(l);
\draw[qedge] (i)--(m);
\end{tikzpicture}
\caption{Separation within each type at $11$. The first three columns suffice for integers. All four enter Proposition~\ref{cor:rational}. Congruences are modulo $11$.}\label{fig:local}
\end{figure}

At the node the projected flag determines $v_{11}(t)$ and the unit
part of $t$ with one possible ambiguity at depth one. The last
coordinate of $\mathrm{Fil}^3$, recovered using the pairing, separates
the remaining pair. At infinity a logarithmic factor acts by
multiplication on a truncated polynomial ring. It cancels in a
quotient of two vectors in $\mathrm{Fil}^2$. The resulting restricted
series recovers $q$. Each comparison thus recovers the fifth power,
which determines a rational parameter.

\step{Rational parameters and odd coefficient primes}
For a nonintegral $x=a/b$ in lowest terms, a prime divisor other
than five of $(a^5-b^5)/(a-b)$ supplies a transvection. A splitting
into two planes is excluded in Proposition~\ref{prop:denom}.
Lemma~\ref{lem:central-full} uses local indecomposability to pass
to the connected component. The transvection then excludes the
symmetric cube representation. This gives the individual groups
needed for the pair argument over $\Q$.

A splitting at an odd coefficient prime would have weights
$\{0,3\}$ and $\{1,2\}$. Both planes would be odd and modular by
Pan \cite[Theorem~1.0.4]{PanM} and Zhang \cite[Theorem~1.0.2]{Zhang}.
Their compatible systems \cite{DelForm,SchollMod} would give a
splitting at two, contrary to Proposition~\ref{cor:rational}. Finally
the Frobenius polynomials transfer the exclusion of a symmetric cube
and of a quadratic twist to every odd prime.
\begin{figure}[!htbp]\centering
\begin{tikzpicture}[x=1mm,y=1mm]
\node[qbox,text width=43mm,minimum height=15mm] (a) at (23,0) {Integral fibres at $2$\\\qref{Theorem}{th:main}};
\node[qbox,text width=43mm,minimum height=15mm] (b) at (75,0) {Inertia and irreducibility\\\qref{Lemma}{lem:order}, \qref{Proposition}{prop:denom}};
\node[qbox,text width=43mm,minimum height=15mm] (c) at (127,0) {Local endomorphisms\\\qref{Lemmas}{lem:fermat-end}, \ref{lem:good-end}, \ref{lem:cone-end}, \ref{lem:mum}};
\node[qbox,text width=43mm,minimum height=15mm] (d) at (23,-23) {Pair criterion at $2$\\\qref{Figure}{fig:local}, \qref{Lemma}{lem:pair}};
\node[qbox,text width=92mm,minimum height=15mm] (e) at (101,-23) {Nonintegral fibres and the connected component\\\qref{Lemma}{lem:central-full}, \qref{Lemma}{lem:types} and \qref{Lemma}{lem:order}};
\node[qmain,text width=119mm,minimum height=15mm] (f) at (75,-46) {All rational parameters at $2$\\\qref{Propositions}{prop:joint} and \ref{cor:rational}};
\node[qbox,text width=66mm,minimum height=15mm] (g) at (38,-69) {Modularity of the two planes\\\qref{Lemma}{lem:odd-irred}};
\node[qbox,text width=66mm,minimum height=15mm] (h) at (112,-69) {Compatible traces and pair obstruction\\\qref{Proposition}{prop:trace}, \qref{Lemmas}{lem:types} and \ref{lem:pair}};
\node[qmain,text width=113mm,minimum height=15mm] (i) at (75,-92) {\textbf{\qref{Theorem}{th:all-ell}}. The common-multiplier group at every prime};
\draw[qedge] (a)--(d);
\draw[qedge] (b.south)--(b.south|-e.north);
\draw[qedge] (e.west)--(d.east);
\draw[qedge] (c.south)--(c.south|-e.north);
\draw[qedge] (d.south)--(d.south|-f.north);
\draw[qedge] (e.south)--(e.south|-f.north);
\draw[qedge] (g.north|-f.south)--(g.north);
\draw[qedge] (h.north|-f.south)--(h.north);
\draw[qedge] (g.south)--(g.south|-i.north);
\draw[qedge] (h.south)--(h.south|-i.north);
\end{tikzpicture}
\caption{Extension to rational parameters and change of prime. The contradiction in Lemma~\ref{lem:odd-irred} uses the previously established case at two.}\label{fig:primes}
\end{figure}

\step{Invariants and period matrices}
Theorem~\ref{th:all-ell} identifies the derived group acting on
the middle cohomology. The even cohomology has a basis of divisor
products. The inverse alternating form is the middle component of
the diagonal, up to the duality sign. This gives Theorem~\ref{th:tate}.
Theorem~\ref{th:rel} follows by examining each adjoint factor.
Its weights have extreme values $-3$ and $3$, which exclude a shared
simple factor with the indicated short Hodge--Tate intervals.

Under Hypothesis~\ref{hyp:mp}, Theorem~\ref{th:rel} allows the
symplectic product to vary the mirror period matrices while fixing
the auxiliary coefficients. The dimension of the variety of $k$
independent rows with their mutual pairings prescribed is
$4k-\binom{k}{2}$. Its values for $k=1,2,3,4$ are $4,7,9,10$.
The case $k=1$ yields the Euler jets in Theorem~\ref{th:values}.
Applying the same orbit argument to the equations of the Hodge
filtration gives Theorem~\ref{th:hodge}.
\begin{figure}[!htbp]\centering
\begin{tikzpicture}[x=1mm,y=1mm]
\node[qbox,text width=43mm,minimum height=15mm] (a) at (23,0) {Divisors and pairings\\\qref{Lemma}{lem:bd}, \cite{RW}};
\node[qmain,text width=43mm,minimum height=15mm] (b) at (75,0) {\textbf{\qref{Theorem}{th:all-ell}}\\Joint group};
\node[qassume,text width=43mm,minimum height=15mm] (c) at (127,0) {\textbf{\qref{Hypothesis}{hyp:mp}}\\Period orbit};
\node[qmain,text width=43mm,minimum height=15mm] (d) at (23,-23) {\textbf{\qref{Theorem}{th:tate}}\\Tate generators};
\node[qmain,text width=43mm,minimum height=15mm] (e) at (75,-23) {\textbf{\qref{Theorem}{th:rel}}\\Relative action};
\node[qbox,text width=43mm,minimum height=15mm] (f) at (127,-23) {Full period locus\\\qref{Proposition}{prop:full}};
\node[qbox,text width=43mm,minimum height=15mm] (g) at (23,-46) {Relative Tate classes\\\qref{Theorem}{th:relative-tate}};
\node[qbox,text width=43mm,minimum height=15mm] (h) at (75,-46) {Hodge filtration\\\qref{Theorem}{th:relative-hodge}};
\node[qbox,text width=43mm,minimum height=15mm] (i) at (127,-46) {Rows and Euler frame\\\qref{Theorem}{th:frame}, \qref{Lemma}{lem:rigid-frame}};
\node[qmain,text width=43mm,minimum height=15mm] (k) at (75,-69) {\textbf{\qref{Theorem}{th:hodge}}\\Hodge classes};
\node[qmain,text width=43mm,minimum height=15mm] (l) at (127,-69) {\textbf{\qref{Theorem}{th:values}}\\Period independence};
\draw[qedge] (a)--(d);
\draw[qedge] (b)--(e);
\draw[qedge] (c)--(f);
\draw[qedge] (b.south west)--(d.north east);
\draw[qedge] (e)--(f);
\draw[qedge] (d)--(g);
\draw[qedge] (e.south west)--(g.north east);
\draw[qedge] (g)--(h);
\draw[qedge] (e)--(h);
\draw[qedge] (f.south west)--(h.north east);
\draw[qedge] (f)--(i);
\draw[qedge] (h)--(k);
\draw[qedge] (i)--(l);
\end{tikzpicture}
\caption{Consequences of joint monodromy. The dashed box marks the extra assumption used in the two complex applications. The relative Tate formula also supplies the descent argument for the relative Hodge formula.}\label{fig:applications}
\end{figure}

\step{Further consequences}
Theorem~\ref{th:deepflag} determines the first depth of injectivity
for the quintic factorial flags, and Theorem~\ref{th:factorial}
treats higher factorial degrees. Appendices~\ref{sec:even}--\ref{sec:full-density}
study separation using the prime two or a fixed finite quotient.
For rational parameters of height at most $B_*$ the loss of distinct
discriminant classes is $O_\varepsilon(B_*^{4/3+1/\sqrt6+\varepsilon})$
by Proposition~\ref{prop:rat-density}. Under the surface non-density
hypothesis in Appendix~\ref{sec:ratplus} it is
$3B_*/\pi^2+O(B_*^{2/3})$. Theorem~\ref{th:abcquintic} gives
finiteness of collisions under classical $abc$ when
$\operatorname{den}(x)\le H(x)^\xi$ with
$\xi<(17-\sqrt{281})/4$. These counting questions concern the
information retained by the discriminant alone.

Write $\operatorname{Frob}_p$ for geometric Frobenius and $\tr$ for trace.
The notation $X\ll Y$ or $X=O(Y)$ means $|X|\le C Y$ with a fixed
constant. Subscripts indicate dependence. For positive quantities
$X\asymp Y$ means both $X\ll Y$ and $Y\ll X$.

\subsection{Comparison conventions and scope of notation}\label{sec:dictionary}
Fix an embedding at a prime $p$. It identifies the local absolute Galois group, up to conjugacy, with the relevant decomposition group. If $L/\Q_p$ is finite, let $L_0$ be its largest unramified subfield and let $\Ga_L=\Gal(\overline\Q_p/L)$. For Fontaine's crystalline, semistable and de Rham period rings $B_{\rm cris},B_{\rm st},B_{\dR}$ we write
\[
 D_{\bullet,L}(V)=(B_\bullet\otimes_{\Q_p}V)^{\Ga_L},
 \qquad \bullet\in\{\mathrm{cris},\mathrm{st},\dR\}.
\]
The first two spaces are over $L_0$, the last over $L$. The corresponding admissibility condition is equality of dimension with $\dim_{\Q_p} V$. When finite coefficients are used, tensor products and invariants retain the coefficient action. For a decreasing filtration put $\operatorname{gr}^i=\mathrm{Fil}^i/\mathrm{Fil}^{i+1}$. We use the following features of comparison \cite{BC,Sch,HK,Tsu}.
\begin{enumerate}
\item For smooth proper varieties the de Rham realization identifies with filtered algebraic de Rham cohomology. The weights in our convention are the jumps of its decreasing filtration, with multiplicities $\dim\operatorname{gr}^i$. In degree three the dimensions of $\operatorname{Fil}^3,\operatorname{Fil}^2,\operatorname{Fil}^1,\operatorname{Fil}^0$ here are $1,2,3,4$.
\item At good reduction the crystalline module has Frobenius $\varphi$, semilinear for the arithmetic Frobenius of $L_0$. The filtration is on its extension to $L$. At strict semistable reduction there is in addition a nilpotent $N$ satisfying $N\varphi=p\varphi N$. Crystalline modules have $N=0$. The comparison at a semistable point uses a choice of uniformizer and logarithm, specified where it matters.
\item An isomorphism of representations induces a filtered isomorphism commuting with the operators by functoriality. Faithfulness follows from the comparison after tensoring with the period ring. A pairing to $\Q_p(-3)$ gives a pairing with Frobenius multiplier $p^3$ in a constant Tate basis. In the forward direction $\Phi$ denotes the matrix from the Frobenius pullback to the original module. The normalized inverse $U=p^3\Phi^{-1}$ goes in the opposite direction. At a fixed rational point it has the same characteristic polynomial as $\Phi$ by the pairing. At a moving point the source and target must first be identified by transport.
\end{enumerate}

A frame is an ordered basis written in columns. The Gauss--Manin connection $\nabla$ differentiates relative de Rham classes. In a frame with logarithmic connection $d+C(w)\,dw/w$ the residue is $C(0)$. A horizontal column $a$ solves $wa'=-C(w)a$. To express vectors in a frame with constant residue $T$, a matrix $G$ must satisfy $wG'=GC-TG$, obtained by differentiating $Ga$. This fixes the direction of all transports. The operator $J$ in the factorial frame is multiplication by a nilpotent variable, whereas $\Jsp$ in the period section is the nonsingular alternating matrix. The double subscript on $V_{x,\ell}$ always denotes parameter and coefficient prime. Write $\End(V)$ for the algebra of linear endomorphisms. A superscript $\vee$ denotes a linear dual, $\Sym^j$ is the $j$th symmetric power and $\bigwedge^j$ the $j$th exterior power. For an action of $H$, the subscript in $\End_H$ means that maps commute with $H$. We write $\mathbf A^n$ and $\mathbf P^n$ for affine and projective space. The symbol $\varepsilon_j$ denotes a standard coordinate column in the frame in use. Frame indices start at zero except where specified. The letter $B$ for the period field is reserved for the complex statements, and $B_*$ denotes the rational height cutoff in Appendix~\ref{sec:ratplus}. The symbols $V_{03}$ and $V_{12}$ used for two-dimensional subspaces refer to pairs of weights.

\section{The toric model and a trace formula}\label{sec:toric}

\subsection{A single integral model on the smooth locus}

In this section $\psi\in\Q$ with $\psi^5\ne1$. We call a prime $p$ admissible for this model if
\[
 p\ne5,\qquad v_p(\psi)\ge0,\qquad v_p(1-\psi^5)=0 .
\]
The equations also make sense at $\psi=0$ with $v_p(0)=+\infty$. In discussing Frobenius on $2$-adic cohomology we additionally require $p\ne2$.

Let $M=\Z^4$ be the character lattice of the torus $\U^4$ and $M^\vee=\operatorname{Hom}(M,\Z)$ its dual. A subscript $\mathbb R$ on a lattice means extension of scalars to $\mathbb R$. For $v=(v_i)\in M$ let $\chi^v=\prod_{i=1}^4 x_i^{v_i}$ be its character, and put $u_i=\langle u,\varepsilon_i\rangle$ for the dual coordinates, where $\varepsilon_i$ is the $i$th standard basis vector. Put $\varepsilon_5=-\sum_{i=1}^4\varepsilon_i$. The Newton polytope $\Delta_{\rm tor}$ of the torus equation and its polar are
\[
 \Delta_{\rm tor}=\operatorname{conv}(\varepsilon_1,\ldots,\varepsilon_5),\qquad
 \Delta_{\rm tor}^{*}
 =\{u\in M^\vee_{\mathbb R}: u_i\ge-1,\ \textstyle\sum_i u_i\le1\}.
\]
Here the defining polar inequality is $\langle u,v\rangle\ge-1$. The five vertices have sum zero and are affinely independent. The displayed inequalities on $u$ identify the polar with an integral simplex, also containing zero in its interior. Thus the polytopes are reflexive. We use the type $A$ alcove triangulation of \cite[\S3, Theorem~3.1]{LPGeo}, restricted to the boundary of the polar.

Write $b_i=u_i+1$ for $1\le i\le4$ and $b_5=1-\sum_{i=1}^4u_i$. They are nonnegative with sum five. The integral affine change $t_j=b_1+\cdots+b_j$ gives
$0\le t_1\le\cdots\le t_4\le5$. Cut by the hyperplanes
\[
 t_i=m,\qquad t_i-t_j=m\qquad (m\in\Z)
\]
meeting this compact simplex. In a unit cube, ordering the fractional parts gives simplices with vertices
\[
 a,\quad a+e_{\sigma(1)},\quad \ldots,\quad
 a+\sum_{i=1}^4e_{\sigma(i)}
 \qquad(a\in\Z^4,\ \sigma\in S_4),
\]
where $e_i$ are the coordinate vectors in the $t$-coordinates. Their edge matrices are triangular with diagonal entries one after permuting rows. The facets of the original simplex lie on walls, so their triangulations are unimodular in their affine lattices. Every original facet has lattice distance one from zero. Consequently cones from zero over the boundary triangles and tetrahedra, with all their faces, form a smooth complete fan.

Let $\mathcal H$ be the finite collection of cutting walls and $L_H=0$ an integral affine equation for $H\in\mathcal H$. Let $\rho$ be the gauge of $\Delta_{\rm tor}^*$, so $\rho(u)=\max_i(-\langle u,\varepsilon_i\rangle)$. For rational $\eta>0$ put
\[
 h_\eta(u)=\rho(u)+\eta\sum_{H\in\mathcal H}
    \big|\rho(u)L_H(u/\rho(u))\big|\qquad (u\ne0),\qquad h_\eta(0)=0 .
\]
On each original facet cone, $\rho$ is linear and each term in the sum is the absolute value of a linear function. Thus $h_\eta$ is convex there, bending strictly across the new walls. Across the old walls the finitely many strict convexity inequalities for $\rho$ persist for all sufficiently small $\eta$. Clearing denominators gives an integral strictly convex support function. The projectivity criterion for complete fans \cite[\S3.4]{TorFul} gives a projective split toric fourfold. The unimodular triangulation uses every boundary lattice point, since a unimodular simplex contains no lattice points besides its vertices. Every new primitive ray generator has height one on its original facet. Thus the support function taking value one on the original rays has that same value on the new ones. By the toric canonical divisor formula the subdivision is crepant.

Take the closure $W_\psi$ of $U_\psi$ there. The ray inequalities give the anticanonical divisor since the minimum of $\langle u,v\rangle$ on $\Delta_{\rm tor}$ is $-1$ for each ray generator $u$. Indeed the order of a character $\chi^v$ along the ray divisor for $u$ is $\langle u,v\rangle$, and the anticanonical divisor is the sum of these divisors \cite{TorFul}. For each cone there is a common minimizing vertex, and division by its character clears all these poles on the corresponding chart. We verify transversality on every stratum.
\begin{enumerate}
\item On the orbit of a nonzero cone the terms attaining the minimum are the vertices of a proper face of $\Delta_{\rm tor}$. This follows by dividing by one minimizing monomial on the affine toric chart and setting the boundary coordinates to zero. If the face has dimension $d$, the surviving equation is
\[
 1+z_1+\cdots+z_d=0.
\]
The exponent differences used as $z_i$ extend to a basis of the orbit character lattice. In fact any four of the five $\varepsilon_i$ are a basis of $M$. Subtracting one of the chosen vertices from the others exhibits the differences as a primitive sublattice in $M$, hence also in the annihilator of the cone, which contains these differences. For $d=0$ the intersection is empty. Otherwise a derivative in a $z_i$ direction is one. More precisely, if the cone has dimension $c$, unimodularity gives chart coordinates on $\mathbb A^c\times\U^{4-c}$, with the orbit cut out by the first $c$ coordinates. The derivative on the orbit is a unit at the point, so those $c$ coordinates are still independent boundary parameters on the hypersurface. In particular the section has no component supported at the boundary and cuts out precisely the closure.
\item On the open torus put $x_5=(x_1x_2x_3x_4)^{-1}$. The logarithmic partial derivatives of the equation are $x_i-x_5$ for $1\le i\le4$. If all vanish then $x_5^5=1$ and $5x_5=5\psi$. This is impossible under the smooth-locus conditions above.
\end{enumerate}
Denote the variable parameter by $\lambda$, reserving $\psi$ for a fibre. The same tests work over $\operatorname{Spec}\Z[1/5,\lambda,1/(1-\lambda^5)]$. The Jacobian criterion on the split charts gives a smooth proper family, with relative simple normal crossings boundary. In particular this construction works at every admissible prime, including two.

\subsection{Hodge numbers and boundary}

For a lattice face $P$ let $l(P)$ and $l^\circ(P)$ count lattice points in $P$ and its relative interior, respectively. We apply Batyrev's formulas \cite[Theorems~4.3.7 and~4.4.2]{Bat} for a nondegenerate hypersurface with the above crepant resolution. Here the face derivative test proves nondegeneracy and the full coherent boundary triangulation gives a maximal projective crepant subdivision. In dimension four the formulas give $h^{1,1}$ from $P=\Delta_{\rm tor}^*$ and $h^{2,1}$ from $P=\Delta_{\rm tor}$. The correction to $l(P)-5-\sum_{\rm facets}l^\circ(\mathrm{facet})$ is a sum over codimension-two faces of products of interior counts for the face and its dual. For $P=\Delta_{\rm tor}^*$ the dual edge is primitive. For $P=\Delta_{\rm tor}$ every proper face is a unimodular simplex by the basis argument above. Thus both corrections vanish. More explicitly,
\[
\begin{array}{c|r|r|r}
P & l(P)&\sum_{\rm facets}l^\circ(\mathrm{facet}) & l(P)-5-\sum l^\circ(\mathrm{facet})\\\hline
\Delta_{\rm tor}^* &\binom94=126 &5\binom43=20&101\\
\Delta_{\rm tor} &6&0&1
\end{array}
\]
In the first row all lattice points are nonnegative integer solutions of $\sum b_i=5$. A point interior to a given facet has one specified zero coordinate and four positive coordinates, leaving one unit to distribute. In the second row each proper face contains just its vertices, and the only interior lattice point is zero, since strict polar inequalities force a lattice point to pair nonnegatively with the entire dual polytope. To spell out the remaining Hodge numbers, write $Y$ for the smooth projective toric fourfold. Its structure sheaf has no higher cohomology \cite{TorFul}. The anticanonical equation gives
\[
 0\longrightarrow\omega_Y\longrightarrow\mathcal O_Y
 \longrightarrow\mathcal O_{W_\psi}\longrightarrow0,
\]
where $\omega_Y$ is its canonical line bundle. By Serre duality $H^j(Y,\omega_Y)=H^{4-j}(Y,\mathcal O_Y)^\vee$, so $H^j(W_\psi,\mathcal O_{W_\psi})$ has dimensions $1,0,0,1$ for $0\le j\le3$. Together with Hodge symmetry this gives
\[
 (h^{1,1},h^{2,1},h^{3,0},h^{1,0},h^{2,0})=(101,1,1,0,0).
\]
In particular $b_3=2+2h^{2,1}=4$. Smooth proper comparison \cite[Theorem~1.6 and Corollary~1.8]{Sch} gives Hodge--Tate weights $0,1,2,3$, each once. Indeed in degree three the multiplicity of $i$ is $h^{i,3-i}$, and Hodge symmetry supplies the other two entries. Poincar\'e duality pairs the middle cohomology alternately into $\Q_2(-3)$ since its degree is odd.

\begin{lemma}[Boundary and cycle classes]\label{lem:bd}
For $q=p^f$ with $p$ admissible and $f\ge1$ one has
\[
 \# W_\psi(\F_q)-\# U_\psi(\F_q)=105q^2+95q+5.
\]
The second and fourth cohomology over $\qb$ are $\Q_\ell(-1)^{101}$ and $\Q_\ell(-2)^{101}$ as Galois representations for every prime $\ell$.
\end{lemma}
\begin{proof}
\emph{Step 1.} \emph{Count the orbit types.}
For a $d$-face let $N_d$ be the number of torus solutions of $1+\sum_{i=1}^d z_i=0$. Then $N_0=0$ and $N_d=(q-1)^{d-1}-N_{d-1}$ by solving for the last nonzero coordinate. This gives
\[
 N_1=1,\quad N_2=q-2,\quad N_3=q^2-3q+3.
\]
Let $c_i(d)$ count $i$-simplices with relative interiors in the relative interior of the dual $(3-d)$-face. An $i$-simplex corresponds to an orbit of dimension $3-i$. The basis extension already proved makes this orbit a product of the $d$-torus and a split $(3-i-d)$-torus, with the equation on the first factor. The contribution per $d$-face is therefore $N_d\sum_i c_i(d)(q-1)^{3-i-d}$.

\emph{Step 2.} \emph{Evaluate the multiplicities.}
The dual edge has lattice length five. The dual triangle contains $\binom42=6$ interior lattice points and has normalized area $25$. Each small triangle has three edges and there are fifteen boundary edges, leaving $(3\cdot25-15)/2=30$ internal edges. Consequently
\[
\begin{array}{c|r|rrr|l}
d &\#\text{ faces} &c_0(d)&c_1(d)&c_2(d)& \sum_i c_i(d)(q-1)^{3-i-d}\\ \hline
3&5&1&0&0&1\\
2&10&4&5&0&4q+1\\
1&10&6&30&25&6q^2+18q+1
\end{array}
\]
Summing gives
\[
 5(q^2-3q+3)+10(q-2)(4q+1)+10(6q^2+18q+1)=105q^2+95q+5 .
\]
The surface strata are exactly the $i=0$ entries. Each is geometrically irreducible over $\Q$ because its factors are a split torus and an open subset of an affine hyperplane. Their closures give $5+40+60=105$ distinct boundary components.

\emph{Step 3.} \emph{Identify the Galois action.}
Let $D_\psi=W_\psi\setminus U_\psi$ and $\iota:D_\psi\hookrightarrow W_\psi$ be its inclusion. First take Betti cohomology with rational coefficients. The compactly supported localization sequence gives
\[
 H^4_c(U_\psi)\longrightarrow H^4(W_\psi)
 \xrightarrow{\iota^*}H^4(D_\psi).
\]
The affine Lefschetz theorem of Bernstein, Danilov and Khovanski\u{\i} \cite{DKGeo}, in the form \cite[Theorem~3.3.1]{Bat},, in the torus of dimension four, gives $H_c^4(U_\psi)\simeq H_c^6(\U^4)(1)$ via the Gysin map. Indeed the isomorphism range is $i>4-1$ for $H_c^i$, and the Tate twist compensates for the bidegree $(1,1)$ of Gysin. By K\"unneth and duality
\[
 H^2(\U^4)\simeq\bigwedge\nolimits^2\Q(-1)^4=\Q(-2)^6,\qquad
 H_c^6(\U^4)\simeq H^2(\U^4)^\vee(-4)=\Q(-2)^6 .
\]
Thus the source of the first arrow has weight two. The middle term is pure of weight four. Functoriality of mixed Hodge structures \cite[\S2.3]{DelII}, \cite[\S8.2]{DelIIIgeo} forces that arrow to vanish. Thus $\iota^*$ is injective.

Betti--\'etale comparison \cite[\S21]{MilEt} preserves this injection and its target decomposition in $\ell$-adic cohomology. For the latter, take the component cover of $D_\psi$. Double intersections have dimension at most one and triple intersections at most zero. In the alternating restriction complex the columns $0,1,2$ correspond to components, pairs and triples. In total degree four the other candidate terms are $H^3$ of pairs and $H^2$ of triples, both zero. The possible targets from the first column are $H^4$ of pairs and $H^3$ of triples, also zero. Hence restriction identifies
\[
 H^4_{\et}(D_{\psi,\qb},\Q_\ell)=
  \bigoplus_{D_i\subset D_\psi}H^4_{\et}(D_{i,\qb},\Q_\ell)
  \simeq\Q_\ell(-2)^{105},
\]
where $D_i$ runs over the irreducible components. Each is defined over $\Q$ and has its Galois-equivariant top-degree trace isomorphism. Thus restriction gives a Galois-equivariant injection
\[
 H^4_{\et}(W_{\psi,\qb},\Q_\ell(2))\lhook\joinrel\longrightarrow
 \bigoplus_i H^4_{\et}(D_{i,\qb},\Q_\ell(2))=\Q_\ell^{105}.
\]
Its source has dimension $101$ by duality and $h^{2,0}=0$. Untwisting and using duality proves the claim.
\end{proof}

\begin{prop}[Trace and residual trace]\label{prop:trace}
For $q=p^f$ as above with $p\ne2$, write $T_\psi(q)$ for the trace of the $f$th power of geometric Frobenius on $V_\psi$. Then
\begin{align}
 T_\psi(q)&=q^3-4q^2+6q-4-\# U_\psi(\F_q),\label{eq:count}\\
 \tr\rho_\psi(\gamma)&\equiv 1+\#\{\text{roots of }g_\psi\text{ fixed by }\gamma\}\pmod2
             \qquad(\gamma\in\Ga_{\Q}).\label{eq:mod}
\end{align}
The first formula also computes the corresponding trace for every $\ell\ne p$.
\end{prop}
\begin{proof}
The degree-one and degree-five groups vanish by the Hodge numbers and duality. By good reduction and Lemma~\ref{lem:bd}, the Grothendieck--Lefschetz trace formula \cite[\S\S25--27]{MilEt} gives
\[
 \# W_\psi(\F_q)=1+101q-T_\psi(q)+101q^2+q^3 .
\]
Substitution of Lemma~\ref{lem:bd} yields \eqref{eq:count} for all $\ell\ne p$, including the odd-adic traces at $p=2$.

For $p$ odd let $\sigma$ rotate the first four coordinates. Every nontrivial orbit has even length. In view of $x_1=\cdots=x_4=x$ at a fixed point,
\[
 \begin{aligned}\#U_\psi(\F_q)&\equiv\#(U_\psi(\F_q)^\sigma)
 =\#\{x\in\F_q^\times:4x^5-5\psi x^4+1=0\}
 \\&=\#\{y\in\F_q:g_\psi(y)=0\}\pmod 2 ,\end{aligned}
\]
where $y=x^{-1}$. Since $q^3-4q^2+6q-4$ is odd, \eqref{eq:mod} follows on good Frobenius elements away from the discriminant and denominators. The left side factors modulo two through the finite image on a stable lattice modulo two. Such a lattice exists since the image of Galois is compact and the orbit of any lattice is finite, with stable sum. The right side factors through $\Gal(L_\psi/\Q)$. Each side is a class function on the relevant finite quotient. Apply the Chebotarev density theorem \cite[Chapter~VII, Theorem~13.4]{NeuAr} to the compositum of the two finite extensions, observing that fixed-point counts are unchanged by inversion. This yields the identity on all Galois elements, recovering \cite[Proposition~5.1]{TY} in the present normalization.
\end{proof}

\section{From the residual quintic to a connected group}\label{sec:single}

\subsection{Irreducibility and the two signs of the integer parameter}

Write $\mathfrak G_\psi=\Gal(L_\psi/\Q)$ with its permutation action on the roots of $g_\psi$. The discriminant follows from $g_\psi'=5(X^4-\psi)$. Indeed, since $g_\psi(z)=4(1-\psi z)$ at the four roots of $z^4=\psi$ counted with multiplicity, the resultant formula (with sign $(-1)^{5\cdot4/2}=1$) gives
\[
 \operatorname{disc}(g_\psi)=5^5\prod_{z^4=\psi}4(1-\psi z)
                        =4^4 5^5(1-\psi^5).
\]

\begin{lemma}[An integral irreducibility test]\label{lem:girr}
For every integer $\psi\notin\{0,1,51\}$ the quintic $g_\psi$ is irreducible over $\Q$. At $51$ one has
\[
 g_{51}=(X+4)(X^4-4X^3+16X^2-64X+1).
\]
\end{lemma}
\begin{proof}
If $|\psi|\ge4$, on $|X|=1$ one has $|5\psi X|>|X^5+4|$, so Rouch\'e's theorem counts exactly one root inside and none on this circle. Every outside root $\alpha$ satisfies
\[
 |\alpha|^4=|5\psi-4/\alpha|>5|\psi|-4\ge16.
\]
By Gauss's lemma a proper factorization over $\Q$ gives a monic integral factor of positive degree $m$ consisting entirely of outside roots, since at most one factor contains the interior root. Its constant term has absolute value $>2^m$ and divides four. This forces $m=1$ and the root is $4$ or $-4$. The corresponding parameters $(\alpha^5+4)/(5\alpha)$ are $257/5$ and $51$. Only the second is integral and direct multiplication gives the factorization.

For the remaining cases the table gives a prime $p$, the remainder $r$ of $X^{p^2}-X$ modulo $(p,g_\psi)$, and a polynomial $h$ with $hr\equiv1\bmod(p,g_\psi)$. To verify each column, reduce powers by $X^j=5\psi X^{j-4}-4X^{j-5}$ for $j\ge5$.
{\small
\[
\begin{array}{r|r|l|l}
 \psi &p&r&h\\ \hline
 -1,2&3&-X^4-1& X^4-X^3+X^2-X+1\\
 -2&13&5X^4+6X^2-6X+1&6X^4+2X^3+6X^2-X+2\\
 -3&7&-3X^4+2X^3+2X-1&-3X^4-2X^2-3X+3\\
 3&7&-3X^4-2X^3-X^2+3X+1&X^4+3X^3+2X^2+X+1
\end{array}
\]}
Every reducible quintic over $\F_p$ has an irreducible factor of degree one or two, hence a common factor with $X^{p^2}-X$. Indeed the least degree of an irreducible factor is at most $\lfloor5/2\rfloor$, and $\F_{p^2}$ contains all roots of every factor of degree one or two. The inverses exclude this. Monicity then gives irreducibility over $\Q$.
\end{proof}

\begin{lemma}[Two permutation tests]\label{lem:perm5}
If $g_\psi$ is irreducible, a transposition in $\mathfrak G_\psi$ implies $\mathfrak G_\psi=S_5$, and a three-cycle implies $\mathfrak G_\psi\supseteq A_5$.
\end{lemma}
\begin{proof}
Transitivity forces $5\mid|\mathfrak G_\psi|$. A five-cycle exists by Cauchy's theorem. Label the letters by $\Z/5\Z$ so this cycle is translation by one. Conjugating a transposition by its powers gives the edges with a fixed nonzero difference. They form a connected graph. Transpositions on a path generate the transposition of its endpoints by successive conjugations, proving the first assertion.

For the second assertion, relabel by an affine permutation of $\Z/5\Z$ so the two letters outside the three-cycle are adjacent. The five-cycle still generates the translation group. Conjugating and taking inverses now gives $(123),(234),(345)$ in consecutive notation. The subgroup generated by the last two is transitive on $\{2,3,4,5\}$ and the stabilizer of $2$ in it contains $(345)$. Thus the stabilizer of $1$ in the group generated by all three cycles has order at least $4\cdot3$. As the latter group is transitive on five letters and even, its order is exactly $60$.
\end{proof}

\begin{lemma}\label{lem:g}
For integers $\psi\ge2$ except $51$, the polynomial $g_\psi$ has group $S_5$. Its splitting field has unique quadratic subfield $\Q(\sqrt{d_\psi})$.
\end{lemma}
\begin{proof}
Let $a=\psi^{1/4}>0$. The derivative changes sign precisely at $\pm a$. The local maximum $g_\psi(-a)=4(1+\psi a)$ is positive, and the local minimum $g_\psi(a)=4(1-\psi a)$ is negative. Thus there are exactly three real roots. Complex conjugation is a transposition. Apply Lemmas~\ref{lem:girr} and~\ref{lem:perm5}. The discriminant has square class $d_\psi$, and the sign character cuts out the unique quadratic extension because the abelianization of $S_5$ has order two.
\end{proof}

\begin{lemma}[A length-three edge at five]\label{lem:fiveedge}
Let $\psi\in\Q$, $\psi\ne1$, $v_5(\psi-1)>0$. If $g_\psi$ is irreducible, then $\mathfrak G_\psi\supseteq A_5$.
\end{lemma}
\begin{proof}
The translate is
\[
 g_\psi(1+T)=T^5+5T^4+10T^3+10T^2+5(1-\psi)T+5(1-\psi).
\]
Writing $c_i=[T^i]g_\psi(1+T)$, we have
\[
 3v_5(c_i)\ge5-i\quad(0\le i\le5),\qquad
 3v_5(c_i)=5-i\ \Longleftrightarrow\ i\in\{2,5\}.
\]
The Newton polygon theorem \cite{RobAr} attaches to a lower edge of slope $\sigma$ and horizontal length $d$ exactly $d$ roots of valuation $-\sigma$, counted with multiplicity. Here it gives three roots of valuation $1/3$. A completion of $L_\psi$ with ramification index $e$ has value group $e^{-1}\Z$, which therefore contains $1/3$. Thus $3\mid e$, so $3$ divides the order of the decomposition group. An element of order three in $S_5$ is a three-cycle. Lemma~\ref{lem:perm5} applies.
\end{proof}

\begin{lemma}[A prime of odd valuation]\label{lem:oddval}
Let $p$ be an odd prime different from five and let $\psi$ be rational, integral at $p$, with $0<v_p(1-\psi^5)<\infty$ odd. Then $\mathfrak G_\psi$ contains a transposition.
\end{lemma}
\begin{proof}
Modulo $p$, a common root of $g_\psi,g_\psi'$ satisfies $z^4=\psi$ and $1-\psi z=0$. The unique such point is $z=\psi^{-1}$ and $g_\psi''(z)=20z^3\ne0$. Thus exactly one root is double and the other three are simple over the residue algebraic closure. Hensel lifting fixes the latter three under inertia, as they lift to the maximal unramified extension. The discriminant has odd valuation since $p\nmid 4^4 5^5$, so its square root generates a ramified quadratic extension. Inertia therefore acts nontrivially on the sign character. As it fixes the three simple lifts, an odd inertia element is a transposition.
\end{proof}

\begin{prop}[All negative integer parameters]\label{prop:negative}
For each integer $\psi\le-1$ one has $\mathfrak G_\psi\supseteq A_5$. If $\psi\not\equiv1\bmod5$ the group is $S_5$.
\end{prop}
\begin{proof}
Write $\psi=-n$. Irreducibility follows from Lemma~\ref{lem:girr}, so Lemma~\ref{lem:fiveedge} handles $\psi\equiv1\bmod5$. At $n=1$ the reduction modulo seven factors as
\[
 (X^2+2X-2)(X^3-2X^2-X-2).
\]
Neither factor has a root in $\F_7$, as substitution of $0,\ldots,6$ confirms. Both are irreducible and distinct. A Frobenius element of cycle type $(2,3)$ has cube a transposition, so Lemma~\ref{lem:perm5} gives $S_5$.

Let $n\ge2$ and $\psi\not\equiv1\bmod5$. Put
\[
 B_n=n^4-n^3+n^2-n+1,\qquad a_n=n^2-n/2 .
\]
Then
\[
 B_n-a_n^2=\tfrac34n^2-n+1>0,\qquad
 (a_n+\tfrac12)^2-B_n=\tfrac14(n-1)(n+3)>0.
\]
As $a_n$ is a half-integer or an integer, the open interval $(a_n,a_n+1/2)$ contains no integer. Thus $B_n$ is not a square. It is odd and $\gcd(n+1,B_n)=\gcd(n+1,5)=1$ by evaluation at $-1$. Also $5\nmid B_n$, since $B_n\equiv(n+1)^4\bmod5$. Some odd $p\ne5$ has $v_p(B_n)$ odd, giving
\[
 v_p(1-\psi^5)=v_p((n+1)B_n)=v_p(B_n).
\]
Apply Lemmas~\ref{lem:oddval} and~\ref{lem:perm5}.
\end{proof}

\subsection{The mod-two representation and connected monodromy}

\begin{lemma}[Residual identification]\label{lem:res}
Assume $\mathfrak G_\psi\supseteq A_5$. The reduction on any stable $\Z_2$-lattice in $V_\psi$ is, after scalar extension to $k=\cl{\F}_2$, isomorphic to
\[
 E=\{(u_1,\ldots,u_5)\in k^5:\textstyle\sum u_i=0\}
\]
with its permutation action through $\mathfrak G_\psi$. The action is faithful on $\mathfrak G_\psi$ and remains irreducible on $A_5$.
\end{lemma}
\begin{proof}
\emph{Step 1.} \emph{Irreducibility of the target.}
The sum of coordinates of the constant vector $\mathbf 1$ is $5=1$ in $k$. Thus $k^5=k\mathbf 1\oplus E$ and the action on $E$ is faithful. Let $E'$ be a nonzero $A_5$-submodule of $E$. Choose $v\ne0$ in $E'$. It cannot be constant, so some three-cycle moves it. Subtract this translate from $v$. The resulting nonzero vector $w$ is supported on at most three letters. In suitable coordinates, with standard basis $e_i$,
\[
 w=(a,b,c,0,0),\quad a\ne0,\qquad (1-(145))w=a(e_1-e_4)\in E'.
\] The group $A_5$ is doubly transitive since the parity of a permutation carrying one ordered pair to another can be corrected on the remaining three letters. Hence $E'$ contains every $e_i-e_j$, so $E'=E$.

\emph{Step 2.} \emph{Trace equality in characteristic two.}
Write $P$ for the action of $\Ga_\Q$ on $E$ and $R$ for the given lattice reduction over $k$. The trace of the permutation on $k^5$ counts fixed letters. Subtracting the constant line gives
\[
 \tr P(\gamma)=\#\operatorname{Fix}(\gamma)-1=\tr R(\gamma)
\]
by \eqref{eq:mod}. Given $\sum_j c_jR(\gamma_j)=0$, for each $\delta\in\Ga_\Q$ one has
\[
 \tr\left(\left(\sum_jc_j P(\gamma_j)\right)P(\delta)\right)
 =\sum_jc_j\tr R(\gamma_j\delta)=0.
\]
Let $\mathcal A$ be the span of $P(\Ga_\Q)$, a unital algebra acting irreducibly on $E$ by Step~1. For a basis $v_1,\ldots,v_4$ of $E$ the subspace
\[
 \{(Av_1,\ldots,Av_4):A\in\mathcal A\}\subseteq E^{\oplus4}
\]
is an $\mathcal A$-submodule. If proper, it is killed by some nonzero module map $E^{\oplus4}\to E$, since a finite direct sum of simple modules is semisimple with all constituents isomorphic to $E$. By Schur's lemma such a map is a scalar linear combination of the projections. Evaluating at $A=1$ contradicts independence of the $v_i$. Hence arbitrary images of the basis can be prescribed, giving $\operatorname{span}_k P(\Ga_\Q)=\End_k(E)$. Pairing with its matrix units extracts each entry of the left factor. Thus $\sum_j c_jP(\gamma_j)=0$. The assignment $R(\gamma)\mapsto P(\gamma)$ extends to a surjective algebra map from the span of the $R(\gamma)$ onto the $16$-dimensional algebra $\End_k(E)$. The source is contained in a $16$-dimensional matrix algebra. Both algebras must be full, and the isomorphism is conjugation. Indeed write $B_{ij}$ for the preimages of matrix units, choose $w\ne0$ in the image of $B_{11}$, and set $w_i=B_{i1}w$. Applying $B_{1j}$ to a linear relation shows its $j$th coefficient is zero. In this basis $B_{ij}w_l=\delta_{jl}w_i$, as required. For the relation with the splitting field see \cite[\S\S5--6]{TY}. In the $S_5$ case this also recovers the standard module of \cite[Theorem~1.4]{Yam}.
\end{proof}

\begin{lemma}[Two connected alternatives]\label{lem:types}
Let $H\subseteq\GSp_4$ be connected reductive in characteristic zero and absolutely irreducible in the defining representation. Over an algebraic closure its derived Lie algebra is $\s_4$ or $\mathfrak{sl}_2$ acting through $\Sym^3$. In the second case every semisimple element of $H$ has eigenvalues $c,ct,ct^2,ct^3$ for some nonzero $c,t$.
\end{lemma}
\begin{proof}
We use the structure of connected reductive groups in characteristic zero \cite{MilAGAr} and the highest-weight classification and Weyl dimension formula \cite{HumAr}. The connected centre acts by scalars by Schur's lemma. The product of this centre and the derived subgroup surjects onto $H$, so the derived subgroup acts irreducibly. As it lies in $\Sp_4$, its rank is at most two. Its rank is positive because a scalar group is reducible in dimension four.

We work on the simply connected cover of the derived group, which preserves irreducibility and the invariant form. No simple Lie factor acts trivially since the derived Lie algebra embeds in $\s_4$. If there are two simple factors, both are of type $A_1$ and the irreducible module is the tensor product of two modules of dimensions at least two. The dimensions must both equal two. The standard alternating forms then give a nondegenerate \emph{symmetric} invariant tensor product form. Schur's lemma gives uniqueness of the invariant bilinear form up to scalar, contradicting the given alternating form.

For a simple rank-two algebra, the root systems are $A_2,C_2,G_2$. With nonnegative integer highest-weight coordinates $a,b$, the $A_2$ dimension is $(a+1)(b+1)(a+b+2)/2$, which is $1,3$ or at least $6$. The $G_2$ dimension by the Weyl formula is
\[
 \frac{(a+1)(b+1)(a+b+2)(a+2b+3)(a+3b+4)(2a+3b+5)}{120},
\]
which for nonzero weight is at least $\min(7,14)=7$. A subalgebra of type $C_2$ has dimension ten and hence equals $\s_4$. In rank one the irreducible four-dimensional $\mathfrak{sl}_2$ module has weights $3,1,-1,-3$. For a torus element with defining eigenvalues $u,u^{-1}$ these give $u^{-3}(1,u^2,u^4,u^6)$. Allow the central scalar and use conjugacy into a maximal torus to obtain the claimed list.
\end{proof}

\begin{prop}\label{prop:generic}
If $\mathfrak G_\psi\supseteq A_5$, then $G_{\{\psi\}}=\GSp(V_\psi)$. This includes every integer $\psi\notin\{0,1,51\}$.
\end{prop}
\begin{proof}
Write $G=G_{\{\psi\}}$ and $H=G^\circ$. 

\emph{Step 1.} \emph{Passage to characteristic zero.}
Let $\Gamma'\subseteq\Ga_\Q$ map onto a subgroup containing $A_5$ in $\mathfrak G_\psi$. If a proper nonzero invariant subspace $U$ exists over $\cl{\Q}_2$, a basis defines it over a finite coefficient extension $E'/\Q_2$. Let $\Lambda'$ be a stable lattice extended to the valuation ring of $E'$, with uniformizer $\varpi$. Since $U\cap\Lambda'$ is saturated,
\[
 (U\cap\Lambda')\cap\varpi\Lambda'=\varpi(U\cap\Lambda').
\]
Indeed if $\varpi v\in U$ then $v\in U$, and clearing denominators in a basis of $U$ shows that $U\cap\Lambda'$ spans $U$. It is free over the valuation ring. Its reduction has dimension $\dim U$ and injects into $\Lambda'/\varpi\Lambda'$, contradicting Lemma~\ref{lem:res}. This proves absolute irreducibility for every such $\Gamma'$. In particular $G$ acts absolutely irreducibly. The unipotent radical of $H$ has a nonzero fixed vector by triangularization. It is characteristic in $H$, hence normal in $G$, so its fixed space is $G$-stable. The fixed space must be all of $V_\psi$. Faithfulness implies the radical is trivial.

\emph{Step 2.} \emph{Connected irreducibility.}
After scalar extension the reductive group $H$ acts completely reducibly. Its isotypic components are permuted by $\Ga_\Q$ since $H$ is normal in $G$. If there are $d$ such components, the permutation kernel $\Gamma'$ has solvable quotient, as $d\le4$. Its image in $\mathfrak G_\psi$ is a normal subgroup with solvable quotient. The quotient map kills $A_5$, since the image of a perfect group is perfect and a solvable perfect group is trivial. Thus this image of $\Gamma'$ contains $A_5$. Step 1 forces $d=1$ since $\Gamma'$ stabilizes each component.

Let $\Ga'$ denote the preimage of $H$. It is closed of finite index, hence open. Over a finite coefficient extension $E'$ defining one constituent $U$ and all the isomorphisms, we have
\[
 (V_\psi\otimes E')|_{\Ga'}\simeq U^{\oplus m},\qquad
 1=\dim\operatorname{gr}^i D_{\rm dR}(V_\psi\otimes E')
   =m\dim\operatorname{gr}^i D_{\rm dR}(U)\quad(0\le i\le3).
\]
Here $D_{\rm dR}$ denotes de Rham periods at a fixed place above two, with dimensions on one coefficient component after extending scalars. The equalities follow from filtered base change under finite extension, additivity, and the four distinct weights of Section~\ref{sec:toric}. Hence $m=1$.

\emph{Step 3.} \emph{Elimination of the symmetric cube.}
Lift a five-cycle to $\gamma\in\Ga_\Q$ and set $h=\rho_\psi(\gamma)$. The characteristic polynomial on the reduction is
\[
 (X^5-1)/(X-1)=X^4+X^3+X^2+X+1
\]
by Lemma~\ref{lem:res}. Its roots are distinct and nonzero, since $X^5-1$ is separable modulo two. All eigenvalues are units in a common splitting field by integrality and the unit constant term, and they reduce there to those four different roots. Hence $h$ is semisimple, and for different eigenvalues $\lambda_i,\lambda_j$ their ratio reduces to a primitive fifth root. Since the order of $2$ modulo $5$ is four, the residue degree of $\Q_2(\lambda_i/\lambda_j)$ is at least four. In particular
\[
 [\Q_2(\lambda_i/\lambda_j):\Q_2]\ge4\quad(i\ne j).
\]

Put $\mathfrak d=\Lie(H^{\rm der})$. Since $H^{\rm der}$ is normal in $G$, conjugation by $h$ preserves $\mathfrak d$ and is semisimple there. In the second case of Lemma~\ref{lem:types},
\[
 \dim\mathfrak d=3,\qquad
 \operatorname{Spec}(\operatorname{Ad}(h)|_{\mathfrak d})
 \subseteq\{\lambda_i/\lambda_j:1\le i,j\le4\}.
\]
The degree bound forces $\det(XI-\operatorname{Ad}(h)|_{\mathfrak d})=(X-1)^3$, whence $\operatorname{Ad}(h)|_{\mathfrak d}=I$. Thus $h$ commutes with the irreducible derived Lie algebra, forcing $h$ scalar by Schur's lemma. This contradicts its distinct reductions. Hence $H$ contains $\Sp(V_\psi)$ by the first case. Its multiplier has infinite image, as a finite-index subgroup of the original cyclotomic image raised to the power $-3$. The image is therefore Zariski dense in $\U$. This gives dimension eleven and equality with $\GSp(V_\psi)$ by connectedness. Finally use Lemma~\ref{lem:g} and Proposition~\ref{prop:negative}.
\end{proof}
\section{The fibre at 51 and two Frobenius polynomials}\label{sec:51}

The rational root of $g_{51}$ precludes a residual five-cycle. We use two local conditions on the connected group. At seven the powers of Frobenius give irreducibility over $\Q_2$, and at thirteen they give a rational line on which the commutant acts faithfully.

\begin{lemma}\label{lem:counts}
For $p=7,13$, write $F_p$ for geometric Frobenius on $V_{51}$. Put $a=T_{51}(p)$, $b=(a^2-T_{51}(p^2))/2$ and $m=p^3$. The characteristic polynomial is
\[
 P_p(X)=X^4-aX^3+bX^2-maX+m^2
\]
with coefficients given by the following counts.
\[
\begin{array}{c|rr|rr|r}
 p & \#U_{51}(\F_p)&\#U_{51}(\F_{p^2})&a&T_{51}(p^2)&b\\ \hline
 7 &195&109075&-10&-740&420\\
 13&1580&4712830&15&745&-260
\end{array}
\]
\end{lemma}
\begin{proof}
Since $51^5\equiv4\bmod7$ and $51^5\equiv-1\bmod13$, both primes are admissible. If $J$ represents the alternating form, then
\[
 F_p^{\mathsf T}JF_p=mJ,\qquad F_p^{\mathsf T}=J(mF_p^{-1})J^{-1},
 \qquad \det F_p=m^2 ,
\]
the last identity following by taking the exterior square of the form. For the elementary symmetric functions $e_i$ of the eigenvalues $\alpha_i$ this gives
\[
 e_1=a,\qquad 2e_2=a^2-T_{51}(p^2),\qquad
 e_3=e_4\sum_i\alpha_i^{-1}=ma,\qquad e_4=m^2 .
\]

We determine the two traces by a torus congruence, using the Teichm\"uller argument of \cite[Theorem~3.1]{HarveyGeo}. Write $q=p^f$ with $f=1,2$, $k=f+1$, and put
\[
 F(X)=X_1+\cdots+X_4+(X_1X_2X_3X_4)^{-1}-255,\qquad
 D(X)=\prod_{i=0}^{f-1}F(X^{p^i})^{p-1}.
\]
Let $\mu_{q-1}$ be the group of $(q-1)$st roots of unity in the unramified extension of $\Q_p$ with residue field $\F_q$. For $X\in\mu_{q-1}^4$,
\[
 D(X)\equiv F(X)^{q-1}\pmod p,\qquad
 (1-D(X))^k\equiv
 \begin{cases}
 1\bmod p^k &\text{if }F(X)\equiv0\bmod p,\\
 0\bmod p^k &\text{otherwise}.
 \end{cases}
\]
Indeed, in the first case all $f$ factors before exponentiation are divisible by $p$ and $f(p-1)\ge k$.

For $0\le j\le k$ put $I_j=j\Delta_{\rm tor}\cap M$, where $\Delta_{\rm tor}$ and $M$ are as in Section~\ref{sec:toric}. In the matrix
\[
 A_j(u,v)=[X^{pu-v}]F(X)^{j(p-1)},\qquad u,v\in I_j ,
\]
brackets denote Laurent coefficients. Orthogonality of the characters of $\mu_{q-1}^4$ gives
\begin{equation}\label{eq:geo8-count}
 \#U_{51}(\F_q)\equiv(q-1)^4
 \sum_{j=0}^k(-1)^j\binom{k}{j}\tr(A_j^f)\pmod{p^k}.
\end{equation}
For $f=1$ the surviving exponents are $(p-1)u$ with $u\in I_j$. For $f=2$ take exponents $c,d\in j(p-1)\Delta_{\rm tor}\cap M$ in the two factors before the substitution $X\mapsto X^p$. Then
\[
 c+pd\in(p^2-1)M
 \ \Longleftrightarrow\
 c=pu-v,\quad d=pv-u\quad\text{for some }u,v\in I_j.
\]
Indeed $u=(pc+d)/(p^2-1)$ and $v=(c+pd)/(p^2-1)$ are integral simultaneously and lie in $j\Delta_{\rm tor}$ by convexity. Thus the sum of the surviving coefficients is $\sum_{u,v} A_j(u,v)A_j(v,u)$, proving \eqref{eq:geo8-count}.

For explicit evaluation, identify $I_j$ with the quintuples $u_i\ge0$ of integers with $|u|=\sum_i u_i\le j$ via $u\mapsto\sum_i u_i\varepsilon_i$. Indeed one may subtract the smallest coefficient from all five in any real presentation with sum $j$. The differences are integers for a lattice point, and $j<5$ forces a zero coordinate in any integral presentation. With $h=j(p-1)$ set $r_i=pu_i-v_i+t$ and $r_0=h-p|u|+|v|-5t$. Then
\[
 A_j(u,v)=\sum_{\substack{t\ge0\\r_0,r_1,\ldots,r_5\ge0}}
 \binom{h}{r_0,r_1,\ldots,r_5}(-255)^{r_0}.
\]
The common shift $t$ accounts for the single relation $\sum_i\varepsilon_i=0$. It is nonnegative since some $u_i=0$, and $5t\le jp$.

For $0\le s\le j$ put $B_{j,s}=\sum_{|u|=s}(A_j^f)(u,u)\bmod p^k$. The table lists these partial traces in increasing order of $s$. For $j=0$ the trace is one. For $j>0$ the summand is invariant under permutations of $u$, so a partition $u$ padded with zeroes has multiplicity $5!/\prod_{a\ge0}(\#\{i:u_i=a\})!$. For $f=2$ and $|u|=j$ the condition $r_0\ge0$ forces $|v|=j,t=0$, and the two entries in the product require identical supports. For the interior rows the only partitions are the empty partition, $(1),(2),(1,1)$, and $|v|<j$ follows by symmetry. For example $B_{1,1}=5$ and
\[
 B_{1,0}=\left(\sum_{t=0}^{\lfloor(p-1)/5\rfloor}
 \frac{(p-1)!\,(-255)^{p-1-5t}}{(p-1-5t)!\,(t!)^5}\right)^f .
\]
{\small\setlength{\arraycolsep}{3.5pt}
\[
\begin{array}{r|r|c|c|c|r}
 q&p^k&(B_{1,s})_s&(B_{2,s})_s&(B_{3,s})_s&T_{51}(q)\bmod p^k\\ \hline
 7&49&(11,5)&(33,34,33)&\text{--}&39\\
 13&169&(119,5)&(54,65,44)&\text{--}&15\\
 49&343&(317,5)&(6,290,152)&(291,235,92,250)&289\\
 169&2197&(979,5)&(1473,416,1695)&(643,438,704,174)&745
\end{array}
\]}
The last column follows from \eqref{eq:geo8-count} and \eqref{eq:count}. To recover the integers, rotate the five coordinates with product one and sum $255$. A fixed point would have all coordinates equal to $51$, contradicting admissibility. Thus $5\mid\#U_{51}(\F_q)$. Since $q^3-4q^2+6q-4\equiv0\bmod5$ for these four values of $q$, it follows that
\[
 T_{51}(q)\equiv0\bmod5,\qquad
 T_{51}(p^2)\equiv T_{51}(p)^2\bmod2 .
\]
The latter follows from $2e_2=a^2-T_{51}(p^2)$ and integrality of $e_2$ at two. By purity \cite[Th\'eor\`eme~1.6]{DelIAr}, $|T_{51}(q)|\le4q^{3/2}$. The interval has length less than $5p^2$ for $f=1$ and less than $10p^3$ for $f=2$. Successive use of the two congruences gives
\[
 (T_{51}(7),T_{51}(13),T_{51}(49),T_{51}(169))=(-10,15,-740,745).
\]
The point counts now follow from \eqref{eq:count}, and $b$ follows from the formula for $e_2$.
\end{proof}

\begin{lemma}\label{lem:powers}
Every positive power of $F_7$ has irreducible characteristic polynomial over $\Q_2$. Every positive power of $F_{13}$ has a simple eigenvalue in $\Q_2$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:counts}, $v_p(a)=0$ and $v_p(b)=1$ at both primes. The Newton polygon \cite{RobAr} has vertices and successive slopes
\[
 (0,6),(1,3),(2,1),(3,0),(4,0),\qquad -3,-2,-1,0 .
\] Thus the four roots have distinct $p$-adic valuations $0,1,2,3$ at a fixed extension of $v_p$ to the splitting field. No ratio of different roots is torsion. Indeed every root of unity has valuation zero. Distinctness after taking any positive power is an assertion about algebraic numbers, independent of the embedding of a splitting field into a local algebraic closure. In particular, inside $\cl{\Q}_2$ the bijection $\alpha\mapsto\alpha^n$ commutes with $\Gal(\cl{\Q}_2/\Q_2)$ for every $n\ge1$. Its image, with multiplicity one, consists of the eigenvalues of $F_p^n$.

To test the Galois action over $\Q_2$, divide $P_p$ by $X^2$ and use $Y=X+m/X$. Put
\[
 Q_p(Y)=Y^2-aY+b-2m,\quad \Delta_p=a^2-4(b-2m),\quad
 N_p=(b+2m)^2-4ma^2.
\]
For the two roots $y_1,y_2$ of $Q_p$ one has
\begin{align*}
 P_p(X)&=X^2Q_p(X+m/X)=\prod_{i=1}^2(X^2-y_i X+m),\\
 \prod_{i=1}^2(y_i^2-4m)
 &= (y_1y_2+4m)^2-4m(y_1+y_2)^2=N_p.
\end{align*}
A nonzero $2$-adic number is square precisely when its valuation is even and its unit part is $1$ modulo eight. For the unit condition, odd squares are $1$ modulo eight. Conversely an odd solution of $u^2\equiv d\bmod 2^n$ for $n\ge3$ can be corrected by either $0$ or $2^{n-1}$ to solve the next congruence, since the latter correction changes the square by $2^n$ modulo $2^{n+1}$. These successive corrections converge in $\Z_2$. The relevant integers are
\[
\begin{array}{c|rr|cc}
p&\Delta_p&N_p&\text{odd part of }\Delta_p\bmod8&\text{odd part of }N_p\bmod8\\\hline
7&1164&1086036&3&5\\
13&18841&15112656&1&5
\end{array}
\]
with respective pairs of $2$-adic valuations $(2,2)$ and $(0,4)$. \par For $p=7$, $\Delta_7$ is nonsquare and $y_1$ generates a quadratic extension of $\Q_2$. Its conjugate is $y_2$. The norm $N_7$ of $y_1^2-4m$ is nonsquare, so this element is nonsquare in that extension. Solving $X^2-y_1 X+m=0$ gives degree four over $\Q_2$ because $y_1=X+m/X$ belongs to the field of the root.

For $p=13$, $\Delta_{13}$ is square, so the two $y_i$ are in $\Z_2$. Their sum is odd, hence one is odd and one is even. For the odd root, $y_i^2-4m\equiv5\bmod8$. The product $N_{13}$ has the same square class as this odd discriminant. Consequently the discriminant for the even root is square in $\Q_2$. The nonzero discriminant then gives two distinct roots $(y_i\pm\sqrt{y_i^2-4m})/2$ in $\Q_2$. Neither can occur for the other $y_i$, since $X$ determines $X+m/X$. In particular there is a rational simple root, and the observation about powers finishes the proof.
\end{proof}

\begin{prop}\label{prop:51}
The group $G_{\{51\}}$ is $\GSp(V_{51})$.
\end{prop}
\begin{proof}
Put $H=G_{\{51\}}^\circ$. Some positive powers $F_7^k$ and $F_{13}^l$ belong to $H$ because the component group is finite. A proper nonzero $H$-stable subspace over $\Q_2$ would factor the characteristic polynomial of $F_7^k$ into the characteristic polynomials on the subspace and quotient. This contradicts Lemma~\ref{lem:powers}. Hence $H$ acts irreducibly over $\Q_2$. Over an algebraic closure the unipotent radical fixes a nonzero vector by triangularization \cite{MilAGAr}. The radical is defined over the perfect field $\Q_2$. Its nonzero fixed space descends and is $H$-invariant. The radical therefore acts trivially, so $H$ is reductive.

By Schur's lemma the algebra $\End_H(V_{51})$ is a division algebra. Each of its elements commutes with $F_{13}^l$, hence preserves the simple rational eigenline $L_{\mathrm{eig}}$ from Lemma~\ref{lem:powers}. The restriction
\[
 \End_H(V_{51})\longrightarrow\End_{\Q_2}(L_{\mathrm{eig}})=\Q_2
\]
is unital and has zero kernel because a nonzero element is invertible. This identifies the commuting algebra with $\Q_2$. The equations defining a commutant are linear and commute with scalar extension. A proper summand after scalar extension would yield a nonscalar commuting projector by complete reducibility. This proves absolute irreducibility.

In the second alternative of Lemma~\ref{lem:types}, the roots for $F_7^k$ would be $ct^i$ for $0\le i\le3$ with $t$ of infinite order. Each Galois automorphism over $\Q_2$ would permute the exponents by a permutation $\sigma$. The relations between consecutive terms imply
\[
 \sigma(0)+\sigma(2)=2\sigma(1),\qquad
 \sigma(1)+\sigma(3)=2\sigma(2)
\]
because $t$ has infinite order. The four exponents thus form an arithmetic progression permuting $0,1,2,3$, with common difference $\pm1$. Only identity and reversal satisfy these equations. This action is intransitive, contradicting irreducibility over $\Q_2$. Hence the derived Lie algebra is $\s_4$, and the connected derived group equals $\Sp_4$ by dimension. The multiplier image of the finite-index subgroup landing in $H$ is infinite, so its algebraic closure is $\U$. This yields $\dim H=11$ and hence $H=G_{\{51\}}=\GSp(V_{51})$.
\end{proof}

\section{Separation and the joint group}\label{sec:joint}

We use the Goursat--Kolchin--Ribet argument of \cite[Proposition~1.8.2]{KatzGKRGeo}. For the common multiplier group, the possible scalar characters of an identification between two factors have order dividing two. We give the reduction explicitly to retain this constraint on the full group.

\briefhead{Structure of the target at any coefficient prime.}
For the groups defined in Section~\ref{sec:main}, the morphism
\[
 \U\times D_{S,\ell}\longrightarrow M_{S,\ell},\qquad
 (c,(h_\psi)_\psi)\longmapsto (c h_\psi)_\psi
\]
is surjective over the algebraic closure. Choose $c$ with $c^2$ equal to the common multiplier, then take $h_\psi=c^{-1}g_\psi$. Its kernel consists of the two simultaneous signs $(c,(c^{-1}I)_\psi)$ with $c=\pm1$. Each rank-four symplectic group is connected and perfect \cite{MilAGAr}. Its Lie algebra consists in a symplectic basis of blocks $\left(\begin{smallmatrix}A&B\\C&-A^{\mathsf t}\end{smallmatrix}\right)$ with $A$ arbitrary and $B,C$ symmetric of size two. Thus the dimension is $4+3+3=10$. The central isogeny therefore gives
\[
 M_{S,\ell}^\circ=M_{S,\ell},\qquad
 \dim M_{S,\ell}=10r+1,\qquad M_{S,\ell}^{\rm der}=D_{S,\ell}.
\]

In this section $S$ is a finite nonempty set of rational parameters, with $G_{\{\psi\}}=\GSp(V_\psi)$ for each $\psi\in S$. Propositions~\ref{prop:generic} and~\ref{prop:51} establish this assumption for all integers outside $\{0,1\}$. Write $r=|S|$. All Lie algebra arguments below may be made over $\cl{\Q}_2$.

\begin{lemma}[A pair obstruction]\label{lem:pair}
Under the individual fullness assumption above, if $\psi,\phi\in S$ are distinct and $G_{\{\psi,\phi\}}\ne M_{\{\psi,\phi\}}$, there are a symplectic identification $C:V_\psi\to V_\phi$ over $\cl{\Q}_2$ and a continuous character $\epsilon:\Ga_\Q\to\{\pm1\}$ such that
\[
 \rho_\phi(\gamma)=\epsilon(\gamma) C\rho_\psi(\gamma) C^{-1}
 \qquad(\gamma\in\Ga_\Q).
\]
In particular all squared traces agree and the residual traces agree.
\end{lemma}
\begin{proof}
\emph{Step 1.} \emph{The graph.}
Write $\mathfrak g=\Lie G_{\{\psi,\phi\}}$ and $\mathfrak h=[\mathfrak g,\mathfrak g]$. The two projections have closed algebraic image containing the dense single images, hence are surjective. In characteristic zero their differentials are surjective, since the quotient maps of algebraic groups onto their images are smooth \cite{MilAGAr}. The Lie algebra of the similitude group is the direct sum of the symplectic algebra and the scalar line. Indeed $X^{\mathsf T}J+JX=bJ$ is equivalent to $X-(b/2)I\in\s(V)$, with $J$ the pairing matrix and $b$ the differential of the multiplier. Taking brackets shows that $\mathfrak h$ projects onto both factors of
\[
 \s(V_\psi)\oplus\s(V_\phi).
\]
If $\mathfrak h$ filled this sum, the common multiplier, also surjective and killing brackets on Lie algebras, would give $\dim\mathfrak g\ge21$. The connected ambient group $M_{\{\psi,\phi\}}$ has dimension $21$, contradicting properness. For the two projections $\pi_1,\pi_2$ the subspaces
\[
 \pi_1(\ker\pi_2)\lhd\s(V_\psi),\qquad
 \pi_2(\ker\pi_1)\lhd\s(V_\phi)
\]
are ideals by surjectivity. A nonzero ideal would be a whole summand by simplicity, giving the full sum by surjectivity on the other factor. Thus both vanish and
\[
 \mathfrak h=\{(X,\alpha(X)):X\in\s(V_\psi)\},\qquad
 \alpha=\pi_2\pi_1^{-1}.
\]
After any symplectic identification the isomorphism is an automorphism of a Lie algebra of type $C_2$. The two simple roots have different lengths, leaving no diagram automorphism. By the description of automorphisms of split simple Lie algebras \cite{HumAr}, the automorphism is inner. The symplectic group surjects onto its adjoint quotient over the algebraic closure, so the original isomorphism is $X\mapsto CXC^{-1}$ for some symplectic $C$.

\emph{Step 2.} \emph{The full group.}
Every pair $(h,k)$ in the joint group normalizes this graph since the bracket algebra is characteristic. Therefore, for all $X\in\s(V_\psi)$,
\[
 kCXC^{-1}k^{-1}=ChXh^{-1}C^{-1}.
\]
It follows that $(ChC^{-1})^{-1}k$ commutes with $\s(V_\phi)$. The standard module is irreducible, so this ratio is scalar. Thus
\[
 k=c\,ChC^{-1},\qquad c^2=\nu(k)/\nu(h)=1 .
\]
The ratio $(ChC^{-1})^{-1}k$ is continuous and central, so $c$ restricts to the required continuous character on the Galois image. Taking traces and then either squaring or reducing the integral traces modulo two removes the sign.
\end{proof}

\begin{prop}[Pairwise and joint separation]\label{prop:joint}
Assume each individual group is full. If every pair in $S$ has full joint group, then $G_S=M_S$. This equality persists after every finite base extension. A sufficient test is that each pair $\psi,\phi$ satisfies at least one of the following conditions.
\begin{enumerate}
\item At a common odd admissible prime $p$ one has $T_\psi(p)^2\ne T_\phi(p)^2$.
\item $L_\psi\ne L_\phi$ and at least one of $\mathfrak G_\psi,\mathfrak G_\phi$ contains $A_5$.
\end{enumerate}
\end{prop}
\begin{proof}
\emph{Step 1.} \emph{Pair tests.}
The first condition contradicts the trace consequence of Lemma~\ref{lem:pair} at geometric Frobenius. For the second condition, reorder the pair so that $[L_\psi:\Q]\ge[L_\phi:\Q]$. Then $\mathfrak G_\psi$ contains $A_5$. Indeed a subgroup of $S_5$ of order at least $60$ has index one or two and the index-two subgroup is unique. Put $L_\cap=L_\psi\cap L_\phi$. By the ordering and inequality of the fields, $L_\cap\ne L_\psi$. Thus $\Gal(L_\psi/L_\cap)$ is a nontrivial normal subgroup of $\mathfrak G_\psi$. It contains $A_5$ by simplicity of $A_5$ and the normal subgroup structure of $S_5$.

Choose a five-cycle in $\Gal(L_\psi/L_\cap)$ and the identity on $L_\phi$. They agree on $L_\cap$ and hence lift simultaneously to $\gamma\in\Ga_\Q$. Indeed restriction embeds the compositum group into the fibre product over $\Gal(L_\cap/\Q)$, and the orders agree by the degree formula for Galois composita. Formula~\eqref{eq:mod} gives traces congruent to $1+0$ and $1+5$ modulo two. These differ, contradicting Lemma~\ref{lem:pair} if the pair group were proper.

\emph{Step 2.} \emph{Induction on the number of factors.}
Order $S$ and put $\mathfrak s_i=\s(V_{\psi_i})$. Let $\mathfrak h_S$ be the bracket algebra of $\Lie G_S$. The single case holds by assumption. For $r\ge2$ the induction hypothesis applied after dropping the last factor gives a surjection
\[
 \mathfrak h_S\longrightarrow\bigoplus_{i<r}\mathfrak s_i.
\]
The kernel is an ideal of $\mathfrak s_r$ by surjectivity on the last factor. If zero, $\mathfrak h_S$ would be the graph of a surjective homomorphism from $\bigoplus_{i<r}\mathfrak s_i$ to $\mathfrak s_r$. The images of individual factors are commuting ideals in $\mathfrak s_r$, so just one can be nonzero, as the target is simple and nonabelian. This factor maps isomorphically, making the corresponding pair projection a graph, contrary to pairwise fullness. Hence the kernel is $\mathfrak s_r$ and $\mathfrak h_S=\bigoplus_{i\le r}\mathfrak s_i$.

The common multiplier adds one dimension. Indeed the differential of the multiplier is surjective and the full bracket algebra lies in its kernel. This gives $\dim G_S=10r+1=\dim M_S$ and equality by connectedness of $M_S$. On passing to a finite extension, finitely many translates of the new closure cover $M_S$. A connected algebraic group is irreducible over the algebraic closure, so one translate already equals $M_S$.
\end{proof}

For $\psi\ge2$ integral and different from $51$, Lemma~\ref{lem:g} shows that distinct discriminant classes force distinct splitting fields. Let $\mathcal P$ consist of primes $p\ne5$ with $p\not\equiv1\bmod5$. Define $\Phi_5(X)=1+X+X^2+X^3+X^4$ and, for $n\ge1$ integral, put
\[
 A(n)=\prod_{\substack{p\in\mathcal P\\ v_p(n)\ {\rm odd}}}p,\qquad
 D(n)=-5n\Phi_5(1+n)=5(1-(1+n)^5).
\]
For $p\in\mathcal P$ the map $x\mapsto x^5$ permutes $\F_p$ since $\gcd(5,p-1)=1$. A root of $\Phi_5$ would have fifth power one, forcing it to be one, yet $\Phi_5(1)=5$ is nonzero there. Thus $v_p(D(n))=v_p(n)$ for all $p\in\mathcal P$. Its parity is determined by $d_{1+n}$, which therefore determines $A(n)$. For squarefree $n$ supported on $\mathcal P$ one has $A(n)=n$. This separates all such parameters by Proposition~\ref{prop:joint}. None equals $51$ since $50$ is divisible by $5$. One may adjoin $51$ since its splitting field has degree at most $24$ by Lemma~\ref{lem:girr}.

\subsection{The weight-three part of the torus chart}\label{sec:chart}
Let $j_\psi:U_\psi\hookrightarrow W_\psi$ denote the open immersion. Fix an embedding of the field of definition into $\C$. In this subsection $H^m$ without coefficients denotes Betti cohomology with rational coefficients and $\mathcal W_\bullet$ denotes Deligne's increasing weight filtration.

\begin{lemma}[Comparison through the open part]\label{lem:chart}
The map $j_\psi^*$ identifies $H^3(W_\psi)$ with $\mathcal W_3 H^3(U_\psi)$. Two smooth projective models with the same open chart and simple normal crossings boundaries whose components have vanishing $H^1$ give the same subspace. If the data are defined over a number field, the identification of images respects the corresponding Galois representations.
\end{lemma}
\begin{proof}
Write $D^{[a]}$ for the disjoint union of the $a$-fold intersections of distinct boundary components, with $D^{[0]}=W_\psi$. In the weight spectral sequence of the open complement \cite[\S\S3.1--3.2, especially (3.2.5)]{DelII},
\[
 E_1^{-a,b}=H^{b-2a}(D^{[a]})(-a)
       \ \Longrightarrow\ H^{b-a}(U_\psi),\qquad a\ge0 .
\]
The differential $d_1$ is the alternating sum of Gysin maps. Here $(-a)$ adds $2a$ to the weight, and $D^{[a]}$ is smooth projective. Thus each term has weight $b$. For $r\ge2$, $d_r$ changes the second index by $1-r$, so purity forces $d_r=0$. Total degree three requires $b=3+a\ge3$. In weight three only $a=0$ contributes. There is no outgoing differential and the edge sequence is
\[
 H^1(D^{[1]})(-1)\xrightarrow{d_1}H^3(W_\psi)
   \xrightarrow{j_\psi^*}\mathcal W_3 H^3(U_\psi)\longrightarrow0 .
\]
Each surface component has a dense open given by a torus times a split hyperplane complement, by Lemma~\ref{lem:bd}. Both factors are rational. A smooth projective rational surface has zero $H^1$ since resolving its birational map to the projective plane by point blowups preserves $H^1$. This kills the left term. For the blowup assertion, the exceptional divisor of a point blowup is $\mathbb P^1$, and the blowup formula adds only $\Q(-1)$ in degree two for a surface. Equivalently, one may resolve the map from $\mathbb P^2$ to the given component and use injectivity of pullback by the resulting degree-one morphism, whose pushforward is a left inverse by the projection formula. The same edge computation proves the comparison for any other model as stated.

For the arithmetic assertion, extend scalars from $\Q$ to an $\ell$-adic field and use Betti--\'etale comparison, which commutes with both restrictions. The equal images now lie inside one \'etale vector space. The two restriction maps are Galois-equivariant injections with that image, so the induced isomorphism is equivariant. For a finite \'etale quotient $\pi:U'\to U$ by a group $A$, the trace identities
\[
 \pi_*\pi^*=|A|\,\mathrm{id},\qquad
 \pi^*\pi_*=\sum_{\sigma\in A}\sigma^*
\]
give $H^3(U)\simeq H^3(U')^A$, hence the same equality on $\mathcal W_3$ by strictness. For a group defined only after extending the base, its average is still Galois-equivariant when the group is stable under Galois conjugation. In a smooth proper family with relative simple normal crossings boundary, local topological trivializations of the pair induce local systems on the open charts, and restrictions commute with parallel transport. Such trivializations can be obtained by lifting coordinate vector fields on the base in adapted charts, tangent to every boundary component. A partition of unity combines the lifts, and properness permits integration over a sufficiently small base neighborhood. Equality of the images fibre by fibre thus gives equality as sub-local systems.
\end{proof}

\section{Semisimplicity and transfer to an auxiliary prime}\label{sec:transfer}
Fix a prime $\ell$. In this section $V_{x,\ell}=H^3_{\et}(W_{x,\qb},\Q_\ell)$ for a smooth rational parameter $x$. The sign in a quadratic twist takes values in $\Q$ and so makes sense simultaneously at all primes. To transport the twist, we first prove a semisimplicity criterion over $\Q$. It applies even at primes of bad reduction. We write $\operatorname{HT}$ for the multiset of Hodge--Tate weights, with $\Q_\ell(-1)$ of weight $1$, and $V_E=V\otimes_{\Q_\ell}E$ for coefficient extension.

\begin{lemma}[Semisimplicity for this Hodge type]\label{lem:allsemi}
Let $V$ be a continuous four-dimensional representation of $\Ga_\Q$ over $\Q_\ell$, unramified outside a finite set and de Rham at $\ell$. Assume that
\begin{enumerate}
\item at all but finitely many primes $v\ne\ell$, the eigenvalues of geometric Frobenius are algebraic and have absolute value $v^{3/2}$ at every complex embedding,
\item the Hodge--Tate weights are $0,1,2,3$, each once,
\item there is a perfect Galois-equivariant alternating pairing $V\otimes V\to\Q_\ell(-3)$.
\end{enumerate}
Then $V$ is absolutely semisimple. In the reducible case, over a finite extension $E$ of coefficients one has an orthogonal decomposition
\[
 V_E=V_{03}\oplus V_{12},\qquad
 \operatorname{HT}(V_{ij})=\{i,j\},\qquad
 \det V_{ij}\simeq E(-3).
\]
The two summands are absolutely irreducible, inequivalent and nondegenerate for the pairing.
\end{lemma}
\begin{proof}
\emph{Step 1.} \emph{The determinant.}
Every subspace after algebraic closure can be defined over a finite extension $E/\Q_\ell$, by adjoining the entries of a basis. Fix a nonzero proper stable subspace $A\subset V_E$ of dimension $m$. Subobjects and quotients of de Rham representations are de Rham, and Hodge--Tate multiplicities add in the resulting exact sequence \cite{BC,SenHT}. Indeed taking de Rham periods is left exact, and their dimensions on the two end terms are at most their respective ranks. Equality for the middle term forces both upper bounds to be attained. Applying the Hodge--Tate decomposition then gives additivity in each weight. In particular the determinant of $A$ has one weight $h$, the sum of its $m$ weights. These assertions use weights with multiplicities over $E$, since the local ground field is $\Q_\ell$. Write $\xi_\ell$ for the character on $\Q_\ell(-1)$. We claim that
\[
 \det A=\chi\,\xi_\ell^h,\qquad \chi\ \text{of finite order}.
\]
Indeed $\chi=(\det A)\xi_\ell^{-h}$ has weight zero. Upon restriction of scalars from $E$ all weights are still zero. It therefore becomes a sum of trivial semilinear representations after tensoring with the completed algebraic closure $\C_\ell$ of $\Q_\ell$. Sen's finite inertia criterion \cite{SenOriginalGeo}, in the form \cite[Chapter~5, Theorem~5.8]{SenHT}, gives finite image on inertia at $\ell$. At a finite prime $v\ne\ell$ the character on inertia factors through $\Z_v^\times$ by local class field theory \cite[Chapter~V]{NeuAr}. This group is virtually pro-$v$, whereas the compact image in $E^\times$ lies in $\mathcal O_E^\times$ and is virtually pro-$\ell$. The image is finite. There are only finitely many ramified primes. Raising $\chi$ to a common multiple of the inertia orders therefore kills all finite inertia. A continuous abelian character of $\Ga_\Q$ with this property is trivial by global class field theory \cite[Chapter~VI]{NeuAr}. Equivalently every finite quotient would give an everywhere finitely unramified abelian extension of $\Q$, and the image is profinite. Such a finite quotient is trivial also by Minkowski's discriminant bound, since an extension unramified at every finite prime has absolute discriminant one.

\emph{Step 2.} \emph{Rank and weights.}
At a good $v\ne\ell$ outside the exceptional set, the eigenvalues on $A$ form a submultiset of those on $V$. Comparing absolute values at any complex embedding yields
\[
 v^{3m/2}=\left|\det A(\operatorname{Frob}_v)\right|=v^h.
\]
Thus $2h=3m$. Since $1\le m\le3$, we get $m=2$, $h=3$. Only $\{0,3\}$ and $\{1,2\}$ have this sum among the two-element subsets of the given weights.

\emph{Step 3.} \emph{Orthogonality and splitting.}
An alternating form on a plane is zero or perfect. In the zero case $A=A^\perp$, since both have dimension two. More explicitly, the kernel of the surjective map $V_E\to A^\vee(-3)$ induced by the perfect form is $A^\perp$, and $A$ belongs to this kernel when the restricted form vanishes. The pairing then induces
\[
 V_E/A\simeq A^\vee(-3),\qquad
 \operatorname{HT}(A^\vee(-3))=\{3-i:i\in\operatorname{HT}(A)\}
 =\operatorname{HT}(A).
\]
Every weight of $A$ would occur twice in $V_E$, a contradiction. Hence $A$ is nondegenerate and $V_E=A\oplus A^\perp$ as representations. On each plane the pairing gives the determinant isomorphism to $E(-3)$. Their weight sets are different, and a proper subspace of either plane after further coefficient extension would violate Step 2.
\end{proof}

\begin{prop}[Transfer with the form]\label{pr:transfer}
Suppose that the two rational parameters $x,y$ have isomorphic representations at two up to a continuous sign character $\epsilon:\Ga_\Q\to\{\pm1\}$. This occurs in particular for a proper joint group when both individual groups are full, by Lemma~\ref{lem:pair}. For every prime $\ell$ there is an isomorphism
\[
 V_{y,\ell}\simeq V_{x,\ell}\otimes\epsilon
\]
over a finite extension of $\Q_\ell$ respecting the alternating forms up to a scalar.
\end{prop}
\begin{proof}
\emph{Step 1.} \emph{Compatibility.}
The smooth proper family of Section~\ref{sec:toric} gives unramifiedness outside finitely many primes by smooth proper base change \cite[\S\S17,20]{MilEt}. Deligne's purity theorem for smooth projective varieties \cite[Th\'eor\`eme~1.6]{DelIAr} gives the first hypothesis of Lemma~\ref{lem:allsemi}. De Rham comparison and the Hodge--Tate decomposition \cite[Theorem~1.6 and Corollary~1.8]{Sch} apply at the coefficient prime even at bad reduction. The weights and the pairing were computed in Section~\ref{sec:toric}. At all common admissible primes $v$ away from $2,\ell$ and the finite ramification set of $\epsilon$, Proposition~\ref{prop:trace} gives the same rational trace $T_x(v)$, respectively $T_y(v)$, in both realizations. Hence
\[
 \tr V_{y,\ell}(\operatorname{Frob}_v)=T_y(v)
 =\epsilon(\operatorname{Frob}_v)T_x(v)
 =\tr(V_{x,\ell}\otimes\epsilon)(\operatorname{Frob}_v).
\]
By Chebotarev density and continuity, the characters agree on the entire Galois group. For the Brauer--Nesbitt argument write $A$ for the algebra spanned by the simultaneous actions on $U=V_{y,\ell}$ and $U'=V_{x,\ell}\otimes\epsilon$ over $\cl{\Q}_\ell$. The traces agree on $A$ by linearity and are unchanged by semisimplification. If
\[
 A/\operatorname{rad}A\simeq\prod_i\operatorname{End}(S_i)
\]
and $e_i$ lifts a rank-one diagonal matrix unit in the $i$th factor, then in characteristic zero the multiplicities satisfy
\[
 [U:S_i]=\tr(e_i|U)=\tr(e_i|U')=[U':S_i].
\] Both representations are absolutely semisimple by the lemma and invariance of semisimplicity under twisting. A choice of isomorphism requires only finitely many algebraic coefficients.

\emph{Step 2.} \emph{Matching pairings.}
The twist retains the same target line because $\epsilon^2=1$. Transport the two pairings to one representation. On an absolutely irreducible representation their ratio is a scalar by Schur's lemma applied to the two identifications with the twisted dual. In the split case the cross pairing vanishes because its associated map is
\[
 V_{03}\longrightarrow V_{12}^\vee(-3)\simeq V_{12}
\]
between inequivalent irreducibles. Each restriction is therefore nondegenerate, and Schur's lemma gives one nonzero scalar on each plane. Rescale the intertwiner separately on the two planes by square roots of the inverse ratios, extending coefficients if necessary.
\end{proof}

\briefhead{Two local consequences.}
For a finite extension $L/\Q_p$ we write $\Ga_L=\Gal(\overline\Q_p/L)$ in local arguments, using a fixed embedding of $\qb$ into $\overline\Q_p$ for restriction. If both representations have good reduction at $p=\ell$, the local sign line embeds in
$\operatorname{Hom}(V_{x,p},V_{y,p})$ after the finite coefficient extension of Proposition~\ref{pr:transfer}. Indeed conjugating the intertwiner by the two local actions multiplies it by $\epsilon$. Good reduction gives crystallinity by crystalline comparison \cite{Tsu}. Crystalline representations are stable under subobjects and tensor operations, and a finite crystalline character is unramified. To see the latter assertion, trivialize the character over a finite Galois extension $L/\Q_p$ and compute its crystalline periods there. The identity $B_{\rm cris}^{\Ga_L}=L_0$, where $B_{\rm cris}$ is Fontaine's crystalline period ring and $L_0$ is the maximal unramified subfield of $L$, identifies the period space there with $L_0$ tensored with the coefficient line \cite{BC}. On the trivialized object inertia acts trivially on the maximal unramified subfield of $L$ and by the character on the coefficient line. Nontrivial inertia would leave no invariant crystalline periods over $\Q_p$. Thus on the crystalline module over $\Q_p$ the sign multiplies Frobenius by $1$ or $-1$ and leaves the filtration unchanged.

For $p=11$ let $K_0/\Q_p$ be the unramified quadratic extension and put
\[
 K=K_0(\sqrt p).
\]
This notation for the local field $K$ applies throughout the local arguments below. Every element of $\Q_p^\times$ is a product of a power of $p$ and a unit. Every residue unit in $\F_p^\times$ has a square root in $\F_{p^2}$, since $p-1$ divides $(p^2-1)/2$, and these roots lift by Hensel's lemma. Thus $K$ contains every quadratic extension of $\Q_p$. Even in the case of bad reduction the sign disappears on restriction to $\Gal(\overline\Q_p/K)$. The residue degree of $K$ is two, so the square of semilinear Frobenius on its semistable module is $K_0$-linear.

\section{Local orders in an integral realization}\label{sec:inertia}

Continue to use $\lambda$ for the variable toric parameter. The toric construction of Section~\ref{sec:toric} uses one subdivision throughout. Its relative equations meet every toric stratum smoothly over
\[
 \mathcal B=\operatorname{Spec}\Z[1/10,\lambda,1/(\lambda^5-1)].
\]
Indeed the same face derivatives are units locally along the boundary and the torus singularity test works in every residue field of this base. Thus the closure gives a smooth projective family $f:\mathcal W\to\mathcal B$. Smooth proper base change \cite[\S\S17--21]{MilEt} gives a lisse rank-four sheaf $R^3f_*\Q_2$. Use the natural lattice $\Lambda$ in this sheaf given by integral third cohomology modulo torsion. This is a stable free $\Z_2$-lattice, with perfect alternating form valued in $\Z_2(-3)$ by integral comparison and Poincar\'e duality on the torsion-free quotient. Here one first takes the inverse limit of the finite-coefficient cohomologies and then divides out its torsion subsheaf, which is preserved under all transports. This does not require identifying finite-coefficient cohomology with reduction of its torsion-free part. At a complex fibre the integral pairing is perfect modulo torsion by integral Poincar\'e duality and the universal coefficient theorem. Comparison and transport give the assertion on the whole connected base. For $x\in\mathcal X_\Q$ its fibre at $x$ gives a stable lattice $\Lambda_x$ in $V_x$. For $j\ge1$ let $E_{x,j}$ be the field cut out by the projective representation on $\Lambda_x/2^j\Lambda_x$, with projective meaning quotient by invertible scalar matrices.

\begin{lemma}[Order of projective inertia]\label{lem:order}
For $x\in\Q\setminus\{0,1\}$ integral at a prime $p>7$, put $e=v_p(x^5-1)$. The inertia image at $p$ in $\Gal(E_{x,j}/\Q)$ is cyclic of order
\[
 \frac{2^j}{\gcd(2^j,e)}.
\]
In particular at level eight the test for ramification is $e\not\equiv0\bmod8$.
\end{lemma}
\begin{proof}
\emph{Step 1.} \emph{The geometric meridian.}
Fix a root $\xi$ of $\xi^5=1$ in characteristic zero. We allow this parameter temporarily in the same projective equation. The boundary derivative test of Section~\ref{sec:toric} is independent of the parameter. The equations on the torus show there is just one singular point on the fibre, with $x_1=\cdots=x_5=\xi$. The total space is smooth there since the derivative of the equation in $\lambda$ is $-5$. In analytic coordinates $x_i=\xi\exp(y_i)$ for $1\le i\le4$ the equation reads
\[
 5(\lambda-\xi)=\xi\left(\sum_{i=1}^4 e^{y_i}
                    +e^{-\sum_{i=1}^4 y_i}-5\right)
 =\frac{\xi}{2}\left(\sum_{i=1}^4 y_i^2+
                   \left(\sum_{i=1}^4 y_i\right)^2\right)
       +O(\|y\|^3).
\]
The matrix of the quadratic expression in parentheses is $I_4+\mathbf 1\mathbf 1^{\mathsf T}$, with $\mathbf 1$ the column of four ones. Its eigenvalues are $1,1,1,5$. Thus this is a single ordinary double point with a simple smoothing parameter.

Let $T_\xi$ denote the action of a small positive loop about $\xi$. The Picard--Lefschetz formula \cite[Expos\'e XIV, (3.2.11), and Expos\'e XV, \S3]{SGA7Ar} gives
\[
 T_\xi=I+N_\xi,\qquad
 N_\xi(v)=\pm\langle v,\delta_\xi\rangle\delta_\xi,\qquad
 N_\xi^2=0,\qquad \operatorname{rank}N_\xi\le1,
\]
where $\delta_\xi$ is the class dual to the vanishing sphere, with an orientation chosen on the sphere and the pairing taken in Betti cohomology. The square vanishes because the middle pairing is alternating. Betti--\'etale comparison at finite levels identifies the loop action on the lattice after transport to a chosen geometric fibre. In particular $N_\xi$ has integral entries on $\Lambda$. We allow $\delta_\xi$ to be zero at this point. Step~3 will prove that the endomorphism is nonzero even modulo two without a choice of period basis.

\emph{Step 2.} \emph{Specialization to the trait.}
For $e=0$ good reduction gives the formula. Otherwise, let $A$ be the strict henselization of the local ring of $\A^1_{\Z_{(p)}}$ at the closed point $\lambda=x\bmod p$. The divisor $u=\lambda^5-1=0$ has regular local ring there, with $u$ part of a regular system of parameters, since $5\lambda^4$ is a unit. The finite linear monodromy cover modulo $2^j$ restricts over $A[1/u]$ to a cover of order prime to $p$. Indeed the reduction kernel of $\mathrm{GL}_4(\Z/2^j)\to\mathrm{GL}_4(\F_2)$ is a $2$-group and the latter group has order $15\cdot14\cdot12\cdot8=2^6\cdot3^2\cdot5\cdot7$. These four factors count independent choices for consecutive basis vectors over $\F_2$. Therefore no prime $p>7$ divides the order. Thus the cover is tame along $u=0$. The regular-divisor form of Abhyankar's lemma \cite{Stacks} makes it a disjoint union of Kummer covers over this strictly henselian base. In particular it is trivialized by adjoining $u^{1/m}$ for a common $m$ prime to $p$.

At the geometric generic point of $u=0$ the same Kummer cover has full inertia $\mu_m$ because $u$ has valuation one. The strict henselization is a filtered limit of \'etale neighborhoods and makes no ramified change of this horizontal parameter. Consequently its generator acts on our finite local system as the reduction of a geometric meridian $T_\xi$, up to conjugacy and a power prime to its order. Here $\xi$ denotes the characteristic-zero branch lifting the given residue root. The section $\lambda=x$ pulls back to the strict henselian trait at $p$. On that trait $u(x)$ is $p^e$ times a unit having an $m$th root by Hensel's lemma. The strict henselian trait contains all $m$th roots of unity $\mu_m$, and the polynomial $X^m-p$ is Eisenstein. Thus inertia acts on $p^{1/m}$ by every member of $\mu_m$. It acts on $u(x)^{1/m}$ by the subgroup of $e$th powers, since the unit factor is fixed. On the finite local system the image is generated, up to conjugacy, by
\[
 T_\xi^e=1+eN_\xi\pmod {2^j}.
\]
This argument at each finite level avoids an assumption about a simultaneous smooth model over the missing divisor.

\emph{Step 3.} \emph{Primitivity on the specified lattice.}
To see that $N_\xi$ is primitive, fix an embedding of the fifth roots of unity into $\Q_{11}$. All five roots have distinct reductions at $11$. For each residue root choose an integer $a\ge2$, $a\ne51$, in its class modulo $11$ avoiding the unique lift modulo $11^2$ which is a root. Then $v_{11}(a^5-1)=1$. Lemmas~\ref{lem:g} and \ref{lem:res} identify the residual field with $L_a$, containing $\Q(\sqrt{d_a})$. This quadratic field is ramified at $11$ by odd valuation, so inertia acts nontrivially on the residual representation. Over $\F_2$ the only invertible scalar is one. The specialization just proved for $j=1$ forces $N_\xi\not\equiv0\bmod2$ on the chosen lattice for each branch. Geometric meridians at the same branch defined using different paths are conjugate up to a change of generator, preserving this property.

This proves $\operatorname{rank}N_\xi=1$ at every branch. For comparison, the differential equation in the coordinate $z=\lambda^{-5}$ has a rank-one unipotent variation around $z=1$ in \cite[p.~2, matrix $M_1$]{Mov}. The calculation above establishes primitivity directly on our lattice. Finally a nonzero square-zero matrix over $\F_2$ cannot be diagonal. Some off-diagonal entry of $N_\xi$ is a unit. Thus $1+beN_\xi$ is scalar modulo $2^j$ if and only if $2^j$ divides $be$. Writing $g=\gcd(2^j,e)$, divisibility is equivalent to $(2^j/g)\mid b$ because $e/g$ is prime to $2^j/g$. This proves the order formula.
\end{proof}

\section{Reduction at eleven and the Fermat disc}\label{sec:cm11}

For $\xi\in\Z_{11}$ write $\bar\xi$ for its reduction. The type $\bar\xi^5$ belongs to $\{0,1,-1\}$ since $\F_{11}^{\times}$ has order ten. Inertia separates type $1$ from the smooth types. To separate the latter we use the constant-term argument of Candelas, de la Ossa and Rodriguez Villegas \cite[\S\S4.2--4.3]{CdORV} on the mirror torus.

\begin{prop}[Different reduction types]\label{prop:different11}
Let $x,y\in\Q\setminus\{0,1\}$ be integral at eleven with full individual groups. If $x^5\not\equiv y^5\bmod11$, then $G_{\{x,y\}}=M_{\{x,y\}}$. The individual hypothesis holds for integers outside $\{0,1\}$ by Propositions~\ref{prop:negative}, \ref{prop:generic} and~\ref{prop:51}.
\end{prop}
\begin{proof}
Suppose the pair is proper. Lemma~\ref{lem:pair} gives a character $\epsilon$ with $\epsilon^2=1$ and $\rho_y\simeq\epsilon\otimes\rho_x$. In particular their projective inertia images are conjugate, and
\[
       \tr(\rho_x(\gamma))^2=\tr(\rho_y(\gamma))^2
       \qquad(\gamma\in\Ga_\Q).
\]
If $\bar x^5=1$, put $e=v_{11}(x^5-1)\in\Z_{>0}$. By Lemma~\ref{lem:order} the projective inertia orders modulo $2^n$ are $2^{\max(0,n-v_2(e))}$, hence unbounded. Good reduction gives trivial inertia for $y$. The same argument applies with $x,y$ interchanged.

For the remaining case we establish a congruence at any good odd prime $p\ne5$. For a parameter $\xi$ integral at $p$, put
\[
 L_\xi(X)=X_1+\cdots+X_4+(X_1X_2X_3X_4)^{-1}-5\xi .
\]
Write $[X^0]$ for the constant Laurent coefficient. For $d=(d_1,\ldots,d_4)\in\Z^4$, character orthogonality gives
\[
 \sum_{a\in(\F_p^\times)^4}a^d=
 \begin{cases}
  1&d\in(p-1)\Z^4,\\
  0&\text{otherwise}
 \end{cases}
 \quad\text{in }\F_p,\qquad a^d=\prod_{i=1}^4a_i^{d_i}.
\]
If $n_1,\ldots,n_5$ count the five nonconstant monomials in a term of $L_\xi^{p-1}$, its exponents are $n_i-n_5$ for $1\le i\le4$. An exponent $\pm(p-1)$ uses all $p-1$ copies of a single monomial. The five pure powers contribute $5$. Every other surviving term has $n_i=n_5=m$ for all $i$. Since $1-L_\xi(a)^{p-1}$ is the indicator of $L_\xi(a)=0$, \eqref{eq:count} gives
\begin{equation}\label{eq:disc-trace-ct}
\begin{aligned}
 \#U_\xi(\F_p)&\equiv 1-5-[X^0]L_\xi^{p-1}\pmod p,\\
 T_\xi(p)&\equiv [X^0]L_\xi^{p-1}\\
 &=\sum_{0\le 5m\le p-1}
 \frac{(p-1)!(-5\xi)^{p-1-5m}}{(m!)^5(p-1-5m)!}\pmod p .
\end{aligned}
\end{equation}
For $p=11$ we have $10!\equiv5!\equiv2^5\equiv-1\pmod{11}$. Thus the three multinomial coefficients are all $1$ modulo eleven. As $5^5\equiv1\pmod{11}$,
\[
 T_\xi(11)\equiv \bar\xi^{10}-\bar\xi^5+1
 =\begin{cases}1&\bar\xi=0,\\3&\bar\xi^5=-1.\end{cases}
\]
The squares $1$ and $9$ differ modulo eleven, contradicting the trace identity on a common geometric Frobenius lift.
\end{proof}

\subsection{Horizontal coordinates at the Fermat point}\label{sec:fermat-transport}

In homogeneous coordinates $Y_0,\ldots,Y_4$ set
\[
 R_Y=\prod_{i=0}^4Y_i,\qquad
 P_\xi=\sum_{i=0}^4Y_i^5-5\xi R_Y,\qquad
 X_\xi=\{P_\xi=0\}\subset\mathbf P^4.
\]
Let $\mu_5$ be the group of fifth roots of unity. The group acting on $X_\xi$ is
\[
 H=\ker\bigl(\mu_5^5\xrightarrow{\ \prod\ }\mu_5\bigr)/\mu_5^{\rm diag},
 \qquad |H|=5^3 .
\]
It acts by scaling the five coordinates. Since Galois permutes its elements, the projector $e_H=5^{-3}\sum_{h\in H}h^*$ on cohomology with characteristic-zero coefficients is Galois invariant. We will use this projector also on the smooth proper family at $p\ne5$ where $\xi^5-1$ is a unit. To check smoothness, a common zero of the five partial derivatives with one zero coordinate would force each other coordinate to vanish. With no zero coordinate the equations are $Y_i^5=\xi R_Y$ for all $i$. Multiplication and cancellation of $R_Y^5$ gives $\xi^5=1$, excluded here. The same argument proves smoothness in characteristic zero.

\begin{lemma}[Passage to the invariant part]\label{lem:fermat-quot}
For $\xi\in\Q$ with $\xi^5\ne1$ and every prime $\ell$ there is a Galois-equivariant identification
\[
 H^3_{\et}(W_{\xi,\qb},\Q_\ell)\simeq H^3_{\et}(X_{\xi,\qb},\Q_\ell)^H .
\]
If the individual group at two is full, the two cup products correspond up to a nonzero rational scalar independent of $\ell$.
\end{lemma}
\begin{proof}
Write $X_\xi^\circ=X_\xi\cap\{R_Y\ne0\}$. On $R_Y\ne0$ the map $Y\mapsto(Y_i^5/R_Y)_{i=0}^4$ takes values in the torus of product one. Its kernel on the ambient projective torus is $H$. Indeed equality of the five fifth powers permits scaling so that all five coordinates are fifth roots of unity, and the kernel condition then says their product is one. The map is an isogeny since both tori have dimension four and the kernel is finite. Its inverse image of the equation of sum $5\xi$ is the indicated open subset of $X_\xi$. The isogeny is \'etale in characteristic zero. Thus its restriction $\pi:X_\xi^\circ\to U_\xi$ is a finite \'etale quotient. On geometric cohomology the trace identities are
\[
 \pi_*\pi^*=5^3 I,\qquad \pi^*\pi_*=\sum_{h\in H}h^*=5^3 e_H .
\]
Thus $\pi^*$ identifies cohomology of the quotient with the invariant part, with inverse $5^{-3}\pi_*$ there. These identities work over $\Q_5$ as well.

Each nonempty intersection of coordinate sections is a smooth Fermat hypersurface of the expected dimension. The coordinate boundary thus has normal crossings, and its surface components have vanishing $H^1$ by weak Lefschetz. Consequently the incoming Gysin term from the components in degree three vanishes. Apply the edge sequence of Lemma~\ref{lem:chart} on each side. Pullback and trace respect the weight filtration, so in rational Betti cohomology we obtain
\[
 H^3(W_\xi)\ \simeq\ \mathcal W_3H^3(U_\xi)
 \ \xrightarrow[\ \sim\ ]{\pi^*}\ e_H\mathcal W_3H^3(X_\xi^\circ)
 \ \simeq\ e_H H^3(X_\xi).
\]
In particular the identification on proper varieties only uses the lowest weight of the two open parts. The restrictions and pullback are defined over $\Q$, so comparison of their images gives the asserted Galois identification.

Since $(h^*)^\dagger=(h^{-1})^*$, the projector is self-adjoint. Hence
\[
  H^3(X_\xi)=\operatorname{im}e_H\perp\ker e_H,
  \qquad \operatorname{rad}\bigl(\langle\, ,\,\rangle|_{\operatorname{im}e_H}\bigr)=0.
\]
On $H^3(W_\xi)$ let $B_W$ denote cup product and $B_X$ the transported form. Define $D$ over $\Q$ by $B_X(v,w)=B_W(Dv,w)$. Both forms are perfect and have the same multiplier at two. Thus
\[
 D\otimes1\in\End_{\Ga_\Q}(V_{\xi,2})=\Q_2 I
\]
under the fullness hypothesis. It follows that $D\in\Q^\times I$. Comparison gives the same scalar for every $\ell$.
\end{proof}

The identification with $e_H H^3(X_\xi)$ holds throughout the smooth locus. Individual fullness enters only in the comparison of pairings used in Appendix~\ref{sec:even}. For $p\ne5$ we work over $\Z_p$ on this locus.

Write $\Omega_Y$ for the homogeneous differential form
\[
 \Omega_Y=\sum_{i=0}^4(-1)^iY_i\,dY_0\wedge\cdots\wedge\widehat{dY_i}\wedge\cdots\wedge dY_4 .
\]
For a homogeneous numerator of degree $5k-5$, multiplication by $\Omega_Y/P_\xi^k$ gives a degree-zero form descending to the projective complement. Write $\operatorname{Res}$ for the cohomological hypersurface residue, and put
\[
 \omega(\xi)=\operatorname{Res}\frac{\Omega_Y}{P_\xi},\qquad
 \varepsilon_j=5^j\operatorname{Res}\frac{R_Y^j\Omega_Y}{P_0^{j+1}}\quad(0\le j\le3).
\]
Write $\Z_p\langle Z\rangle$ for the series $\sum_{m\ge0} b_m Z^m$ with $b_m\in\Z_p$ and $b_m\to0$. Congruences in this ring are coefficientwise.

\begin{lemma}[Horizontal Taylor series]\label{lem:fermat-series}
The $\varepsilon_j$ form a basis of the invariant cohomology at zero. On $\xi=pZ$ crystalline comparison identifies the invariant cohomologies horizontally with that at zero. In this identification $\operatorname{Fil}^3$ has generator
\begin{equation}\label{eq:even-series}
 \omega(\xi)=\sum_{j=0}^3 f_j(\xi)\varepsilon_j,\qquad
 f_j(\xi)=\xi^j h_j(\xi^5),\qquad
 h_j(T)=\sum_{m\ge0}
 \frac{j!\prod_{a=0}^{m-1}(j+1+5a)^5}{(j+5m)!}\,T^m .
\end{equation}
The product at $m=0$ is one.
\end{lemma}
\begin{proof}
The Gysin map $H^2(X_\xi)(-1)\to H^4(\mathbf P^4)$ sends the hyperplane class to five times its square. As $H^5(\mathbf P^4)=0$, residue gives
\[
 H^4(\mathbf P^4\setminus X_\xi)\simeq H^3(X_\xi)(-1).
\]
At $\xi=0$ take $R_0^{\rm Jac}=\Q_p[Y_0,\ldots,Y_4]/(Y_0^4,\ldots,Y_4^4)$. The residue description of Griffiths \cite[\S\S4, 8]{GriffDiscs}, with the diagonal basis of \cite[Definition~3.2 and Theorem~3.9]{PTdiscs}, yields
\[
 \operatorname{gr}_{\rm Fil}^{4-k}H^3_{\dR}(X_0)
 \simeq (R_0^{\rm Jac})_{5k-5},
 \qquad \operatorname{Res}\frac{Y^m\Omega_Y}{P_0^k}\longleftrightarrow Y^m
 \quad (1\le k\le4).
\]
Here $Y^m=\prod_i Y_i^{m_i}$. On the right $\Omega_Y$ contributes the trivial character of $H$. Invariance under $(Y_i,Y_j)\mapsto(\zeta Y_i,\zeta^{-1}Y_j)$ gives $m_i\equiv m_j\bmod5$ for every pair. Thus $0\le m_i\le3$ forces $m_i=k-1$ for every $i$. Taking invariants is exact by averaging, so the $\varepsilon_j$ lift bases of the four graded lines. Adjunction identifies $\omega(\xi)$ as a generator of $\operatorname{Fil}^3$ at every smooth fibre.

The smooth proper crystalline direct image after inverting $p$ is a convergent isocrystal with base change, by Ogus \cite[Theorem~3.1]{OgusDisc} and Morrow \cite[Proposition~6.1 and Corollary~6.2]{MorDiscs}. The projector $e_H$ is compatible with this comparison. Indeed the automorphisms act over an unramified extension containing $\mu_5$, where functoriality applies to each of them, and their average descends. Evaluate on the enlargement $\operatorname{Spf}\Z_p\langle Z\rangle$ with $\xi=pZ$. Its special-fibre map factors through zero. The isocrystal rule for this factorization identifies the evaluation with the constant module pulled back from zero, respecting Frobenius and cup product. Evaluation via the smooth lift is relative de Rham cohomology with the Gauss--Manin connection $\nabla$. The identification is horizontal, with connection operator $p\nabla_{\partial_\xi}$ in the coordinate $Z$. At each $Z\in\Z_p$ it is the crystalline identification for that lift by functoriality in the enlargement. In particular it identifies the underlying Frobenius modules, while the filtration still has to be evaluated at each lift. This argument covers the boundary at $p=2$ as well.

By the Gauss--Manin connection \cite[Theorems~1--2]{CyKatzOda} and compatibility with residue, the coefficient in the horizontal frame is
\[
 c_n=\left.\frac{\nabla_{\partial_\xi}^n\omega}{n!}\right|_{\xi=0}
     =5^n\operatorname{Res}\frac{R_Y^n\Omega_Y}{P_0^{n+1}},
\]
since $\partial_\xi P_\xi^{-k}=5kR_YP_\xi^{-k-1}$. With $\partial_i=\partial/\partial Y_i$, Griffiths reduction \cite[\S4]{GriffDiscs}, \cite[Proposition~3.1]{PTdiscs} reads
\[
 \frac{A(\partial_i P_0)\Omega_Y}{P_0^{q+1}}
 \equiv\frac{(\partial_i A)\Omega_Y}{qP_0^q}\quad
 \text{modulo exact forms}.
\]
For $c_{n+5}$ we have $\partial_iP_0=5Y_i^4$. Dividing $Y_i^{n+5}$ by $5Y_i^4$ and differentiating gives $(n+1)Y_i^n/5$. Performing the five reductions with $q=n+5,\ldots,n+1$ cancels the extra $5^5$, giving
\[
 c_{n+5}=\frac{(n+1)^5n!}{(n+5)!}c_n,\qquad
 c_4=0,\qquad c_j=\varepsilon_j\quad(0\le j\le3).
\]
For $c_4$ the first differentiation is of a constant in that coordinate. For each $j=0,\ldots,3$, the consecutive factorial ratios telescope to $j!/(j+5m)!$, and every coefficient of index $4\bmod5$ vanishes. This gives \eqref{eq:even-series}. For an explicit convergence check use Legendre's formula $v_p(N!)=\sum_{i\ge1}\lfloor N/p^i\rfloor\le N/(p-1)$. Among $m$ consecutive factors $j+1+5a$ at least $\lfloor m/p\rfloor$ are divisible by $p$. After $\xi=pZ$ the contribution at $Z^{j+5m}$ has valuation at least
\[
 (j+5m)\left(1-\frac1{p-1}\right)+5\lfloor m/p\rfloor .
\]
This tends to infinity even at $p=2$. The Taylor coefficients computed at the origin therefore represent the section in the horizontal frame on the whole closed disc.
\end{proof}

\begin{lemma}[Frobenius in residue coordinates]\label{lem:fermat-frob}
Let $p=2$ or $p\equiv1\bmod5$ be prime. Denote by $\sigma_p$ the permutation of $0,1,2,3$ defined by $\sigma_p(j)+1\equiv p(j+1)\bmod5$. After normalizing the alternating pairing by $\langle\varepsilon_0,\varepsilon_3\rangle=1$, its only other nonzero upper triangular entry is $\langle\varepsilon_1,\varepsilon_2\rangle=-3$. Crystalline Frobenius satisfies
\[
 \varphi\varepsilon_j=\lambda_j\varepsilon_{\sigma_p(j)},\qquad
 v_p(\lambda_j)=3-j+v_p(\sigma_p(j)!)-v_p(j!).
\]
\end{lemma}
\begin{proof}
At zero, scaling one coordinate by $\zeta$ acts on $\varepsilon_j$ by $\zeta^{j+1}$. Invariance of the pairing implies that an entry indexed by $i,j$ vanishes unless $i+j=3$. Perfection allows the normalization in the statement. By Griffiths transversality both $\omega$ and $\nabla_{\partial_\xi}\omega$ belong to the isotropic plane $\operatorname{Fil}^2$. Their pairing has coefficient at $\xi^2$ equal to
\[
 3\langle\varepsilon_0,\varepsilon_3\rangle
 +(2-1)\langle\varepsilon_1,\varepsilon_2\rangle .
\]
Its vanishing determines the other entry.

Apply \cite[Definition~4.1 and Theorems~4.3 and~4.7]{PTdiscs} with $n=4$ and degree five. The operator after removing the complement twist is $p^{-1}F_p$ in their notation. Their source tuple $u=(j,\ldots,j)$ has pole order $j+1$ and the target tuple $v=(\sigma_p(j),\ldots,\sigma_p(j))$ has order $\sigma_p(j)+1$. The factors $5^j$ are units. More explicitly, with $k=\sigma_p(j)$ their formula in our scaled basis reads
\[
 \lambda_j=(-1)^{k+1}5^{j-k}\frac{k!}{j!}\,p^{3-j}\alpha_{u,v}^{-1}.
\]
Here $\alpha_{u,v}$ is the coefficient of their Definition~4.1, whose integrality follows from their Theorem~4.7. Taking valuations gives
\[
 v_p(\lambda_j)=3-j+v_p(\sigma_p(j)!)-v_p(j!)-v_p(\alpha_{u,v}),
 \qquad v_p(\alpha_{u,v})\ge0.
\]
For $p\equiv1\bmod5$ the upper bounds are $(3,2,1,0)$. At two the images of the four indices are $(1,3,0,2)$ and the bounds are $(3,3,0,0)$. In each case opposite bounds sum to three. Frobenius scales the form by $p^3$ and permutes opposite pairs. Both nonzero entries of the form are units at these primes. More precisely,
\[
 \lambda_j\lambda_{3-j}
 \langle\varepsilon_{\sigma_p(j)},\varepsilon_{\sigma_p(3-j)}\rangle
 =p^3\langle\varepsilon_j,\varepsilon_{3-j}\rangle .
\]
Hence $v_p(\lambda_j)+v_p(\lambda_{3-j})=3$, forcing equality in every bound.
\end{proof}

We will use the following elementary observation twice. Here $\Z_p\langle Z\rangle$ consists of series with integral coefficients tending to zero $p$-adically. For $B(Z)=\sum b_mZ^m\in\Z_p\langle Z\rangle$ and distinct $z,w\in\Z_p$,
\begin{equation}\label{eq:fd-diff}
 \frac{B(z)-B(w)}{z-w}
 =\sum_{m\ge1}b_m\sum_{i=0}^{m-1}z^{m-1-i}w^i\in\Z_p.
\end{equation}
Each inner sum is integral, so convergence follows from $b_m\to0$. In particular, if $B(Z)\equiv cZ\bmod p$ with $c$ a unit, the quotient is a unit and $B$ preserves distances.

\subsection{Scalar endomorphisms after local extension}

Throughout this subsection and the next let $p$ be a prime congruent to one modulo five. Thus $p\ge11$, and $\sigma_p$ in Lemma~\ref{lem:fermat-frob} is the identity. With $s$ an indeterminate local to the Fermat calculation write $\beta_j=[T]h_j(T)$ for the linear coefficient. Then \eqref{eq:even-series} gives
\begin{align}
 h_j(p^5s)&=1+p^5 \beta_j s+p^6 B_j(s),\qquad B_j\in\Z_p\langle s\rangle,\label{eq:split-unit}\\
 (\beta_0,\beta_1,\beta_2,\beta_3)&=\left(\frac1{120},\frac2{45},\frac{27}{280},\frac{16}{105}\right).\notag
\end{align}
Indeed $\beta_j=j!(j+1)^5/(j+5)!$. For $m\ge2$ the valuation of the coefficient of $s^m$ is bounded below by
\[
 5m-v_p((j+5m)!)\ \ge\ 5m-\frac{j+5m}{p-1}
 \ \ge\ 5m-\frac{3+5m}{10}>6.
\]
The lower bound tends to infinity. It follows that $h_j(\xi^5)$ is a unit for every $\xi\in p\Z_p$. In particular all four $f_j(\xi)$ are nonzero when $\xi\ne0$.

\begin{lemma}[Scalar endomorphisms on the Fermat disc]\label{lem:fermat-end}
Let $\xi\in p\Z_p\setminus\{0\}$ and $L/\Q_p$ be any finite extension. The filtered crystalline module of the invariant part $H^3(X_\xi)^H$ over $L$ has only scalar endomorphisms. For rational $\xi$ and every finite coefficient extension $E/\Q_p$ this gives
\[
 \End_{\Gal(\overline\Q_p/L)}(V_{\xi,p}\otimes_{\Q_p} E)=E
\]
where the endomorphisms are $E$-linear. The assertion also holds over $\overline\Q_p$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:fermat-frob} with $p\equiv1\bmod5$. Its permutation is the identity and its factorial corrections vanish. Let $L_0$ be the maximal unramified subfield of $L$, $d=[L_0:\Q_p]$ and $\sigma_{\rm nr}$ its arithmetic Frobenius. Crystalline base change tensors the module with $L_0$ and replaces $\varphi$ by $\varphi_L=\varphi\otimes\sigma_{\rm nr}$. Its $d$th power is $L_0$-linear and diagonal with entries $\lambda_j^d$ of valuations $d(3-j)$. They are pairwise distinct. Thus for any endomorphism $C$ commuting with $\varphi_L$ the equations
\[
 (\lambda_i^d-\lambda_j^d)C_{ij}=0
\]
force $C$ to be diagonal. Commutation with $\varphi_L$ now gives $\sigma_{\rm nr}(C_{jj})=C_{jj}$, so the diagonal entries belong to $\Q_p$.

After extending to $L$ the top filtration line is spanned by $\omega(\xi)$ by Lemma~\ref{lem:fermat-series}. If $C\omega(\xi)=b\omega(\xi)$ for $b\in L$, then
\[
 (C_{jj}-b)f_j(\xi)=0\qquad(0\le j\le3).
\]
All four coefficients are nonzero by \eqref{eq:split-unit}, so $C=bI$ with $b\in\Q_p$.

For rational $\xi$, Lemma~\ref{lem:fermat-quot} and the comparison isomorphism of Section~\ref{sec:dictionary} give
\[
 \Q_p I\subseteq\End_{\Ga_L}(V_{\xi,p})
 \hookrightarrow
 \End_{\varphi_L,\mathrm{Fil}}\big(D_{\rm cris,L}(V_{\xi,p})\big)
 =\Q_p I,\qquad \Ga_L=\Gal(\overline\Q_p/L).
\]
Indeed, a morphism with zero realization is zero after extension to the period ring, hence zero. The centralizer equations $C\rho_{\xi,p}(g)=\rho_{\xi,p}(g)C$ span a finite-dimensional subspace of the dual matrix space. A basis of the equations has the same kernel after tensoring with any coefficient field.
\end{proof}

\subsection{A coordinate of the Hodge flag}

\begin{lemma}[Recovery of the fifth power]\label{lem:split-flag}
The filtered Frobenius module, with Frobenius allowed to change by a sign, determines $\xi^5$ for every nonzero $\xi\in p\Z_p$.
\end{lemma}
\begin{proof}
Put $u=\xi^5$. Let $W_{ij}=f_i f_j'-f_i'f_j$, where derivatives are with respect to $\xi$. For $i<j$, differentiation yields
\[
 W_{ij}=\xi^{i+j-1}h_i(u)h_j(u)
 \left(j-i+5u\left(\frac{h_j'(u)}{h_j(u)}-\frac{h_i'(u)}{h_i(u)}\right)\right).
\]
In this expression the primes on $h_j$ denote $u$-derivatives. At $u=p^5s$ the operator $u\,d/du$ becomes $s\,d/ds$. By \eqref{eq:split-unit} the bracket is congruent to $j-i$ modulo $p$. In particular $W_{01}$ and $W_{02}/\xi$ are units. Transversality and the Hodge numbers give
\[
 \operatorname{Fil}^3=\langle\omega\rangle,\qquad
 \operatorname{Fil}^2=\langle\omega,\nabla_{\partial_\xi}\omega\rangle.
\]
For $\xi\ne0$ their coordinates define
\begin{equation}\label{eq:flag11}
 \mathcal R(\xi)=\frac{2 W_{01}f_2}{W_{02}f_1}
   =\frac{2\left(1+5u(h_1'/h_1-h_0'/h_0)\right)}
           {2+5u(h_2'/h_2-h_0'/h_0)},
\end{equation}
whose right-hand side extends to $\xi=0$.

Write $f_i$ for the homogeneous line coordinates and $W_{ij}$ for the Pl\"ucker coordinates of the plane. Rescaling the line generator by $d$, changing the plane basis by $A_2\in\mathrm{GL}_2$ and replacing $\varepsilon_j$ by $b_j\varepsilon_j$ gives
\[
 (f_i,W_{ij})\longmapsto
 \left(\frac{d f_i}{b_i},\frac{\det(A_2)W_{ij}}{b_i b_j}\right).
\]
The factors in \eqref{eq:flag11} cancel. The distinct Frobenius slopes order the eigenlines even after a sign twist. Thus every filtered isomorphism intertwining Frobenius up to sign preserves $\mathcal R$.

If $\mathcal R(\xi)=R_*(u)$, we have $u h_j^\prime/h_j\equiv p^5\beta_j s\bmod p^6$ by \eqref{eq:split-unit}. After division of both terms by two, the numerator and denominator are congruent modulo $p^6$ to $1+5p^5(\beta_1-\beta_0)s$ and $1+\frac52p^5(\beta_2-\beta_0)s$, respectively. Both are units in the restricted ring. The square of either correction is divisible by $p^{10}$. Expanding the inverse denominator therefore gives
\[
 \frac{R_*(p^5s)-1}{p^5}
 \equiv 5\left(\beta_1-\beta_0-\tfrac12(\beta_2-\beta_0)\right)s
 =-\frac5{126}s\pmod{p}
 \quad\text{in }\Z_{p}\langle s\rangle.
\]
Since $p\ge11$, $-5/126$ is a unit. Formula~\eqref{eq:fd-diff} therefore makes the normalized map an isometry on $\Z_p$. Equality of the coordinates implies equality of $\xi^5$.
\end{proof}

\begin{lemma}[Vanishing of local morphisms]\label{lem:fermat-hom}
Let $x,y\in\Q\cap p\Z_p$ be distinct and nonzero. For every finite extension $L/\Q_p$ one has
\[
 \operatorname{Hom}_{\Gal(\overline\Q_p/L)}
 \big(V_{x,p}\otimes_{\Q_p}\overline\Q_p,V_{y,p}\otimes_{\Q_p}\overline\Q_p\big)=0 .
\]
\end{lemma}
\begin{proof}
The linear equations for equivariance commute with scalar extension, so it suffices to use $\Q_p$ coefficients. By Lemmas~\ref{lem:fermat-quot} and~\ref{lem:fermat-series} the two crystalline modules have identical underlying Frobenius in the horizontal basis. As in Lemma~\ref{lem:fermat-end}, every intertwiner over $L$ is diagonal with entries $c_j\in\Q_p$. Compatibility with the top filtration line gives
\[
 c_j f_j(x)=b f_j(y)\qquad (0\le j\le3)
\]
for some $b\in L$. If $b=0$, all four entries vanish. If $b\ne0$, all four entries are nonzero, by \eqref{eq:split-unit}. This gives an isomorphism of flags since the two filtrations have the same dimensions. In fact the flags are defined over $\Q_p$ and the matrix is rational over $\Q_p$, so each filtration inclusion descends by faithful scalar extension. Lemma~\ref{lem:split-flag} gives $x^5=y^5$, hence $x=y$ since the fifth power is injective on $\Q$. This contradiction proves the vanishing by faithfulness of crystalline comparison.
\end{proof}

\begin{prop}[The whole Fermat disc at eleven]\label{prop:cm11}
For distinct nonzero rational parameters $x,y$ in $11\Z_{11}$ with full individual groups at two one has $G_{\{x,y\}}=M_{\{x,y\}}$.
\end{prop}
\begin{proof}
Suppose the pair is proper. By Lemma~\ref{lem:pair} there is a sign twist at two. Proposition~\ref{pr:transfer} transports the twist to eleven. Restrict to the local extension cut out by that sign, of degree at most two. The resulting isomorphism contradicts Lemma~\ref{lem:fermat-hom}.
\end{proof}

\begin{cor}[A common prime divisor]\label{cor:commonprime}
Let $p\equiv1\bmod5$ be prime. If $x,y$ are distinct nonzero rational numbers in $p\Z_p$ with full individual groups, then $G_{\{x,y\}}=M_{\{x,y\}}$. This applies in particular to all distinct nonzero integers divisible by $p$.
\end{cor}
\begin{proof}
A proper pair would give a sign twist by Lemma~\ref{lem:pair}. Proposition~\ref{pr:transfer} transports this twist to $p$, where killing the sign by a finite extension again contradicts Lemma~\ref{lem:fermat-hom}. In the integer case divisibility by $p$ excludes $1$. Propositions~\ref{prop:negative}, \ref{prop:generic} and~\ref{prop:51} supply the individual groups.
\end{proof}

\section{Geometric Frobenius in the factorial coordinate}\label{sec:geometric}

\subsection{The factorial coordinate and the geometric connection}\label{sec:rigid11}

The Picard--Fuchs equation here is the mirror-quintic equation of Candelas, de la Ossa, Green and Parkes \cite{COGPdisc}, in the normalization of \cite[\S4]{MorrisonPF} after $z=5^5q$. For the deformation of Frobenius see Dwork \cite[\S6]{DworkCyc}, Candelas and de la Ossa \cite[\S4.2]{CdO}, and Candelas, de la Ossa and van Straten \cite[\S\S4.1--4.4, 6.1]{CdOVS}. We require the geometric operator on both smooth and logarithmic charts. To determine its normalization we combine the horizontal equation at $q=0$ with purity and the trace at $q=-1$.

Set
\[
 p=11,\quad \mu=5^5,\quad s=(5\psi)^{-1},\quad q=s^5,\quad
 z=\mu q,\quad \Delta_q=1-\mu q,\quad \theta=q\,d/dq=z\,d/dz .
\]
The letters $s$ and $q$ now denote the rescaled parameter and the factorial series coordinate. We will also use $q$ as an independent variable. On this chart and in the logarithmic calculation, $\varepsilon_j$ denotes the unit column at index $j$, with indices starting at zero. The residue classes denoted by $\varepsilon_j$ in Lemma~\ref{lem:fermat-series} belong to the separate calculation at the Fermat point. We write $v_p$ for the valuation with $v_p(p)=1$ and $v_p(0)=+\infty$. Put $\mathcal A=\Z_p[q,q^{-1},\Delta_q^{-1}]$. Its $p$-adic completion is $\widehat{\mathcal A}$ and its weak completion is $\mathcal A^\dagger$. Concretely the latter consists of sums $\sum_{m\ge0}p^m P_m(q,q^{-1},\Delta_q^{-1})$ with $P_m$ integral polynomials of total degree $O(m+1)$. Set $\mathcal D=\mathcal A^\dagger[1/p]$. Our Frobenius lift $\sigma$ fixes $\Q_p$ and sends $q$ to $q^p$. It acts on $\mathcal D$ since
\[
 \sigma(\Delta_q)^{-1}
 =\Delta_q^{-p}\sum_{j\ge0}\bigl(1-\sigma(\Delta_q)/\Delta_q^p\bigr)^j ,
 \qquad 1-\sigma(\Delta_q)/\Delta_q^p\in p\mathcal A .
\]
Indeed $\mu^p\equiv\mu\bmod p$ and the intermediate binomial coefficients of $\Delta_q^p$ are multiples of $p$. After division by $p$ the term in parentheses is a fixed polynomial in the generators of $\mathcal A$. Its $j$th power before division is therefore $p^j$ times a polynomial of degree $O(j)$. This gives the stated weak convergence. On the cover $q=s^5$, the lift $s\mapsto s^p$ sends $\psi=(5s)^{-1}$ to $5^{p-1}\psi^p$.

Put $y_i=sx_i$ in the torus of Sections~\ref{sec:toric} and~\ref{sec:chart}. The transformed equation and the normalized residue are
\[
 P_q=1-\sum_{i=1}^4 y_i-\frac q{y_1y_2y_3y_4}=0,\qquad
 \Omega=\omega_q=\operatorname{Res}_{P_q=0}
       \frac{\bigwedge_{i=1}^4 d\log y_i}{P_q}.
\]
Indeed multiplying the original equation by $s$ turns its right side into one and its inverse product into $s^5/(y_1y_2y_3y_4)$. The coordinate change extends by torus action to the fixed ambient variety. The transformed family is defined directly over $\mathcal A$. Its face equations are smooth because the five monomial coefficients are units and the proper-face characters of Section~\ref{sec:toric} are primitive and independent after division by one monomial. The logarithmic partial derivatives in the torus vanish only when all five monomials including their coefficients are equal. Their sum is one, so they must all equal $1/5$, forcing $\Delta_q=0$. This proves smooth proper liftability over the stated chart. Anticanonical adjunction gives a regular three-form $\Omega$ on the compactification. More explicitly, the divisor of the toric logarithmic volume form is the negative of the toric boundary, whereas the divisor of $P_q$ is the hypersurface minus that same boundary. Thus the ratio has a single simple pole along the hypersurface and is regular elsewhere.

\begin{lemma}[Euler frame]\label{lem:rigid-frame}
Let $\nabla$ denote the Gauss--Manin connection on the degree-three relative de Rham cohomology in characteristic zero. The classes $e_j=\nabla_\theta^j\Omega$ for $0\le j\le3$ are a frame. In column notation $\nabla_\theta=\theta+A(q)$, with
\[
 A(q)\varepsilon_j=\varepsilon_{j+1}\ (0\le j<3),\qquad
 A(q)\varepsilon_3=\frac q{\Delta_q}(120,1250,4375,6250)^{\mathsf t}.
\]
The complex connection is irreducible.
\end{lemma}
\begin{proof}
Pass to $\C$ and take $4\epsilon+|q|\epsilon^{-4}<1$ with $\epsilon>0$, $q\ne0$. On $|y_i|=\epsilon$ the expansion of $1/P_q$ converges uniformly. In the multinomial expansion a term involving $(q/\prod y_i)^n\prod y_i^{n_i}$ is constant in $y$ precisely if $n_i=n$ for every $i$. Hence
\[
\begin{aligned}
 \frac1{(2\pi i)^4}
 \int_{|y_i|=\epsilon}\frac{\bigwedge_i d\log y_i}{P_q}
 &=[y^0]\sum_{k\ge0}\left(\sum_{i=1}^4 y_i+\frac{q}{\prod_i y_i}\right)^k\\
 &=\sum_{n\ge0}\frac{(5n)!}{(n!)^5}q^n=:f(q)=F(\mu q).
\end{aligned}
\]
The four-torus bounds in the complete ambient variety. Indeed the first coordinate one-parameter subgroup extends to zero by properness. Multiplying its filling disc by the other three circles gives a bounding chain. Write $B$ for this smooth complete toric fourfold and $D_q$ for the compactified hypersurface. In integral homology the relevant part of the exact sequence, with the Thom isomorphism on the left, is
\[
 H_3(D_q)\ \simeq\ H_5(B,B\setminus D_q)
 \xrightarrow{\ \partial\ } H_4(B\setminus D_q)\longrightarrow H_4(B).
\]
The class of our torus is zero on the right by the filling chain. Hence in the complement it is the tube $\partial\delta$ of a three-cycle $\delta$ on $D_q$. This identification persists under local parallel transport by naturality for the smooth family of pairs. Integration once around the normal circle gives the factor $2\pi i$ in the residue formula. Thus, orienting $\delta$ accordingly,
\[
 (2\pi i)^4f(q)=(2\pi i)\int_{\delta}\Omega .
\]

Writing $f_n=[q^n]f$, for $n\ge1$ cancellation of the factor $5n$ gives
\[
 \frac{f_n}{f_{n-1}}=\frac{(5n)\prod_{i=1}^4(5n-5+i)}{n^5}
 =\frac{\mu}{n^4}\prod_{i=1}^4(n-1+i/5).
\]
Since $\theta q^n=nq^n$, comparison of coefficients gives
\[
 \mathcal L_q f=0,\qquad \mathcal L_q=\theta^4-\mu q\prod_{i=1}^4(\theta+i/5).
\]
The differences $i/5-1$ are nonintegral. By Beukers--Heckman \cite[Propositions~3.2--3.3]{FroBH}, the monodromy of $\mathcal L_q$ is irreducible. At an ordinary base point write $\operatorname{Sol}$ for the space of solution germs. For every nonzero $B\in\C(q)[\theta]$ annihilating $f$,
\[
 \operatorname{Sol}(\mathcal L_q)
 =\operatorname{span}_{\C}\{f^\gamma:\gamma\text{ a continuation loop}\}
 \subseteq\operatorname{Sol}(B).
\]
Indeed the finite set of additional singularities of $B$ can be avoided by deforming the loops. Thus $\operatorname{ord}B\ge4$. As
\[
 \int_\delta\nabla_\theta^j\Omega=(2\pi i)^3\theta^jf(q),
\]
the classes $e_0,\ldots,e_3$ are linearly independent over $\C(q)$. Rank four supplies a monic relation of order four, which equals $\Delta_q^{-1}\mathcal L_q$ since the difference would have order at most three. Expanding,
\[
 \mu\prod_{i=1}^4(D+i/5)=3125D^4+6250D^3+4375D^2+1250D+120 .
\]
Moving the term $\mu q\theta^4$ to the left produces the factor $\Delta_q$, hence precisely $A(q)$.

The resulting map from the companion connection to cohomology is horizontal and generically invertible. On the smooth complex chart its rank is constant by parallel transport. Its determinant therefore vanishes nowhere, and the frame assertion descends to $\Q$ and extends to $\Q_p$. The connection has the dual of the solution monodromy and is irreducible as well.
\end{proof}

Write $E=\mathcal D^4$ for this framed module after scalar extension. The smooth proper case of \cite[\S3.1, (4)--(5)]{FroLa} identifies it with relative rigid cohomology. Indeed the removed polynomial $q\Delta_q$ is nonzero modulo $p$ and the preceding family satisfies assumption (SP) of that reference. For overconvergence one may compactify the projective family over the projective parameter line by closure, complete over $\Z_p$ and apply \cite[Theorem 5.1]{FroLz} on the smooth open. Here the formal total space and base are proper by construction, and over the open where $q\Delta_q$ is invertible the formal morphism is the smooth lift just proved. Write $\sigma^*E=\mathcal D\otimes_{\sigma,\mathcal D}E$. In its pulled-back frame the connection is $\theta+p\sigma(A)$, because $d\log(q^p)=p\,d\log q$. Commuting the forward cohomological Frobenius with these two connections yields
\begin{equation}\label{eq:rigid-forward}
 \Phi:\sigma^*E\longrightarrow E,\qquad
 \theta\Phi+A\Phi=p\Phi\,\sigma(A),\qquad \Phi\in\mathrm{GL}_4(\mathcal D).
\end{equation}
At $q=-1$, which is fixed by $\sigma$ and has $\Delta_q\equiv2\bmod p$, this specializes to crystalline Frobenius of the smooth projective fibre by smooth proper base change. By the comparison theorem of Katz and Messing \cite[Theorem~1]{FroKM} its characteristic polynomial agrees with the geometric \'etale Frobenius polynomial. In particular the eigenvalues are algebraic, all of complex absolute value $p^{3/2}$ under every embedding by purity in degree three \cite[\S1]{FroKM}.

\subsection{A scalar comparison from a single pure fibre}
For uniqueness of Frobenius structures compare Dwork \cite{DworkUniqueDisc}. Here the endomorphisms commute with the connection. We control them by two specializations, using a regular nilpotent residue and one pure fibre.

\begin{lemma}[A single Jordan block and purity]\label{lem:rigid-schur}
For this lemma allow any odd prime $p$ and $\mu\in\Z_p^\times$ with $1+\mu\in\Z_p^\times$. Use $\mathcal D$ and $\sigma$ defined by the same formulas. Over $\mathcal D$ take any rank $d\ge1$ connection $\theta+A_0$ having a Frobenius $\Phi_0$ as in \eqref{eq:rigid-forward} with $A_0$ in place of $A$. Assume that
\begin{enumerate}
\item there is an invertible matrix $M_0$ of Laurent series over $\Q_p$ on an annulus $\rho<|q|_p<1$, $\rho<1$, with $\theta M_0=M_0A_0-J_0 M_0$, where $J_0$ is one nilpotent Jordan block over $\Q_p$,
\item the eigenvalues of $\Phi_0(-1)$ are algebraic and have a common nonzero complex absolute value under a common embedding.
\end{enumerate}
Then every horizontal endomorphism over $\mathcal D$ is a scalar in $\Q_p$. Any two horizontal isomorphisms from the module to its Frobenius pullback differ by a scalar.
\end{lemma}
\begin{proof}
Elements of $\mathcal D$ admit Laurent expansions in an annulus as above by \cite[\S3.1]{FroLa}. Indeed if the degree bound for $P_m$ is $c(m+1)$, then for $0<|q|_p<1$ one has $|\Delta_q|_p=1$ and
\[
 |p^mP_m(q,q^{-1},\Delta_q^{-1})|_p\le p^{-m}|q|_p^{-c(m+1)}.
\]
Choose the inner radius $\rho$ sufficiently close to one that $p^{-1}\rho^{-c}<1$. For any finite set of matrices the annuli can be intersected. Expansion and differentiation are understood as germs on such annuli. To see injectivity, scale into $\mathcal A^\dagger$ and reduce the coefficients modulo $p^N$. The resulting expansion comes from a finite polynomial in $q,q^{-1},\Delta_q^{-1}$. If it is zero, clearing $q$ and $\Delta_q$ denominators gives the zero polynomial over $\Z/p^N\Z$. Passing to all $N$ proves the assertion. Expansion in $q+1$ at $-1$ is faithful by the same argument, since both denominators are units there.

For a horizontal endomorphism $H$, write $H^\flat=M_0 H M_0^{-1}$. By $\theta H=H A_0-A_0 H$,
\[
 \theta H^\flat=-[J_0,H^\flat].
\]
For Laurent degree $n\ne0$, $nI+\operatorname{ad}J_0$ is invertible since left and right multiplication by $J_0$ are commuting nilpotents. Explicitly $(\operatorname{ad}J_0)^{2d-1}=0$ by the binomial theorem, so for $n\ne0$ the inverse is $n^{-1}\sum_{k=0}^{2d-2}(-\operatorname{ad}J_0/n)^k$. Thus $H^\flat$ is constant and commutes with $J_0$. Choose $w$ so that $w,J_0w,\ldots,J_0^{d-1}w$ is a basis. Writing $H^\flat w=h(J_0)w$ in this basis, commutation gives $H^\flat J_0^iw=h(J_0)J_0^iw$ for every $i$. Hence the centralizer consists of the polynomials in $J_0$ of degree $<d$. In particular the space of horizontal endomorphisms embeds in $\Q_p[J_0]$.

Increase the inner radius so that $M_0(q^p)$ is defined as well. Put $B_0=M_0\Phi_0(\sigma M_0)^{-1}$. The equation for $\Phi_0$ gives
\[
 \theta B_0=p B_0J_0-J_0B_0.
\]
Here $\theta(\sigma M_0)=p\sigma(\theta M_0)$, so both terms containing $\sigma A_0$ cancel. The commuting nilpotents of left multiplication by $J_0$ and right multiplication by $pJ_0$ give the same coefficient argument, making $B_0$ constant with $B_0J_0 B_0^{-1}=p^{-1}J_0$. The linear endomorphism $H\mapsto\Phi_0\,\sigma(H)\Phi_0^{-1}$ preserves horizontality. In the embedding into $\Q_p[J_0]$ it sends
\[
             h(J_0)\longmapsto B_0 h(J_0) B_0^{-1}=h(p^{-1}J_0).
\]
Its possible eigenvalues are therefore $1,p^{-1},\ldots,p^{1-d}$, each with multiplicity at most one.

Evaluation $H\mapsto H(-1)$ is injective. In the local variable $w=q+1$, write $H=\sum H_nw^n$ and $A_0=\sum B_n' w^n$. Then
\[
 nH_n-(n+1)H_{n+1}=\sum_{i=0}^n[H_i,B'_{n-i}]
\]
by $\theta=(w-1)d/dw$. Thus $H(-1)=H_0=0$ gives $H_{n+1}=0$ inductively in characteristic zero. Faithfulness of the local expansion proves injectivity. Since $-1$ is fixed by $\sigma$, evaluation intertwines $H\mapsto\Phi_0\sigma(H)\Phi_0^{-1}$ with conjugation by $\Phi_0(-1)$. Denoting the eigenvalues of $\Phi_0(-1)$ by $\alpha_i$, we obtain
\[
 \operatorname{Spec}\bigl(H\mapsto\Phi_0\sigma(H)\Phi_0^{-1}\bigr)
 \subseteq\{p^{-j}:0\le j<d\}
 \cap\{\alpha_i/\alpha_k:1\le i,k\le d\}=\{1\},
\]
where the equality follows by taking complex absolute values. The action on $\Q_p[J_0]$ has distinct eigenvalues and its fixed space is $\Q_p I$. The quotient of two horizontal isomorphisms is such an endomorphism.
\end{proof}

Return to $p=11$ and $\mu=5^5$. Identify a column $(v_i)_{0\le i\le3}$ with $\sum_i v_i X^i$ in $\Q_p[X]/(X^4)$, and let $J$ denote multiplication by $X$. Define
\[
 A_n(X)=\frac{\prod_{k=1}^{5n}(k+5X)}{\prod_{k=1}^n(k+X)^5},\qquad
 M\varepsilon_j=\sum_{n\ge0} A_n(X)(n+X)^j q^n .
\]
For $n\ge1$,
\[
 (n+X)^4 A_n(X)=\mu A_{n-1}(X)
 \prod_{i=1}^4(n-1+X+i/5).
\]
At $n=0$ the indicial contribution is $X^4=0$. On writing $v=M\varepsilon_0$, we obtain $\mathcal L_q(\theta+X)v=0$, where the notation means substitution of $\theta+X$ for $\theta$ in the displayed scalar equation. Since $M\varepsilon_j=(\theta+X)^j v$, all four columns give
\begin{equation}\label{eq:rigidM}
 \theta M=MA-JM,\qquad M(0)=I,\qquad \det M=\Delta_q^{-2}.
\end{equation}
Indeed $M(0)=I$ follows from the columns $X^j$ at $n=0$. The determinant derivative gives
\[
 \frac{\theta\det M}{\det M}=\tr A-\tr J
 =\frac{2\mu q}{\Delta_q}=-2\frac{\theta\Delta_q}{\Delta_q}.
\]
Thus $\Delta_q^2\det M$ has zero derivative and constant coefficient one. For $n>0$, $A_n(0)$ is an integral multinomial coefficient. After removing this factor, terms through degree three of the products of $1+5X/k$ and $(1+X/k)^{-5}$ have valuation at least $-3\lfloor\log_p(5n)\rfloor$. Multiplication by $(n+X)^j$ preserves that bound. Thus $M$ converges on $|q|_p<1$, and so does its inverse by the determinant formula. This checks the first assumption of Lemma~\ref{lem:rigid-schur}. Purity at $-1$ checks the second. Hence all horizontal endomorphisms of $E$ are scalars.

\subsection{An interpolation formula with a precision bound}
For the constants in the quintic case see Shapiro \cite{ShapQDisc,ShapGDisc} and Beukers--Vlasenko \cite[Theorem~1.4]{BVFrobDisc}. We need coefficient bounds uniform in the order of differentiation. For $n\ge0$, let $B_p(n)=\prod_{1\le i\le n,\,p\nmid i}i$. In the ring $\Z_p\langle Y\rangle$ of power series whose coefficients tend to zero $p$-adically put
\[
   \mathcal R^{\rm dig}_p(Y)=\prod_{d=0}^4\prod_{b=1}^{10}
                    \frac{5pY+pd+b}{pY+b}.
\]
For any nonzero series in this ring its valuation is the minimum valuation of its coefficients. This convention extends to the same ring with $p$ inverted.

\begin{lemma}[Interpolation of the unit factors]\label{lem:rigid-T}
There exists $T\in1+p\Z_p\langle Y\rangle$ with
\[
 T(0)=1,\qquad T(Y+1)=\mathcal R^{\rm dig}_p(Y)T(Y),\qquad
 T(n)=B_p(5pn)/B_p(pn)^5\quad(n\ge0).
\]
Its coefficients satisfy, for some $\delta>0$,
\[
 v_p([Y^i]T)\ge\max\{\min(i,9),\delta i\},\qquad
 T(Y)\equiv1+c_3Y^3\pmod{Y^4},\quad c_3\equiv9p^3\bmod p^4 .
\]
\end{lemma}
\begin{proof}
The series $\mathcal R^{\rm dig}_p$ reduces to one. Write $\log\mathcal R^{\rm dig}_p(Y)=\sum_{k\ge0}\lambda_kY^k$. Thus $v_p(\lambda_0)\ge1$, and expansion of the individual factors gives, for $k>0$,
\[
 \lambda_k=\frac{(-1)^{k+1}p^k}{k}
       \sum_{d=0}^4\sum_{b=1}^{10}
       \left(\frac{5^k}{(pd+b)^k}-\frac1{b^k}\right).
\]
Define $\Sigma$ on polynomials by $(\Sigma P)(0)=0$ and $(\Sigma P)(Y+1)-(\Sigma P)(Y)=P(Y)$. Indeed on the falling factorials $Y^{\underline j}=\prod_{i=0}^{j-1}(Y-i)$ set $\Sigma(Y^{\underline j})=Y^{\underline{j+1}}/(j+1)$. This works because $(Y+1)^{\underline{j+1}}-Y^{\underline{j+1}}=(j+1)Y^{\underline j}$. Both changes between powers and falling factorials have integer coefficients since the change matrix is triangular with diagonal one. Thus $\deg\Sigma Y^k=k+1$ and its valuation is at least $-\lfloor\log_p(k+1)\rfloor$.

For $1\le k\le9$, $\sum_{b=1}^{10} b^{-k}\equiv0\bmod p$ by cyclicity, so $v_p(\lambda_k\Sigma Y^k)\ge k+1$. For $k\ge10$ the bound is
\[
 k-v_p(k)-\lfloor\log_p(k+1)\rfloor\ge9.
\]
For $k=10,11$ the left side is nine. For $k\ge12$ use $k-2\log_{11}(k+1)>9$, increasing at least linearly. Hence $L_*=\sum_{k\ge0}\lambda_k\Sigma Y^k$ converges and its degree-$i$ coefficient has valuation at least $\min(i,9)$, growing at least linearly for large $i$. All coefficients of $L_*$ are divisible by $p$ and its constant term is zero. Consequently the exponential defining $T=\exp L_*$ converges, since $v_p(L_*^a/a!)\ge a-a/(p-1)$. The shift $Y\mapsto Y+1$ is continuous for the coefficient norm. Applying it term by term to the discrete integral gives $L_*(Y+1)-L_*(Y)=\log\mathcal R^{\rm dig}_p(Y)$, hence the claimed multiplicative relation and $T(0)=1$. Taking successive quotients of $B_p(5pn)/B_p(pn)^5$ gives $\mathcal R^{\rm dig}_p(n)$, proving the interpolation formula.

Reflection $b\mapsto p-b,\ d\mapsto4-d$ gives $\mathcal R^{\rm dig}_p(-1-Y)=\mathcal R^{\rm dig}_p(Y)$. Hence $-L_*(-Y)$ solves the same difference equation and has the same value at zero as $L_*(Y)$. They agree on the nonnegative integers and therefore as series by the analytic identity principle. This removes the even coefficients. For $N=p^{m+1}$, factor the numerator $B_p(5N)$ into five blocks of length $N$ and take logarithms to get
\[
 L_*(p^m)=\sum_{d=0}^4\sum_{\substack{1\le j\le N\\p\nmid j}}
                       \log(1+dN/j).
\]
In the linear terms pair $j$ with $N-j$. The reciprocal sum of each pair is $N/(j(N-j))$. Terms of order $a\ge2$ have valuation at least $a(m+1)-v_p(a)\ge2(m+1)$. Thus $L_*(p^m)/p^m\to0$ and $L_*'(0)=0$.

Now $v_p(L_*)\ge3$. In $\exp L_*$ the terms $L_*^a/a!$ for $a\ge11$ have valuation $\ge3a-v_p(a!)>9$. For $a<11$ the factorial is a unit and the bound $\min(i,9)$ is preserved under products by subadditivity of this function of $i$. For a sufficiently small $\delta>0$ every nonconstant coefficient of $L_*$ has valuation $\ge\delta i+1/(p-1)$ by the coefficient estimates for the discrete integral. Thus $v_p(a!)\le a/(p-1)$ gives the linear bound for $T$ as well.
Only $\lambda_2\Sigma Y^2$ contributes to $[Y^3]L_*$ modulo $p^4$. Since $\Sigma Y^2=Y(Y-1)(2Y-1)/6$,
\[
 c_3\equiv \lambda_2/3
 \equiv-\frac{p^2}{6}(5\cdot25-5)\sum_{b=1}^{10}b^{-2}
 \equiv9p^3\pmod {p^4}.
\]
Indeed $(pd+b)^{-2}\equiv b^{-2}-2pdb^{-3}\bmod p^2$ and $\sum b^{-3}\equiv0\bmod p$ removes the correction. For $b=1,\ldots,10$ the inverse squares modulo $121$ are
\[
 (1,91,27,53,92,37,42,104,3,23).
\]
Their sum is $110=10p$ modulo $p^2$. Thus the cubic digit is $-20\cdot10\equiv9\bmod11$.
\end{proof}

The normalization is also visible in Morita's function \cite{MoritaDisc}, defined by continuity from $\Gamma_p(n+1)=(-1)^{n+1}B_p(n)$ for $n\ge0$. For $Y\in\Z_p$ one has
\[
 T(Y)=\frac{\Gamma_p(1+5pY)}{\Gamma_p(1+pY)^5}
     =\frac{\Gamma_p(5pY)}{\Gamma_p(pY)^5}.
\]
The first equality follows on the nonnegative integers and hence by continuity. The second follows from $\Gamma_p(1+x)=-\Gamma_p(x)$ for $x\in p\Z_p$. Thus the quotient of \cite[Theorem~1.4, $n=4$]{BVFrobDisc} occurs with argument $5pY$, reflecting the substitution $q=s^5$. For the underlying simplicial family see also \cite[Proposition~1.8 and \S3]{BVdisc}.

For $0\le a<p$ write $5a=p\ell_a+r_a$ with $0\le r_a<p$. Define the digit series
\[
 H_a(Y)=T(Y)
 \frac{\prod_{i=1}^{\ell_a}p(5Y+i)
        \prod_{\substack{1\le i\le5a\\p\nmid i}}(5pY+i)}
      {\prod_{i=1}^a(pY+i)^5},\qquad h_{ak}=[Y^k]H_a .
\]
\begin{lemma}[Digit identity and interpolation]\label{lem:digit11}
For a constant $\delta>0$ independent of $a$,
\begin{equation}\label{eq:H-bound11}
 v_p(h_{ak})\ge\min(k,9),\qquad v_p(h_{ak})\ge\delta k .
\end{equation}
For $1\le N\le9$ and modulo $p^N$, $H_a$ is the polynomial of degree $<N$ interpolating at $n=0,\ldots,N-1$ the values
\begin{equation}\label{eq:digit-values}
 H_a(n)=\frac{B_p(5(pn+a))}{B_p(pn+a)^5}
             \prod_{i=1}^{\ell_a}p(5n+i).
\end{equation}
In $\Q_p[X]/(X^4)$ the deformed factorials satisfy
\begin{equation}\label{eq:fact-digit11}
       T(X)A_{a+pn}(pX)= A_n(X)H_a(n+X).
\end{equation}
\end{lemma}
\begin{proof}
For $1\le i\le a$ the inverse factor $(pY+i)^{-5}$ has degree-$k$ coefficient $(-1)^k\binom{k+4}4p^k i^{-5-k}$, divisible by $p^k$. Every linear numerator has integral constant coefficient and linear coefficient divisible by $p$. Thus the entire factor outside $T$ contributes at least one $p$ per degree. Apply Lemma~\ref{lem:rigid-T} and decrease $\delta$ to at most one. Evaluation at integers gives \eqref{eq:digit-values}, and \eqref{eq:H-bound11} discards all degrees $\ge N$ at the stated precision. The Vandermonde determinant $\prod_{j=1}^{N-1}j!$ is a unit.

In $A_{a+pn}(pX)$ the multiples of $p$ in the first $5pn$ numerator and $pn$ denominator factors give
\[
 \frac{\prod_{k=1}^{5n}p(k+5X)}{\prod_{k=1}^{n}p^5(k+X)^5}=A_n(X).
\]
The remaining multiples of $p$ give $\prod_{i=1}^{\ell_a}p(5(n+X)+i)$. In the initial complete blocks, the unit factors give $\prod_{j=0}^{n-1}\mathcal R^{\rm dig}_p(X+j)=T(n+X)/T(X)$. The incomplete blocks contribute the remaining unit factors in $H_a(n+X)$. Multiplying by $T(X)$ proves the identity.
\end{proof}

\subsection{The arithmetic map and the Frobenius normalization}
The operators $H_a(\nabla_\theta)$ act by the series
$\sum_{k\ge0} h_{ak}\nabla_\theta^k$ on the column $\varepsilon_0$. Define
\begin{equation}\label{eq:inv-cols11}
 \begin{aligned}
 u_0&=\sum_{a=0}^{p-1}q^a\,\sigma\big(H_a(\nabla_\theta)\varepsilon_0\big),\\
 u_{j+1}&=\theta u_j+p(\sigma A)u_j\quad(0\le j<3),\qquad
 U=(u_0,u_1,u_2,u_3).
 \end{aligned}
\end{equation}
Here $\sigma$ substitutes $q^p$ in the entries of the first column after the indicated covariant differentiations. The remaining columns apply the pullback connection. We establish convergence below before using any analytic identity. Put $K_p=\operatorname{diag}(1,p,p^2,p^3)$ and $V=K_p^{-1}U$. A bar denotes reduction modulo $p$.

\begin{prop}[Frobenius in the factorial marking]\label{prop:rigid11}
The columns in \eqref{eq:inv-cols11} converge over $\mathcal A^\dagger$ and give
\[
                         U=p^3\Phi^{-1}:E\longrightarrow\sigma^*E.
\]
The matrix $V$ is integral over the same chart, in the sense that its entries belong to $\mathcal A^\dagger$. With $0\le i,j\le3$ we have
\begin{equation}\label{eq:digit11}
 \begin{aligned}
 \overline V_{ij}(q)&=[X^i]\sum_{a=0}^{10}q^a(a+X)^j G_a(X),\\
 G_a(X)&=(1+9X^3)(-5X)^{\ell_a}
       \frac{\prod_{b=1}^{r_a}(5X+b)}{\prod_{b=1}^{a}(X+b)^5},
 \qquad 5a=11\ell_a+r_a .
 \end{aligned}
\end{equation}
The products and inverses here are in $\F_{11}[X]/(X^4)$. In particular,
\begin{equation}\label{eq:V11}
 \overline V(-1)=
 \begin{pmatrix}
 3&3&5&9\\
 4&0&10&5\\
 7&6&4&4\\
 0&8&4&5
 \end{pmatrix}.
\end{equation}
The assertion about divided rows is in a rational derivative frame. It does not require a comparison of integral cohomology lattices.
\end{prop}
\begin{proof}
Use the frame of Lemma~\ref{lem:rigid-frame}.
Write $\nabla_\theta^k\varepsilon_0=P_k/\Delta_q^k$, with $P_0=\varepsilon_0$. The recursion
\[
 P_{k+1}=\Delta_q\theta P_k-k(\theta\Delta_q)P_k+(\Delta_q A)P_k
\]
shows by induction that $P_k$ has integral polynomial entries of degree $\le k$. By \eqref{eq:H-bound11} only $k<N/\delta$ can contribute modulo $p^N$. Explicitly, in the $p$-adic digit expansion of $h_{ak}$, a nonzero digit at place $m$ forces $k\le m/\delta$. Its contribution uses a polynomial of degree at most $2k$ in the generators $q,\Delta_q^{-1}$. Summing the finitely many contributions at place $m$ therefore gives degree at most $2m/\delta$, as required for weak completion. Euler differentiation raises each bound by at most one and $\sigma$ preserves the weak completion by the expansion at the beginning of Section~\ref{sec:rigid11}.

Let $C$ be the linear map on truncated polynomials $P(X)\mapsto T(X)P(pX)$. In matrix notation $C=K_p+c_3 E_{30}$, where $E_{ij}$ is the matrix unit with its one in position $(i,j)$. In particular $CJ=pJC$. We claim
\begin{equation}\label{eq:rigid-C}
                   (\sigma M)U=CM.
\end{equation}
By \eqref{eq:rigidM}, $M\nabla_\theta v=(\theta+J)Mv$ for every column $v$. Iteration gives
\[
 [q^n]M\nabla_\theta^k\varepsilon_0
 =[q^n](\theta+X)^k M\varepsilon_0=A_n(X)(n+X)^k.
\]
Each nonnegative exponent has a unique expression $a+pn$ with $0\le a<p$. Thus
\[
 [q^{a+pn}](\sigma M)u_0=A_n(X)\sum_{k\ge0}h_{ak}(n+X)^k
 = A_n(X)H_a(n+X).
\] Coefficientwise summation is justified by \eqref{eq:H-bound11}, since $(n+X)^k$ is integral for each $k$. By \eqref{eq:fact-digit11} the coefficient is $T(X)A_{a+pn}(pX)$, proving the first column. For $j<3$ we have
\[
 \begin{aligned}
 (\theta+pJ)((\sigma M)u_j)&=(\sigma M)u_{j+1},\\
 (\theta+pJ)(CM\varepsilon_j)&=C(\theta+J)M\varepsilon_j=CM\varepsilon_{j+1}.
 \end{aligned}
\]
This proves the other columns by induction. Differentiate \eqref{eq:rigid-C}. On the left use $\theta(\sigma M)=p(\sigma M)\sigma A-pJ(\sigma M)$, and on the right use $\theta(CM)=CMA-pJCM$. The $J$-terms cancel and $\sigma M$ is invertible on the common annulus. Also $\det C=p^{0+1+2+3}=p^6$, so applying \eqref{eq:rigidM} to both determinants gives
\[
 \theta U+p(\sigma A)U=UA,\qquad
 \det U=p^6\bigl(\sigma(\Delta_q)/\Delta_q\bigr)^2 .
\]
Both identities extend from the annulus to $\mathcal D$ by faithful expansion. In particular $U$ is a horizontal isomorphism. Applying Lemma~\ref{lem:rigid-schur} to $U^{-1}p^3\Phi^{-1}$ now gives $p^3\Phi^{-1}=\lambda U$ for some $\lambda\in\Q_p^\times$.

Put $D_p=K_p^{-1}$. Since $\nabla_\theta^k\varepsilon_0=\varepsilon_k$ for $k\le3$ and all terms of degree at least four in $H_a$ are divisible by $p^4$, the column $D_p u_0$ is integral. Its reduction in polynomial notation is $\sum_a q^a G_a(X)$, where $G_a$ is obtained by dividing the first four coefficients of $H_a$ by $1,p,p^2,p^3$. To calculate it, first truncate modulo $Y^4$, then substitute $Y=X/p$ and reduce. The factor $T$ gives $1+9X^3$. Each leftover multiple of $p$ gives $5X$. Each full block of units gives
\[
                   \prod_{b=1}^{10}(5X+b)=(5X)^{10}-1
                           \equiv-1\pmod{X^4}
                          \qquad\text{in }\F_{11}[X].
\]
This yields $G_a$ as stated. In the recursion on divided columns the connection term becomes $pD_p(\sigma A)D_p^{-1}$, which is integral with reduction $J$, because the factors on its last column are $p^{4-i}$ in row $i$. Thus modulo $p$ each new column applies $\theta+X$ to its predecessor, proving \eqref{eq:digit11}. For clarity, successive products give the entries below. In $\F_{11}[X]/(X^4)$ each denominator contributes the polynomial
\[
 (X+b)^{-5}=b^{-5}\left(1-5X/b+15X^2/b^2-35X^3/b^3\right).
\]
Collecting like powers gives
\[
\begin{array}{c|rrrrrrrrrrr}
 a&0&1&2&3&4&5&6&7&8&9&10\\ \hline
 X^0&1&10&1&0&0&0&0&0&0&0&0\\
 X^1&0&0&9&10&5&0&0&0&0&0&0\\
 X^2&0&3&1&7&5&4&4&0&0&0&0\\
 X^3&9&7&0&2&4&2&3&8&3&0&0
\end{array}
\]
Substitution gives \eqref{eq:V11}, whose leading principal minors are $3,10,3,1$ modulo eleven.

At the fixed point $q=-1$ take $s=-1$, so $\psi=-1/5\equiv2\bmod11$. Put $\Phi_*=\Phi(-1)$ and let $Q_{\rm cup}$ be the matrix of cup product there. Poincar\'e duality gives
\[
 \Phi_*^{\mathsf t}Q_{\rm cup}\Phi_*=p^3Q_{\rm cup},
 \qquad p^3\Phi_*^{-1}=Q_{\rm cup}^{-1}\Phi_*^{\mathsf t}Q_{\rm cup}.
\]
The square of the alternating form spans the fourth exterior power of the dual. Thus
\[
 \det\Phi_*=p^6=\det U(-1),\qquad
 \lambda^4=\frac{\det(p^3\Phi_*^{-1})}{\det U(-1)}=1 .
\]
As $-1$ is nonsquare modulo $11$, one has $\lambda\in\{1,-1\}$. Since $2^5\equiv-1\bmod11$, comparison at the smooth point and \eqref{eq:disc-trace-ct} give
\[
 \lambda\,\tr U(-1)=\tr\Phi_*=T_{-1/5}(11)\equiv3\pmod {11}.
\]
On the other hand $U=K_p V$, so $\tr U(-1)\equiv\overline V_{00}(-1)=3$ by \eqref{eq:V11}. Hence $\lambda=1$.
\end{proof}

\begin{remark}
At a lift $q_0$ that is not fixed by $q\mapsto q^p$, the matrix here maps the fibre at $q_0$ to that at $q_0^p$. One must compose with the corresponding horizontal transport before interpreting it as an endomorphism of a single marked fibre. In particular \eqref{eq:digit11} alone does not identify a moving Hodge flag with a constant Frobenius frame.
\end{remark}

\section{The smooth nonzero disc at eleven}\label{sec:good11}
For $p=11$, $x\in\Q\cap\Z_p$ with $x^5\equiv-1\bmod p$ one has
\[
 \mu=5^5\equiv1\bmod p,\qquad z=x^{-5},\qquad
 q=z/\mu\equiv-1\bmod p,\qquad 1-\mu q\in\Z_p^\times .
\]
The scaling of Section~\ref{sec:rigid11} by $s=(5x)^{-1}\in\Z_p^\times$ identifies these models over $\Z_p$ with the fibres at $q=s^5$, all of which specialize to the same model at $\bar q=-1$. The fixed point $q=-1$ of $\sigma$ is the centre of the disc with coordinates
\[
 u=p^{-1}\log(-q)\in\Z_p,\qquad q=-\exp(pu).
\]
At this centre use the frame $e_i=\nabla_\theta^i\Omega$ of Lemma~\ref{lem:rigid-frame}, $0\le i\le3$, and the rescaling $K_p=\operatorname{diag}(1,p,p^2,p^3)$ of Proposition~\ref{prop:rigid11}. The first $r$ columns of a flag matrix span $\operatorname{Fil}^{4-r}$, $1\le r\le4$.

\subsection{Frobenius and the moving flag}
\begin{lemma}[The centralizer in rescaled coordinates]\label{lem:goodcentral}
In this section $U$ denotes the specialization at $q=-1$ of the normalized inverse Frobenius in Proposition~\ref{prop:rigid11}. Put $P=K_p^{-1}U K_p$. The four eigenvalues of $P$ have valuations $0,1,2,3$. A basis for its centralizer over $\overline{\Q}_p$ is
\[
 T_0=I,\qquad T_1=P,\qquad
 T_2=(P^2-\tr(P)P)/p,\qquad T_3=p^3P^{-1}.
\]
All four have integral entries. Their reductions are $\overline T_0=I$ and
\[
 \overline T_1=\begin{pmatrix}3&0&0&0\\4&0&0&0\\7&0&0&0\\0&0&0&0\end{pmatrix},
 \quad\overline T_2=\begin{pmatrix}1&0&0&0\\0&1&0&0\\2&3&0&0\\10&9&0&0\end{pmatrix},
 \quad\overline T_3=\begin{pmatrix}0&0&0&0\\0&0&0&0\\0&0&0&0\\0&7&7&3\end{pmatrix}.
\]
\end{lemma}
\begin{proof}
Put $U^\circ=K_p^{-1}U=V(-1)$. By \eqref{eq:V11}, $U^\circ$ is integral with successive leading principal minors congruent to $3,10,3,1$ modulo $p$. For $I\subseteq\{0,1,2,3\}$ use the subscript $I,I$ for the corresponding principal submatrix. Write $\det(1-tP)=\sum_{r=0}^4(-t)^r s_r$. Since $P=U^\circ K_p$,
\[
 s_r=\sum_{|I|=r}p^{\sum_{i\in I}i}\det U^\circ_{I,I},\qquad
 p^{-\binom r2}s_r\equiv\det U^\circ_{I_r,I_r}\pmod p,\quad
 I_r=\{0,\ldots,r-1\}.
\]
Indeed $\sum_{i\in I}i\ge\binom r2$ with equality precisely for $I=I_r$. Thus the Newton polygon has vertices $(r,\binom r2)$, $0\le r\le4$, and successive slopes $0,1,2,3$. Let $\lambda_i$ have valuation $i$. These eigenvalues lie in $\Q_p$ by Galois invariance of the valuation and multiplicity one. The unique term of least valuation in $s_r$ is $\prod_{i<r}\lambda_i$, whence
\[
 (\lambda_i/p^i)_{i=0}^3\equiv (3,10/3,3/10,1/3)=(3,7,8,4)\pmod p.
\]

Let $P_j$ retain only column $j$ of $U^\circ$, with all other entries zero. Thus $P=\sum_j p^jP_j$ and $P_0^2=\tr(P_0)P_0$ exactly. The numerator of $T_2$ is divisible by $p$, and
\[
 T_2\equiv P_0P_1+P_1P_0-\tr(P_0)P_1-\tr(P_1)P_0\bmod p.
\]
Also $T_3=p^3K_p^{-1}(U^\circ)^{-1}$, so only the last row of $(\overline{U^\circ})^{-1}$ survives. These formulas give the displayed matrices. In a relation among the reductions, entries $(2,2),(1,0),(2,1),(3,2)$ force the coefficients of $T_0,T_1,T_2,T_3$ to vanish in that order. A nonzero minor remains nonzero in characteristic zero. Since $P$ has four distinct eigenvalues, its centralizer consists of diagonal operators in an eigenbasis and has dimension four.
\end{proof}

Write $\Z_p\langle u\rangle$ for the ring of series with integral coefficients tending to zero $p$-adically. Recall that the matrix $J$ of multiplication by $X$ has $J_{i+1,i}=1$ for $0\le i<3$, with all other entries zero.
\begin{lemma}[An integral flag]\label{lem:goodflag}
The rescaled Hodge flag has a matrix $W(u)\in\mathrm{GL}_4(\Z_p\langle u\rangle)$ with
\[
 W(u)\equiv W_0(u)=I+uJ+6u^2J^2+2u^3J^3\pmod {11}.
\]
\end{lemma}
\begin{proof}
Use the horizontal identification of Section~\ref{sec:fermat-transport} at the centre $q=-1$. In the parameter $w=\log(-q)$ we have $\partial_w=\theta$. Differentiating the column of a section in the horizontal frame gives the column of its covariant derivative. Therefore the transport from $q$ to the centre, expressed in rescaled coordinates, has columns
\[
 W(u)\varepsilon_j=
 \sum_{n\ge0}\frac{u^n}{n!}\,p^{n+j}K_p^{-1}(\nabla_\theta^ne_j)(-1).
\]
The change of coordinates $v\mapsto K_p^{-1}v$ conjugates the normalized inverse Frobenius matrix to $P$, and the factors $p^j$ preserve the column flag. The Euler frame is adapted to the filtration by transversality, independence and the Hodge numbers. For $n+j\le3$ the summand is $u^n\varepsilon_{n+j}/n!$. Otherwise the connection is integral at $-1$, and the minimum coefficient valuation is bounded below by
\[
 n+j-3-v_p(n!)\ge
 \begin{cases}
 1& n<11,\\
 9n/10-3& n\ge11.
 \end{cases}
\]
This proves convergence and gives $\overline W=\sum_{i=0}^3u^iJ^i/i!$. In particular $\det W\in1+p\Z_p\langle u\rangle$, a unit by the geometric series.
\end{proof}

\subsection{Two minors suffice}
For a matrix $B$ let $\mathcal L(B)$ be the column of entries in positions
$(1,0),(2,0),(2,1),(3,0),(3,1),(3,2)$, in that order. For $0\le j\le3$ put
\[
 d_j(u,v)=\mathcal L\bigl(W(v)^{-1}T_jW(u)\bigr).
\]
For $C=\sum_j c_j T_j$ the flag condition is
\[
 C\operatorname{Fil}^i_u\subseteq\operatorname{Fil}^i_v\quad(\text{all }i)
 \ \Longleftrightarrow\
 W(v)^{-1}CW(u)\ \text{upper triangular}
 \ \Longleftrightarrow\ \sum_jc_jd_j(u,v)=0 .
\]

\begin{lemma}\label{lem:good-minors}
For all $u,v\in\Z_p$, including $u=v$, the integral matrix
\[
 \left(\frac{d_0(u,v)}{u-v},\ d_1(u,v),\ d_2(u,v),\ d_3(u,v)\right)
\]
has a unit minor of size four. The first column uses the continuous divided difference.
\end{lemma}
\begin{proof}
We use the centralizer basis of Lemma~\ref{lem:goodcentral} and the transported flag of Lemma~\ref{lem:goodflag}.
Since $\mathcal L(I)=0$, we may replace $W(u)$ in the first column by $W(u)-W(v)$. For each term of positive degree $n$, division uses
$(u^n-v^n)/(u-v)=\sum_{m=0}^{n-1}u^mv^{n-1-m}$. Every entry of the divided difference at total degree $n-1$ uses only the degree-$n$ coefficient of $W$. The coefficients therefore still tend to zero, and multiplication by $W(v)^{-1}$ preserves the integral restricted ring in $u,v$. In particular evaluation on the diagonal gives $\mathcal L(W(u)^{-1}W'(u))$. This proves that division, diagonal evaluation and reduction are all legitimate.

Write $a=\bar u$, $b=\bar v$, $\rho=a-b$ in $\F_{11}$. The polynomial $W_0$ is the exponential truncated by $J^4=0$, so $W_0(-b)W_0(a)=W_0(\rho)$. The first reduced column is
$(1,6\rho,1,2\rho^2,6\rho,1)^{\mathsf t}$.
The other three are $\mathcal L(W_0(-b)\overline T_j W_0(a))$. Number the rows from zero. To display the arithmetic compactly, put
\[
 \begin{aligned}
 r(b)&=5b^3+2b^2+4b, & s(a)&=-5a^3-2a^2-4a,\\
 m(a,b)&=-5ab^2-3ab-2a-2b^3-2b-1, & n(a)&=a^2+a+1 .
 \end{aligned}
\]
The entry in position $(i,k)$ of $W_0(a)$ for $i\ge k$ is $a^{i-k}/(i-k)!$. For $j=1,2,3$ the corresponding entry of the product defining the reduced column is
\[
 \sum_{h=0}^i\sum_{\ell=k}^3
 \frac{(-b)^{i-h}a^{\ell-k}}{(i-h)!(\ell-k)!}(\overline T_j)_{h\ell}.
\]
Thus the full matrix is
\[
 \begin{pmatrix}
 1&4-3b&\rho&0\\
 6\rho&-4n(b)&-ab+3a-5b^2+2&0\\
 1&0&3-b&0\\
 2\rho^2&r(b)&m(a,b)&s(a)\\
 6\rho&0&-5b^2-3b-2&-4n(a)\\
 1&0&0&3a-4
 \end{pmatrix}.
\]
Write $\Delta_{ijkl}$ for the determinant of the four indicated rows. Expansion along the last column gives
\[
 \begin{aligned}
 \Delta_{0124}
 &=-4n(a)\det\begin{pmatrix}
 1&4-3b&\rho\\
 6\rho&-4n(b)&-ab+3a-5b^2+2\\
 1&0&3-b
 \end{pmatrix}\\
 &=-4n(a)(3ab-a-b-4).
 \end{aligned}
\]
Here $n(a)$ cannot vanish. Indeed $(a-1)n(a)=a^3-1$, and the cyclic group $\F_{11}^\times$ of order ten has no element of order three. The remaining possibility $a=1$ gives $n(1)=3$. If the determinant vanishes then $(3a-1)b=a+4$. At $a=4$ this would give $0=8$, so $3a-1\ne0$. For the other minor, expanding the same column and collecting powers of $b$ gives
\[
 \begin{aligned}
 \Delta_{1234}={}&(4a^3+3a^2+4a-1)b^3+(3a^3-2a^2-a+5)b^2\\
                 &+(4a^3-a^2+5)b-a^3+5a^2+5a+5 .
 \end{aligned}
\]
Substitute $b=(a+4)/(3a-1)$ and clear the denominator. The result is
\[
 \begin{aligned}
 (3a-1)^3\Delta_{1234}
 &=2a^5-4a^4+a^3+2a^2-3a+3\\
 &=2(a-4)n(a)^2\ne0 .
 \end{aligned}
\]
Consequently the two minors never vanish together, as required.
\end{proof}

\begin{lemma}[Endomorphisms on the smooth nonzero disc]\label{lem:good-end}
Let $x\in\Q$ be integral at $p=11$ with $x^5\equiv-1\bmod p$. For every finite extension $L/\Q_p$ the filtered crystalline module over $L$ has only scalar endomorphisms, also with algebraically closed coefficients. In particular,
\[
 \End_{\Ga_L}\bigl(V_{x,p}\otimes_{\Q_p}\overline{\Q}_p\bigr)=\overline{\Q}_p .
\]
\end{lemma}
\begin{proof}
Let $L_0$ be the maximal unramified subextension of $L$ and $m=[L_0:\Q_p]$. Crystalline base change tensors the central Frobenius module with $L_0$, and the filtration with $L$. If $\sigma_{\rm nr}$ is arithmetic Frobenius of $L_0$, the normalized inverse on the extended module acts as $P\otimes\sigma_{\rm nr}^{-1}$ before extension of coefficients. The coefficient factor is fixed. On the product
\[
 L_0\otimes_{\Q_p}\overline{\Q}_p
 \simeq\prod_{\iota:L_0\hookrightarrow\overline{\Q}_p}\overline{\Q}_p
\]
the action of $\sigma_{\rm nr}^{-1}$ cyclically permutes the components. Endomorphisms linear over this product preserve each component. On each component the $m$th power of semilinear normalized inverse Frobenius is $P^m$. The four valuations remain distinct after multiplication by $m$, so $P^m$ and $P$ have the same eigenlines and centralizer. An endomorphism on this component is therefore $\sum c_jT_j$. Extend its embedding to $L$ to impose preservation of the flag. The flag is given by $W(u)$ over $\Q_p$.

Using the coordinates of Lemmas~\ref{lem:goodcentral} and~\ref{lem:goodflag} at $u=v$, we have $d_0(u,u)=0$ and the three columns $d_1,d_2,d_3$ are independent by Lemma~\ref{lem:good-minors}. Thus $c_1=c_2=c_3=0$. Commutation with semilinear Frobenius identifies the scalars on consecutive components, which form one cycle. This proves the assertion for the module. Crystalline comparison is faithful on morphisms, so the same holds for Galois endomorphisms. Each morphism with algebraic coefficients is defined over a finite coefficient extension.
\end{proof}

\begin{prop}\label{prop:good11}
For distinct rational parameters $x,y$ integral at eleven with $x^5\equiv y^5\equiv-1\bmod11$, the two local representations at eleven admit no nonzero intertwiner over any finite extension of $\Q_{11}$, even with algebraically closed coefficients. If the two individual groups at two are full, then the pair group is full.
\end{prop}
\begin{proof}
Let $u,v$ correspond to $x,y$. Equality $u=v$ would imply $x^5=y^5$, hence $x=y$ in $\Q$. For $u\ne v$, multiplying the first column in Lemma~\ref{lem:good-minors} by $u-v$ preserves rank over $\overline{\Q}_p$. The component argument of Lemma~\ref{lem:good-end} now forces \emph{all} four coefficients of a filtered intertwiner to vanish. This proves the local assertion by faithfulness. Under individual fullness, a proper pair group would give a sign twist by Lemma~\ref{lem:pair}. Proposition~\ref{pr:transfer} would then give an isomorphism at eleven after killing the sign by a finite extension.
\end{proof}

\section{The conifold disc and its logarithmic comparison}\label{sec:log11}

The remaining integral reduction type has $\psi^5\equiv1\bmod p$, where $p=11$.
Every fifth root of unity modulo $11$ lifts uniquely by Hensel's lemma,
since $5$ is invertible. Choose $\omega^5=1$ with
$\omega\psi\equiv1\bmod p$. Torus translation $x_i\mapsto\omega x_i$
also multiplies $(\prod_i x_i)^{-1}$ by $\omega^{-4}=\omega$ and extends
over the fixed compactification of Section~\ref{sec:toric}. It gives an
isomorphism with the fibre at $\omega\psi$ over $\Q_p$. We may therefore
work on the branch $\psi\equiv1\bmod p$ without changing $\psi^{-5}$. We use the coordinate
\[
 t=1-z,\qquad z=\psi^{-5}=\mu q,\qquad \mu=5^5 .
\]
Write $t_0=p^ku$ for a point of the punctured disc with
$k=v_p(t_0)\ge1$ and $u\in\Z_p^\times$, where $v_p(p)=1$.
The derivative $dt/d\psi=5\psi^{-6}$ is a unit at $1$, so Hensel's
lemma gives precisely one $\psi$ on this branch for each such $t_0$.
The common filtered module will be expressed in terms of $k$, $u$
and the logarithmic residue at $t=0$.

\subsection{The regular logarithmic frame}

Use the residue $\Omega$ and the frame $e_j=\nabla_\theta^j\Omega$ of
Lemma~\ref{lem:rigid-frame}, with $\theta=z\,d/dz$ and $0\le j\le3$.
Set
\[
 a_0=24/625,\qquad a_1=2/5,\qquad a_2=7/5,
 \qquad
 \begin{aligned}
 b_0&=e_0,& b_1&=e_1,\\
 b_2&=t e_2,& b_3&=t e_3-z e_2-a_1e_1 .
 \end{aligned}
\]
Matrices act on columns, with both indices starting at zero.
Write $E_{ij}$ for the matrix unit in position $(i,j)$.

\begin{lemma}\label{lem:log-basis}
On the punctured disc the columns of $\nabla_\theta$ on the $b_j$ are
\begin{equation}\label{eq:logframe}
 b_1,\qquad b_2/t,\qquad b_3+a_1 b_1,\qquad
 z a_0 b_0+z a_1 b_1-a_1 b_2 .
\end{equation}
Let $B(t)$ denote the matrix of these columns multiplied by $-t/(1-t)$.
The connection on coordinate vectors is $d+B(t)\,dt/t$, with residue
$R=B(0)=-E_{21}$. The cup pairing is a nonzero constant multiple
of the alternating matrix $Q(t)$ determined by
\[
 Q_{03}=1,\qquad Q_{12}=-1,\qquad Q_{23}=-a_1t,\qquad
 Q_{01}=Q_{02}=Q_{13}=0 .
\]
At a smooth point the first two spans
$\langle b_0\rangle\subset\langle b_0,b_1\rangle$
are $\operatorname{Fil}^3\subset\operatorname{Fil}^2$.
\end{lemma}

\begin{proof}
The change of basis has determinant $t^2$. The first two columns follow
from the definition of $e_j$. The third is $-z e_2+t e_3$ since
$\theta t=-z$. For the fourth, the Picard--Fuchs relation gives
\[
\begin{aligned}
 \nabla_\theta b_3
 &=t\nabla_\theta e_3-2z e_3-(z+a_1)e_2\\
 &=z(a_0e_0+a_1e_1)+(za_2-z-a_1)e_2 .
\end{aligned}
\]
Here the term $2ze_3$ from $t\nabla_\theta e_3$ cancels
$-2ze_3$ by the last coefficient of the Picard--Fuchs equation.
Since $a_2=1+a_1$, we have $za_2-z-a_1=-ta_1$. This proves \eqref{eq:logframe}.
As $t\,d/dt=-(t/z)\theta$, only the second column contributes at
$t=0$. In particular $R b_1=-b_2$, $R b_j=0$ for $j\ne1$, and
$R^2=0$. Writing $B(t)=\sum_{i\ge0}B_i t^i$, expansion of
$t/(1-t)=\sum_{i\ge1}t^i$ gives
\[
 B_i=-E_{10}-E_{21}-E_{32}-a_1E_{12}+a_1E_{23}
       -\mathbf1_{i=1}(a_0E_{03}+a_1E_{13})\qquad(i\ge1),
\]
where the indicator is one for $i=1$ and zero otherwise.

For the pairing write $C_\theta$ for the matrix in \eqref{eq:logframe}.
The upper triangular entries of $C_\theta^{\mathsf T}Q+QC_\theta$ in
the order $01,02,03,12,13,23$ are
\[
 0,\quad -1+1,\quad 0,\quad 0,\quad -a_1+a_1,\quad
 z a_1 .
\]
These are exactly the entries of $\theta Q$, since
$\theta(-a_1t)=a_1z$. Multiplying by $-t/z$ gives
$B^{\mathsf T}Q+QB=tQ'$. The Pfaffian is
$Q_{01}Q_{23}-Q_{02}Q_{13}+Q_{03}Q_{12}=-1$, so $\det Q=1$.
Composing this pairing with the inverse cup pairing gives a horizontal
endomorphism on the smooth $q$-curve. Over $\C$ it is scalar by
absolute irreducibility in Lemma~\ref{lem:rigid-frame}. The pairings are
defined over $\Q$ in this algebraic frame, so comparison of any nonzero
entry gives the same scalar over $\Q_p$. Finally $\Omega$ generates the
top Hodge line, and Griffiths transversality puts $b_1$ in
$\operatorname{Fil}^2$. The two vectors are independent and this step
has dimension two.
\end{proof}

Let $D$ be the four-dimensional $\Q_p$-space of the frame at zero.
We also use $b_j$ for its ordered basis and for the corresponding unit
columns. The extension to the geometric log fibre will be justified
in Lemma~\ref{lem:log-central}.
Define $Y(t)=\sum_{n\ge0}Y_n t^n$ by $Y_0=I$ and transport from the
variable frame to the constant connection $d+R\,dt/t$ on $D$.
Explicitly, writing $\operatorname{ad}R(M)=RM-MR$, the transport equation
and its coefficient recursion are
\begin{equation}\label{eq:transport}
 tY'=Y B-RY,\qquad
 (nI+\operatorname{ad}R)Y_n=\sum_{i=1}^n Y_{n-i}B_i\quad(n>0).
\end{equation}
Indeed applying the constant connection to $Yx$ for a variable column $x$
must give $Y(dx+Bx\,dt/t)$. Extracting the term $Y_nB_0$ gives the recursion.

\begin{lemma}\label{lem:log-bound}
The recursion uniquely determines $Y$. For a matrix use $v_p$ for the
minimum valuation of its entries. Then
$v_p(Y_n)\ge-3v_p(n!)$, and $\det Y(t)=1$.
The series, its inverse and their derivatives converge for
$|t|_p\le p^{-1}$, and $Y(t)^{\mathsf T}Q(0)Y(t)=Q(t)$.
\end{lemma}

\begin{proof}
Since $R^2=0$, one has $(\operatorname{ad}R)^2(M)=-2RMR$ and
$(\operatorname{ad}R)^3=0$. Consequently
\[
 \begin{aligned}
 (nI+\operatorname{ad}R)^{-1}
   &=n^{-1}I-n^{-2}\operatorname{ad}R+n^{-3}(\operatorname{ad}R)^2,\\
 v_p(Y_n)&\ge\min_{1\le i\le n} v_p(Y_{n-i})-3v_p(n)
       \ge-3v_p(n!).
 \end{aligned}
\]
The last inequality follows by induction from $Y_0=I$ and the
integrality of $B_i$ in \eqref{eq:logframe}.
For each $j\ge0$ and $n\ge j$, on $v_p(t)\ge1$ we have
\[
 v_p\!\left(\left(\frac d{dt}\right)^jY_n t^n\right)
     \ge n-j-3v_p(n!)\ge7n/10-j .
\]
The initial condition gives formal invertibility. Jacobi's formula yields
\[
 t(\det Y)'=(\det Y)\tr(Y^{-1}tY')
            =(\det Y)(\tr B-\tr R)=0.
\]
Thus $\det Y=1$ and $Y^{-1}=\operatorname{adj}Y$ converges on the same disc.
Finally
$R^{\mathsf T}Q(0)+Q(0)R=0$ by the pairing equation at zero. Differentiating
$H=Y^{\mathsf T}Q(0)Y$ by \eqref{eq:transport} therefore gives
$tH'=B^{\mathsf T}H+HB$. If $H-Q$ first differs from zero in degree $n>0$,
its coefficient $J_n$ satisfies
$nJ_n=R^{\mathsf T}J_n+J_nR$. The operator on the right is a sum of
commuting square-zero operators, hence nilpotent. This forces $J_n=0$,
proving the asserted compatibility.
\end{proof}

\subsection{A proper semistable family and the central Frobenius}

We use the divisorial log structure of a reduced divisor, whose local
sections are functions invertible off the divisor. At a smooth base
coordinate $r$ with marked point $r=0$ the chart has one generator $r$.
At a crossing $XY=r$ the two generators $X,Y$ have product $r$.
Relative log differentials there satisfy
$d\log X+d\log Y=0$, with $dX=X\,d\log X$ and $dY=Y\,d\log Y$.

\begin{lemma}\label{lem:log-model}
After $t=r^2$ there is a projective modification over an \'etale
neighborhood of the zero section of the $r$-line over $\Z_p$.
It leaves $r\ne0$ unchanged and gives a strict semistable family near
zero. There are two distinguished components at zero, with only double
crossings.
\end{lemma}

\begin{proof}
Use the split compactification of Section~\ref{sec:toric}. The
hypersurface family is smooth over the base at every point on the
toric boundary by the face calculation there. On the
torus put $L(x)=\sum_{i=1}^4 x_i+(\prod_{i=1}^4 x_i)^{-1}$.
All four logarithmic derivatives vanish only if each $x_i$ equals
$(\prod x_i)^{-1}$. The equation $L=5\psi$ then forces $x_i=\psi$
and $\psi^5=1$. Restrict the \'etale $t$-chart to exclude the other
roots. The only critical section is $x_i=1$, $\psi=1$, in both
characteristics.

Put $\xi_i=x_i-1$. The constant and linear terms of $L(1+\xi)-5$
vanish. Grouping terms after clearing the unit denominator, and
symmetrizing using $2^{-1}$, writes it as $\xi^{\mathsf T}M(\xi)\xi$.
Here $2M(0)$ is the Hessian with diagonal $2$ and off-diagonal $1$,
of determinant $5$ since it is the sum of the identity and the
all-ones matrix of size four. More precisely,
\[
  5(\psi-1)=t\,c,\qquad
  c=\frac{5\psi^5}{1+\psi+\psi^2+\psi^3+\psi^4},\qquad c(1)=1.
\]
The denominator is a unit near the chosen section.
After the base change blow up $(\xi_1,\ldots,\xi_4,r)$.
On each chart put $\xi=\rho V$, $r=\rho h$, where one of
$V_1,\ldots,V_4,h$ is $1$. Dividing by $\rho^2$ gives
\[
 V^{\mathsf T}M(\rho V)V=h^2 c .
\]
Modulo $\rho$ this equation defines the projective quadric of the
nondegenerate form $M(0)\oplus(-1)$ in the indicated chart. In
particular the equation has no further exceptional factor and gives
the strict transform. The hyperplane $h=0$ cuts out the nondegenerate
quadric of $M(0)$. The Jacobian criterion gives smoothness along
$\rho=0$ and independence of $d\rho,dh$ on the intersection.
Away from the exceptional locus smoothness over the base was already
checked. Hence $r=\rho h$ gives two transverse reduced components, the
exceptional divisor and the proper transform of the old central fibre.
Indeed, where $\rho=h=0$ some derivative of the equation with
respect to a free $V_i$ is a unit by smoothness of the hyperplane
quadric. Eliminating that variable \'etale locally leaves the
equation $\rho h=r$ and two free variables. Where $h$ is invertible
we may instead eliminate $\rho$ from $r=\rho h$ and use smoothness
of the exceptional quadric. These tests work both in characteristic
zero and modulo $p$.

For the component count, the exceptional quadric is geometrically
integral. On the torus the original central fibre has equation
\[
 x_4^2+(x_1+x_2+x_3-5)x_4+(x_1x_2x_3)^{-1}=0.
\]
Its discriminant has a simple pole at $x_1=0$ over the rational function
field in the first three coordinates, even after extending the constant
field algebraically. Hence it is not a square. The equation is monic
and the resulting algebra injects into its generic quadratic field,
so this open fibre is geometrically integral. The face calculation
excludes a component contained in the boundary, where the intersection
has dimension at most two. Thus the proper transform supplies precisely
one further component.
\end{proof}

Let $A_r=\Z_p[[r]]$, the completed local ring on the chosen branch at
$(p,r)$. At $r=0$ the log point has one chart generator
sent to zero. We use the forward cohomological Frobenius from the
Frobenius pullback. The normalized inverse is $p^3$ times its inverse.

\begin{lemma}\label{lem:log-central}
In the pulled-back $b$ frame the degree-three relative log cohomology
of Lemma~\ref{lem:log-model} has connection
$d+2B(r^2)\,dr/r$. For $r\mapsto r^p$ the matrix $\Phi_r$ of forward
Frobenius and its inverse have entries in $A_r[1/p]$. Write
\[
 \Phi_*=\Phi_r(0),\qquad U_*=p^3\Phi_*^{-1}.
\]
Then $\Phi_*$ is Frobenius on the cohomology at the central log point
over $\F_p$, identified with $D$, and
\[
 U_*R=pR U_*,\qquad
 U_*^{\mathsf T}Q(0)U_*=p^3 Q(0).
\]
The normalized inverse on the smooth locus, changed to the lift
$t\mapsto t^p$ and to the $b$ frame, has Laurent constant term $U_*$.
\end{lemma}

\begin{proof}
\emph{Step 1.} \emph{The cohomology on the lift.}
Equip the base and family with the divisorial log structures above.
The charts are the identity and the diagonal map
$\mathbf N\to\mathbf N^2$, $1\mapsto(1,1)$, with extra smooth
coordinates. Both group maps are injective with free cokernel.
The morphism is log smooth by Kato's chart criterion
\cite[Theorem 3.5 and Remark 3.6]{LogKat}. It is proper by construction,
and integral and saturated by the semistable charts. Work first over an affine neighborhood on the algebraic
curve, before completion. Modulo $p$ the total space is smooth, the
parameter curve is smooth, and only the marked point has a singular
fibre, a reduced strict normal crossings divisor. These are the
hypotheses of \cite[\S\S2--3]{CT}. The Frobenius lift on the
completed base sending $r$ to $r^p$ exists by formal \'etaleness.

The relative log de Rham complex on the lift computes log crystalline
cohomology by \cite[Proposition 2.20]{HK}. For the trivial coefficient
crystal the relative Frobenius and base change to the log point are
those of \cite[Theorems 3.3 and 3.4]{CT}, see also
\cite[Theorem 1.19]{Shi} for derived crystalline base change.
The local freeness, specialization and agreement of the connection
from the crystal with log Gauss--Manin are given in
\cite[Theorems 3.11, 3.13 and Corollary 3.12]{CT}.
The two projections of the logarithmic divided-power diagonal
give the stratification. Functoriality under Frobenius makes the
Frobenius map horizontal.

Let $A^{\rm alg}$ be the affine base ring and $\mathfrak X$ the
algebraic family. For a finite affine cover $\mathfrak U$ of
$\mathfrak X$ set
\[
 C^{i,j}=\check C^i(\mathfrak U,\Omega^j_{\mathfrak X/A^{\rm alg},\log}),
 \qquad C^\bullet=\operatorname{Tot}(C^{i,j}).
\]
Separatedness makes the intersections affine. Flatness of the charts
and local freeness of the log forms make each $C^{i,j}$ flat over
$A^{\rm alg}$. For any $A^{\rm alg}$-algebra $D'$ the same cover
after base change computes
\[
 C^\bullet\otimes_{A^{\rm alg}}^{\mathbf L}D'
  \simeq C^\bullet\otimes_{A^{\rm alg}}D'
  \simeq R\Gamma(\mathfrak X_{D'},\Omega^\bullet_{\mathfrak X_{D'}/D',\log}).
\]
The complexes $C^{\bullet,j}$ are perfect by
\cite[Lemma 30.22.1]{ConeBase}. The relative differential is
$A^{\rm alg}$-linear, so the finite filtration by form degree has
perfect quotients $C^{\bullet,j}[-j]$. The total complex therefore
admits a bounded finite projective representative.

Completing that representative first $p$-adically computes the
log crystalline complex, by the lift computation at each finite level
and termwise surjectivity of reduction. We then extend to the completed
local base $A_r$. Both completions here are flat over the corresponding
noetherian rings. By \cite[Corollary 3.12]{CT}, after inverting $p$
the cohomology in every degree is projective locally on the formal
base. Restrict to a neighborhood of the marked point and pull back
the resulting direct summands of free modules to $A_r[1/p]$. Thus for
any subsequent change of this rational base there are no higher tensor
terms in passage to cohomology. In particular specialization at $r=0$
is ordinary evaluation, including the Frobenius on the log point.

\emph{Step 2.} \emph{Identifying the frame.}
Write $T_0,\Psi_0$ for the geometric residue and invertible central
Frobenius in a local basis of rank $m$. Horizontality and
$d\log(r^p)=p\,d\log r$ yield
\[
 T_0\Psi_0=p\Psi_0T_0,\qquad
 \det(XI-T_0)=\det(XI-pT_0).
\]
For $1\le j\le m$ this implies
$(1-p^j)[X^{m-j}]\det(XI-T_0)=0$. Thus $T_0^m=0$. Over an
unramified extension of degree $d$ the $d$th Frobenius iterate gives
the same argument with $p^d$.

The pulled-back $b$ frame has matrix $2B(r^2)$ for $r\,d/dr$ and
nilpotent residue $2R$. To see why it extends, let $P$ be a
meromorphic horizontal identification between logarithmic frames
with nilpotent residues $T_1,T_2$. If its lowest Laurent exponent $m$
is negative, then
\[
 mP_m+T_2P_m-P_mT_1=0 .
\]
The last two operations are commuting nilpotent operators, so their
difference plus $mI$ is invertible. This contradicts $P_m\ne0$.
Applying the same argument to $P^{-1}$ proves regular invertibility.
For our identification put $A=A_r[1/p]$ and let $H$ be the projective
degree-three module just constructed. Over $A[1/r]$ its lift is the
smooth de Rham complex, so the algebraic $b$ columns give an
isomorphism $A[1/r]^4\simeq H[1/r]$. Over $\Q_p[[r]]$ the module
$H$ becomes free since this ring is local. The preceding argument
over $\Q_p((r))$ proves that the isomorphism and its inverse have no
pole there. To descend this conclusion, realize $H$ as a direct
summand of a finite free module and its dual as the corresponding
dual summand. Applied to the entries of each map the identity
\[
 A[1/r]\cap\Q_p[[r]]=A\qquad\text{inside }\Q_p((r))
\]
follows by deleting the finitely many possible negative terms from a
series with bounded denominators. Both maps therefore extend over $A$.
Their compositions remain identities by injectivity into $A[1/r]$.
This supplies the required frame, and identifies the central fibre
with $D$ without assuming in advance that the $b_j$ extend.

\emph{Step 3.} \emph{Restriction and specialization.}
The ring map
\[
 A_r[1/p]\longrightarrow
 \bigl(A_r[1/r]\bigr)^{\wedge}_p[1/p]
\]
is injective. After clearing a fixed power of $p$, reduce modulo
$p^m$ for every $m$ and use injectivity into Laurent series at each
level. On the right the log structure is trivial, so the Frobenius
is the smooth crystalline one. Its lift in $z$ is
$z\mapsto1-(1-z)^p$, since $t=r^2$. The crystalline stratification
changes the smooth lift of Proposition~\ref{prop:rigid11} to
this one by Taylor transport. The two lifts agree modulo $p$.

On the puncture Frobenius carries the cup product to $p^3$ times its
pullback, since the target is the degree-six Tate line. Injectivity
gives over $A_r[1/p]$
\[
 \Phi_r^{\mathsf T} Q(r^2)\Phi_r=p^3Q(r^{2p}).
\]
In particular
\[
 \Phi_r^{-1}=p^{-3}Q(r^{2p})^{-1}\Phi_r^{\mathsf T}Q(r^2)
\]
over the same ring. The equality follows first on the puncture and
then by injectivity. The constant term of the inverse
can therefore be read in the completed Laurent ring. Substitution of
$r^2$ for $t$ doubles exponents and preserves the constant term.
Finally horizontality says
\[
 r\Phi_r'+2B(r^2)\Phi_r=2p\Phi_r B(r^{2p}).
\]
At $r=0$ this gives $R\Phi_*=p\Phi_*R$. Left and right multiplication
by $\Phi_*^{-1}$ gives $\Phi_*^{-1}R=pR\Phi_*^{-1}$. Similarly
$\Phi_*^{-\mathsf T}Q(0)\Phi_*^{-1}=p^{-3}Q(0)$. Scaling the inverse by
$p^3$ gives the two identities for $U_*$.
\end{proof}

\subsection{Changing depth and resolving the crossings}

Use the field $K=K_0(\pi)$ of Section~\ref{sec:transfer}, with
$K_0/\Q_p$ unramified quadratic and $\pi^2=p$. Put
$W=\mathcal O_{K_0}$ and let $\sigma_0$ be its Witt Frobenius.
For $t_0=p^ku$ choose $v\in W^\times$ with $v^2=u$, possible since
every nonzero element of $\F_p$ is a square in $\F_{p^2}$ and $2$ is
invertible. Indeed $(p^2-1)/2$ is a multiple of $p-1$, so every
nonzero residue from $\F_p$ has $(p^2-1)/2$ power one, and Hensel
lifts each of its two square roots. Let $v_0$ be the Teichm\"uller representative of the residue
of $v$, the unique lift of order dividing $p^2-1$. Put
\[
 \lambda=(v/v_0-1)/p\in W,\qquad \eta(w)=1+\lambda w^2,\qquad
 r(w)=v_0 w^k \eta(w),\qquad t(w)=r(w)^2 .
\]
This chart interpolates between the Teichm\"uller unit at zero and the
desired unit at $\pi$. Indeed $\eta(0)=1$, $\sigma_0(v_0)=v_0^p$ and
$r(\pi)=v\pi^k$, so $t(\pi)=t_0$. Work near $w=0$ with $\eta$ a unit,
on the base change of the preceding \'etale neighborhood. Its completed
local ring is $A_w=W[[w]]$.

\begin{lemma}\label{lem:log-subdivision}
The family pulled back by $r(w)$ admits a proper modification, unchanged
where $w\ne0$, which is strictly semistable over the $w$-curve.
In the pulled-back frame its connection is $d+B_w(w)\,dw/w$, where
\[
 B_w(w)=\left(2k+2w\eta'(w)/\eta(w)\right)B(t(w)).
\]
At the central log point the forward Frobenius is
$\Phi_*\sigma_0$ on $D\otimes_{\Q_p}K_0$ and the log residue is $2kR$.
\end{lemma}

\begin{proof}
\emph{Step 1.} \emph{The charts.}
Absorb the unit $v_0 \eta(w)$ into one factor of $XY=r(w)$.
Consider the resulting equation $XY=w^m$, initially with $m=k$.
For $m=1$ nothing is required. For $m>1$ blow up $(X,w)$.
On the first chart substitute $w=Xa$ and cancel $X$.
On the second substitute $X=wb$ and cancel $w$. The results are
\[
 w=Xa,\quad Y=X^{m-1}a^m,\qquad\qquad
 X=wb,\quad bY=w^{m-1}.
\]
The cancellation is legitimate in the blowup charts. The first
resulting ring is polynomial in $X,a$, and the second embeds in the
localization at $b$ by the primitive relation $bY-w^{m-1}=0$.
Both are domains over the coefficient ring, with the exceptional
parameter a nonzero element. The first chart is semistable since
$w=Xa$. The second reduces the exponent by one. On the overlap $b=a^{-1}$. The centre is globally the reduced
component $X=w=0$ on the chosen side of the crossing, since the
original two components are distinguished. Outside the crossing its
ideal is invertible or the unit ideal. The closure of its inverse image
from the locus where the blowup is an isomorphism has ideal $(b,w)$
on the second chart. Indeed over $Y\ne0$ the relation gives
$b=w^{m-1}/Y$, and $Y\ne0$ is dense in $b=w=0$. Thus the same choice can be iterated, ending
after $k-1$ steps. At each stage the unresolved crossing is confined
to the second chart, off the overlap where $b$ is a unit. The new
exceptional components meet their neighbors in distinct sections of
the local chain, so there is no triple crossing. Properness follows
from projectivity of the blowups.

\emph{Step 2.} \emph{The direct image.}
Write $\rho$ for one such blowup. In the polynomial model the ring of
the original chart is normal. It is a hypersurface, hence satisfies
Serre's depth condition $S_2$, and its possible nonregular points
lie in $X=Y=w=0$, of codimension two. If $A_m$ is its ring,
Serre's criterion and the height-one intersection formula
\cite[Lemmas 10.157.4 and 10.157.6]{LogSerre} give
\[
 A_m\subseteq \Gamma(\rho^{-1}(\operatorname{Spec}A_m),\mathcal O)
 \subseteq\bigcap_{\operatorname{ht}\mathfrak p=1}(A_m)_{\mathfrak p}
 =A_m.
\]
The middle inclusion follows since the centre is Cartier off the
indicated closed set. For the higher direct images use the two affine charts.
The intersection has monomials $X^i a^j$, $i\ge0$ and $j\in\Z$.
For $j\ge0$ they extend to the first chart. For $j<0$ they equal
$w^i b^{i-j}$ and extend to the second. Hence the difference of the
two restriction maps is surjective, and the \v Cech complex has no
positive cohomology. Smooth extra variables and \'etale localization
preserve these calculations by flatness.

\emph{Step 3.} \emph{Forms and the central operators.}
In the original monoid chart the relation is $X+Y=m w$ in additive
notation for the generators. Its group is free on $X,w$, and the
monoid is saturated. Indeed its generators in this basis are
$(1,0),(0,1),(-1,m)$, and a lattice point $(i,j)$ of the cone has
$j\ge\max(0,-mi)$, which gives a nonnegative integral expression.
Relative log forms in the crossing direction are freely generated by
$d\log X=-d\log Y$. This generator pulls back to $d\log X$ in the first
chart and to $d\log b$ in the second. Both generate there. With the
base differential retained, the changes
$d\log w=d\log X+d\log a$ and
$d\log X=d\log w+d\log b$ are unimodular.
Thus the relative forms and the forms with one base differential
adjoined pull back isomorphically, in all degrees by exterior powers.
Absorbing a unit into $Y$ merely adds the base differential
$d\log(v_0\eta)$ to its absolute logarithmic differential.
Let $Z'$ and $Z$ be the source and target of $\rho$.
The projection formula \cite[Lemma 20.54.3]{LogProj} gives, degree by degree,
\[
 R\rho_*\Omega^j_{Z'/A_w,\log}
  \simeq \Omega^j_{Z/A_w,\log}\otimes^{\mathbf L} R\rho_*\mathcal O_{Z'}
  \simeq \Omega^j_{Z/A_w,\log}.
\]
The natural pullback commutes with exterior differentiation. Moreover,
for $\Omega^\bullet_{\rm rel}$ relative to the $w$-curve and
$\Omega^\bullet_{\rm abs}$ relative to $W$, it preserves the exact sequence
\[
 0\longrightarrow\Omega^\bullet_{\rm rel}[-1]
 \xrightarrow{\,d\log w\wedge\,}\Omega^\bullet_{\rm abs}
 \longrightarrow\Omega^\bullet_{\rm rel}\longrightarrow0 .
\]
Thus it preserves the connecting morphism defining the logarithmic
Gauss--Manin connection, as in the Katz--Oda construction
\cite[\S3]{CyKatzOda} and its logarithmic version
\cite[Theorem 3.13]{CT}. Iteration gives the assertion for the composite.
Before resolving, base change of the relative log forms is obtained
by replacing $r$ by $r(w)$ in the original crossing relation. The
chart above is already saturated, and the perfect complex argument of
Lemma~\ref{lem:log-central} applies to this base change.

Consequently the connection is the pullback under $t(w)$, with the
displayed matrix since $d\log t=2k\,d\log w+2\,d\log \eta$.
Its residue is $2kR$. At the central log point the chart sends $r$
to $v_0 w^k$ in the log structure. Its two Frobenius pullbacks agree,
since $\sigma_0(v_0)=v_0^p$. In fact both send the generator to
$v_0^p w^{kp}$ in the log structure, where a symbol such as $w^{kp}$
records a monoid element even though its image as a function is zero.
Pullback on log crystalline cohomology is
functorial for these maps and is obtained on the lifts by the maps of
complexes above. After specializing at zero these are isomorphisms
by the base change argument of Lemma~\ref{lem:log-central}. Hence
the central Frobenius is $\Phi_*\sigma_0$. This argument only compares
the two lifts at zero. Away from zero the factor $\eta(w)$ will enter
the transport of the filtration.
\end{proof}

\subsection{The filtration from a formal transport}

We give a version of the comparison step allowing any nilpotent
residue. This will distinguish the choice of comparison map from the
convergence estimate needed for its evaluation.

\begin{lemma}[Transport on the divided-power base]\label{lem:log-transport-pd}
In this lemma allow any unramified coefficient field $K_0$ finite
over $\Q_p$, with ring $W$ and Frobenius $\sigma_0$, and any
$K=K_0(\pi)$ with $\pi^e=p$, $e\ge1$. Suppose a proper strictly
semistable family over the $w$-curve has a lifted logarithmic complex
as in Step 1 of Lemma~\ref{lem:log-central}, with a bounded finite
projective representative and locally free cohomology in all degrees
after inversion of $p$. In the degree under consideration
fix a frame over $W[[w]][1/p]$ in which the connection is
$d+C(w)\,dw/w$ and $T=C(0)$ is nilpotent.
Use the horizontal crystalline Frobenius for $w\mapsto w^p$,
$\sigma_0$ on coefficients, with invertible central matrix $\Phi_0$.
Write $G'=dG/dw$ in this lemma. Let $G(w)$ solve
\[
 G(0)=I,\qquad wG'=GC(w)-TG .
\]
If $G$ converges at $\pi$, the inverse Hyodo--Kato comparison
for uniformizer $\pi$ sends de Rham columns at $\pi$ to central
columns by $G(\pi)$. In particular one transports a Hodge flag by
left multiplication by this matrix.
\end{lemma}

\begin{proof}
\emph{Step 1.} \emph{The ring and the two projections.}
The completed divided-power envelope of $w^e-p$, with the usual
divided powers on $pW$, is
\[
 \mathcal S=\left(W[w,w^{ej}/j!\ (j\ge1)]\right)^{\wedge}_p .
\]
This is the intermediate ring of \cite[pp.~341--342]{Tsu}.
Indeed $w^e-p$ is the Eisenstein equation of $\pi$, and
\[
 \frac{(w^e-p)^j}{j!}=
 \sum_{i=0}^j\frac{w^{ei}}{i!}\frac{(-p)^{j-i}}{(j-i)!}.
\]
The reverse formula uses $w^e=(w^e-p)+p$. Since $p^i/i!\in W$,
the two sets of divided powers generate the same algebra.
For $n\ge0$ put $m_n=\lfloor n/e\rfloor$.
Before completion the elements $w^n/m_n!$ form a $W$-basis. Indeed each
is a generator times a power of $w$, the product of two has integral
coefficient $m_{n+n'}!/(m_n!m_{n'}!)$ in that basis, and their degrees
are distinct. Hence after completion every element has a unique
expression
\[
 \sum_{n\ge0}c_n\,w^n/m_n!,\qquad c_n\in W,\quad c_n\longrightarrow0 .
\]
It follows that $\mathcal S[1/p]$ embeds in $K_0[[w]]$. The ring
$W[[w]]$ maps into $\mathcal S$ because $m_n!\to0$ $p$-adically.
Evaluation at $\pi$ is defined since
$n/e-v_p(m_n!)\ge n/e-m_n/(p-1)\ge0$. Evaluation at zero is the
constant coefficient. These evaluations give the two projections
of the divided-power base of \cite[\S4.3]{Tsu}. The formula
$w\mapsto w^p$ extends continuously over it, since
$w^{pej}/j!=((pj)!/j!)\,w^{pej}/(pj)!$.

\emph{Step 2.} \emph{The intermediate cohomology.}
Specialize the family at $w=\pi$. The charts show that this gives a
proper strict semistable model over $\mathcal O_K$. For each $a\ge1$
its reduction modulo $p^a$ has a log smooth lift over
$\mathcal S/p^a$ obtained from the family. The immersion from the
specialization is exact, since both log structures pull back from
the same charts, and its ideal is extended from the divided-power
base. Thus the log crystalline Poincar\'e lemma of Kato
\cite[Theorem 6.4]{LogKat}, in the form \cite[Theorem 4.1.3]{Tsu}, computes the intermediate cohomology using
the relative log de Rham complex of that lift. Compatibility with
reduction by a divided-power subideal is \cite[Theorem 4.1.4]{Tsu}.
These identifications are natural under the base maps, so the
projections to $0$ and $\pi$ are the two evaluations above. The
Frobenius is obtained from the absolute Frobenius modulo $p$ and
$w\mapsto w^p$ on the base. Equivalently, pull the relative crystal
back to the divided-power base and then reduce to the immersion
$w=\pi$ modulo $p$. These operations give the same map by functoriality
of crystalline pullback, since the square on that reduction commutes
with absolute Frobenius.

For precision on completion, take the bounded finite projective complex
in Step 1 of Lemma~\ref{lem:log-central}. Its tensors with
$\mathcal S/p^a$ have surjective transition maps in every degree.
Their termwise limit is its tensor with $\mathcal S$, since taking
a finite free module and then an idempotent summand commutes with
these limits. Denote the complexes by $P_a^\bullet$ and their
transition maps by $\rho_a$. Termwise surjectivity makes
\[
 0\to\varprojlim_a P_a^\bullet\to\prod_a P_a^\bullet
 \xrightarrow{\ (x_a)\mapsto(x_a-\rho_a x_{a+1})\ }\prod_a P_a^\bullet\to0
\]
exact, by solving each successive lifting problem. Products of modules
are exact, so taking cohomology surjects from the cohomology of the
limit to the kernel of the displayed difference on cohomology, namely
the limit of the cohomologies. After inversion of $p$ the source is
free in our frame by the assumed cohomological base change. The target
is free of the same rank by \cite[Proposition 4.3.2]{Tsu}, which
identifies the intermediate module with the scalar extension of
central cohomology. A surjection between finite free modules of the
same rank over a commutative ring is an isomorphism, by taking
determinants of a right inverse. This proves the required identification
without a noetherian hypothesis on $\mathcal S$.

\emph{Step 3.} \emph{Identifying the section.}
Write $\Phi(w)$ for forward Frobenius in our chosen frame and
$\varphi(M)=\sigma_0(M)(w^p)$ for a matrix power series, where
$\sigma_0$ acts on coefficients. Over $K_0[[w]]$ the equation for $G$
has a unique solution, since the operator $nI+\operatorname{ad}T$ is
invertible for $n>0$ by nilpotence. More explicitly, if $T^d=0$,
each term of $(\operatorname{ad}T)^{2d-1}(M)$ contains at least $d$
copies of $T$ on one side of $M$. Thus the inverse is
$n^{-1}\sum_{j=0}^{2d-2}(-\operatorname{ad}T/n)^j$.
In the transported coordinates
Frobenius has matrix $F=G\Phi\,\varphi(G)^{-1}$. From
$w\Phi'=p\Phi\varphi(C)-C\Phi$ and the equation for $G$ one obtains
\[
 \begin{aligned}
 w(G\Phi)'&=-TG\Phi+pG\Phi\varphi(C),\\
 w\varphi(G)'&=p\varphi(G)\varphi(C)-p\sigma_0(T)\varphi(G).
 \end{aligned}
\]
Differentiate $F\varphi(G)=G\Phi$ and cancel the common term
$pG\Phi\varphi(C)$ to get $wF'+TF=pF\sigma_0(T)$.
In positive degree $n$ the operator on $F_n$ is $nI$ plus the
difference of commuting nilpotent left and right multiplications.
Consequently $F_n=0$ for every $n>0$, and $F=\Phi_0$.

By \cite[Theorem 5.1 and Lemma 5.2]{HK}, in the formulation
\cite[Theorem 4.3.1 and Proposition 4.3.2]{Tsu}, the comparison from
central cohomology to de Rham cohomology is the $K$-linearization of
the Frobenius-equivariant section of evaluation at zero followed by
evaluation at $\pi$. Let $S_{\rm HK}(w)$ be the columns of this section in the
chosen frame, with entries in $\mathcal S[1/p]$. Then
\[
 S_{\rm HK}(0)=I,\quad S_{\rm HK}\Phi_0=\Phi\,\varphi(S_{\rm HK}),\quad
 (GS_{\rm HK})\Phi_0=\Phi_0\varphi(GS_{\rm HK}).
\]
If $GS_{\rm HK}-I$ has lowest positive degree $n$, the right side after
subtracting $\Phi_0$ starts in degree $pn$, whereas the left starts
in degree $n$ by invertibility of $\Phi_0$. Therefore $GS_{\rm HK}=I$ as
formal series. Since $S_{\rm HK}$ converges at $\pi$ by Step 1 and $G$ does
by hypothesis, $G(\pi)S_{\rm HK}(\pi)=I$. In particular this step
does not assume membership of $G$ itself in $\mathcal S[1/p]$.
The section gives the forward comparison at $\pi$, so its inverse
on de Rham columns is $G(\pi)$ as claimed.
\end{proof}

\subsection{The common filtered module}

Return to $p=11$, $K_0$ unramified quadratic and $\pi^2=p$. On units
we take the $p$-adic logarithm vanishing on Teichm\"uller representatives
and given by the power series for $\log(1+x)$ on $1+pW$.

\begin{lemma}\label{lem:hk11}
For $t_0=p^ku$ as above the degree-three representation of the fibre
is semistable over $K$. Its filtered semistable module has the following
description with the same uniformizer in every fibre.
\begin{enumerate}
\item The space is $D\otimes_{\Q_p}K_0$ with alternating form $Q(0)$
up to scalar. The square of the normalized inverse Frobenius is $U_*^2$.
\item The monodromy is a fixed nonzero scalar times $kR$.
\item Over $K$ the highest Hodge line and plane are spanned by the
first column and first two columns, respectively, of
\[
 \exp\bigl((\log u)R\bigr)Y(t_0).
\]
Modulo $\operatorname{im}R$ the exponential acts as the identity.
\end{enumerate}
After extension of representation coefficients these descriptions
apply in either fixed embedding of $K_0$ into a common algebraic closure.
\end{lemma}

\begin{proof}
The resolution of Lemma~\ref{lem:log-subdivision} specialized at $\pi$
has the desired generic fibre since $t(\pi)=t_0\ne0$. Its local crossing
equations become $XY=\pi$. Hence Tsuji's semistable comparison
theorem \cite{LogTsuji} applies in the form of \cite[Theorem 1.1]{Tsu}. This identifies the module with the log
crystalline cohomology of the special fibre over the log point,
compatibly with products, Frobenius and monodromy. The filtration is
the pullback of the de Rham filtration by the Hyodo--Kato map for $\pi$.
The special fibre and its log structure come from $w=0$ over the residue
field. By Lemma~\ref{lem:log-subdivision} the forward Frobenius is
$\Phi_*\sigma_0$. Its square is $\Phi_*^2$ because $\Phi_*$ is defined
over $\Q_p$ and $\sigma_0^2=1$. Thus the normalized inverse square is
$p^6\Phi_*^{-2}=U_*^2$. All changes of frame and pullbacks used to
identify the central space preserve cup products, giving the first claim.

The residue of the log connection equals the Hyodo--Kato monodromy in
the residue convention of \cite[Theorem 3.15]{CT}. Explicitly the
connecting map at zero obtained by retaining the extra differential
$d\log w$ is the operator of \cite[\S3.6]{HK}. Our connection gives
$2kR$ for this residue. Conversion to a convention using the absolute
ramification index only changes the fixed scalar, since that index
is two for every point. In particular the operator is nonzero for
every positive integer $k$, even when $p$ divides $k$.

It remains to compute the transport of the flag. The resolved family
has the base change property required in
Lemma~\ref{lem:log-transport-pd} by the direct image calculation in
Lemma~\ref{lem:log-subdivision} and Step 1 of
Lemma~\ref{lem:log-central}. Its Frobenius for $w\mapsto w^p$ is
horizontal by the same relative crystalline construction. In particular only the
matrix at zero was taken from the original $r$-family. There is no
assumption that the two chosen Frobenius lifts commute with $r(w)$
for $w\ne0$. Put
\[
 d_w=w\,d/dw,\qquad \ell(w)=d_w\eta/\eta,\qquad
 G(w)=\exp\bigl(2R\log \eta(w)\bigr)Y(t(w)).
\]
Here $\log \eta$ is first a formal series with zero constant term. Since
$d_wt/t=2k+2\ell(w)$, equation \eqref{eq:transport} gives
\[
 \begin{aligned}
 d_wG
 &=2\ell(w)RG+(2k+2\ell(w))\bigl(G B(t(w))-RG\bigr)\\
 &=G B_w(w)-2kRG .
 \end{aligned}
\]
Thus $G(0)=I$ and the residue in the transported frame is $2kR$.
On $|w|_p\le|\pi|_p$ one has $|\eta(w)-1|_p\le p^{-1}$ and
$|t(w)|_p\le p^{-k}$. These bounds hold also for the Gauss norms
on that disc, since $|\lambda|_p\le1$ and $|v_0|_p=1$. Thus substitution
into the logarithm series and into Lemma~\ref{lem:log-bound} gives
convergent series there. The exponential truncates after its linear
term since $R^2=0$. The transport lemma now sends
the de Rham flag of Lemma~\ref{lem:log-basis} to the first two spans
of $G(\pi)$. Finally
\[
 2\log \eta(\pi)=2\log(v/v_0)=\log(v^2)=\log u .
\]
Here $\log v_0=0$ and $v^2=u$, so the result is unchanged by
replacing the chosen square root by its negative. This fixes the sign
for the map from de Rham columns to central columns. As $R^2=0$, the exponential is $I+(\log u)R$, which proves
the assertion on the quotient. The two coefficient embeddings are
related by $\sigma_0$. The displayed matrices have entries in $\Q_p$
and hence the formulas hold in either embedding.
\end{proof}

From now on we write $t$ also for the specialized value $t_0$.

\section{Computing the boundary matrix}\label{sec:cone11}
Keep $p=11$ and the frame of Lemma~\ref{lem:log-basis}. We use Proposition~\ref{prop:rigid11} for the lift $q\mapsto q^p$ and Lemma~\ref{lem:log-central} for the lift $t\mapsto t^p$. The calculation below includes the change of lift. All valuations are normalized by $v_p(p)=1$. The slopes of an invertible linear operator over $\Q_p$ are the valuations of its eigenvalues, counted with multiplicities.

\begin{prop}\label{prop:cone11}
In the $b$ frame the normalized inverse log Frobenius at the origin of the conifold disc satisfies
\begin{equation}\label{eq:F0}
 U_*\equiv
 \begin{pmatrix}
 9274&6029&0&430\\
 0&11&0&0\\
 8349&14036&121&7139\\
 3993&0&0&5324
 \end{pmatrix}\pmod {14641}.
\end{equation}
It is a similitude of multiplier $p^3$ and has distinct slopes $0,1,2,3$.
\end{prop}

\begin{proof}
The two Frobenius lifts in Proposition~\ref{prop:rigid11} and
Lemma~\ref{lem:log-central} differ on the overlap. We compare them
in the Euler frame, then specialize in the logarithmic frame.
The underlying space is the central space of Lemma~\ref{lem:hk11}.

\emph{Step 1.} \emph{The change of lift.}
Write
\[
 \mathcal B_t=\varprojlim_N(\Z/p^N\Z)[[t]][1/t],\qquad
 w=\mu^{1-p}z^p,\qquad g=1-t^p,\qquad \delta_w=w-g .
\]
Here $w$ denotes the image of $z$ under $q\mapsto q^p$ and $g$ its
image under $t\mapsto t^p$. Since $z=1-t$, we have
$\delta_w\in p\Z_p[t]$. The reductions of $w,g$ equal $1-t^p$,
and those of $1-w,1-g$ equal $t^p$. Thus all four are units in
$\mathcal B_t$. Put
\[
 A_z(Z)=A(Z/\mu),\quad \mathcal E_Z=Z\partial_Z+A_z(Z),\quad
 \xi=Z/(1-Z),\quad a_3=2 .
\]
For a column $v$ polynomial in $\xi$ the Euler connection satisfies
\begin{equation}\label{eq:cone-step}
 ((\mathcal E_Z-i)v)_j
 =\xi(1+\xi)\partial_\xi v_j+v_{j-1}+a_j\xi v_3-i v_j,
 \qquad v_{-1}=0,\quad 0\le j\le3 .
\end{equation}
In particular it preserves $\Z_p[\xi]^4$. Denote the coordinate
columns by $\varepsilon_j$, and evaluation at $Z=x$ by a subscript $x$.
For any such section $v$ the transport from $w$ to $g$ is
\[
 \mathcal T_{g\leftarrow w}v_w
   =\sum_{n\ge0}(\delta_w/g)^n
      \left(\binom{\mathcal E_Z}{n}v\right)_g,\qquad
 \binom{\mathcal E_Z}{n}=\frac1{n!}\prod_{i=0}^{n-1}(\mathcal E_Z-i).
\]
Indeed $(Z^{-1}\mathcal E_Z)^n=Z^{-n}n!\binom{\mathcal E_Z}{n}$.
The Taylor formula on the basis extends to all sections by Leibniz's
rule. By \cite[Lemma 2.4]{FroKT} the forward maps and their normalized
inverses satisfy
\[
 \Phi_w=\Phi_g\mathcal T_{g\leftarrow w},\qquad
 U_g=p^3\Phi_g^{-1}=\mathcal T_{g\leftarrow w}U_w .
\]
The $n$th Taylor term has valuation at least $n-v_p(n!)$, which is
at least five for $n\ge5$ since $p=11$. Henceforth all finite
congruences in Steps 2--4 are modulo $p^5=161051$.

\emph{Step 2.} \emph{Reduction to one polynomial of degree four.}
For a scalar variable $X$ put
\[
 D_a(X)=\sum_{k=0}^4 h_{ak}X^k,\qquad
 \mathbf m_a(X)=\bigl(1,a+pX,(a+pX)^2,(a+pX)^3\bigr).
\]
By \eqref{eq:H-bound11}, $H_a\equiv D_a$. Since
$\theta w=pw$ and $\theta q^a=aq^a$, the columns in
\eqref{eq:inv-cols11} satisfy
\[
 U_w\varepsilon_j\equiv
  \sum_{a=0}^{10}q^a
  \bigl(D_a(\mathcal E_Z)(a+p\mathcal E_Z)^j\varepsilon_0\bigr)_w .
\]
Indeed for any section $v$ one has
$(\theta+pA_z(w))(q^a v_w)=q^a((a+p\mathcal E_Z)v)_w$.
Let $L(z)$ be the matrix of the $b$ columns in the Euler frame. Then
\[
 L(z)=\begin{pmatrix}
 1&0&0&0\\0&1&0&-a_1\\0&0&t&-z\\0&0&0&t
 \end{pmatrix},\qquad
 L(g)^{-1}=\begin{pmatrix}
 1&0&0&0\\0&1&0&a_1t^{-p}\\0&0&t^{-p}&gt^{-2p}\\0&0&0&t^{-p}
 \end{pmatrix}.
\]
Define a row polynomial $\mathcal W$ by
\[
 \mathcal W(X,t)=
 \sum_{a=0}^{10}(z/\mu)^a D_a(X)\mathbf m_a(X)L(z)
       \sum_{n=0}^4 \binom Xn\delta_w^n g^{4-n}.
\]
A degree-$j$ term of $\mathbf m_a$ contains $p^j$,
$h_{ak}$ contains $p^k$ for $0\le k\le4$, and
$\delta_w^n/n!$ contains $p^n$ for $0\le n\le4$.
Thus $[X^i]\mathcal W$ vanishes for $i\ge5$, and
$\deg_t\mathcal W\le10+1+4p=55$. Since
\[
 \mathcal E_Z^i\varepsilon_0=\varepsilon_i\ (0\le i\le3),
 \qquad
 \mathcal E_Z^4\varepsilon_0=\frac{Z}{1-Z}(a_0,a_1,a_2,a_3)^{\mathsf T},
\]
the $i$th row of $g^4U_g L(z)$ for $0\le i\le3$ is
\[
 [X^i]\mathcal W+a_i(t^{-p}-1)[X^4]\mathcal W .
\]
Here the scalars $q^a$ and $L(z)$ multiply after transport, so
$\mathcal E_Z$ acts only on the indicated sections.

\emph{Step 3.} \emph{Specialization.}
Let $P=L(g)^{-1}U_gL(z)$. The integral columns in
Proposition~\ref{prop:rigid11}, the Taylor formula and the displayed
frame matrices give $P\in M_4(\mathcal B_t)$. By
Lemma~\ref{lem:log-central}, $P(r^2)=p^3\Phi_r^{-1}$ in the completed
Laurent ring with $p$ inverted. Since $p^3\Phi_r^{-1}$ belongs to
$M_4(A_r[1/p])$, uniqueness of Laurent coefficients yields
\[
 [t^j]P=0\quad(j<0),\qquad U_*=[t^0]P=[t^0](g^4 P).
\]
In particular the polynomial factor $g^4$ used to clear the Taylor
denominators leaves the constant term unchanged. Put
\[
 W_{i,m}=[X^i t^{pm}]\mathcal W,\qquad
 S_{i,m}=W_{i,m}+a_i(W_{4,m+1}-W_{4,m}) .
\]
Multiplication by $L(g)^{-1}$ now gives
\[
 U_*\equiv
 \begin{pmatrix}
 S_{0,0}\\ S_{1,0}+a_1 S_{3,1}\\
 S_{2,1}+S_{3,2}-S_{3,1}\\ S_{3,1}
 \end{pmatrix}.
\]

\emph{Step 4.} \emph{The nine coefficients.}
For $0\le i\le4$ the residues $h_{ai}/p^i$ modulo $p^{5-i}$
are as follows.
\[
\begin{array}{c|rrrrr}
a&i=0&1&2&3&4\\ \hline
0&1&0&0&97&0\\
1&120&770&575&84&8\\
2&113400&4970&221&44&2\\
3&30756&9349&513&79&1\\
4&75636&5230&335&26&10\\
5&103697&12078&477&46&7\\
6&132979&5060&774&47&6\\
7&147741&1331&1243&19&5\\
8&57233&3993&1177&14&5\\
9&29282&10648&726&77&9\\
10&14641&5324&363&99&10
\end{array}
\]
Indeed \eqref{eq:digit-values} and the Newton interpolation formula give
\[
 D_a(X)\equiv\sum_{k=0}^4\binom Xk
    \sum_{j=0}^k(-1)^{k-j}\binom kj H_a(j).
\]
For example, $H_0=T$ has zero linear term and zero quadratic term.
The relation $T(-X)T(X)=1$ from Lemma~\ref{lem:rigid-T} forces
the quartic term to vanish as well. By \eqref{eq:H-bound11},
$h_{03}\equiv T(1)-1\equiv146343/99758-1\equiv97p^3$.

To extract the $t$ coefficients write $L(z)=L_0+zL_1$ and put
$\kappa=\mu^{1-p}$. For $b\ge0$ let $J_{b,n,m}=[t^{pm}]z^b\delta_w^n g^{4-n}$. The binomial theorem gives
\[
\begin{aligned}
 {}[t^{pm}]z^b\delta_w^n g^{4-n}
 &=\sum_{j=0}^n(-1)^{n-j}\binom nj\kappa^j
      [t^{pm}](1-t)^{b+pj}(1-t^p)^{4-j}\\
 &=(-1)^m\sum_{j=0}^n(-1)^{n-j}\binom nj\kappa^j
       \sum_{l=0}^{\min(m,4-j)}\binom{4-j}{l}
                  \binom{b+pj}{p(m-l)} .
\end{aligned}
\]
Here $p$ is odd and $b=a$ or $a+1$. For instance
$W_{0,0}=\sum_{a=0}^{10}\mu^{-a} h_{a0}(1,a,a^2,a^3)L(1)$.
In general
\[
 W_{i,m}=\sum_{a=0}^{10}\sum_{d=0}^1
  \sum_{\substack{n,k\ge0\\n+k\le4}}
  \mu^{-a} h_{ak}J_{a+d,n,m}
  [X^{i-k}]\left(\binom Xn\mathbf m_a(X)L_d\right),
\]
where a coefficient of negative degree is zero. This gives the nine rows
\[
\begin{array}{cc|rrrr}
i&m&\multicolumn{4}{c}{W_{i,m}}\\\hline
0&0&82479&152439&0&44353\\
1&0&74536&14652&0&50578\\
2&1&102850&63283&89298&158873\\
3&1&3993&29282&14641&107811\\
3&2&85184&67881&130438&0\\
4&0&0&0&0&0\\
4&1&117128&43923&0&0\\
4&2&43923&29282&73205&43923\\
4&3&43923&146410&73205&58564
\end{array}
\]
For example $(S_{0,0})_0=82479+(24/625)117128\equiv126402$.
Substitution in Step 3 gives
\[
 U_*\equiv
 \begin{pmatrix}
 126402&108516&0&44353\\
 0&11&0&0\\
 66913&87241&121&21780\\
 18634&0&0&34606
 \end{pmatrix}\pmod{161051},
\]
whose reduction modulo $p^4$ is \eqref{eq:F0}.

\emph{Step 5.} \emph{Read off the slopes.}
Use $R=-b_2 b_1^\vee$ where $b_1^\vee$ extracts the $b_1$ coordinate. By Lemma~\ref{lem:log-central}, $U_*R=pR U_*$. Applying this equality first to $b_1$ and then to arbitrary vectors gives
\[
 U_* b_2=p\lambda b_2,\qquad b_1^\vee U_*=\lambda b_1^\vee,\qquad
 \lambda=b_1^\vee U_* b_1 .
\]
As $Q(0)(b_1,b_2)=-1$ and $b_2$ pairs only with $b_1$, the multiplier identity gives $p\lambda^2=p^3$. The solutions are $\lambda=\pm p$, distinct already modulo $p^2$.
The entry $(1,1)$ in zero-based indexing in \eqref{eq:F0} is
$p\bmod p^4$, selecting $\lambda=p$. Now $\ker R$ is the orthogonal complement of $\operatorname{im}R$ for $Q(0)$. The induced form on
\[
 G=\ker R/\operatorname{im}R
\]
is nondegenerate and alternating. In the ordered basis $(\overline b_0,\overline b_3)$ write the induced matrix as $A_*=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$. The induced form has matrix
$J_2=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$.
Since $A_*^{\mathsf T}J_2 A_*=(\det A_*)J_2$, the determinant equals
the multiplier $p^3$. Reading rows and columns $0,3$ of \eqref{eq:F0} gives
\begin{equation}\label{eq:abcd11}
 a\equiv b\equiv1\bmod p,\qquad c\equiv3p^3,\quad d\equiv4p^3\bmod p^4 .
\end{equation}
The characteristic polynomial of $A_*$ reduces to $X(X-1)$ modulo $p$. Its distinct roots lift by Hensel's lemma. One is a unit, so the other has valuation three by the determinant. On $\operatorname{im}R=\langle b_2\rangle$ the eigenvalue is $p^2$,
and on $D/\ker R$ the functional $b_1^\vee$ identifies the action with
$p$. In a basis adapted to this flag the matrix is block triangular,
so its characteristic polynomial is
$(X-p^2)(X^2-(a+d)X+p^3)(X-p)$. This proves all four slopes
and diagonalizability over $\Q_p$.
\end{proof}

\begin{cor}\label{cor:split11}
The eigenvector of $U_*$ for $p$ with $b_1$ coefficient one exists uniquely. Write it as
\[
 e=b_1+\alpha b_0+\beta b_3+\gamma b_2 .
\]
Then $\alpha\equiv-1\bmod p$ and $\beta\equiv-3p^2\bmod p^3$.
\end{cor}
\begin{proof}
The $p$ eigenline maps isomorphically to $D/\ker R$ since $p$ has multiplicity one and does not occur on $\ker R$. Project the eigenvector equation onto coordinates $0,3$. The $b_2$ term contributes zero since that line is invariant. With $x=(U_*)_{01}$ and $y=(U_*)_{31}$ we obtain
\[
 (pI-A_*)\binom{\alpha}{\beta}=\binom{x}{y},\qquad
 \det(pI-A_*)=p^2-p(a+d)+p^3\equiv-p\bmod p^2 .
\]
By \eqref{eq:F0}, $x\equiv1\bmod p$ and $y\equiv0\bmod p^4$. Cramer's numerators $(p-d)x+by$ and $cx+(p-a)y$ are respectively $p\bmod p^2$ and $3p^3\bmod p^4$. Thus $\alpha=(1+O(p))/(-1+O(p))$ and
$\beta=p^2(3+O(p))/(-1+O(p))$, giving the stated congruences.
For completeness, coordinate $2$ then determines the last coefficient by
\[
 (p-p^2)\gamma=(U_*)_{21}+\alpha(U_*)_{20}+\beta(U_*)_{23}.
\]
The coefficient $p-p^2$ is nonzero. No congruence for $\gamma$ is needed.
\end{proof}

\section{Separating every depth of the conifold disc}\label{sec:separate}
Keep $p=11$ and the notation $D,R,b_i,Y,U_*$ of Sections~\ref{sec:log11} and~\ref{sec:cone11}. For a rational parameter $x$ integral at $p$ with $x^5\equiv1\bmod p$ and $x\ne1$, write
\[
 t=1-x^{-5}=p^k u,\qquad k=v_p(t)\ge1,\qquad u\in\Z_p^\times.
\]
All local calculations also apply to any $x\in\Z_p^\times$ with
$x^5\equiv1\bmod p$ and $x^5\ne1$. Only at the last step will
rationality distinguish $x$ from the other branches. We first extract
two invariants from the Hodge line and plane modulo $\operatorname{im}R$. Their joint values distinguish the depths and almost all unit classes. A pairing on the full space then resolves the remaining ambiguity.

\subsection{The normalized line and the projected plane}
Use the integral restricted Laurent ring
\[
 \mathcal A_u=\left\{\sum_{n\in\Z}c_n u^n:
       c_n\in\Z_p,\quad c_n\longrightarrow0\text{ as }|n|\to\infty\right\}.
\]
This is the $p$-adic completion of $\Z_p[u,u^{-1}]$.
In particular the reduction of a series is a Laurent polynomial.
The ring is closed under $u\,d/du$ since that operator multiplies
each coefficient by its integral exponent. An element reducing to a nonzero monomial has an inverse in the ring by factoring out a lifted monomial and using a geometric series. Throughout, $O(t^j)$ at fixed depth means an element of $t^j\mathcal A_u$, uniformly in the unit $u$. Thus $d/dt=t^{-1}u\,d/du$ lowers such an order by at most one.

If $F=\sum_n c_n u^n\in\mathcal A_u$ and $u\ne v$ reduce to the
same unit $\bar a$, then
\[
 \frac{F(u)-F(v)}{u-v}\in\Z_p,\qquad
 \frac{F(u)-F(v)}{u-v}\equiv \bar F'(\bar a)\pmod p.
\]
Indeed, for $n>0$,
\[
 \frac{u^n-v^n}{u-v}=\sum_{i=0}^{n-1}u^iv^{n-1-i},\qquad
 \frac{u^{-n}-v^{-n}}{u-v}=-(uv)^{-n}\frac{u^n-v^n}{u-v}.
\]
Both expressions are integral and $c_n\to0$ as $|n|\to\infty$. In particular,
for $a\in\Z_p^\times$, $i\in\Z_p$ and $m\ge1$,
\[
 F(a+p^m i)\equiv F(a)+p^m i F'(a)\pmod{p^{m+1}} .
\]
Thus a nonvanishing reduced derivative implies injectivity on that class.

\briefhead{Expansion of the top column.}
Set $f=Y(t)b_0$ and denote its $b_i$ coordinates by $f_i$. We claim
\begin{equation}\label{eq:gauge-terms}
\begin{aligned}
 f_0&=1+2t^3/625+O(t^4),\\
 f_1&=-t-7t^2/10-41t^3/75+O(t^4),\\
 f_2&=-t-t^2/4-t^3/18+O(t^4),\\
 f_3&=-t^2/2-37t^3/60-2309t^4/3600+O(t^5).
\end{aligned}
\end{equation}
Here are the recurrence and the intermediate columns for this calculation. Put $y_{n,j}=Y_n b_j$, and write $s_{n,j}=\sum_{i=0}^{n-1}y_{i,j}$. Let $T_{n,j}=\sum_{i=1}^nY_{n-i}B_i b_j$. By \eqref{eq:logframe},
\[
 \begin{aligned}
 T_{n,0}&=-s_{n,1},& T_{n,1}&=-s_{n,2},\\
 T_{n,2}&=-a_1s_{n,1}-s_{n,3},&
 T_{n,3}&=-a_0y_{n-1,0}-a_1y_{n-1,1}+a_1s_{n,2}.
 \end{aligned}
\]
Equation~\eqref{eq:transport} gives
\[
 y_{n,j}=(n^{-1}I-n^{-2}R)
      (T_{n,j}-\mathbf{1}_{j=1}y_{n,2}).
\]
Here $\mathbf{1}_{j=1}$ is one for $j=1$ and zero otherwise. Indeed $R b_1=-b_2$ and $R$ kills the other columns. Compute $j=2$ before $j=1$ in each row. For example
$y_{1,2}=(I-R)(-a_1 b_1-b_3)=-a_1(b_1+b_2)-b_3$ and
$y_{1,1}=(I-R)(-b_2-y_{1,2})$. Starting with $y_{0,j}=b_j$ gives
\[
 \begin{array}{c|rrrr}
 n&(y_{n,1})_0&(y_{n,1})_1&(y_{n,1})_2&(y_{n,1})_3\\\hline
 1&0&2/5&-1/5&1\\
 2&-6/625&6/25&-9/50&17/20\\
 3&-104/9375&108/625&-268/1875&161/225
 \end{array}
\]
For $j=0$ the recursion is
$y_{n,0}=-s_{n,1}/n+Rs_{n,1}/n^2$. Its entries in positions
$0,1,3$ are $-(s_{n,1})_i/n$, while its entry in position $2$ is
$-(s_{n,1})_2/n-(s_{n,1})_1/n^2$.
In particular $[t^4]f_3=-(1+17/20+161/225)/4=-2309/3600$.
These substitutions give \eqref{eq:gauge-terms}. For the tails, the coefficients through degree ten are integral by Lemma~\ref{lem:log-bound}. For $n\ge11$ the estimate $nk-3v_p(n!)\ge nk-3n/10>5k$ tends to infinity. This proves the claimed orders in $\mathcal A_u$.

\briefhead{Normalizing the line.}
Since $f_1/(-t)\equiv1\bmod p$, it is a unit in $\mathcal A_u$. Write
\[
 \ell(t)=\exp(R\log u)\,f/f_1=f/f_1-b_2\log u .
\]
By Lemma~\ref{lem:hk11} this is the unique generator of $\operatorname{Fil}^3$ with $b_1$ coordinate one. The eigenvector $e$ of Corollary~\ref{cor:split11} has the same coordinate. Thus $\ell(t)-e\in\ker R$, and its image in $G=\ker R/\operatorname{im}R$ is
\[
 V(t)=\binom{X}{Z},\qquad X=f_0/f_1-\alpha,\qquad Z=f_3/f_1-\beta .
\]
The logarithmic term maps to zero. We take the coordinates in the
ordered basis $(\overline b_0,\overline b_3)$ of $G$.
In the following expansion $\delta,\eta$ denote scalar coefficients.
Since
$-t/f_1=1-7t/10+O(t^2)$, division gives
\begin{equation}\label{eq:XZ}
 \begin{aligned}
 X&=-t^{-1}+\delta+O(t),& \delta&=7/10-\alpha\equiv17/10\bmod p,\\
 Z&=-\beta+t/2+\eta t^2+O(t^3),& \eta&=37/60-7/20=4/15.
 \end{aligned}
\end{equation}

\briefhead{Recovering a direction from the plane.}
Write $g_1=Y(t)b_1$ and let $(g_1)_1$ denote its second coordinate. By \eqref{eq:transport},
\[
 f'=-g_1/(1-t)-Rf/t,\qquad
 (f/f_1)'=-\frac{g_1-(g_1)_1 f/f_1}{(1-t)f_1}-\frac{Rf}{tf_1}.
\]
Here primes on $f,V,X,Z$ denote $d/dt$.
Indeed $B(t)b_0=-t b_1/(1-t)$ and $(Rf)_1=0$, so taking coordinate
$1$ gives $f_1'=-(g_1)_1/(1-t)$, which yields the quotient rule above.
The vector in the numerator of the first term has zero $b_1$ coordinate. The exponential in the filtration fixes that vector, which therefore spans $\operatorname{Fil}^2\cap\ker R$ by independence of the first two columns of $Y$. The second term belongs to $\operatorname{im}R$. Projecting proves that the direction of this intersection in $G$ is spanned by $V'(t)$, nonzero since $X'=t^{-2}+O(1)$. More precisely, its projection is $-(1-t)f_1 V'(t)$, with
$(1-t)f_1\ne0$. This calculation uses only the plane at the given point.
In particular an intertwiner of filtrations at two isolated points
need not extend to a family or commute with differentiation.

\subsection{Invariants of an intertwiner}\label{sub:intertwiner}
Let $t=p^ku$ and $s=p^hv$ with $k,h\ge1$ and $u,v\in\Z_p^\times$.
Suppose the associated filtered semistable modules over $K$ are
isomorphic by a similitude, allowing finite coefficient extension.
This hypothesis follows for rational parameters from a global sign
twist at two by Proposition~\ref{pr:transfer} and the fact that $K$
kills every local sign character. Take the isomorphism in the direction
$t$ to $s$, inverting it if necessary. On a fixed embedding of $K_0$
and an extension to $K$, Lemma~\ref{lem:hk11} gives a filtered
similitude $C$ of the constant space satisfying
\[
 CU_*^2=U_*^2 C,\qquad CkR=hRC .
\]
The common normalization of monodromy cancels in the second identity. The four eigenvalues of $U_*^2$ have distinct valuations
$0,2,4,6$ by Proposition~\ref{prop:cone11}. Each $U_*$-eigenline is
therefore an entire $U_*^2$-eigenspace. Hence $C$ preserves each of
these four lines and commutes with $U_*$. It preserves the eigenline $\langle e\rangle$, and we multiply it by a scalar so that $Ce=e$. It preserves $\ker R$ and $\operatorname{im}R$ by the second identity. Since $D=\langle e\rangle\oplus\ker R$, it now fixes the $b_1$ coordinate functional. In particular $C\ell(t)=\ell(s)$.

As $Re=-b_2$, we have $Cb_2=(h/k)b_2$. Evaluating the pairing $Q(0)$ on $e,b_2$, whose pairing is $-1$, shows that the similitude multiplier is $h/k$. The radical of $Q(0)$ on $\ker R=\langle b_0,b_2,b_3\rangle$ is $\langle b_2\rangle$. Thus the same multiplier acts on the alternating plane $G$, where it equals the determinant. If $M$ is the induced matrix, we have proved
\[
 \det M=h/k,\qquad MA_*=A_*M,\qquad
 V(s)=MV(t),\qquad V'(s)=\lambda MV'(t)
\]
for some $\lambda\ne0$. Indeed $Ce=e$ identifies the classes of
$\ell(t)-e$ and $\ell(s)-e$, and the equality of planes identifies
only the \emph{directions} of the two projected intersections with
$\ker R$. The scalar $\lambda$ accounts for that freedom.
Define three determinants using the entries of $A_*$ in \eqref{eq:abcd11},
\begin{equation}\label{eq:KL}
 \begin{aligned}
 \mathcal K&=\det(V,A_*V)=cX^2+(d-a)XZ-bZ^2,\\
 \mathcal L&=\det(V,A_*V')=cXX'+dXZ'-aZX'-bZZ',\\
 \mathcal D&=\det(V,V')=XZ'-ZX'.
 \end{aligned}
\end{equation}
By multilinearity and $A_*M=MA_*$,
\[
 \begin{aligned}
 \mathcal K(s)&=\det(MV(t),MA_*V(t))=(h/k)\mathcal K(t),\\
 (\mathcal L(s),\mathcal D(s))
    &=\lambda\det(M)(\mathcal L(t),\mathcal D(t)).
 \end{aligned}
\]
We obtain the invariants
\[
 \mathcal K(t)/k=\mathcal K(s)/h,\qquad
 [\mathcal L(t):\mathcal D(t)]=[\mathcal L(s):\mathcal D(s)]
\]
provided the projective pair is nonzero. This follows at each depth below.

\subsection{Separating depths two and higher}\label{sub:deepcone}
\briefhead{Step 1. Determine the lowest terms.}
At $k=1$, \eqref{eq:XZ} gives $XZ\equiv-1/2\bmod p$, and $cX^2$, $dXZ$ and $bZ^2$ vanish modulo $p$. Hence $\mathcal K\equiv a/2\bmod p$. For $k\ge2$ we have
\[
 v_p(X)=-k,\quad v_p(X')=-2k,\quad v_p(Z)\ge2,\quad v_p(Z')=0.
\]
Using \eqref{eq:abcd11}, the successive terms in \eqref{eq:KL} have the valuations or lower bounds in the table below.
\[
 \begin{array}{c|rrrr}
 &1&2&3&4\\\hline
 \mathcal K&3-2k&\ge2-k&\ge4&\\
 \mathcal L&3-3k&\ge3-k&\ge2-2k&\ge2
 \end{array}
\]
For instance $v_p(cXX')=3-k-2k$ and
$v_p(aZX')\ge 2-2k$. The difference between the latter bound and
the former value is $k-1>0$, as is the gap between the first two
bounds for $\mathcal K$. All remaining bounds are larger too.
The first entry in each row is strictly smallest. Thus
\[
 p^{2k-3}\mathcal K\equiv3/u^2,\quad
 p^{3k-3}\mathcal L\equiv-3/u^3\pmod p,\quad
 v_p(\mathcal K/k)=3-2k-v_p(k).
\]
Thus $v_p(\mathcal K/k)$ is zero at depth one by the separate computation, $-1$ at depth two, and at most $-3$ at higher depths. This separates the three ranges, including depths divisible by $p$.
No monotonicity of $3-2k-v_p(k)$ for large $k$ is needed. In particular
$\mathcal K$ never vanishes.

\briefhead{Step 2. Read off the depth and unit in the deeper range.}
Since $XZ'=-1/(2t)+O(1)$ and $ZX'=-\beta/t^2+1/(2t)+O(1)$,
\[
 \mathcal D=-1/t+\beta/t^2+O(1),\qquad
 p^{2k-2}\mathcal D\equiv-p^{k-2}/u-3/u^2\bmod p
 \quad(k\ge2).
\]
Taking the quotient by $p^{3k-3}\mathcal L$, whose reduction is an invertible monomial, gives an element of $\mathcal A_u$ satisfying
\[
 p^{1-k}\mathcal D/\mathcal L\equiv
 \begin{cases}
 u+u^2/3 & k=2,\\
 u & k\ge3
 \end{cases}\pmod p .
\]
For $k\ge3$ the quotient $\mathcal D/\mathcal L$ has valuation $k-1$, so the projective invariant determines the depth. Its normalized reduction determines the unit modulo $p$. The derivative of that reduction is one, giving injectivity within
each class by the injection test. Explicitly, equal projective values
give equal quotients since $\mathcal L$ is nonzero. Their valuations
first yield $k=h$ and only then do we multiply by $p^{1-k}$ to
compare the unit classes.

\briefhead{Step 3. Resolve the sign at depth two.}
Here $k$ is already known. Equality of the scalar invariants forces equality of $3/u^2$ modulo $p$. Indeed $k=h=2$, so equality of $\mathcal K/k$ gives equality of
$p\mathcal K$ itself. The two possible unit classes are $u$ and $-u$,
and the reductions of the normalized projective invariant on these
classes differ by $(u+u^2/3)-(-u+u^2/3)=2u\ne0$. This also covers $\mathcal D=0$, since $\mathcal L\ne0$. Within one class the derivative $-6/u^3$ of the reduced normalized scalar is nonzero, proving equality of the units.

\subsection{The first shell and the exceptional residue pair}\label{sub:firstcone}
\briefhead{Step 1. Compute the two reduced functions.}
Take $k=1$. From $tXZ'\equiv-1/2$ and $tZX'\equiv1/2\bmod p$
we get $t\mathcal D\equiv-1\bmod p$, so the projective coordinate
is defined. It is convenient to take its reciprocal relative to
the deeper range. Set
\[
 \mathcal P(u)=(\mathcal K-a/2)/p,\qquad
 \mathcal S(u)=(2\mathcal L/\mathcal D-a)/p .
\]
We compute the numerators modulo $p^2$. By \eqref{eq:XZ}, with $t=pu$,
\[
 \begin{aligned}
 XZ&\equiv-1/2+\beta/t+(\delta/2-\eta)t,\\
 tXZ'&\equiv-1/2+(\delta/2-2\eta)t,\\
 tZX'&\equiv-\beta/t+1/2+\eta t\pmod {p^2}.
 \end{aligned}
\]
Terms involving $d$ and $b$ in $\mathcal K$ and $t\mathcal L$ vanish at this precision. For the $c$ terms we have $cX^2\equiv c/t^2$ and $ctXX'\equiv-c/t^2$. Thus
\[
 \begin{aligned}
 \mathcal K-a/2&\equiv c/t^2-a\beta/t+a(\eta-\delta/2)t,\\
 t\mathcal D&\equiv -1+\beta/t+(\delta/2-3\eta)t,\\
 t\mathcal L&\equiv -c/t^2-a/2+a\beta/t-a\eta t\pmod{p^2}.
 \end{aligned}
\]
Subtracting gives
\[
 2t\mathcal L-at\mathcal D
 \equiv -2c/t^2+a\beta/t+a(\eta-\delta/2)t\pmod{p^2}.
\]
This lies in $p\mathcal A_u$ because $v_p(c)=3$, $v_p(\beta)=2$
and $v_p(t)=1$. Division by $t\mathcal D$ in this difference
therefore requires only its residue $-1$. We obtain
\[
 2\mathcal L/\mathcal D-a\equiv2c/t^2-a\beta/t-a(\eta-\delta/2)t\pmod{p^2}.
\]
Thus $\mathcal P$ and $\mathcal S$ both belong to $\mathcal A_u$.
Using $c/p^3\equiv3$, $\beta/p^2\equiv-3$, $a\equiv1$ and
$\eta-\delta/2\equiv4/15-17/20=-7/12\equiv4\bmod p$ gives
\begin{equation}\label{eq:PS}
 \mathcal P(u)\equiv 3/u^2+3/u+4u,\qquad
 \mathcal S(u)\equiv 6/u^2+3/u-4u\pmod p.
\end{equation}

\briefhead{Step 2. Elimination over the residue field.}
Write $r_1=1/\bar u$, $r_2=1/\bar v$, and denote the two
reductions in the inverse variable by
\[
 P_0(r)=3r^2+3r+4/r,\qquad S_0(r)=6r^2+3r-4/r .
\]
The divided differences of $P_0+S_0$ and $P_0-S_0$ are
\[
 9(r_1+r_2)+6,\qquad -3(r_1+r_2)-8/(r_1r_2),
\]
respectively, also on the diagonal by differentiation. Simultaneous
vanishing in $\F_{11}$ requires
\[
 r_1+r_2=3,\qquad r_1r_2=4,\qquad
 (T-r_1)(T-r_2)=T^2-3T+4=(T-6)(T-8).
\]
The roots are distinct. On the diagonal at least one derivative is
therefore nonzero. Since inversion has nonzero derivative, the
divided-difference test gives injectivity on every unit class.
Off the diagonal the sole unordered collision is
$\{\bar u,\bar v\}=\{2,7\}$. The two functions and their derivatives at
these points follow directly from \eqref{eq:PS},
\[
 \begin{array}{c|rrrr}
 u&\mathcal P&\mathcal S&\mathcal P'&\mathcal S'\\\hline
 2&2&6&8&2\\
 7&2&6&7&7
 \end{array}
 \quad\bmod 11 .
\]
For $H(u,v)=(\mathcal P(u)-\mathcal P(v),\mathcal S(u)-\mathcal S(v))^{\mathsf T}$
the Jacobian at $(2,7)$ is
$J=\left(\begin{smallmatrix}8&-7\\2&-7\end{smallmatrix}\right)$,
with determinant $-42\ne0$ modulo $11$. For any solution
$(u_m,v_m)$ modulo $p^m$ reducing to $(2,7)$,
\[
 \frac{H(u_m+p^m i,v_m+p^m j)}{p^m}
 \equiv\frac{H(u_m,v_m)}{p^m}+J\binom{i}{j}\pmod p.
\]
Hence the projected collision lifts uniquely at every step. Completeness
and continuity give a unique limiting pair in these two residue classes.

\briefhead{Step 3. Lift the exceptional pair by one digit.}
We need $\mathcal P,\mathcal S$ modulo $p^2$, so their numerators must be known modulo $p^3$. Use the precision-five matrix in Step 4 of Proposition~\ref{prop:cone11}. With $x,y$ denoting the two entries of the matrix column as in
Corollary~\ref{cor:split11}, direct substitution gives
\[
 \begin{aligned}
 (p-d)x+by&\equiv148841,&cx+(p-a)y&\equiv91839,\\
 \det(pI-A_*)&\equiv1925 &&\pmod{161051}.
 \end{aligned}
\]
All three residues are divisible by $11$ and $1925/11=175$ is a unit.
Thus $\alpha,\beta$ are obtained by dividing $13531,8349$ respectively
by $175$ modulo $11^4$. Cancelling $p$ before inversion yields
\[
 (\alpha,\beta)\equiv(7105,968)\bmod p^4,\qquad
 (a,b,c/p^2,d)\equiv(1288,1,154,0)\bmod (p^3,p,p^3,p^3)
\]
where the last congruences are componentwise. Only $b\bmod p$ is needed. Define
\[
 h_1=f_1/p,\quad h_0=f_0-\alpha f_1,\quad
 h_3=(f_3-\beta f_1)/p^2,\qquad
 \xi=h_0/h_1=pX,\quad \zeta=h_3/h_1=Z/p .
\]
The series $h_1$ reduces to $-u$. Formula~\eqref{eq:gauge-terms} gives all three $h_i$ modulo $p^3$, since $f_3$ is known modulo $p^5$, $f_1$ modulo $p^4$ and $v_p(\beta)=2$. For example, with all three lines read modulo $p^3$,
\[
 \begin{aligned}
 h_1&\equiv-u-\tfrac7{10}pu^2-\tfrac{41}{75}p^2u^3,\\
 h_0&\equiv1-\alpha p h_1,\\
 h_3&\equiv-\tfrac12u^2-\tfrac{37}{60}pu^3
              -\tfrac{2309}{3600}p^2u^4-(\beta/p)h_1.
 \end{aligned}
\]
The same precision holds for $\dot h_i=u\,dh_i/du$ since each power
of $u$ is multiplied by its exponent. Compute $\dot\xi=(\dot h_0-\xi\dot h_1)/h_1$ and $\dot\zeta=(\dot h_3-\zeta\dot h_1)/h_1$. Replacing derivatives by $t\,d/dt$ gives
\[
 \begin{aligned}
 \mathcal K&=(c/p^2)\xi^2+(d-a)\xi\zeta-bp^2\zeta^2,\\
 t\mathcal L&=(c/p^2)\xi\dot\xi+d\xi\dot\zeta-a\zeta\dot\xi-bp^2\zeta\dot\zeta,\\
 t\mathcal D&=\xi\dot\zeta-\zeta\dot\xi .
 \end{aligned}
\]
For $u=2,7$ the triples $(h_0,h_1,h_3)$ are respectively
$(1310,911,636)$ and $(287,983,465)$ modulo $1331$.
The intermediate residues at this precision are
\[
 \begin{array}{c|rrrr|rrr}
 u&\xi&\zeta&\dot\xi&\dot\zeta&\mathcal K&t\mathcal L&t\mathcal D\\\hline
 2&599&683&1150&1057&303&973&758\\
 7&3&515&173&416&787&49&1330
 \end{array}
\]
It follows modulo $1331$ that
\[
 \left(\mathcal K-a/2,\,2(t\mathcal L)(t\mathcal D)^{-1}-a\right)\equiv
 \begin{cases}
 (990,913)&(u=2),\\
 (143,1276)&(u=7).
 \end{cases}
\]
Dividing by $11$ gives
\[
 (\mathcal P(2),\mathcal S(2))\equiv(90,83),\qquad
 (\mathcal P(7),\mathcal S(7))\equiv(13,116)\pmod{121}.
\]
For $u=2+11i$ and $v=7+11j$, the congruence for $H$ with $m=1$ requires
\[
 7+8i-7j=0,\qquad -3+2i-7j=0\qquad\text{in }\F_{11}.
\]
Subtracting gives $10+6i=0$, hence $i=2$. The first equation
then reads $7j=23\equiv1\bmod11$, so $j=8$. Thus the ordered unit
parts must be $24,95$ modulo $121$. The reverse ordering gives the
same unordered pair.

\subsection{Recovering the missing coordinate}\label{sub:lastcone}
Equal depths give a symplectic $C$ fixing $e$. Since $C\ell(t)=\ell(s)$, the quantity $-Q(0)(e,\ell(t))$ must agree at the two points. The pairing entries $Q_{03}(0)=1$, $Q_{12}(0)=-1$ give
\[
 \begin{aligned}
 -Q(0)(e,f/f_1)&=-\gamma+E(t),&
 E(t)&=(f_2+\beta f_0-\alpha f_3)/f_1,\\
 -Q(0)(e,\ell(t))&=-\gamma+E(t)-\log u .
 \end{aligned}
\]
The sign in the second equality follows from $\ell(t)=f/f_1-b_2\log u$ and $Q(0)(e,b_2)=-1$. Explicitly
\[
 Q(0)(e,f)=\alpha f_3-\beta f_0-f_2+\gamma f_1.
\]
After division by $f_1$ only the common constant $-\gamma$ can be
discarded from the comparison.

At depth one, \eqref{eq:gauge-terms} gives $f_2/f_1\equiv1+(1/4-7/10)t\bmod p^2$. Also $\beta f_0/f_1\equiv-\beta/t\equiv3p/u$ and $-\alpha f_3/f_1\equiv t/2$ at this precision. Consequently
\[
 E(pu)\equiv1+p(3/u+u/20)\pmod{121}.
\]
For $u\equiv24,95\bmod121$ the reductions of $3/u+u/20$ are
respectively $6,4\bmod11$, yielding $E\equiv67,45\bmod121$.
For actual units $u,v$ in these classes we have
$u/v\equiv24/95\equiv27\bmod121$ and $27^5\equiv1\bmod121$.
Hence $\log u-\log v\in p^2\Z_p$. Indeed the logarithm maps $1+p^2\Z_p$ into $p^2\Z_p$ and $5$ is a unit. The difference of the two negative pairings is therefore
$67-45\equiv22\not\equiv0\bmod121$, excluding the last pair.
We have proved that a filtered similitude intertwining Frobenius and
monodromy over $K$ determines the parameter $t$ throughout the entire
punctured $\Q_p$-disc.

\subsection{Endomorphisms and pair separation}
\begin{lemma}[Endomorphisms on the conifold disc]\label{lem:cone-end}
Let $x\in\Z_p^\times$ with $p=11$, $x^5\equiv1\bmod p$ and
$x^5\ne1$. For a local parameter let $V_{x,p}$ denote the degree-three
$p$-adic \'etale cohomology of the corresponding geometric fibre over
$\overline{\Q}_p$, agreeing with local restriction for $x\in\Q$.
For every finite extension $L/\Q_p$,
\[
 \End_{\Ga_L}\bigl(V_{x,p}\otimes_{\Q_p}\overline{\Q}_p\bigr)=\overline{\Q}_p .
\]
Over every finite extension containing $K$, the filtered semistable module itself has only scalar endomorphisms after coefficient extension.
\end{lemma}
\begin{proof}
Use the boundary matrix of Proposition~\ref{prop:cone11} with its splitting in Corollary~\ref{cor:split11}.
\emph{Step 1.} \emph{Reduce to one component.}
Replacing $L$ by $LK$ only enlarges the algebra of Galois endomorphisms, so assume $L\supset K$. The representation is semistable over $K$ by Lemma~\ref{lem:hk11}. Over $L$ its module is obtained by extending scalars to the maximal unramified subfield $L_0$ and its filtration by extending to $L$. In fact the period invariants over $K$ inject after this scalar extension into the invariants over $L$, and semistability gives equality by dimension. The same base change for de Rham periods identifies the filtrations. If $m=[L_0:\Q_p]$, then $m$ is even. On each coefficient component for an embedding of $L_0$ the $m$th power of normalized inverse Frobenius acts by $(U_*^2)^{m/2}$. Its eigenvalues have distinct valuations. A module endomorphism $C_0$ thus commutes with $U_*$ on this component. It also commutes with $R$, since monodromy is a nonzero multiple of $R$. Extend the embedding to $L$ to impose the filtration.

\emph{Step 2.} \emph{Control the two extreme lines for the residue.}
Commutation with $U_*$ implies $C_0e=\lambda_0 e$ for some scalar $\lambda_0$, possibly zero. Thus $C_0b_2=\lambda_0 b_2$ by $Re=-b_2$. As $C_0$ preserves $\ker R$, it multiplies the $b_1$ coordinate by $\lambda_0$. It preserves the highest Hodge line, so $C_0\ell(t)=\lambda_0\ell(t)$ by that coordinate. No similitude assumption is needed.

\emph{Step 3.} \emph{Control the quotient and lift.}
On $G$ the induced map $M_0$ commutes with $A_*$. Projecting $C_0(\ell(t)-e)$ gives $M_0V(t)=\lambda_0 V(t)$ and hence
$M_0A_*V(t)=\lambda_0 A_*V(t)$. These two vectors $V(t),A_*V(t)$ span $G$ since their determinant $\mathcal K(t)$ was proved nonzero at every depth. Therefore $M_0=\lambda_0 I$.

Put $J_0=C_0-\lambda_0 I$. The three preceding conclusions say
\[
 J_0D\subset\ker R,\qquad J_0(\ker R)\subset\operatorname{im}R,\qquad
 J_0(\operatorname{im}R)=0.
\]
Hence $J_0^3=0$. Since $J_0$ commutes with $U_*$, which has four
distinct one-dimensional eigenspaces, it is diagonal in their basis.
All diagonal entries are nilpotent scalars, hence zero. Thus
$C_0=\lambda_0 I$. Frobenius carries each component invertibly to the
next while acting trivially on the coefficient extension. Commuting
with it forces equality of the scalars around the whole cycle.
Every matrix over $\overline{\Q}_p$ has entries in a finite extension.
Faithfulness of semistable comparison for that extension gives the
Galois assertion.
\end{proof}

\begin{prop}[The conifold disc]\label{prop:allcone}
Let $x,y\in\Q\setminus\{0,1\}$ be distinct, integral at $11$ and satisfy $x^5\equiv y^5\equiv1\bmod11$. Their representations at two cannot be isomorphic up to a sign character. If each individual group at two is full, the pair group is full.
\end{prop}
\begin{proof}
Suppose a sign twist exists. Proposition~\ref{pr:transfer} gives an isomorphism up to sign at eleven respecting the alternating forms up to scale. After killing the sign, Lemma~\ref{lem:hk11} identifies its source and target with the common model. Proposition~\ref{prop:cone11} and Corollary~\ref{cor:split11} supply the central Frobenius and the splitting used in Section~\ref{sub:intertwiner}. Thus the two projected invariants agree. Sections~\ref{sub:deepcone} and~\ref{sub:firstcone} force equal depths and equal units except possibly for the two exceptional classes at depth one. For that pair Section~\ref{sub:lastcone} uses the full pairing to exclude equality. It follows that $1-x^{-5}=1-y^{-5}$, implying $x=y$ because the fifth power map is injective on $\Q$. This contradiction proves the first assertion. For the second apply Lemma~\ref{lem:pair}.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{th:main}]
Let $x\in\Z\setminus\{0,1\}$. Propositions~\ref{prop:negative},
\ref{prop:generic} and~\ref{prop:51} give $G_{\{x\}}=\GSp(V_x)$.
The image of fifth powering on $\F_{11}$ is $\{0,1,-1\}$.
For distinct $x,y$ put $(a,b)=(\overline{x^5},\overline{y^5})$.
The following cases exhaust the possible pairs.
\[
\begin{array}{c|cccc}
 (a,b)& a\ne b &(0,0)&(1,1)&(-1,-1)\\ \hline
 \text{Proposition}&\ref{prop:different11}&\ref{prop:cm11}&
     \ref{prop:allcone}&\ref{prop:good11}
\end{array}
\]
In each case $G_{\{x,y\}}=M_{\{x,y\}}$. Proposition~\ref{prop:joint}
gives $G_S=M_S$ and the same equality after every number field extension.
\end{proof}

\section{Denominators and maximal unipotent monodromy}\label{sec:mum}

Let $p\in\{2,11\}$ and let $x$ be a nonzero rational parameter with
$x^5\ne1$. Set
\[
 s_x=(5x)^{-1},\qquad q_x=s_x^5,\qquad
 \mathcal R_p=\Q_p[X]/(X^4),\qquad J(P)=XP\quad(P\in\mathcal R_p).
\]
Here $X$ is an indeterminate. For a variable $s$ put $q=s^5$. The
Euler basis $e_0,\ldots,e_3$ of Lemma~\ref{lem:rigid-frame} is algebraic
over $\Q$ and so applies at both primes. We use the term
\emph{central Euler frame} for its extension to $s=0$ with nilpotent
residue, identifying the value of $e_j$ there with $X^j$. The existence
of this extension on the geometric log cohomology is part of the proof.
The factor $5$ in the residue comes from $q=s^5$. The valuation of $s_x$
contributes the second factor through a ramified base change.

\begin{lemma}[The operator at infinity]\label{lem:mum}
If $k=v_p(s_x)>0$, the restriction of $V_{x,p}$ to the local Galois
group at $p$ is semistable over $\Q_p$. In the central Euler frame
its monodromy operator is
\[
 N=5kJ
\]
with the residue convention, and $-5kJ$ with the opposite convention.
It has one Jordan block of size four, also after finite extensions of
the ground field or of the coefficient field. In this frame the central
Frobenius is independent of $k$ and the unit $s_x/p^k$.
\end{lemma}

\begin{proof}
\emph{Step 1.} \emph{The invariant summand on a smooth curve.}
Use the projective Dwork family
\[
 \prod_{i=0}^4Y_i=s\sum_{i=0}^4Y_i^5
 \qquad\text{in }\mathbf P^4 .
\]
Over $s\ne0$ its parameter in Lemma~\ref{lem:fermat-quot} is
$\xi=(5s)^{-1}$. Restrict to $1-5^5s^5\ne0$.
In this proof let $H$ be the group of diagonal fifth-root scalings of product one
modulo common scaling. Its order is $5^3$. On the projective torus put
\[
 y_i=\frac{sY_i^5}{\prod_{j=0}^4Y_j}\qquad(0\le i\le4).
\]
Their sum is $1$ and their product is $s^5=q$. Eliminating $y_0$ gives
the equation $P_q=0$ of Section~\ref{sec:rigid11}. This is the quotient
map of Lemma~\ref{lem:fermat-quot} followed by the coordinate scaling.

Write $\mathcal D$ for the Dwork family, $\mathcal D^\circ$ for its torus part, and
$\mathcal W$ for the mirror over this punctured curve. In relative de Rham
cohomology the maps of Lemma~\ref{lem:fermat-quot} give
\[
 H^3_{\dR}(\mathcal W)
 \xrightarrow{\;\text{restriction and pullback}\;}
 H^3_{\dR}(\mathcal D^\circ)^H
 \xleftarrow{\;\text{restriction}\;} H^3_{\dR}(\mathcal D)^H .
\]
Both arrows are horizontal by functoriality of the differential sequence
for Gauss--Manin. The smooth Fermat intersections on $\mathcal D$ and the face
equations on $\mathcal W$ give relative normal crossings boundaries, so one
may compute open cohomology by logarithmic forms. On each complex fibre
the arrows are injective, have common image $W_3H^3_{\dR}(\mathcal D^\circ)^H$
(the weight-three part), and are strict for the Hodge filtration
\cite[\S\S1.2, 3.2]{DelII}. The constant ranks give subbundles. Their
images coincide since the base is reduced and they agree on each complex
fibre. The arrows and the averaging projector descend to $\Q$, hence so
does the filtered horizontal isomorphism. Comparison on the fibre at $s_x$
identifies it with the \'etale isomorphism by naturality.

\emph{Step 2.} \emph{Resolving the family at $s=0$.}
The first modification is the construction of Shepherd-Barron described by
Qian \cite[Lemma~2.1 and the paragraph preceding it]{QianDwork}. For the
subsequent base change we specify the subdivision over the original base.
Work over $\Z_p$ with $1-5^5s^5$ inverted. At a point of the central
fibre choose a nonvanishing projective coordinate equal to $1$, and
write $z_1,\ldots,z_r$ for the coordinates vanishing there, in the
order inherited from $Y_0,\ldots,Y_4$. Then $1\le r\le4$ and the
equation has the form
\[
 z_1\cdots z_r=s h,\qquad
 h=\frac{\sum_iY_i^5}{\prod_{Y_i\ {\rm nonvanishing\ at\ the\ point}}Y_i}.
\]
If $h$ is a unit, replace $z_1$ by $z_1/h$. The change is \'etale
since its derivative in $z_1$ at the point is $1/h$. If $h$ vanishes,
some nonconstant projective coordinate $Y_j$ is nonzero there besides
the coordinate set equal to $1$. Otherwise the numerator would be $1$.
Restricted to the stratum $z_i=0$, the derivative of $h$ in $Y_j$ is
$5Y_j^4$ divided by the indicated product at the point. This is a unit
at both primes. We may therefore include $h$ as an extra smooth
coordinate in an \'etale chart.

Blow up the reduced components $\{s=Y_i=0\}$ in the fixed order,
using the proper transforms of the components still to be treated.
When $h$ is a unit the centres are Cartier and the blowups do nothing.
In the other chart type, for $r>1$, the first local centre has ideal
$(s,z_1)$. The charts after cancellation are
\[
 \begin{array}{ll}
 s=z_1v, & z_2\cdots z_r=vh,\\
 z_1=sv, & vz_2\cdots z_r=h .
 \end{array}
\]
These equations give the blowup because the cancelled variables are
nonzerodivisors in the respective chart rings. In the second chart
one eliminates $h$, leaving $s$ a free coordinate. The later proper
transforms are absent there, since their dense opens with $z_1\ne0$,
$s=0$ lie outside that chart. In the first chart the next centre is
$(v,z_2)$, by closure from $z_1\ne0$. The same equations now have
one fewer factor and base variable $v$, with $s=z_1v$. At one remaining
factor the equation $z_r=vh$ eliminates $z_r$. Induction gives
strict semistable charts with $s$ a product of distinct coordinates.
Each factor labels one of the original components, so these labels
give a global order. All centres are invariant under $H$ and the
result is projective. The construction works over $\Z_p$ since the
only derivative test involving a numerical coefficient used $5$.
To check smoothness off $s=0$, first suppose one homogeneous
coordinate vanishes. For any nonzero coordinate $Y_j$, the derivative
in that direction is then $-5sY_j^4\ne0$. If all coordinates are
nonzero and all derivatives vanish, then $\prod_i Y_i=5sY_j^5$ for
every $j$. Multiplying these five equalities and cancelling the
nonzero product gives $(5s)^5=1$, excluded on the chosen base.

\emph{Step 3.} \emph{The integral specialization and its subdivision.}
Write $s_x=p^ku$, $u\in\Z_p^\times$, and let $u_0$ be the
Teichm\"uller lift of the reduction of $u$, so $u_0^p=u_0$ and $u_0\equiv u\bmod p$.
Use the algebraic chart
\[
 \lambda=(u/u_0-1)/p,\qquad a(w)=u_0(1+\lambda w),
 \qquad s(w)=a(w)w^k .
\]
Then $\lambda\in\Z_p$ and $s(p)=s_x$. Shrink the $w$-curve around
the point defined by the ideal $(p,w)$ so that $a(w)$ and $1-5^5s(w)^5$ are units.
Replacing one factor $z_i$ by $z_i/a(w)$, a pulled-back chart is
\[
 z_1\cdots z_r=w^k .
\]
We keep the names $z_i$ for its ordered local factors and suppress
the extra smooth variables. We give the subdivision for arbitrary
$k$, including $p\mid k$.

The lattice of monomial exponents is
\[
 M=\left(\bigoplus_{i=1}^r\Z e_i'\oplus\Z f'\right)
       \big/\left(\sum_i e_i'-kf'\right)
\]
where $e_i'$ represents $z_i$ and $f'$ represents $w$.
The only relation in the group is primitive because it has
coefficient one on $e'_1$. Thus $M$ is free of rank $r$.
Its dual lattice consists of integral $(v_1,\ldots,v_r,b)$ with
$\sum v_i=kb$. The cone $\sigma$ of evaluations nonnegative on
the generators has $v_i\ge0$, hence $b\ge0$. The chart ring is the
monoid ring $\Z_p[\sigma^\vee\cap M]$, where the dual cone consists of
linear forms nonnegative on $\sigma$. Indeed, represent a class by
$(c_1,\ldots,c_r,d)$ and subtract $\min_i c_i$ times the relation.
The resulting $c_i$ are nonnegative with minimum zero. Testing the
linear form at $b=1$ with $v_i=k$ at a minimizing index forces the
resulting $d$ to be nonnegative as well. This also gives a unique
reduced monomial, since the relation translates all $c_i$ equally.

On the slice $b=1$ use the lattice coordinates
$B_j=\sum_{i=1}^jv_i$ with $B_0=0$ and $B_r=k$. The slice is
\[
 0\le B_1\le\cdots\le B_{r-1}\le k .
\]
Use the type $A$ alcove subdivision \cite[\S\S1--3]{LPGeo} by the walls
$B_j-B_i\in\Z$ for $0\le i<j\le r$. Inside each unit cube the walls
order the fractional parts of the $B_j$. More explicitly the
full-dimensional pieces are translates of
\[
 0\le t_{\varpi(1)}\le\cdots\le t_{\varpi(r-1)}\le1
\]
for permutations $\varpi$ compatible with the slice inequalities in
that cube. The vertices start at zero and add the unit coordinate
vectors one at a time in reverse order. Successive differences are
a lattice basis. Thus each simplex is unimodular. Restricting to
$v_i=0$ repeats one cumulative coordinate, so deletion of this
repetition gives precisely the subdivision for the smaller ordered
set. For $r=1$ the slice is a single lattice point.
In fact the walls with $i=0$ give the cube faces, and those with
$0<i<j<r$ identify two fractional parts.

Take cones over these simplices. In a maximal cone the $r$ vertex
vectors at $b=1$ form a basis of the full dual lattice. Indeed their
differences generate the kernel of $b$ and any one of them maps to
$1$ under $b$. In the dual basis of $M$ the affine chart is a
polynomial ring in $r$ variables $Z_1,\ldots,Z_r$. Since the character
$f'$ has value $1$ on every vertex vector, the base map is
\[
 w=Z_1\cdots Z_r .
\]
This gives strict semistability. In particular no extension adjoining
a root of the uniformizer has been used.

\emph{Step 4.} \emph{Properness and gluing.}
Let $\mathcal I_I$ be the pullback of the product of the invertible
ideals of the central components in a consecutive interval $I$ of the
global order. For the pullback $\mathcal Y$ to the $w$-curve put
\[
 \mathfrak a=\prod_I\prod_{l=1}^{k-1}(\mathcal I_I+(w^l)),\qquad
 \rho:\widetilde{\mathcal Y}=(\operatorname{Bl}_{\mathfrak a}\mathcal Y)^{\rm nor}
       \longrightarrow\mathcal Y ,
\]
where the superscript denotes normalization and the empty product is the unit
ideal. This construction is $H$-equivariant. Each factor is locally generated by
$\prod_{i\in I}z_i$ and $w^l$ up to units, omitting components absent in
the chart. Every local interval is the restriction of a global interval.

To verify the charts, select one generator from each pair and take
their product as denominator in a blowup chart. The chart ring
adjoins each ratio of the other generator to the chosen one, since
switching a single choice gives just that ratio. All other ratios
are products of these. Thus its exponent monoid is generated by
the original generators and these differences of exponents. The
dual cone is the part of $\sigma$ satisfying one chosen weak
inequality for each comparison
\[
 \sum_{i\in I}v_i\ \lesseqgtr\ l b .
\]
On $b=1$ the sums are the consecutive differences $B_j-B_i$
with $i<j$. The comparisons give exactly the subdivision in Step 3,
including its faces.
If a selection imposes equality throughout a lower-dimensional cone,
its chart is already covered by charts for maximal cones. Indeed
take a point of its relative interior and perturb it into an adjacent
chamber. Only comparisons tied at that point can change sign.
For each such change the ratio has value zero on the entire face
and becomes a unit on its normalized chart. Inverting these ratios
in the adjacent chart gives the same face chart by the normalization
calculation below.

For completeness, normalization replaces this exponent monoid by
all lattice points in its rational cone. Indeed each such point is a
nonnegative rational combination of generators, so an integer
multiple belongs to the monoid and the corresponding monomial is
integral. Subtracting the integer parts of all coefficients leaves
only finitely many lattice points in a bounded set. This proves
finiteness. Conversely the enlarged ring is normal. In the Laurent
polynomial ring $\Z_p[M]$, impose nonnegative monomial valuation
for each ray of the dual cone, where the valuation is the minimum
of the pairings over exponents with nonzero coefficient. These are
valuations since the product of the two lowest homogeneous parts is
nonzero. The enlarged ring is the intersection of the normal Laurent
ring with those valuation rings in its fraction field. Consequently
the normalized blowup is finite over the blowup, hence proper.
These computations are preserved by smooth coordinates and \'etale
localization, since the resulting finite birational map still has
normal source. Replacing local equations by unit multiples gives the
same ideals. A boundary component of the new model is locally labelled
by the vector of its vanishing orders on the ordered old components,
extended by zeros at absent components. Distinct rays in any chart
have distinct labels, so no two local branches of one component are
identified. This verifies the strict normal crossings assertion globally.

\emph{Step 5.} \emph{The structure sheaf under subdivision.}
We claim that $\mathcal O_{\mathcal Y}\to R\rho_*\mathcal O_{\widetilde{\mathcal Y}}$ is an isomorphism.
It suffices by flat localization to work on the affine monomial model.
Use the affine cover indexed by the maximal cones $\mathfrak c$ of Step 3.
The intersection of charts corresponds to the common face of the
cones. Indeed on an overlap the ratios for which the choices differ
are inverted, imposing equality in the corresponding inequalities.
Thus all intersections are affine.

Fix $m\in M$. The degree-$m$ part on such an intersection is one
copy of $\Z_p$ precisely if $\langle m,v\rangle\ge0$ throughout the
common face, and zero otherwise. All nonzero restrictions are
identities in the monomial basis. Write $\mathcal T$ for the full
abstract simplex on the set of maximal cones. Its subcomplex
$\mathcal B_m$ consists of the nonempty index sets whose common face
has some point with $\langle m,v\rangle<0$, together with their
faces. Then degree $m$ in the \v Cech complex is the relative cochain
complex of $(\mathcal T,\mathcal B_m)$ with coefficients in $\Z_p$.

A linear form is negative somewhere on a common face exactly when
it is negative on one of the vertex vectors at $b=1$. Since those
vectors are integral, this is equivalent to meeting the cut
\[
 L_m=\{v\in\sigma\mid b=1,\ \langle m,v\rangle\le-1\}.
\]
Thus $\mathcal B_m$ is the nerve of the cover of $L_m$ by its
intersections with the maximal simplices. When $L_m$ is nonempty it
is convex, and all nonempty finite intersections in this cover are
convex. To see the cohomological consequence, triangulate the cut
and its covering polytopes simultaneously by subdividing their faces.
In the double complex of simplicial cochains on intersections,
the augmented covering direction is exact on each simplex, since
its covering indices form a simplex. Taking cohomology first on
each intersection instead gives just the constant coefficients in
degree zero. Hence the nerve has the cohomology of $L_m$. We obtain
\[
 H^i(\mathcal T,\mathcal B_m;\Z_p)=
 \begin{cases}
 \Z_p & i=0,\ m\in\sigma^\vee\cap M,\\
 0 &\text{otherwise}.
 \end{cases}
\]
Indeed $L_m=\varnothing$ precisely for $m\in\sigma^\vee\cap M$,
and otherwise the two nonempty complexes have the cohomology of a point.
The finite \v Cech complex commutes with the sum over $m$. In degree
zero the map is pullback on each monomial. Affineness of the target
and quasi-coherence of the higher direct images prove the claim.

\emph{Step 6.} \emph{Log cohomology and the comparison maps.}
Use the divisorial log structures at the marked points and the
corresponding reduced inverse-image divisors. Before subdivision the
relation on logarithmic differentials is
\[
 \sum_{i=1}^r d\log z_i=k\,d\log w .
\]
The monoid is saturated by the calculation of $\sigma^\vee\cap M$
in Step 3. The chart log differentials, before quotienting out the base,
are given by $M$ tensored with the structure sheaf, with the additional
ordinary differentials in the smooth directions. After subdivision
the new generators in each maximal chart form a basis of the very
same lattice $M$. Hence these forms pull back isomorphically, as do
relative forms by quotienting by $d\log w$ and all their exterior
powers. In particular the relative lattice is $M/\Z f'$, free of
rank $r-1$ even if $p\mid k$. Multiplication of a local coordinate
by a unit adds its ordinary logarithmic differential, compatibly on
both sides.

Write $\Omega^i_{\log}$ for the relative logarithmic forms. The
projection formula and Step 5 give
\[
 R\rho_*\Omega^i_{\widetilde{\mathcal Y},\log}
 \simeq\Omega^i_{\mathcal Y,\log}\otimes^{\mathbf L}_{\mathcal O_{\mathcal Y}}
 R\rho_*\mathcal O_{\widetilde{\mathcal Y}}
 \simeq\Omega^i_{\mathcal Y,\log}.
\]
The pullbacks commute with the exterior differentials as maps of
sheaves over the base. The same argument keeping the base differential
identifies the connecting morphisms for Gauss--Manin. Before subdivision,
the relative complex is obtained by base change from the $s$-family,
since $\sum_i d\log z_i=0$ relatively and $a(w)$ is a base unit.
On the absolute complexes the base map is
\[
 d\log s\longmapsto k\,d\log w+d\log a(w)
 =\left(k+\frac{wa'(w)}{a(w)}\right)d\log w .
\]

On the
resolved $s$-family and the subdivided $w$-family, use the affine
base curves above, marked at zero. Both morphisms are proper. Modulo
$p$ the parameter curve and total space are smooth, the marked fibre
is a reduced strict normal crossings divisor and all remaining fibres
are smooth by Step 2 and smooth base change. The log charts are
$\mathbf N\to\mathbf N^r$, $1\mapsto(1,\ldots,1)$, with extra smooth
directions. They give integral, saturated log smooth morphisms of
Cartier type, including in characteristic two. The lifts of the two
base parameters to their $p$th powers define Frobenius lifts on the
completed bases, since each inverted polynomial still maps to a
unit modulo $p$ there.

Apply the argument of Step 1 of Lemma~\ref{lem:log-central} to each
of these two semistable families. The log de Rham complex of the lift
computes relative log crystalline cohomology
\cite[Proposition~2.20]{HK}. Perfection, Frobenius and specialization
are given by \cite[Theorems~3.3 and 3.4]{CT}. Local projectivity
after inverting $p$ in every degree, identification of the connection
and comparison of the residue with monodromy follow from
\cite[Theorems~3.11, 3.13, 3.15 and Corollary~3.12]{CT}.
In particular, for the $s$-family the finite projective complex of
Lemma~\ref{lem:log-central} has projective cohomology locally on the
completed base after inverting $p$. Thus the higher $\operatorname{Tor}$
terms in derived base change vanish. Pulling it back by $s=a(w)w^k$
and using the direct image calculation above identifies its degreewise
cohomology with that of the subdivided family. This reasoning applies
the semistable comparisons to the two resolved families. It requires
no smoothness of the total space of the intermediate pullback.

For either parameter $z=s,w$, let $T_z$ be the central residue and
$\Phi_z$ the invertible central Frobenius, in any basis over $\Q_p$.
Since $d\log(z^p)=p\,d\log z$, horizontality implies
\[
 T_z\Phi_z=p\Phi_zT_z,\qquad
 \det(I-tT_z)=\det(I-ptT_z)=1.
\]
The last equality follows by comparing every coefficient of degree $i>0$
with its multiple by $p^i$. Thus $T_z$ is nilpotent.
The group $H$ splits over an unramified extension since $p\ne5$.
Its action lifts throughout, and Galois permutes the terms in
$e_H=5^{-3}\sum_{g\in H}g^*$. Consequently $e_H$ descends and
commutes with the connection and Frobenius, so the same assertions
hold on its image.

At the central log point the map on the chart generator is
$s\mapsto u_0 w^k$, because $a(0)=u_0$. On the log chart Frobenius
multiplies exponents by $p$ and on the coefficient ring $\Z_p$ it
is the identity. The two composites therefore have unit factors
$u_0$ and $u_0^p$, which coincide. Specialization of the pullback of
forms is the crystalline pullback by functoriality of comparison.
Consequently the isomorphism just obtained identifies the two
central Frobenius operators, even though the chosen Frobenius lifts
on the curves need not commute with $s=a(w)w^k$ away from zero.

\emph{Step 7.} \emph{The residue and the individual representation.}
Write $A(q)$ for the matrix in Lemma~\ref{lem:rigid-frame}. On the
punctured $s$-curve Step 1 gives the invariant connection in the
Euler frame as $d+5A(s^5)\,ds/s$. Its last column in $A$ vanishes
at zero and the other columns send $e_j$ to $e_{j+1}$ for $j<3$.
Consequently $A(0)=J$ under $e_j\mapsto X^j$. This is a logarithmic
frame with nilpotent residue. To check its extension, choose a
geometric local frame near the centre after inverting $p$ and write
$B(s)$ for its logarithmic connection matrix. The change of coordinates
$P$ from the Euler frame to that frame satisfies
\[
 sP'=P\,5A(s^5)-B(s)P.
\]
If $P=s^j(P_j+O(s))$, $P_j\ne0$, comparison of the leading terms yields
\[
 jP_j=P_j\,5J-B(0)P_j,\qquad
 (R_{5J}-L_{B(0)})^7=0 ,
\]
where $L,R$ denote left and right multiplication. Indeed they commute,
and every monomial of degree seven contains at least four copies of
one factor. Thus $j^7P_j=0$, whence $j=0$. Interchanging the frames
gives the same conclusion for $P^{-1}$.
As in Step 2 of Lemma~\ref{lem:log-central}, algebraicity on the
puncture gives only finite poles and bounded denominators on completion.
Explicitly, with $A_s=\Z_p[[s]]$ one uses
$A_s[1/p,1/s]\cap\Q_p[[s]]=A_s[1/p]$ on the entries in a projective
presentation. Thus the two mutually inverse maps extend over $A_s[1/p]$.

On the $w$-curve the connection matrix for $w\,d/dw$ is therefore
\[
 C_x(w)=5\left(k+\frac{w a'(w)}{a(w)}\right)A\bigl(s(w)^5\bigr),
 \qquad C_x(0)=5kJ .
\]
This gives the lifted family, the locally free cohomology and the
horizontal Frobenius with invertible central value required in
Lemma~\ref{lem:log-transport-pd}, with $\pi=p$ and $e=1$.
The convergence of a transport is needed only to compute a filtration.

Finally specialize at $w=p$. The resulting equations are
$Z_1\cdots Z_r=p$ in the semistable charts. Thus the projective
Dwork fibre has a proper strict semistable model over $\Z_p$.
The log fibre over the residue field is the central log fibre of the
$w$-curve. In fact $w=p$ and $w=0$ induce the same underlying point
modulo $p$, and with the uniformizer $p$ the log chart sends the
generator for $w$ to the generator of the standard log point.
The $H$-projector acts on this model after unramified base extension,
and descends as in Step 6.
Semistable comparison \cite[Theorem 1.1]{Tsu} and the projector of
Step 6 give semistability of $V_{x,p}$ by Lemma~\ref{lem:fermat-quot}.
The monodromy on this summand is the residue $C_x(0)$ by
\cite[Theorem 3.15]{CT}. Here only rational comparison is used, so no lower bound for $p$ in terms of the cohomological degree is required. The ground field has absolute ramification
index one. Since $J^3(1)=X^3\ne0$ and $J^4=0$, the operator has a
single Jordan block. For a finite extension $L/\Q_p$ with maximal
unramified subfield $L_0$, the natural inclusion
\[
 L_0\otimes_{\Q_p}D_{\rm st,\Q_p}(V_{x,p})
 \longrightarrow D_{\rm st,L}(V_{x,p}|_{\operatorname{Gal}(\overline{\Q}_p/L)})
\]
is an isomorphism. Indeed a semistable period basis remains a basis
after restriction, and the invariants of the semistable period ring
over $L$ are $L_0$ \cite{BC}. Thus ground field extension preserves the Jordan
type, as does any change of normalization by a nonzero ramification
factor. Extension of coefficients preserves the two identities for
$J^3$ and $J^4$ directly.
\end{proof}

\subsection{A filtered invariant independent of the logarithm}\label{sec:mum-flag}
Fix $p=11$. Use $\mathcal R_p=\Q_p[X]/(X^4)$ and $J$ as in Lemma~\ref{lem:mum}. A flag consists of a one-dimensional subspace $L$ contained in a two-dimensional subspace $P$. Assume a generator $l$ of $L$ is a unit in the algebra, equivalently its constant coefficient is nonzero. Pick $v\in P$ independent of $l$ and write
\[
 v/l=c_0+c_1X+c_2X^2+c_3X^3,\qquad
 \mathcal I(L,P)=\frac{c_2^2}{c_1c_3}\quad(c_1c_3\ne0).
\]
Here $[X^j]$ denotes coefficient extraction. For $a,b,\lambda\ne0$,
$d\in\Q_p$ and a unit $u(X)$ the change
\[
 (l,v)\longmapsto
 \bigl(a\,u(X)l(\lambda X),\,u(X)(b\,v(\lambda X)+d\,l(\lambda X))\bigr)
\]
sends $c_j$ to $(b/a)\lambda^jc_j$ for $1\le j\le3$, preserving $\mathcal I$.
These changes exhaust the ambiguities. Indeed, if $k,h\ne0$ and
$CkJ=hJC$, induction gives
\[
 C(X^j)=(h/k)^jX^jC(1),\qquad
 \det C=([X^0]C(1))^4(h/k)^6 .
\]
Thus an invertible $C$ acts by substitution followed by multiplication by a unit.
A change of adapted basis contributes $a,b,d$. The same proof works after any coefficient extension.

\begin{prop}[Separation at infinity]\label{prop:mum-pair}
Let $x,y\in\mathcal X_\Q$ and suppose $v_{11}(s_x),v_{11}(s_y)>0$. If $V_{x,11}$ and $V_{y,11}$ become isomorphic over a finite extension of $\Q_{11}$, even with extended coefficients, then $q_x=q_y$. In particular $x=y$ for rational parameters.
\end{prop}
\begin{proof}
\emph{Step 1.} \emph{Transport of the two generators.}
Write $s_x=p^k u$ and let $u_0$ be the Teichm\"uller lift of the reduction of $u$. In the chart of Lemma~\ref{lem:mum} choose
\[
 \lambda=(u/u_0-1)/p,\qquad s=u_0 w^k(1+\lambda w),\qquad q=s^5 .
\]
Here $\lambda\in\Z_p$ and $s(p)=s_x$. Let $M(q)$ be the matrix of \eqref{eq:rigidM} with $M(0)=I$. In the Euler frame the connection for $w\,d/dw$ has matrix $D(w)A(q)$, where
$D(w)=5k+5\lambda w/(1+\lambda w)$. Direct differentiation gives
\[
 \begin{split}
 G(w)&=\exp(5\log(1+\lambda w)J)M(q(w)),\\
 wG'&=(D-5k)JG+GDA-DJG=GDA-5kJG .
 \end{split}
\]
The exponential terminates at degree three, the logarithm converges at $w=p$, and $M$ converges there by the coefficient estimate after \eqref{eq:rigidM}. Lemma~\ref{lem:log-transport-pd} applies with $e=1$ by the model and cohomology checks of Lemma~\ref{lem:mum}. It sends the first two Euler vectors to
\[
 l=\eta(X)f(X,q_x),\qquad
 v=\eta(X)(\theta+X)f(X,q_x),\qquad
 f(X,q)=\sum_{n\ge0}A_n(X)q^n,
\]
where $\eta(X)=\exp(5\log(u/u_0)X)$, $A_n(X)$ is the factorial quotient preceding \eqref{eq:rigidM}, and $\theta=q\,d/dq$ acts before evaluation. Indeed $G(0)=I$ and the two columns of $M$ have coefficients
$A_n(X),(n+X)A_n(X)$ in degree $n$. The residue construction,
Griffiths transversality and independence of $e_0,e_1$ give
\[
 \mathrm{Fil}^3=\langle e_0\rangle,\qquad
 e_1=\nabla_\theta e_0\in\mathrm{Fil}^2,\qquad
 \mathrm{Fil}^2=\langle e_0,e_1\rangle
\]
since the two Hodge dimensions are $1,2$. Changing the logarithm
multiplies both columns by a common exponential in $J$.

For a finite ground extension $L_{\rm loc}$ let $L_{\rm nr}$ be its maximal
unramified subfield. Enlarge the coefficient field $E$ to contain the images
of all embeddings of $L_{\rm loc}$. Semistable and filtered de Rham base
change give respectively
\[
 L_{\rm nr}\otimes_{\Q_p} E=\prod_{\iota:L_{\rm nr}\hookrightarrow E}E,\qquad
 L_{\rm loc}\otimes_{\Q_p} E=\prod_{\tilde\iota:L_{\rm loc}\hookrightarrow E}E
\]
as coefficient rings. For $\tilde\iota$ extending $\iota$, functoriality
of comparison with the same logarithm identifies the map on the
$\iota$-factor with the filtered map on the $\tilde\iota$-factor. Hence
$Ck_xJ=k_yJC$ and $C(L_x,P_x)=(L_y,P_y)$ on that factor, where
$k_z=v_p(s_z)$ and $(L_z,P_z)$ denotes the transported flag. The two
values of $\mathcal I$ therefore coincide whenever defined.

\emph{Step 2.} \emph{The coefficients.}
The constant coefficient in $X$ of $f$ is a $p$-adic unit. In the truncated algebra the quotient is
\[
 v/l=X+(\theta f)/f .
\]
For $j=1,2,3$ let $r_j(q)$ be the coefficient of $X^j$ in this expression. Expanding
\[
 A_1(X)=
 \frac{5(1+5X)(2+5X)(3+5X)(4+5X)}{(1+X)^4}
 =120+770X+575X^2-1150X^3
\]
gives the first-order terms of $(\theta f)/f$. For the remaining terms put $q=p^5Y$ and use the ring $\Z_p\langle Y\rangle$ of power series with integral coefficients tending to zero. For $n\ge2$, every coefficient of $A_n(X)q^{n-1}$ has valuation at least
\[
 5(n-1)-3\lfloor\log_p(5n)\rfloor .
\]
This follows by extracting the integral multinomial factor and using at most three denominators from the linear factors. Since $5n<11^n$ by induction, the bound is at least $2(n-1)$. Multiplication by $n$ cannot lower it. Thus $f\equiv1\bmod p$ coefficientwise in the restricted algebra, $f^{-1}$ is integral there, and
\[
 r_1\equiv1,\qquad r_2/q\equiv575,\qquad r_3/q\equiv-1150\pmod p .
\]
The quotients by $q$ denote power series after formal division. The two constants reduce to $3$ and $5$ respectively at eleven. Hence $r_1$ and $r_3/q$ are units of the restricted series ring, by the geometric series for the inverse of $1+pD$. In particular $r_1r_3\ne0$ for the parameters in the proposition.

\emph{Step 3.} \emph{An isometry.}
For nonzero $q=p^5Y$ we have
\[
 p^{-5}\mathcal I(L,P)=Y\,\frac{(r_2/q)^2}{r_1(r_3/q)}
                    =\frac{575^2}{-1150}Y+p\,D_1(Y),
 \qquad D_1\in\Z_p\langle Y\rangle .
\]
For $Y\ne Z$ in $\Z_p$, \eqref{eq:fd-diff} gives
\[
 \frac{p^{-5}\mathcal I(Y)-p^{-5}\mathcal I(Z)}{Y-Z}
   =-\frac{575}{2}+p\,\frac{D_1(Y)-D_1(Z)}{Y-Z}\in\Z_p^\times ,
\]
where $\mathcal I(Y)$ denotes the invariant at $q=p^5Y$ with its analytic
extension at zero. Hence equality of invariants implies $q_x=q_y$,
and $(x/y)^5=1$ in $\Q^\times$ implies $x=y$.
\end{proof}

\begin{remark}[Inverse at precision $11^6$]
For the quintic put $A=A_1(X)$ and $B_2=2A_2(X)-A_1(X)^2$ modulo $X^4$. Then $(\theta f)/f=qA+q^2 B_2+O(q^3)$. If $a_j=[X^j]A$ and $b_j=[X^j]B_2$, we obtain the following expansion.
Indeed $f^{-1}=1-qA+q^2(A^2-A_2)+O(q^3)$, and direct multiplication gives
\[
 B_2=212400+1435650X+\tfrac{2746375}{2}X^2-\tfrac{4517375}{2}X^3 .
\]
Insert $r_1=1+a_1q+O(q^2)$ and $r_j=q(a_j+b_jq+O(q^2))$ for $j=2,3$ into $r_2^2/(r_1r_3)$. The coefficients of $q$ and $q^2$ are
\[
 \frac{a_2^2}{a_3}=-\frac{575}{2},\qquad
 \frac{a_2^2}{a_3}\left(\frac{2b_2}{a_2}-a_1-\frac{b_3}{a_3}\right)
 =-\frac{4697125}{8}.
\]
After $q=11^5Y$ the terms from $n\ge3$ in $(\theta f)/q$ vanish modulo $11^6$ by the bound in Step 2, which gives seven at $n=3$ and at least six for $n\ge4$. Products containing two further powers of $q$ vanish as well. Thus
\[
 11^{-5}\mathcal I\equiv885493Y+805255Y^2\pmod{11^6}.
\]
For a direct check in $\Z/11^6\Z$, write $c=885493$ and $d=805255$. Then $c$ is invertible and $d^2=0$. The polynomial $c^{-1}Y-dc^{-3}Y^2$ is inverse to $cY+dY^2$ because the two terms linear in $d$ in either composition cancel. This proves that all $1\,771\,561$ residues occur exactly once, including the analytic extension at zero. Step 3 proves the assertion at every precision.
\end{remark}

\subsection{The same flag criterion in every factorial degree}\label{sec:degrees}
The quotient by the image of the fourth power of monodromy also recovers the parameter
for the following family of abstract flags.

For an integer $d\ge5$ put
\[
 A_{d,n}(X)=\frac{\prod_{i=1}^{dn}(i+dX)}{\prod_{i=1}^n(i+X)^d},\qquad
 b_{d,j}=[X^j]A_{d,1}(X),\qquad
 f_d(X,q)=\sum_{n\ge0}A_{d,n}(X)q^n .
\]
We expand denominators at $X=0$, with the empty product equal to one. For $p>d$ take $\mathcal R_{d,p}=\Q_p[X]/(X^{d-1})$ and let $J_d$ be multiplication by $X$. For $0\ne q\in p^d\Z_p$, a unit $\eta\in\mathcal R_{d,p}^{\times}$ and $\kappa\in\Q_p^\times$ consider the operator and flag
\[
 N_q=\kappa J_d,\qquad
 L_q=\langle\eta f_d\rangle,\qquad
 \mathcal P_q=\langle\eta f_d,\eta(\theta+X)f_d\rangle .
\]
All evaluations are at $q$ after applying $\theta=q\,d/dq$. These series converge. Indeed, after removing the multinomial factor, a coefficient through degree $d-2$ has valuation at least $-(d-2)\lfloor\log_p(dn)\rfloor$ for $n>0$, by the linear factor expansion.
More explicitly, for $n\ge1$ write
\[
 A_{d,n}(X)=\frac{(dn)!}{(n!)^d}
 \prod_{i=1}^{dn}(1+dX/i)
 \prod_{i=1}^{n}\left(\sum_{j\ge0}(-1)^j
       \binom{d+j-1}{j}X^j/i^j\right).
\]
A term of degree $m$ has at most $m$ denominator factors, counted with multiplicity. Multiplication by $n$ for $\theta$ preserves the lower bound. Thus each valuation in the two series grows at least as $dn-(d-2)\lfloor\log_p(dn)\rfloor$. An isomorphism of these data is an invertible linear map intertwining the operators and carrying the line and plane onto their counterparts.

\begin{theorem}[Local recovery in degree $d$]\label{th:factorial}
For every $d\ge5$ the integers $b_{d,2},b_{d,3}$ are nonzero. Suppose $p>d$ and $p\nmid b_{d,2} b_{d,3}$. The isomorphism class of $(N_q,L_q,\mathcal P_q)$ determines $q$ even after coefficient extension and with unrestricted choices of $\eta,\kappa$ at the two points.
\end{theorem}

\begin{proof}
\emph{Step 1.} \emph{The first two relevant coefficients.}
Integrality follows by expanding $(1+X)^{-d}$. Write $H_d^{(m)}=\sum_{i=1}^d i^{-m}$ and put
\[
 h=H_d^{(1)}-1,\qquad u=H_d^{(2)}-1/d,\qquad v=H_d^{(3)}-1/d^2 .
\]
The formal logarithm of $A_{d,1}(X)/d!$ is
\[
 \sum_{m\ge1}\frac{(-1)^{m+1}}m\bigl(d^m H_d^{(m)}-d\bigr)X^m
 =dhX-\frac{d^2u}{2}X^2+\frac{d^3v}{3}X^3+O(X^4).
\]
For a series $aX+bX^2+cX^3+O(X^4)$ the second and third coefficients of its exponential are $b+a^2/2$ and $c+ab+a^3/6$. Hence
\[
 b_{d,2}=\frac{d!\,d^2}{2}(h^2-u),\qquad
 b_{d,3}=\frac{d!\,d^3}{6}(h^3-3hu+2v).
\]
To determine the signs put $U_d=h^2-u$, $V_d=h^3-3hu+2v$, $a=1/(d+1)$ and $b=1/d$. Passing from $d$ to $d+1$ adds $a$, $a^2+ab$ and $a^3+b^2-a^2$ to $h,u,v$, respectively. Since $b-a=ab$,
\[
 \begin{aligned}
 U_{d+1}-U_d&=a(2h-b),\\
 V_{d+1}-V_d&=3a(h^2-u-hb)+ab(2b-a).
 \end{aligned}
\]
For $d=5$, $U_5=23/60$ and $U_5-h/5=19/150$. For $d\ge6$,
\[
 u<\sum_{i=1}^5i^{-2}+\int_5^\infty t^{-2}\,dt<\frac53,\qquad
 h(h-b)\ge\frac{29}{20}\left(\frac{29}{20}-\frac16\right)>\frac53 .
\]
Thus $U_d>0$ and $V_d$ is strictly increasing for $d\ge5$. The formula for $b_{d,3}$ gives $b_{7,3}=-44\,541$ and $b_{8,3}=691\,712$, whence $V_d<0$ for $5\le d\le7$ and $V_d>0$ for $d\ge8$.

\emph{Step 2.} \emph{The intrinsic quotient.}
An intertwiner sends $\operatorname{im}N_q^4$ onto the corresponding image at the other point. In the displayed algebra this is $(X^4)$, so the quotient is exactly the four-dimensional algebra of Section~\ref{sec:mum-flag}. The first vector is a unit, since $f_d(0,q)\equiv1\bmod p$ and $\eta$ is a unit. After cancelling $\eta$, the generators on the quotient reduce to $1,X$ modulo $p$. Indeed $dn<p^n$ for $n\ge1$, by induction from $d<p$ and $n+1\le2n<pn$. Thus every positive-degree term through degree three in $X$ has valuation at least $dn-3(n-1)\ge d$. They remain independent. On the quotient every intertwiner acts by multiplication by a unit and a substitution $X\mapsto aX$, as proved before Proposition~\ref{prop:mum-pair}. Denote the images by $\bar L_q,\overline{\mathcal P}_q$. Thus $\mathcal I$ on this quotient is intrinsic.

\emph{Step 3.} \emph{Recover the coordinate.}
Write $q=p^dY$. In degrees at most three the bound on $q^{n-1}A_{d,n}$ for $n\ge2$ is
\[
 d(n-1)-3\lfloor\log_p(dn)\rfloor\ge(d-3)(n-1),
\]
because $dn<p^n$ by induction. The same bound applies after multiplication by $n$. Therefore $(\theta f_d)/(q f_d)\equiv A_{d,1}\bmod p$ on the quotient, as a restricted series in $Y$. The coefficient of $X$ in $X+(\theta f_d)/f_d$ is one modulo $p$. Its quadratic and cubic coefficients divided by $q$ reduce to $b_{d,2}$ and $b_{d,3}$. They are units by assumption. It follows that
\[
 p^{-d}\mathcal I(\bar L_q,\overline{\mathcal P}_q)\equiv (b_{d,2}^2/b_{d,3})Y\pmod p
\]
coefficientwise on the quotient. The omitted part is $p$ times a restricted integral series. For distinct $Y,Z\in\Z_p$ its divided difference lies in $p\Z_p$ by \eqref{eq:fd-diff}, while the displayed linear term has unit slope. Thus distinct arguments give distinct invariants.
\end{proof}

\subsection{Irreducibility at two for nonintegral parameters}

\begin{prop}\label{prop:denom}
Let $x\in\Q\setminus\Z$. The representation
$V_x=H^3_{\et}(W_{x,\qb},\Q_2)$ is absolutely irreducible.
\end{prop}
\begin{proof}
Write $x=a/b$ in lowest terms with $b>1$. We retain $s_x=(5x)^{-1}$ and $q_x=s_x^5$, independent of the place of evaluation. These are nonzero and the fibre is smooth since a nonintegral rational cannot satisfy $x^5=1$.
Suppose $V_x$ is reducible over $\overline{\Q}_2$. Purity, smooth proper comparison and the cup pairing give the hypotheses of Lemma~\ref{lem:allsemi}. Over a finite Galois extension $E/\Q_2$ we therefore have
\begin{equation}\label{eq:denom-split}
 V_x\otimes_{\Q_2}E=V_{03}\oplus V_{12},
 \qquad \det V_{03}=\det V_{12}=E(-3).
\end{equation}
In particular no unipotent element of the image can have a single Jordan block of size four. On a stable plane every unipotent operator $h$ satisfies $(h-I)^2=0$ by Cayley--Hamilton. Likewise, a nilpotent endomorphism respecting both planes has square zero.

\emph{Step 1.} \emph{An even denominator.}
Suppose $2\mid b$. Then $v_2(s_x)=v_2(b)>0$ and
Lemma~\ref{lem:mum} gives a semistable realization with $N^3\ne0$.
Write $D=D_{\rm st,\Q_2}$. The summands of \eqref{eq:denom-split} satisfy
\[
 \dim_E D(V_{03})+\dim_E D(V_{12})=4,\qquad
 \dim_E D(V_{ij})\le\dim_E D_{\dR,\Q_2}(V_{ij})\le 2
\]
by additivity, scalar extension and the period dimension bound \cite{BC}.
Thus each is a two-dimensional $N$-stable space, forcing $N^2=0$.

\emph{Step 2.} \emph{A horizontal boundary over an odd prime.}
Suppose some odd $p\mid b$ satisfies $p\ne5$ or $v_5(b)\ge2$. Then
\[
 e=v_p(q_x)=5\bigl(v_p(b)-v_p(5)\bigr)>0.
\]
Consider the family in the factorial coordinate $q$ of Section~\ref{sec:rigid11}, now over
\[
 \mathcal B^{\rm fac}
 =\operatorname{Spec}\Z[1/2,q,q^{-1},(1-5^5q)^{-1}].
\]
The equation on the torus is $y_1+\cdots+y_4+q/(y_1y_2y_3y_4)=1$. The face calculation in Section~\ref{sec:toric} works over this base because all five coefficients are units. At an interior singularity the five summands must be equal to some $c$ with $5c=1$ and $c^5=q$. In characteristic five the first equality is impossible. Elsewhere these equalities give $5^5q=1$. This verifies smoothness of the proper toric model everywhere on $\mathcal B^{\rm fac}$, including the fibre over five. Indeed the change $y_i=s_x x_i$ multiplies the first four terms of the original equation by $s_x$, and $q_x/(y_1y_2y_3y_4)=s_x/(x_1x_2x_3x_4)$. The right side becomes $1$. This torus translation extends to the fixed toric compactification, identifying the fibre over $q_x$ with $W_x$.

By smooth proper base change \cite{MilEt}, degree-three cohomology with $\Z_2$ coefficients modulo torsion gives a lisse free lattice $\Lambda^{\rm fac}$ on this base. Choose a marking of one geometric stalk and let $T$ be a meridian about $q=0$ in characteristic zero acting on that stalk. Then
\begin{equation}\label{eq:denom-block}
                    (T-I)^4=0,\qquad (T-I)^3\ne0 .
\end{equation}
Indeed the Euler connection of Lemma~\ref{lem:rigid-frame} has the change of frame $M$ of \eqref{eq:rigidM}. The same series converges complex analytically near zero. To see this, for $n\ge1$ the consecutive quotient $A_n(X)/A_{n-1}(X)$ is
\[
 5^5\prod_{i=1}^4\frac{n-1+X+i/5}{n+X}
 \quad\text{in }\C[X]/(X^4).
\]
Its four coefficients are bounded uniformly in $n$ by expansion of $(n+X)^{-1}$. With the sum of absolute coefficients as a submultiplicative norm, the coefficients of $A_n$ thus grow at most exponentially. Multiplication by $(n+X)^j$ adds only polynomial growth, and $M(0)=I$. The horizontal equation in this frame is $\theta v=-Jv$ with $J$ multiplication by $X$ modulo $X^4$. Its loop matrix is $\exp(-2\pi i J)$. The difference from the identity is $J$ times an invertible polynomial in $J$, since the constant term of that polynomial is $-2\pi i$. This proves \eqref{eq:denom-block} in Betti cohomology. Betti--\'etale comparison \cite{MilEt} at finite levels identifies the loop on the integral lattice modulo torsion, hence also after tensoring with $\Q_2$. Inversion or dualization preserves the two displayed assertions.

\emph{Step 3.} \emph{Specialize the meridian, including at $p=3,5,7$.}
Let $A^{\rm sh}$ be the strict henselization of $\Z_{(p)}[q]_{(p,q)}$. It is a regular local ring with parameters $p,q$. The factor $1-5^5q$ is a unit there. For $j\ge1$ take the finite \'etale cover of $\operatorname{Spec}A^{\rm sh}[1/q]$ trivializing the marked lattice modulo $2^j$, given by its frame torsor. The meridian on this finite module has order dividing a power $m=2^k$, where $k$ here depends on $j$. In fact $T^4\equiv I\bmod2$ by \eqref{eq:denom-block}, and each successive kernel from level $2^{i+1}$ to level $2^i$ is a $2$-group. More explicitly, if a matrix is $I+2^i U$ with $i\ge1$, its square equals $I+2^{i+1}U+2^{2i}U^2$ and is the identity modulo $2^{i+1}$. Thus $m=2^{j+1}$ suffices. This controls the horizontal inertia order even when $p$ divides the order of the full linear group.

Adjoin an $m$th root of the horizontal parameter, putting
\[
                 A'=A^{\rm sh}[u]/(u^m-q).
\]
This is a strictly henselian regular local ring. It is finite and local with unchanged residue field, of dimension two, and the maximal ideal is generated by $p,u$. The extension is \'etale off $q=0$ and contains the $m$th roots of unity by Hensel's lemma. Normalize $\operatorname{Spec}A'$ in the pulled-back cover, component by component. The normalization is finite by excellence. It is \'etale off $u=0$, and unramified at the generic point of $u=0$ for the following reason. The horizontal trait has residue characteristic zero. Its geometric inertia is generated topologically by a meridian, and the strict henselization at $(p,q)$ is a limit of \'etale neighborhoods, preserving the horizontal uniformizer. Passing from $q$ to $u^m$ sends a generator to the $m$th power of a generator. The latter acts trivially modulo $2^j$ by the choice of $m$. The residue extensions there are separable in characteristic zero, hence the normalization is \'etale at this height-one point.

Thus every codimension-one point is unramified. Each component is finite dominant over the regular base and has the same local dimension at a closed point by going down over a normal domain. Purity of the branch locus \cite{Purity} gives \'etaleness everywhere. The resulting cover splits since $A'$ is strictly henselian. Consequently the original action on the punctured base factors through the cyclic Kummer cover $u^m=q$. At the generic point of $q=0$ this cover has full inertia $\mu_m$ because $q$ has valuation one. A generator therefore acts on the finite module as $T$ up to conjugacy and raising to a power prime to $m$.

Now specialize along $q=q_x$ on the strict henselian trait at $p$. Here $p$ denotes the fixed odd prime, and the trait is the spectrum of the strict henselization of $\Z_p$. Since $e>0$, the substitution $q\mapsto q_x$ is local and extends to the strict henselizations after choosing a map of residue closures. Its generic point factors through $q\ne0$. Write $q_x=p^e v$ with $v$ a unit. The unit has an $m$th root on this trait by Hensel's lemma, since $p$ is odd. The extension obtained by adjoining $p^{1/m}$ has inertia $\mu_m$ by Eisenstein's criterion. Hence on a root of $q_x$ the inertia image is the subgroup of $e$th powers in $\mu_m$. In a fixed marking of the specialized lattice its image modulo $2^j$ contains a conjugate of $T^e$. Indeed replacing a generator by a power coprime to $m$ leaves its subgroup of $e$th powers unchanged.

Let $I_p$ be inertia and $\rho_x$ the representation in the fixed marking. For each $j$ the set
\[
 \{(\gamma,C)\in I_p\times\mathrm{GL}_4(\Z_2):
               \rho_x(\gamma)\equiv C T^e C^{-1}\pmod {2^j}\}
\]
is nonempty since an invertible matrix modulo $2^j$ lifts to an invertible integral matrix. These are nested closed subsets of a compact space, hence have a common point. For that point $\rho_x(\gamma)=CT^eC^{-1}$. With $D=T-I$ we have $D^4=0$ and $T^e-I=eD+\binom e2D^2+\binom e3D^3$. Every term of the cube except $(eD)^3$ has degree at least four in $D$. Since the coefficients lie in characteristic zero, even when $2\mid e$ we obtain
\[
 (T^e-I)^4=0,\qquad (T^e-I)^3=e^3(T-I)^3\ne0.
\]
This contradicts \eqref{eq:denom-split}.

\emph{Step 4.} \emph{A denominator of exactly five.}
The sole remaining denominator is $b=5$. In fact, let $v_5(b)=1$ and
$t=\overline{5x}\in\F_5^\times$. Then $q_x\in\Z_5^\times$ and
$1-5^5q_x\equiv1\bmod5$, so the section factors through $\mathcal B^{\rm fac}$.
Step 2 gives good reduction. Returning by the unit scaling $s_x$ to the
torus equation of right side $t$ leaves all boundary counts unchanged.
The even cohomology is Tate by Lemma~\ref{lem:bd} and smooth proper
base change. The proof of \eqref{eq:count} therefore applies at five.

For $Q=5,25$ let $n_Q(t)$ be the number of torus points with right side $t$ in $\F_Q$. Define
\[
 \mathfrak t_Q=Q^3-4Q^2+6Q-4-n_Q(t),\qquad
 \mathfrak b_5=(\mathfrak t_5^2-\mathfrak t_{25})/2,\qquad
 \mathfrak d_5=\mathfrak t_5^2-4(\mathfrak b_5-2\cdot5^3).
\]
We also write $\mathfrak t_Q(t)$ for $\mathfrak t_Q$ to display the parameter. Here $\mathfrak t_5,\mathfrak t_{25}$ are the traces of geometric Frobenius and its square. The second elementary symmetric function of the four eigenvalues is $\mathfrak b_5$ by Newton's identity.

The Fourier calculation uses the connection of the toric family with Kloosterman sums due to Katz \cite[\S5.5]{KatzSomM} and developed by Rojas-Le\'on and Wan \cite[\S2]{RLWM}. Fix a primitive fifth root of unity $\zeta$ and put
\[
 \Psi(y)=\zeta^{\operatorname{Tr}_{\F_Q/\F_5}(y)},\qquad
 K_j(d)=\sum_{\substack{y_i\in\F_Q^\times\\y_1\cdots y_j=d}}
             \Psi(y_1+\cdots+y_j)\qquad (d\ne0).
\]
For $a\ne0$, Frobenius invariance gives $K_5(a^5)=K_5(a)$. Introducing the fifth coordinate with product one and imposing the sum by orthogonality gives
\[
 \begin{aligned}
 Q n_Q(t)
   &=(Q-1)^4+\sum_{a\ne0}\Psi(-at)K_5(a^5)\\
   &=(Q-1)^4+
    \sum_{y_1,\ldots,y_4\ne0}\Psi(y_1+\cdots+y_4)
       \sum_{y_5\ne0}\Psi\bigl((1-t y_1\cdots y_4)y_5\bigr)\\
   &=(Q-1)^4-1+QK_4(t^{-1}).
 \end{aligned}
\]
The inner sum is $Q\mathbf 1_{y_1\cdots y_4=t^{-1}}-1$ and $\sum_{y\ne0}\Psi(y)=-1$. Thus $\mathfrak t_Q=-K_4(t^{-1})$.

Take $g=2$ in $\F_5$ and $g=1+2h$ in $\F_{25}=\F_5[h]/(h^2-2)$. The latter has order $24$ since $g^{12}=-1$ and $g^8=2+2h$. In $\Z[S,U]/(S^{Q-1}-1,U^5-1)$ put
\[
 F_Q=\sum_{i=0}^{Q-2} S^i U^{\tau_i},\qquad
 \tau_i=\operatorname{Tr}_{\F_Q/\F_5}(g^i),\qquad
 B_Q(a)=[S^aU^0]F_Q^4 .
\]
Coefficient extraction uses the reduced exponents in both variables. The coefficients of $S^aU^j$ for $1\le j\le4$ in $F_Q^4$ are equal, since multiplying all four field elements by $c\in\F_5^\times$ preserves the product and multiplies the trace by $c$. Their sum with $B_Q(a)$ is $(Q-1)^3$. Evaluating $U=\zeta$ gives
\[
 K_4(g^a)=\frac{5B_Q(a)-(Q-1)^3}{4}.
\]
The trace vectors and the required coefficients are
\[
 \begin{aligned}
 (\tau_i)_{Q=5}&=(1,2,4,3),\\
 (\tau_i)_{Q=25}&=(2,2,3,0,1,2,1,1,4,0,3,1,\\
                &\hspace{1.65em}3,3,2,0,4,3,4,4,1,0,2,4),\\
 (B_5(a))_{a=0,3,1,2}&=(12,0,16,24),\\
 (B_{25}(a))_{a=0,6,18,12}&=(2692,2848,2960,2976).
 \end{aligned}
\]
Indeed $\operatorname{Tr}(u+vh)=2u$ in the quadratic field. The last two lines follow by squaring twice, with indices in $\Z/(Q-1)$ and $\Z/5$ respectively,
\[
 b_{i,j}=\sum_{r=0}^{Q-2}\mathbf 1_{\tau_r+\tau_{i-r}=j},\qquad
 B_Q(a)=\sum_{i=0}^{Q-2}\sum_{j=0}^4 b_{i,j}b_{a-i,-j}.
\]
In each line the exponents satisfy $g^a=t^{-1}$ for $t=1,2,3,4$ in that order. For instance $\mathfrak t_{25}(1)=(24^3-5\cdot2692)/4=91$. With $k=v_2(\mathfrak d_5)$ this yields
\[
\begin{array}{c|rr|rr|rr|rr}
 t& n_5& n_{25}& \mathfrak t_5&\mathfrak t_{25}&\mathfrak b_5&\mathfrak d_5& k& 2^{-k}\mathfrak d_5\bmod8\\ \hline
 1&50&13180&1&91&-45&1181&0&5\\
 2&35&13375&16&-104&180&536&3&3\\
 3&55&13515&-4&-244&130&496&4&7\\
 4&65&13535&-14&-264&230&276&2&5
\end{array}
\]
A nonzero square in $\Q_2$ has even valuation and odd part congruent to one modulo eight. Thus none of these $\mathfrak d_5$ is a square in $\Q_2$.

To turn this test into an obstruction over the algebraic closure, we show that the two planes in \eqref{eq:denom-split} descend to $\Q_2$. Indeed they are inequivalent absolutely simple summands of multiplicity one, so each is the unique stable plane with its Hodge--Tate weights. Coefficient conjugation by $\Gal(E/\Q_2)$ preserves the weights, since it preserves the dimensions of the graded de Rham filtration. It therefore preserves both planes. The projector onto either along the other is fixed entry by entry, proving descent. If $c_0,c_1\in\Q_2$ are the two Frobenius traces on the descended planes, their determinants are $5^3$ by \eqref{eq:denom-split}. Multiplying the characteristic polynomials gives
\[
 \mathfrak t_5=c_0+c_1,\qquad \mathfrak b_5=c_0c_1+2\cdot5^3,\qquad
 \mathfrak d_5=(c_0-c_1)^2.
\]
This contradicts every row of the table and proves the proposition.
\end{proof}

\subsection{From local indecomposability to connected irreducibility}

For a parameter $x$ and prime $\ell$, put $H_{x,\ell}=G_{\{x\},\ell}^{\circ}$, the identity component. We use absolute irreducibility throughout this subsection, extending scalars to an algebraic closure when forming irreducible constituents.

\begin{lemma}[A connected comparison criterion]\label{lem:central-full}
For every $x\in\Q\setminus\{0,1\}$ the group $H_{x,11}$ acts absolutely irreducibly. At any prime $\ell$ for which $V_{x,\ell}$ is absolutely irreducible, the same holds for $H_{x,\ell}$.
\end{lemma}
\begin{proof}
\emph{Step 1.} \emph{Complete reducibility on open subgroups.}
Put $G=G_{\{x\},\ell}$, $H=G^\circ$ and $U=R_u(H)$, its unipotent radical.
Work over $\overline\Q_\ell$. By Lemma~\ref{lem:allsemi} and Zariski density
the representation of $G$ is semisimple. For each simple summand $W$,
triangularization gives $W^U\ne0$, and $U\triangleleft G$ makes $W^U$
a $G$-submodule. Thus $W^U=W$. Faithfulness gives $U=1$, so $H$ is
reductive and acts completely reducibly \cite{MilAGAr}.
For $\Delta_\ell=\rho_{x,\ell}^{-1}(H)$ and any open
$\Delta'\subseteq\Delta_\ell$,
\[
 [\Ga_\Q:\Delta_\ell]<\infty,\qquad
 H=\bigcup_{\gamma\in\Delta_\ell/\Delta'}
 \rho_{x,\ell}(\gamma)\,\overline{\rho_{x,\ell}(\Delta')}^{\,\rm Zar}
 =\overline{\rho_{x,\ell}(\Delta')}^{\,\rm Zar}.
\]
Indeed the finitely many components are open and closed, and the connected
group $H$ is irreducible.

\emph{Step 2.} \emph{The prime eleven.}
A proper $H_{x,11}$-summand would give a nontrivial idempotent commuting
with $\Delta_{11}$, defined over a finite coefficient extension. Let
$K$ be the field fixed by $\Delta_{11}$ and choose a place above eleven.
The idempotent commutes with the corresponding local action. If $x$ is
integral at eleven, then $\overline{x}^5\in\{0,-1,1\}$ and every local
endomorphism is scalar after coefficient extension by
Lemmas~\ref{lem:fermat-end}, \ref{lem:good-end} and~\ref{lem:cone-end},
respectively. Otherwise Lemma~\ref{lem:mum} gives $\dim\ker N=1$. On
each coefficient factor the semistable period functor preserves the
dimensions of both summands by the argument of Step 1 of
Proposition~\ref{prop:denom}. A decomposition $D=D_1\oplus D_2$ with
both summands nonzero would imply
\[
 1=\dim\ker N=\dim\ker(N|_{D_1})+\dim\ker(N|_{D_2})\ge2.
\]
Thus $H_{x,11}$ acts absolutely irreducibly.

\emph{Step 3.} \emph{A permutation obstruction.}
Suppose $V_{x,\ell}$ is absolutely irreducible. The isotypic components for $H_{x,\ell}$ are permuted transitively, since the connected group is normal and the sum over each orbit is stable under the full image. Let $\Pi$ be the finite permutation image on the set $\Omega$ of isotypic
components. If $|\Omega|>1$, then
\[
 \frac{1}{|\Pi|}\sum_{\sigma\in\Pi}|\Omega^\sigma|
   =\frac{1}{|\Pi|}\sum_{\omega\in\Omega}|\Pi_\omega|=1
   <|\Omega^{1}|.
\]
Some $\sigma$ fixes no point. The inverse image $\mathcal U$ of all such
elements in $\Ga_\Q$ is nonempty, open and conjugation invariant. On
$\mathcal U$ every diagonal block vanishes, hence $\tr\rho_{x,\ell}=0$.

At good primes away from $11,\ell$ this trace is a common rational number by \eqref{eq:count}. The trace at eleven therefore vanishes on $\mathcal U$ by Chebotarev \cite[Chapter~VII]{NeuAr} and continuity. More explicitly, for every element of $\mathcal U$ and every sufficiently small open normal subgroup one can choose a conjugate of a good Frobenius in the corresponding coset. Take a coset $\gamma\Gamma'$ contained in $\mathcal U$, shrinking $\Gamma'$ into the component subgroup at eleven. By Step 2 and density, $\Gamma'$ acts absolutely irreducibly there. Here the span of the matrices is a unital associative algebra, since products remain in the group. Its radical kills the simple module and vanishes by faithfulness. By the structure theorem for finite-dimensional semisimple algebras over an algebraically closed field, a faithful simple module leaves just one matrix factor in its defining representation. This proves the needed form of Burnside's matrix theorem, namely
\[
 \operatorname{span}_{\overline\Q_{11}}\{\rho_{x,11}(\delta):\delta\in\Gamma'\}
 =\End(V_{x,11}\otimes\overline\Q_{11}).
\]
The trace pairing with $\rho_{x,11}(\gamma)$ vanishes on this entire space. Pairing against matrix units forces every entry to vanish, contradicting invertibility.

\emph{Step 4.} \emph{Multiplicity.}
Write $V_{x,\ell}|_{\Delta_\ell}\simeq W^{\oplus m}$ over a finite
coefficient field defining the copies and their isomorphisms. At a place
above $\ell$, filtered base change and additivity give, in every coefficient
embedding,
\[
 1=\dim\operatorname{gr}^i D_{\dR}(V_{x,\ell})
   =m\dim\operatorname{gr}^i D_{\dR}(W)
       \qquad(0\le i\le3).
\]
Thus $m=1$.
\end{proof}

\begin{prop}[All rational fibres at two]\label{cor:rational}
For every finite nonempty $S\subset\Q\setminus\{0,1\}$ one has $G_S=M_S$, also after every finite extension of $\Q$.
\end{prop}
\begin{proof}
\emph{Step 1.} \emph{Finding a transvection.}
For nonintegral $x=a/b$ in lowest terms with $b>1$ put $B_0=\max(|a|,b)$. The homogeneous cyclotomic value
\[
 C(a,b)=a^4+a^3b+a^2b^2+ab^3+b^4
\]
is at least $B_0^4/2$. For $a>0$ this follows from the two end terms. For $a<0$ write it as $(|a|^5+b^5)/(|a|+b)$. A prime dividing it divides neither $a$ nor $b$. The prime five divides it only if $a\equiv b\bmod5$, since $C(a,b)\equiv(a-b)^4\bmod5$. In this case put $u=a-b\in5\Z$ and expand
\[
 C(a,b)=5b^4+10b^3u+10b^2u^2+5bu^3+u^4\equiv5b^4\pmod{25}.
\]
As $5\nmid b$ in this case, the valuation is exactly one. Since $B_0^4/2\ge8$, a prime $v\ne5$ divides $C(a,b)$. The ratio $a/b$ has order exactly five modulo $v$, because its fifth power equals one and $C(b,b)=5b^4$ is nonzero modulo $v$. Thus $v\equiv1\bmod5$ and $v>7$.

Lemma~\ref{lem:order} gives unbounded orders of projective inertia. Choose an inertia element with nontrivial projective action on $V_x$ and write its matrix as $I+N$. The unbounded orders suffice here because a scalar action on the rational space of a lattice would reduce to a scalar at every level. At each finite level the chosen element is conjugate to a power of a transvection by the linear specialization in that lemma. Consequently $N^2$ and all two-rowed minors of $N$ vanish modulo every $2^j$. They vanish over $\Z_2$, and $N\ne0$, so $\operatorname{rank}N=1$. The integer powers $I+nN$ are Zariski dense in the line $I+tN$. This line is connected and contains the identity, so it lies in $H_{x,2}$.

\emph{Step 2.} \emph{The individual group.}
For $x\notin\Z$, Proposition~\ref{prop:denom} and
Lemma~\ref{lem:central-full} give absolute irreducibility of $H_{x,2}$.
Suppose the symmetric cube alternative of Lemma~\ref{lem:types} holds.
The unipotent line of Step 1 maps trivially to the torus quotient
$H_{x,2}/H_{x,2}^{\rm der}$. Its tangent vector $N$ is a nonzero nilpotent
in the image of $\mathfrak{sl}_2$. Indeed the semisimple part maps to zero,
and the Lie algebra representation is faithful. Over the algebraic closure
a nonzero nilpotent of $\mathfrak{sl}_2$ is conjugate to $E$ with
$Ee_2=e_1$, $Ee_1=0$. On the symmetric cube,
\[
 e_2^3\overset{E}{\longmapsto}3e_1e_2^2\overset{E}{\longmapsto}6e_1^2e_2
 \overset{E}{\longmapsto}6e_1^3\overset{E}{\longmapsto}0 .
\]
This contradicts $N^2=0$. Hence $H_{x,2}^{\rm der}=\Sp_4$, and the
infinite multiplier gives $H_{x,2}=\GSp_4$. For integral parameters
apply Theorem~\ref{th:main}.

\emph{Step 3.} \emph{All pairs.}
By Step 2 the individual groups at two are full for all parameters under consideration. For distinct parameters a proper pair gives a sign twist by Lemma~\ref{lem:pair}. If both parameters are integral at eleven, Propositions~\ref{prop:different11}, \ref{prop:cm11}, \ref{prop:good11} and~\ref{prop:allcone} exclude it. Otherwise transfer the sign to eleven by Proposition~\ref{pr:transfer} and kill it over the local field $K=K_0(\sqrt{11})$ defined after that proposition. For a parameter with negative valuation the monodromy has rank three by Lemma~\ref{lem:mum}. An integral parameter gives rank zero in the good cases and rank one in the remaining case by Lemma~\ref{lem:hk11}. Thus both parameters must have negative valuation. Proposition~\ref{prop:mum-pair} forces equality, a contradiction. The joint assertion and its persistence under finite extension follow from Proposition~\ref{prop:joint}.
\end{proof}

\subsection{All primes and sharp integral depths for the quintic flags}\label{sub:deep}

We extend the explicit flag calculation of Theorem~\ref{th:factorial}. In this subsection $\mathcal R_{d,p}$, $N_q$, $L_q$ and $\mathcal P_q$ are defined by the same formulas for every prime $p$ and $0\ne q\in p\Z_p$. The coefficient estimate there still gives convergence because the negative contribution grows only logarithmically with the series index. The term flag below requires linear independence of the displayed generators, which we verify on each domain of recovery and at the counterexamples. The statements concern these linear data. A geometric interpretation at a new prime requires its own comparison theorem.

\begin{theorem}[Recovery at every prime]\label{th:deepflag}
Let $d\ge5$, let $p$ be any prime, and write
\[
 \begin{gathered}
 b_2=b_{d,2},\qquad b_3=b_{d,3},\qquad
 M=\max\{v_p(b_2),v_p(b_3)\},\\
 h_0=\max\{3,\,1+M-v_p(d!)+3\lfloor\log_p(2d)\rfloor\}.
 \end{gathered}
\]
On $p^{h_0}\Z_p\setminus\{0\}$ the isomorphism class of $(N_q,L_q,\mathcal P_q)$ determines $q$, allowing arbitrary $\eta,\kappa$ as in Theorem~\ref{th:factorial}. For $d=5$ the least positive integer depth giving this conclusion is
\[
 h_p=\begin{cases}
       2 & p=2,3,23,\\
       1 & \text{all other primes}.
     \end{cases}
\]
In particular for $d=5$ the domain $p^5\Z_p\setminus\{0\}$ works simultaneously at all primes. The positive assertions hold also with $\Z_p$ replaced by the valuation ring of any complete valued extension of $\Q_p$.
\end{theorem}

\begin{proof}
\emph{Step 1.} \emph{A criterion permitting a zero cubic coefficient.}
Pass to the quotient by $\operatorname{im} N_q^4$ as in Theorem~\ref{th:factorial}, and work modulo $X^4$. Set $A_n=A_{d,n}$, $f=f_d$, $H=(\theta f)/q$, and write
\[
 R=X+qH/f=\sum_{j=0}^3 c_jX^j,\qquad C_j=[X^j](H/f).
\]
Thus $c_1=1+q C_1$ and $c_j=qC_j$ for $j=2,3$. When $c_1c_2\ne0$ we can use the invariant
\[
 \mathcal K=\frac{c_1c_3}{c_2^2}
 =\frac{b_3}{b_2^2 q}\,W,\qquad
           W=c_1\,\frac{C_3/b_3}{(C_2/b_2)^2}.
\]
It is unchanged by the operations in Section~\ref{sec:mum-flag}, even when $c_3=0$. For $q=p^h Y$ suppose $c_1$ and $C_2/b_2$ are units in $\Z_p\langle Y\rangle$ and
\[
                    W=1+aY+pD(Y),\qquad
              a\in\Z_p,\quad D\in\Z_p\langle Y\rangle .
\]
Equality of invariants at nonzero $Y,Z$ implies
\[
             0=ZW(Y)-YW(Z)=(Z-Y)+p\big(ZD(Y)-YD(Z)\big).
\]
For distinct integral arguments use
\[
 \frac{ZD(Y)-YD(Z)}{Z-Y}=D(Y)-Y\,\frac{D(Z)-D(Y)}{Z-Y}.
\]
The last quotient is integral by the divided difference of each power and convergence in the valuation ring. Division of the previous equality by $Z-Y$ would give $0\equiv1\bmod p$. This proves injectivity, also over the stated extensions. The constant term in $X$ of $f$ is a unit since $A_n(0)$ is integral and $q$ has positive valuation. Thus the original first vector is a unit and $c_1\ne0$ ensures independence of the two generators.

\emph{Step 2.} \emph{A uniform sufficient depth.}
For $n\ge1$ the integer $A_n(0)=(dn)!/(n!)^d$ is divisible by $d!$, since it counts ordered partitions of $dn$ elements into $d$ blocks of size $n$ and permuting these nonempty disjoint blocks acts freely. Extract this multinomial before applying the denominator estimate through degree three. Each coefficient of $A_n$ has valuation at least
\[
                  v_p(d!)-3\lfloor\log_p(dn)\rfloor .
\]
For $n\ge2$ use $\lfloor\log_p(dn)\rfloor\le\lfloor\log_p(2d)\rfloor+n-2$, since $(n+1)/n\le p$. Putting $B=\lfloor\log_p(2d)\rfloor$, the coefficient valuations of $q^{n-1}A_n$ are at least
\[
 h_0+v_p(d!)-3B+(n-2)(h_0-3)\ \ge\ M+1 .
\] The original logarithmic bound shows that the valuations tend to $+\infty$. For $qA_1$ the lower bound $h_0+v_p(d!)-3\lfloor\log_p d\rfloor$ is again at least $M+1$. In the truncated algebra over $\Z_p\langle Y\rangle$ we have
$f\equiv1$ and $H\equiv A_1\bmod p^{M+1}$. As $A_1$ has integral coefficients this yields $C_j\equiv b_j\bmod p^{M+1}$ for $j=2,3$ and $c_1\equiv1\bmod p$. Step 1 applies with $a=0$.

\emph{Step 3.} \emph{The quintic for $p\ge5$.}
Here $b_2=575$, $b_3=-1150$. Put $q=pY$. Use $A_0=1$ and the recurrence
\begin{equation}\label{eq:deep-rec}
 A_n=A_{n-1}\frac{5\prod_{j=1}^4(5n-5+j+5X)}{(n+X)^4},
 \qquad
 (n+X)^{-4}=\sum_{k=0}^3(-1)^k\binom{k+3}{3}\frac{X^k}{n^{4+k}}
 \pmod{X^4}.
\end{equation}
This follows by cancelling $5(n+X)$ against one denominator factor in $A_n/A_{n-1}$ and expanding the four remaining inverse factors. The real lower bounds used below are increasing where $n>3/\log p$, by differentiation.

For $p\ge7$ and $2\le n\le4$ the coefficients are integral by this recurrence. For $n\ge5$ the bound
$n-1-3\lfloor\log_7(5n)\rfloor\ge1$ holds, directly for $n=5,6$ and by the increasing real lower bound $n-1-3\log_7(5n)>0$ thereafter. Thus $H/f\equiv A_1\bmod p$, sufficient except at $23$.

For $p=5$, the minima of the four coefficient valuations of $A_n$ obtained from \eqref{eq:deep-rec} are
\[
 \begin{array}{c|rrrrrrrrr}
 n&1&2&3&4&5&6&7&8&9\\\hline
 \min_j v_5([X^j]A_n)&1&2&3&4&-1&0&1&2&3
 \end{array}
\]
and $n-1-3\lfloor\log_5(5n)\rfloor\ge3$ for $n\ge10$ (check $10,11$ and use the increasing real bound thereafter). For $n\ge2$ add $n-1+v_5(n)$ to the listed minima for $H$ and $n$ for $f$. The former sums are at least three and the latter at least four. The $n=1$ term of $f-1$ has valuation two. Consequently $H-A_1$ is divisible by $5^3$ and $f-1$ by $5^2$. Since $5\mid A_1$ coefficientwise, $H/f\equiv A_1\bmod 5^3$. This suffices because $M=2$.

For $p=23$ we need the next term. For $n=3,4$ integrality suffices. At $n=5$, $v_{23}(A_5(0))=1$ improves the bound on $q^4A_5$ to two. For $n\ge6$ we have $n-1-3\lfloor\log_{23}(5n)\rfloor\ge2$, directly for $6,7$ and by the real lower bound thereafter. Hence
\[
 H/f\equiv A_1+23Y(2A_2-A_1^2)\pmod {23^2},\qquad
 \begin{aligned}
 C_2/23&\equiv 2+7Y\pmod{23},\\
 C_3/23&\equiv -4+16Y\pmod{23}.
 \end{aligned}
\]
Indeed the two coefficients in $2A_2-A_1^2$ are $2746375/2$ and $-4517375/2$. The constant terms satisfy $575/23=25$ and $-1150/23=-50$. Replacing $Y$ by $23Y$ makes $C_2/b_2$ and $C_3/b_3$ congruent to one modulo $23$, and $c_1$ is already one modulo $23$. This proves recovery at depth two.

\emph{Step 4.} \emph{The quintic at three and two.}
For $p=3$, $q=3Y$, the minima of the coefficient valuations of $A_n$ for $1\le n\le10$ by \eqref{eq:deep-rec} are
\[
                    0,\ 0,\ -3,\ -2,\ 0,\ -3,\ -2,\ 1,\ -6,\ -5 .
\]
The bound $n-1-3\lfloor\log_3(5n)\rfloor\ge1$ holds for $n\ge11$ by checking $11,12$ and using the real bound thereafter. The cubic coefficient of $A_3$ is $-46661619875/54$ and its lower coefficients have valuations $1,-1,-2$ in increasing degree. Multiplying that cubic coefficient by $3^3$ gives $2\bmod 3$ for both $f$ and $H$, because $n=3$ contributes the same factor $3^3$ to each. All other terms for $n\ge2$ vanish modulo three by adding $n$ or $n-1+v_3(n)$ to the listed minima. Consequently modulo three,
\[
 f\equiv 1+2Y^3 X^3,\qquad H\equiv A_1+2Y^2X^3,\qquad
 C_2\equiv 2,\quad C_3\equiv 2+2Y^2 .
\]
Here the constant term of $A_1$ is divisible by three. Substituting $3Y$ for $Y$ gives Step 1 at depth two.

For $p=2$, $q=2Y$, write $f_j=[X^j]f$, $H_j=[X^j]H$. Now $f_3$ may have a denominator. The following table records the coefficients of $Y^n$ in $(f_0-1,f_1,f_2,2f_3)$ and of $Y^{n-1}$ in $(H_0,H_1,H_2,H_3)$. All entries are residues modulo $16$ except $H_0$, taken modulo $32$.
\[
 \begin{array}{c|rrrr|rrrr}
 n& f_0-1&f_1&f_2&2f_3&H_0&H_1&H_2&H_3\\\hline
 1&0&4&14&8&24&2&15&2\\
 2&0&4&15&2&0&4&15&9\\
 3&0&0&0&8&0&0&0&10\\
 4&0&8&15&9&0&0&14&9\\
 5&0&0&0&8&0&0&0&14\\
 6&0&0&0&8&0&0&0&4\\
 8&0&0&12&2&0&0&0&4
 \end{array}
\]
The rows follow by multiplying the four coefficients in \eqref{eq:deep-rec} by $2^n$ and $n2^{n-1}$ respectively, doubling the fourth only in the first list. All rows with $n\le25$ outside the indicated set vanish by this recurrence. For $n\ge26$ the increasing real bound $n-1-3\log_2(5n)>3$ suffices, with $H_0$ covered by multinomial integrality. As $f_0\equiv1\bmod16$ and $H_0\equiv24\bmod32$, one has $C_0=H_0/f_0\equiv24\bmod32$. Thus $f_3 C_0=(2f_3)(C_0/2)$ is integral and known modulo $16$. Likewise $C_1\equiv 2+4Y\bmod16$ since $f_1 C_0\equiv0\bmod16$. Successive division
$C_j=(H_j-\sum_{i=1}^j f_i C_{j-i})/f_0$ yields integral restricted series with
\begin{align*}
 C_2&\equiv15+7Y+14Y^3+8Y^4\pmod {16},\\
 C_3&\equiv2+Y+4Y^2+Y^3+4Y^4+8Y^5+4Y^7\pmod {16}.
\end{align*}
Substituting $2Y$ for $Y$ makes $C_2/b_2\equiv1$ and $C_3/b_3\equiv1+Y$ modulo two. Since $c_1\equiv1$, this is Step 1 with $a=1$.

\emph{Step 5.} \emph{Failure at depth one in the three exceptional cases.}
In dimension four equality of $\mathcal K$ is sufficient for an isomorphism with suitable choices of $\kappa$, when $c_1c_2\ne0$ at both points. Indeed, denote the second set of coefficients by $c'_j$ and put
$\lambda=c'_2 c_1/(c'_1 c_2)$. Then $R(\lambda X)$ is a constant plus $(\lambda c_1/c'_1)R'(X)$, where $R'$ denotes the second polynomial. Indeed the coefficient of $X^2$ matches by the choice of $\lambda$, and equality of $\mathcal K$ reads $c_1 c_3(c'_2)^2=c'_1c'_3 c_2^2$, or $\lambda^3c_3=(\lambda c_1/c'_1)c'_3$. For line generators $l,l'$ the map $u(X)\mapsto l'(X)(u/l)(\lambda X)$ carries the flags to one another and intertwines $\kappa J_5$ with $\lambda\kappa J_5$.

For $q=23Y$, on the unit residue discs used below the reciprocal invariant satisfies
\[
 \frac{1}{23^2\mathcal K}\equiv
   \frac{Y(2+7Y)^2}{-4+16Y}\pmod{23}.
\]
At $Y=11,20,21$ the three residues of this function are all $8$ and its derivative residues are $12,16,3$, respectively. The denominators and the displayed linear factors are units at all three points. The congruence can be differentiated on these discs, since it comes from restricted integral numerators and denominators with unit denominator there. Equivalently one may clear the denominator before applying Hensel's lemma to the equation with target $8$. This gives three distinct lifts with the same value $8$ of the scaled reciprocal invariant.

For $q=3Y$ on $Y\equiv1\bmod3$ one has
$3\mathcal K\equiv2(Y+1/Y)\bmod3$. The reduced first and second derivatives are $2(1-Y^{-2})$ and $4Y^{-3}$. At $1$ the first vanishes and the second is a unit, so Hensel's lemma applied to the derivative gives a critical point with nonzero second derivative. For $q=2Y$, the series $C_2$ has a simple zero modulo two lifting to $Y_0\equiv5\bmod16$, since $C_2(5)\equiv0\bmod16$ and its derivative is odd. Here $C_3(Y_0)\equiv8\bmod16$ and $c_1$ is a unit. Hence $1/\mathcal K=q C_2^2/(c_1 C_3)$ has a zero of order exactly two there.

In both cases the indicated analytic function has the local form $b+a t^2(1+O(t))$ with $a\ne0$ in a coordinate centred at the critical point. On a sufficiently small disc the binomial series gives an analytic square root of the final factor, also at two after shrinking the disc. Indeed for $m\ge1$, $v_p\binom{1/2}{m}\ge-m v_p(2)-v_p(m!)$, so it suffices to make the argument of the binomial series have valuation greater than $v_p(2)+1/(p-1)$. Multiplying $t$ by this root gives a map with derivative one. After scaling to a small closed unit disc it has the form $z\mapsto z+pD(z)$ with integral restricted $D$. Its inverse at $w$ is obtained by iterating the strict contraction $z\mapsto w-pD(z)$. Opposite nonzero values of the new coordinate thus give distinct points with equal invariant. They can be taken with $c_1c_2c_3\ne0$. This proves sharpness for the stated abstract flags. The construction allows the scalar of the nilpotent to vary and gives no collision of geometric fibres with prescribed monodromy.
\end{proof}

\section{Changing the coefficient prime}\label{sec:ell}
In a putative splitting both summands have dimension two and distinct Hodge--Tate
weights. Modularity transfers such a splitting to the prime two.

\begin{lemma}[Excluding a decomposition at an odd prime]\label{lem:odd-irred}
If $x\in\Q\setminus\{0,1\}$ and $\ell$ is odd, then $V_{x,\ell}$ is absolutely irreducible.
\end{lemma}
\begin{proof}
Suppose otherwise. Lemma~\ref{lem:allsemi} gives
$V_{x,\ell}\simeq U_{03}\oplus U_{12}$ after finite coefficient extension.
For $U=U_{ij}$ either absolutely irreducible plane, write $c$ for complex
conjugation. The subobject property of de Rham representations and the pairing give
\[
 \dim D_{\dR}(U)=2,\qquad \htw(U)=\{i,j\},\qquad
 \det U(c)=\chi_\ell^{-3}(c)=-1.
\]
Both representations of $\Ga_\Q$ are continuous and unramified outside
the finite ramification set of $V_{x,\ell}$. Thus Pan
\cite[Theorem~1.0.4]{PanM} for $\ell\ge5$ and Zhang
\cite[Theorem~1.0.2]{Zhang} for $\ell=3$ give $U\simeq R\otimes\chi$
for the representation $R$ of a cuspidal eigenform, up to duality, and
a character $\chi$. Pass to the normalized newform with the same good
eigenvalues. If its weight is one, $R$ has finite image
\cite[Th\'eor\`eme~4.1]{DelSerreOne}. Then the two weights of $U$
coincide after restriction to an open subgroup, contrary to $i\ne j$.

For weight $w\ge2$ use \cite{DelForm} and \cite[Theorem~1.2.4(i)]{SchollMod}. In the cohomological convention geometric Frobenius at $v$ away from the level and coefficient prime has polynomial
\[
 T^2-a_v T+\varepsilon(v)v^{w-1}
\]
where $a_v$ is the Hecke eigenvalue and $\varepsilon$ the nebentypus. If a dual is needed, replace a polynomial $T^2-aT+b$ by $T^2-(a/b)T+1/b$ throughout. The motivic construction realizes $R$ in smooth projective cohomology up to direct summands and duality. Smooth proper de Rham comparison gives the de Rham property even at primes dividing the level. No assertion of crystallinity at such primes is used.

For an intertwiner $\alpha:R\otimes\chi\to U$ and a basis vector $e$
of the character line put $A(r)=\alpha(r\otimes e)$. Then
\[
 U(\gamma)A R(\gamma)^{-1}=\chi(\gamma)A
       \qquad(\gamma\in\Ga_\Q),
\]
so $\chi$ occurs in $\operatorname{Hom}(R,U)$. Hence $\chi$ is de Rham and unramified outside finitely many places. Step 1 of Lemma~\ref{lem:allsemi} applied to this character gives $\chi=\chi_0\,\xi_\ell^j$, with $\chi_0$ finite, $j\in\Z$ and $\xi_\ell$ the character of $\Q_\ell(-1)$. For any good geometric Frobenius let
$u_v=\chi_0(\operatorname{Frob}_v)v^j$. The characteristic polynomials
then satisfy
\[
 P_{R,v}(T)=T^2-aT+b\quad\Longrightarrow\quad
 P_{U,v}(T)=u_v^2 P_{R,v}(T/u_v)=T^2-u_vaT+u_v^2b.
\]

Choose a common number field $E$ for the two systems of Hecke eigenvalues and the finite characters, using the embedding at $\ell$ realizing the summands. For every prime $v$ outside the bad sets, $\{2,\ell\}$ and the levels, the two monic quadratic polynomials $P_{1,v},P_{2,v}\in E[T]$ satisfy
\[
 P_{1,v}P_{2,v}=\det(TI-\rho_{x,\ell}(\operatorname{Frob}_v))\in\Q[T].
\]
Indeed this holds after the fixed embedding at $\ell$, which is injective. Rationality and independence of $\ell$ follow from \eqref{eq:count} over the extensions of the residue field and Newton's identities. Choose one embedding of $E$ into $\overline\Q_2$. Transfer the values of each finite character by this same embedding and use $\xi_2^j$ for its Tate factor. The two resulting two-dimensional representations at two now have direct sum with the same good Frobenius polynomials as $V_x$. Chebotarev and the characteristic-zero trace argument in Step~1 of Proposition~\ref{pr:transfer} identify the semisimplifications. Here only that trace argument is used, without assuming the existence of a twist. A sum of two nonzero planes cannot have irreducible semisimplification, contrary to Proposition~\ref{cor:rational}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:all-ell}]
The case $\ell=2$ is Proposition~\ref{cor:rational}. Take an odd $\ell$.

\emph{Step 1.} \emph{The connected group on one factor.}
Lemmas~\ref{lem:odd-irred} and~\ref{lem:central-full} give absolute irreducibility of $H_{x,\ell}$. For four eigenvalues counted with multiplicity define
\[
 \mathcal P_{\rm gp}(\alpha_1,\ldots,\alpha_4)=
 \prod_{\substack{i,j,k\in\{1,2,3,4\}\\ i,j,k\ {\rm pairwise\ distinct}}}
       (\alpha_i^2-\alpha_j\alpha_k).
\]
It is symmetric with integer coefficients, hence an integral polynomial in the characteristic coefficients. In the second case of Lemma~\ref{lem:types} it vanishes identically on $H_{x,\ell}$. Indeed the semisimple part belongs to that group, has the same eigenvalues, and three consecutive entries $a,ar,ar^2$ of a geometric progression give the zero factor $(ar)^2-a(ar^2)$, even in case of repeated eigenvalues.

Let $L/\Q$ be the finite Galois extension cutting out the component subgroup at $\ell$. At every common good prime outside $\{2,\ell\}$ splitting completely in $L$, vanishing transfers to two by rationality. Conjugates of these Frobenius elements are dense in $\Ga_L$. To see this, for an open normal subgroup of $\Ga_\Q$ inside $\Ga_L$, apply Chebotarev in the finite quotient to the class of any prescribed element of $\Ga_L$. Every such class maps to the identity in $\Gal(L/\Q)$. Continuity gives vanishing on $\rho_x(\Ga_L)$, hence on all of $\GSp(V_x)$ by Proposition~\ref{cor:rational}. In a symplectic basis ordered with the first two vectors paired respectively with the last two, the diagonal matrix with entries $2,3,1/2,1/3$ contradicts this. The exponent vectors of these entries in the primes $2,3$ are the four vertices $(\pm1,0),(0,\pm1)$, none the midpoint of two others. Thus the first case holds. As before the infinite multiplier gives the whole group.

\emph{Step 2.} \emph{Pairs and products.}
The Lie algebra and normalizer argument of Lemma~\ref{lem:pair} works over every characteristic-zero coefficient field. Hence a proper pair gives a sign twist at $\ell$. For the corresponding sign $\epsilon$, at all common good primes $v$
away from $2,\ell$ and the conductor of $\epsilon$, \eqref{eq:count} gives
\[
 \tr\rho_{y,2}(\operatorname{Frob}_v)
 =T_y(v)=\epsilon(\operatorname{Frob}_v)T_x(v)
 =\tr(\rho_{x,2}\otimes\epsilon)(\operatorname{Frob}_v).
\]
Chebotarev and semisimplicity give $V_y\simeq V_x\otimes\epsilon$. This would make the projective actions isomorphic, impossible for the full pair group of Proposition~\ref{cor:rational} since its two symplectic factors act independently. Apply the Lie algebra induction in Proposition~\ref{prop:joint}, which uses only characteristic zero. The finite-extension conclusion follows from connectedness as in that proposition.
\end{proof}

\begin{remark}[Limits of the parameter set]
At $x=1$ the point $(1,1,1,1)$ is singular in the affine chart. At $x=0$ the diagonal characters of the Fermat fibre in Section~\ref{sec:fermat-transport} split its invariant part after adjoining the fifth roots of unity and extending coefficients. At this point one can scale just $Y_0$ by a fifth root. On the four invariant residue classes of pole orders $1,2,3,4$ the eigencharacters are its first four powers. This precludes connected irreducibility. Over larger fields the list of parameters must also be modified. If $\zeta^5=1$, multiplying all four torus coordinates by $\zeta$ carries $U_x$ to $U_{\zeta x}$ and extends by the torus action. Distinct algebraic parameters can therefore give the same representation after finite extension.
\end{remark}

\section{Fixing auxiliary representations}\label{sec:rel}

Fix a number field $K$, a prime $\ell$, a finite extension $E/\Q_\ell$ and a nonempty finite set $S\subset\mathcal X_\Q$. In this section suppress $\ell$ in the notation and extend scalars to $E$. With $r=|S|$, Theorem~\ref{th:all-ell} gives
\[
 \overline{(\rho_{\psi,\ell})_{\psi\in S}(\Ga_K)}^{\rm Zar}=M_S,
 \qquad M_S^{\rm der}=D_S=\prod_{\psi\in S}\Sp(V_\psi),
 \qquad \dim M_S=10r+1 .
\]
The extremal Hodge--Tate weights of the adjoint representation distinguish it from the endomorphisms of any auxiliary of weight range at most two.

\briefhead{The adjoint representation.}
Let $V$ be a nonzero symplectic space in characteristic zero. The relation
$\langle Tv,w\rangle=-\langle v,Tw\rangle$ and nondegeneracy give
\[
 \s(V)\xrightarrow{\sim}\Sym^2(V^\vee),\qquad
 T\longmapsto\big((v,w)\mapsto\langle Tv,w\rangle\big).
\]
Under this map $N_v(w)=\langle v,w\rangle v$ corresponds to
$\langle v,-\rangle^2$. Polarization therefore gives
$\s(V)=\operatorname{span}\{N_v:v\in V\}$. Since $N_v^2=0$ and its
image is isotropic, $1+tN_v\in\Sp(V)$ for every $t$.

Over an algebraic closure let $L\subseteq\s(V)$ be stable under conjugation by $\Sp(V)$.
If $0\ne T\in L$, polarization gives $v$ with $\langle v,Tv\rangle\ne0$. Now
\[
 \begin{aligned}
 (1+tN_v)T(1-tN_v)&=T+t[N_v,T]-t^2\langle v,Tv\rangle N_v,\\
 \sum_{t=\pm1}(1+tN_v)T(1-tN_v)-2T&=-2\langle v,Tv\rangle N_v\in L .
 \end{aligned}
\]
Thus $L$ contains $N_v$, hence every $N_w$ by symplectic basis completion and
$gN_vg^{-1}=N_{gv}$. The adjoint representation is absolutely irreducible. In dimension four
$\dim\s(V)=10$ and $[\s(V),\s(V)]=\s(V)$, since the bracket subspace is stable and
$[N_v,N_w]v=-v$ when $\langle v,w\rangle=1$.

\begin{proof}[Proof of Theorem~\ref{th:rel}]
Let $A_1,\ldots,A_m$ be auxiliaries of the first two kinds and set $A_0=E(-1)$.
Let $\widetilde H$ be the joint Zariski closure and $H=\widetilde H^\circ$.
The first projection $\widetilde H\to M_S$ is surjective. Indeed a constructible dense subgroup
contains a dense open $U$, so contains $UU^{-1}=M_S$. The image of $H$ is closed
by the same argument in its closure. Its finitely many translates cover the
irreducible variety $M_S$, giving $H\twoheadrightarrow M_S$.
By generic smoothness and translation the differential is onto. Put
\[
 \begin{aligned}
 \mathfrak m&=\Lie(M_S),\qquad \mathfrak h=\Lie(H)
 \ \subseteq\ \mathfrak m\oplus\bigoplus_{j=0}^m\End_E(A_j),\\
 \mathfrak k&=\{X\in\mathfrak m:(X,0)\in\mathfrak h\}.
 \end{aligned}
\]
For $X\in\mathfrak k$ and $Y\in\mathfrak m$ choose a lift $(Y,Z)\in\mathfrak h$.
Then $([Y,X],0)=[(Y,Z),(X,0)]\in\mathfrak h$. Since
$\nu(g_\psi)=g_{A_0}^{\,3}$ on $\Ga_K$ and hence on $\widetilde H$,
\[
 [\mathfrak m,\mathfrak k]\subseteq\mathfrak k
 \subseteq\ker(d\nu)=\bigoplus_{\psi\in S}\s(V_\psi).
\]

For $\psi\in S$ write $J$ for a matrix of its alternating form. The infinitesimal
similitude condition gives
\[
 X_\psi^{\mathsf t}J+JX_\psi=cJ
 \ \Longrightarrow\ 2\tr(X_\psi)=4c
 \ \Longrightarrow\
 q_\psi(X)=X_\psi-\tfrac14\tr(X_\psi)I\in\s(V_\psi).
\]
Hence $q_\psi:\mathfrak h\to\s(V_\psi)$ is a surjective $\Ga_K$-map for conjugation.
Here we use normality of $H$ and the inclusion of each summand $\s(V_\psi)$ in
$\mathfrak m$. Its target is simple as a $\Ga_K$-module by density and the adjoint calculation.

Suppose $\operatorname{pr}_\psi\mathfrak k=0$. Write $L$ for the projection of $\mathfrak h$
to the auxiliary coordinates and $L_j=L\cap\bigoplus_{i=0}^j\End_E(A_i)$, with $L_{-1}=0$.
Then $q_\psi$ factors through $L$. For the least $j$ on which the induced map is nonzero we get
\[
 \End_E(A_j)\ \supseteq\ L_j/L_{j-1}\ \twoheadrightarrow\ \s(V_\psi).
\]
Thus $(\dim_E A_j)^2\ge10$, excluding the dimension clause. At the common place over
$\ell$, suppose the weights of $A_j$ lie in $[c_j,c_j+2]$. Exactness on Hodge--Tate
subquotients and the tensor and dual rules \cite[\S2.4, Proposition~2.4.4]{BC} imply
\[
 \htw(\s(V_\psi))\subseteq\htw(\End_E(A_j))
 \subseteq [c_j,c_j+2]-[c_j,c_j+2]=[-2,2].
\]
One can forget $E$ here since $\End_E(A_j)\subseteq\End_{\Q_\ell}(A_j)$.
On the other hand the pairing with values in $E(-3)$ gives
\[
 \s(V_\psi)\simeq\Sym^2(V_\psi^\vee)\otimes E(-3)
 \simeq\Sym^2 V_\psi\otimes E(3),
 \quad
 \htw(\s(V_\psi))=\{i+j-3:0\le i\le j\le3\},
\]
with multiplicities, by \cite[Corollary~1.8]{Sch} and Section~\ref{sec:toric}.
The two weights $-3,3$ contradict the inclusion.

By normality, $\operatorname{pr}_\psi\mathfrak k$ is stable under conjugation by
$\Sp(V_\psi)$, hence equals $\s(V_\psi)$. Bracketing with the summand supported at
$\psi$ gives
\[
 \s(V_\psi)=[\s(V_\psi),\operatorname{pr}_\psi\mathfrak k]
           =[\s(V_\psi),\mathfrak k]\subseteq\mathfrak k .
\]
Thus $\mathfrak k=\Lie(D_S)$. By the multiplier equation the kernel in $H$
fixing all $A_j$ lies in $D_S\times\{1\}$. It has the same dimension by smoothness in
characteristic zero, hence equals this connected group.

Adjoin all auxiliaries with solvable connected monodromy. In the enlarged connected group
take the identity component $H_0$ of the inverse image of $D_S\times\{1\}$.
The finite-index argument above gives $H_0\twoheadrightarrow D_S$.
For a group $R$ let $R^{(0)}=R$ and $R^{(i+1)}=(R^{(i)})^{\rm der}$.
Images commute with these operations by closedness of algebraic group images.
If the new projections have derived length at most $d$, then
\[
 \operatorname{pr}_{M_S}(H_0^{(d)})=D_S^{(d)}=D_S,\qquad
 \operatorname{pr}_{\rm aux}(H_0^{(d)})=1.
\]
The equality $D_S^{\rm der}=D_S$ follows from the bracket calculation and connectedness.

Finally adjoin the filtered representations, including all basic systems used in their
graded pieces. The joint group preserves the filtrations, subquotients and intertwining
maps since these conditions are closed on the dense Galois image. The analogous inverse
image now acts trivially on each associated graded space. For a filtration
$0=F_0\subset\cdots\subset F_h$ its action belongs to
$U_1$, where $U_i=\{g:(g-1)F_a\subseteq F_{a-i}\ \forall a\}$ and $F_b=0$ for $b<0$.
The inclusions $[U_i,U_j]\subseteq U_{i+j}$ and $U_h=1$ give solvability.
Apply the same derived series argument and project away the extra factors.
\end{proof}

\begin{cor}\label{cor:aux}
The following representations over number fields are permitted auxiliaries.
\begin{enumerate}
\item degrees at most two of smooth varieties and all degrees of smooth varieties of dimension at most two,
\item all degrees of abelian varieties,
\item tensor constructions and successive extensions built from representations of rank at most three, including Tate twists.
\end{enumerate}
The list is closed under finite products of varieties all of whose cohomology is permitted.
\end{cor}
\begin{proof}
We check the conditions of Theorem~\ref{th:rel} on the stated realizations and their successive subquotients.
Write $H^a(Z)=H^a_{\et}(Z_{\qb},\Q_\ell)$ in this proof, with zero groups in negative degrees. For smooth projective $Z$ of dimension $d$, the weight $i$ piece of its Hodge--Tate decomposition comes from $H^{a-i}(Z,\Omega_Z^i)$ by \cite[Corollary~1.8]{Sch}. The inequalities $0\le i\le d$ and $0\le a-i\le d$ give the interval $[\max(0,a-d),\min(a,d)]$, of length at most two if $a\le2$ or $d\le2$. For an abelian variety the cup map $\bigwedge^a H^1\to H^a$ is equivariant and is an isomorphism by comparison with the cohomology of a complex torus, a product of circles. Exterior powers are tensor quotients, so this proves (2). Item (3) uses the filtration clause. The product assertion follows from K\"unneth \cite[\S\S21--22]{MilEt}, since tensoring two filtrations gives graded pieces built from tensor products of their graded pieces. Subobjects and quotients are allowed by intersecting a filtration or taking its images, and filtrations of an extension are obtained by adjoining inverse images of the filtration on the quotient.

For a smooth quasi-projective $Z$, resolve its projective closure over $K$ without changing $Z$, then principalize the boundary ideal \cite[Theorems~1.0.3 and 1.0.1]{CyWlo}. This gives a smooth projective compactification with simple normal crossings boundary. Induct on dimension and, for fixed dimension, on the number of boundary components removed. When the next component is removed its part $D$ in the current open $U$ is a smooth closed divisor. The Gysin sequence \cite[Corollary~16.2]{MilEt}, passed to $\Q_\ell$ coefficients, gives
\[
 H^a(U)\longrightarrow H^a(U\setminus D)\longrightarrow H^{a-1}(D)(-1).
\]
The outer terms are permitted by the two inductions, since $a-1\le2$ in the low-degree case and the twist is a tensor factor of rank one. Exactness expresses the middle term as an extension of a subobject on the right by a quotient on the left.

For an arbitrary smooth variety take a finite affine open cover. Write it as $U\cup U'$ with $U'$ the last affine and $U$ the union of the earlier opens. Then $U\cap U'$ is quasi-projective, being open in $U'$. In the Mayer--Vietoris sequence
\[
 H^{a-1}(U\cap U')\longrightarrow H^a(U\cup U')
      \longrightarrow H^a(U)\oplus H^a(U')
\]
the two outer terms are permitted by the preceding case and induction on the size of the cover. The same extension argument completes (1).
\end{proof}

\section{The period input and full frames}\label{sec:period}

\briefhead{Realizations and bases.}
For the comparison systems return to $\ell=2$ and fix the complex embedding of $\qb$. Write $\tau=2\pi i$. Let $P_\psi$ represent the degree-three comparison by integration
\cite[Theorem~$1'$]{CyGrothDR},
\[
 H^3_{\dR}(W_{\psi,\qb}/\qb)\otimes_{\qb}\C
 \xrightarrow{\ \sim\ }H^3(W_\psi(\C),\Q)\otimes_{\Q}\C .
\]
Its $(i,j)$ entry is the integral of de Rham basis vector $j$ over the homology class dual to Betti basis vector $i$. Normalize the top generators by $h^3/\deg(h^3)$ in the respective theories for a fixed ample divisor class $h$ over $\Q$. Choose symplectic bases over $\qb$ on the de Rham side and over $\Q$ on the Betti side with respect to these generators. The two alternating matrices are then
\[
 {\Jsp}=\begin{pmatrix}0&I_2\\-I_2&0\end{pmatrix}.
\]
For a divisor the untwisted de Rham class maps to $\tau$ times the ordinary Betti class, by the comparison of the logarithmic differential with the exponential sequence \cite[\S1]{CyDeligne}. Thus the top comparison in the chosen generators is multiplication by $\tau^3$. The pairing of columns $i,j$ of $P_\psi$ is the image of their de Rham cup product and equals $\tau^3({\Jsp})_{ij}$. In matrix form
\begin{equation}\label{eq:polar}
 P_\psi^{\mathsf t}{\Jsp}P_\psi=\tau^3 {\Jsp}.
\end{equation}

\briefhead{Conditional input.}
We use Hypothesis~\ref{hyp:mp} only for the finite sums specified in each assertion. The Tate line $\Q(-1)$ can be represented by $H^1(\U)$ with comparison entry $\int_{|t|=1}dt/t=\tau$. The comparison direction in \cite[Theorem~7.3]{MP} is reversed in the symbol $c_U$, so the integration matrix here is $c_U^{-1}$. Each auxiliary must come with the compatible presentation of \cite[\S8.1]{MP} to contribute periods. Theorem~\ref{th:rel} supplies the joint action. The passage from this action to polynomial relations uses Hypothesis~\ref{hyp:mp}.

\begin{prop}[Full period locus]\label{prop:full}
Let $S$ be as in Section~\ref{sec:rel}. Assume Hypothesis~\ref{hyp:mp} for the mirror systems and their required sums with the Tate line and auxiliary systems. The algebraic locus of $(P_\psi)_{\psi\in S}$, meaning the smallest closed subvariety of $\prod_{\psi\in S}\mathrm{GL}_4$ over the given field containing this tuple, is given in the table below.
\[
 \begin{array}{c|c|c}
 \text{field} & \text{equations or group} &\text{dimension}\\ \hline
 B & \text{\eqref{eq:polar} in each factor}& 10r\\
 \qb & M_S & 10r+1 .
 \end{array}
\]
\end{prop}
\begin{proof}
Put $P=(P_\psi)_{\psi\in S}$, write $L(P)$ for the field generated by its entries over a subfield $L$ of $\C$, and let $B_0$ be the field generated over $\qb$ by $\tau$ and the chosen auxiliary periods. For a tuple $\mathbf Z$ of variable matrices and each $f\in B_0[\mathbf Z]$ vanishing at $P$ choose a finite tuple $\mathbf a$ of these generators, including $\tau$. For an equally long tuple of indeterminates $\mathbf A$ we can write
\[
 d(\mathbf a)f(\mathbf Z)=F_0(\mathbf Z,\mathbf a),\qquad
 F_0\in\qb[\mathbf Z,\mathbf A],\quad d\in\qb[\mathbf A],\quad d(\mathbf a)\ne0 .
\]
Take a common number field for the finite sum of the systems involved.
Theorem~\ref{th:rel} gives $D_S$ acting trivially on the auxiliary and Tate blocks.
In Betti bases its factors are $\Sp_4$ for $\Jsp$, since comparison respects the projections and
takes each pairing to a scalar multiple of $\Jsp$. Hypothesis~\ref{hyp:mp} applied to the polynomial $F_0$ on these blocks gives
\[
 F_0(P,\mathbf a)=0\quad\Longrightarrow\quad
 d(\mathbf a)f(gP)=F_0(gP,\mathbf a)=0\qquad (g\in D_S(\C)).
\]
Equation~\eqref{eq:polar} gives the equivalence
\[
 Z_\psi^{\mathsf t}\Jsp Z_\psi=\tau^3\Jsp
 \quad\Longleftrightarrow\quad
 (Z_\psi P_\psi^{-1})^{\mathsf t}\Jsp(Z_\psi P_\psi^{-1})=\Jsp.
\]
Consequently the $B_0$-locus has complex points
\begin{equation}\label{eq:orbit}
 D_S(\C)P=\prod_{\psi\in S}\{g_\psi P_\psi:g_\psi\in\Sp_4(\C)\}.
\end{equation}
This variety is geometrically irreducible of dimension $10r$. Since $B/B_0$ is algebraic,
\[
 \td_B B(P)=\td_{B_0}B_0(P)=10r.
\]
Every proper closed subvariety has smaller dimension, proving the first row.

Over $\qb$ the multiplier may vary. Theorem~\ref{th:all-ell} and connectedness of $M_S$
give the full projection $M_S$ from the connected joint group. By \eqref{eq:polar},
$P\in M_S(\C)$, and Hypothesis~\ref{hyp:mp} puts the entire orbit $M_S(\C)P=M_S(\C)$
in its $\qb$-locus. The reverse inclusion holds since $M_S$ is defined over $\Q$.
The sequence
\[
 1\longrightarrow D_S\longrightarrow M_S
 \xrightarrow{\ \nu\ }\U\longrightarrow 1
\]
splits by $t\mapsto(\operatorname{diag}(I_2,tI_2))_{\psi\in S}$, giving dimension $10r+1$.
\end{proof}

\begin{cor}[Fixing other fibres]\label{cor:fixedperiod}
Under the corresponding joint hypotheses, the first row of Proposition~\ref{prop:full} remains valid if one adjoins to $B$ all period entries of any disjoint family of additional mirror fibres and takes the algebraic closure inside $\C$. The additional parameters may range over all of $\Q\setminus(S\cup\{0,1\})$.
\end{cor}
\begin{proof}
For a finite set $T$ of added fibres, use Theorem~\ref{th:rel} for $S\cup T$ and restrict to the subgroup $\prod_{\psi\in S}\Sp(V_\psi)$ with identity on $T$. This fixes the extra entries, so the same denominator argument gives \eqref{eq:orbit}. For an infinite family, each finite set of algebraic coefficients involves only finitely many of the additional generators in its defining equations. The finite argument applies to that set.
\end{proof}

\section{Selected rows, rectangular blocks and hypergeometric jets}\label{sec:rows}

For a matrix or tuple $R$ let $B(R)$ be generated by its entries over $B$. All applications to the mirror periods in this section use Proposition~\ref{prop:full} under its hypotheses. They also hold over the enlarged field of Corollary~\ref{cor:fixedperiod} under its hypotheses. The linear algebra in Theorem~\ref{th:stairs} needs only its stated locus assumption.

For a point $P$ with locus $\mathcal V$ over $B$ and a polynomial map $\varphi$ over $B$, write
$I_B(P)$ for the ideal of relations over $B$. Then
\[
 I_B(\varphi(P))=(\varphi^*)^{-1}I_B(P),\qquad
 \td_B B(\varphi(P))=\dim\overline{\varphi(\mathcal V)} .
\]
The second equality follows from the first by taking the fraction field of the image of the coordinate ring. We may compute this dimension after extension to $\C$.

\begin{theorem}[Partial frames under the period hypothesis]\label{th:frame}
Assume Hypothesis~\ref{hyp:mp} for the systems in Proposition~\ref{prop:full}.
Choose $0\le k_\psi\le4$ and $\Lambda_\psi\in\operatorname{Mat}_{k_\psi\times4}(B)$ of rank $k_\psi$. For $R_\psi=\Lambda_\psi P_\psi$,
\[
 \td_B B((R_\psi)_{\psi\in S})=\sum_{\psi\in S}
   \left(4k_\psi-\binom{k_\psi}{2}\right).
\]
On the open set of full row rank the algebraic locus is given by
\[
 R_\psi {\Jsp}^{-1}R_\psi^{\mathsf t}
  =\tau^3 \Lambda_\psi {\Jsp}^{-1}(\Lambda_\psi)^{\mathsf t}.
\]
\end{theorem}
\begin{proof}
For a single fibre write $P=P_\psi$, $L=\Lambda_\psi$, $k=k_\psi$ and $m=\tau^3$. The case $k=0$ gives a point. Otherwise inverting \eqref{eq:polar} and multiplying on the left by $P$ and on the right by $P^{\mathsf t}$ gives $P{\Jsp}^{-1}P^{\mathsf t}=m{\Jsp}^{-1}$. This gives the required equation on $LP$, also after replacing $P$ by $gP$ for any symplectic $g$. Conversely let $R$ have rank $k$ and satisfy this equation. Then
\[
 (RP^{-1}){\Jsp}^{-1}(RP^{-1})^{\mathsf t}
 =m^{-1}R{\Jsp}^{-1}R^{\mathsf t}=L{\Jsp}^{-1}L^{\mathsf t}.
\]
The map taking the rows of $L$ to those of $RP^{-1}$ is therefore an isometry of their spans for the row pairing $(v,w)\mapsto v{\Jsp}^{-1}w^{\mathsf t}$.

This is the alternating case of Witt's extension lemma \cite[Theorem~3.4]{CyWitt}.
Explicitly, split the first span into its radical and a nondegenerate summand and transport that decomposition to the second span. In the orthogonal complement of the nondegenerate part choose dual vectors $f_j$ to a basis $e_i$ of the radical, so $\langle e_i,f_j\rangle=\delta_{ij}$. They exist by nondegeneracy of this complement. Replacing $f_j$ by
\[
 f_j+\tfrac12\sum_i\langle f_i,f_j\rangle e_i
\]
preserves the dualities. Writing $q_{ij}=\langle f_i,f_j\rangle$, the new pairing of vectors $i,j$ is $q_{ij}-q_{ij}/2+q_{ji}/2=0$. Complete by symplectic bases in the remaining nondegenerate complements. The resulting basis correspondence extends the original isometry, so $RP^{-1}=Lg$ with $g{\Jsp}^{-1}g^{\mathsf t}={\Jsp}^{-1}$. By inversion this means $g^{\mathsf t}{\Jsp}g={\Jsp}$. Consequently $R=LgP$ lies in the image.

For a variation $H'$ in the space of $k$ by four matrices the derivative of the Gram map is
\[
 H'\longmapsto A-A^{\mathsf t},\qquad A=H'{\Jsp}^{-1}R^{\mathsf t}.
\]
Since ${\Jsp}^{-1}R^{\mathsf t}$ has a left inverse, $A$ ranges over all square matrices of order $k$. Every alternating matrix is obtained by taking half of it as $A$. The Jacobian criterion gives codimension $\binom{k}{2}$. The image on this open set is irreducible as an orbit of $\Sp_4$. Independent choices in each factor give the sum.
\end{proof}

The dimensions for $k=1,2,3,4$ are $4,7,9,10$. In particular every nonzero row gives four algebraically independent entries. Dividing by any one gives three independent ratios, since a relation would homogenize to a relation on the row.

\begin{theorem}[Rectangular blocks under the period hypothesis]\label{th:rectangle}
Assume the same period hypothesis as in Proposition~\ref{prop:full}.
For each $\psi$ choose $0\le l_\psi\le4$ and let $C_\psi$ be a $4$ by $l_\psi$ matrix over $B$ of rank $l_\psi$. Choose $\Lambda_\psi$ as in Theorem~\ref{th:frame} and put $\delta_\psi^{\rm int}=\max(0,k_\psi+l_\psi-4)$. Then
\[
 \td_B B\big((\Lambda_\psi P_\psi C_\psi)_{\psi\in S}\big)
  =\sum_{\psi\in S}\left(k_\psi l_\psi-\binom{\delta_\psi^{\rm int}}{2}\right).
\]
In particular any three by two block after arbitrary invertible changes of bases over $B$ has six independent entries. The entries of a three by three block generate a field of transcendence degree eight over $B$.
\end{theorem}
\begin{proof}
Fix one factor, suppress $\psi$ and write $L=\Lambda_\psi$, $C=C_\psi$, $P=P_\psi$,
$k=k_\psi$, $l=l_\psi$. Assume $kl>0$, the other case being immediate.
In $E=\C^4$ use $\langle u,v\rangle=u^{\mathsf t}\Jsp v$. Write row $i$ of $L$ as
$\langle u_i,-\rangle$ and put $U=\operatorname{span}\{u_i\}$, $W=\operatorname{im}(PC)$,
$G=\Sp(E)$. For
\[
 \mathcal I=\{(g,a,b)\in G\times\mathbf P(U)\times\mathbf P(W):gb=a\}
\]
the fibre over $(a,b)$ is a coset of a line stabilizer. Symplectic basis completion gives
transitivity on $\mathbf P(E)$. Thus
\[
 \dim\mathcal I=10-3+(k-1)+(l-1)=10+k+l-5,\quad
 \mathcal I_g\simeq\mathbf P(U\cap gW).
\]
If $k+l\le4$, the projection to $G$ misses a dense open. If $k+l>4$, the projection
is surjective and the fibre dimension theorem gives $\dim\mathcal I_g=k+l-5$ for general $g$.
Hence $D=U\cap gW$ has generic dimension $d=\max(0,k+l-4)$.

For $\varphi(g)=LgPC$ and $v_j$ column $j$ of $gPC$,
\[
 d\varphi_g(Xg)_{ij}=\langle u_i,Xv_j\rangle,\qquad X\in\s(E).
\]
By the adjoint calculation in Section~\ref{sec:rel} the forms $(u,v)\mapsto\langle u,Xv\rangle$ fill $\Sym^2(E^\vee)$.
The sequence
\[
 \Sym^2(E^\vee)\xrightarrow{\rm res}U^\vee\otimes(gW)^\vee
 \xrightarrow{\ B'\mapsto(B'-B'^{\mathsf t})|_{D\times D}\ }
 \bigwedge\nolimits^2D^\vee\longrightarrow0
\]
is exact. Indeed, complete a basis of $D$ separately in $U$ and $gW$, then complete their
union in $E$. A rectangular array extends to a symmetric array precisely when its common
$d$ by $d$ square is symmetric. Any alternating array on that square is the difference of
its half and the transpose of its half. Consequently
\[
 \dim\overline{\varphi(G)}=\operatorname{rank}_{\rm gen}d\varphi
    =kl-\binom d2.
\]
The first equality follows by separability in characteristic zero. Proposition~\ref{prop:full}
identifies the locus with this image closure, and dimensions add under products.
\end{proof}

\begin{cor}[The equation of a three by three block]\label{cor:minor3}
Under the hypotheses of Proposition~\ref{prop:full}, in a single factor write $R=\Lambda P C$, where $\Lambda$ has size $3$ by $4$ and $C$ has size $4$ by $3$, both over $B$ of rank three. Delete column $i$ of $\Lambda$ or row $i$ of $C$ using a hat over its index. Define column vectors $a,b\in B^4$ by
\[
 a_i=(-1)^i\det\Lambda_{\widehat i},\qquad
 b_i=(-1)^i\det C_{\widehat i}\qquad (1\le i\le4).
\]
There are unique $\alpha,\beta\in B^3$ satisfying
\[
 \alpha^{\mathsf t}\Lambda=a^{\mathsf t}{\Jsp},\qquad
 C\beta={\Jsp}^{-1}b.
\]
The entire ideal of relations over $B$ on the nine entries of $R$ is generated by
\[
                    \det R-\tau^3\alpha^{\mathsf t}R\beta .
\]
\end{cor}
\begin{proof}
Expanding determinants with a repeated row or column gives $\Lambda a=0$ and $b^{\mathsf t}C=0$. As the ranks are three, $a,b$ are nonzero and span the respective kernels of $\Lambda$ and $C^{\mathsf t}$. Now $a^{\mathsf t}{\Jsp}a=b^{\mathsf t}{\Jsp}^{-1}b=0$, so $a^{\mathsf t}{\Jsp}$ belongs to the row space of $\Lambda$ and ${\Jsp}^{-1}b$ to the column space of $C$. Full rank gives the asserted uniqueness.

Put $m=\tau^3$. The square of the alternating form, taken in the exterior algebra, is a nonzero volume form. Pullback by $P$ multiplies that volume form by $m^2$, so $\det P=m^2$. Equation~\eqref{eq:polar} gives $P^{-\mathsf t}=m^{-1}{\Jsp}P{\Jsp}^{-1}$. Applying the Cauchy--Binet formula twice, and writing $\operatorname{Cof}(P)$ for the matrix of signed minors, yields
\[
 \begin{aligned}
 \det R
  &=\sum_{i,j=1}^4\det\Lambda_{\widehat i}\,\det P_{\widehat i,\widehat j}\,
                    \det C_{\widehat j}\\
  &=a^{\mathsf t}\operatorname{Cof}(P)b
    =(\det P)a^{\mathsf t}P^{-\mathsf t}b\\
    &=m a^{\mathsf t}{\Jsp}P{\Jsp}^{-1}b
   =m\alpha^{\mathsf t}R\beta.
 \end{aligned}
\]
Here $P_{\widehat i,\widehat j}$ deletes row $i$ and column $j$, so the two signs in $a_i b_j$ supply precisely the cofactor sign. For a variable three by three matrix $Z$, the highest homogeneous part of the proposed relation is $\det Z$, which is irreducible. Indeed the locus of rank at most two is the image of the multiplication map from pairs of three by two and two by three matrices, hence irreducible. The determinant vanishes there with multiplicity one since its derivative in the last diagonal entry at $\operatorname{diag}(1,1,0)$ is one. A factorization of the proposed relation into positive degrees would factor its highest homogeneous part. Thus the equation defines an irreducible hypersurface of dimension eight. By Theorem~\ref{th:rectangle} this equals the dimension of the period locus inside it, forcing equality and proving the ideal assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:values}]
Proposition~\ref{prop:full} gives
\[
 \td_B B((P_\psi)_{\psi\in S})=10r,\qquad
 \td_{\qb}\qb((P_\psi)_{\psi\in S})=10r+1 .
\]
These degrees also hold upon adjoining all other cohomological periods. Indeed, dualizing
the injective restriction in the proof of Lemma~\ref{lem:bd} exhibits degree two as spanned
by boundary divisors. Hard Lefschetz \cite[Example~2.1(c)]{CyDeligne} gives degree four by
multiplication with an ample class $h$. The unit and $h^3$ span degrees zero and six,
and $H^1=H^5=0$. The even periods lie in $\qb(\tau)$, while \eqref{eq:polar} recovers
$\tau^3$ from the first and third columns of any $P_\psi$.

Let $\delta$ be the locally constant rational three-cycle of Lemma~\ref{lem:rigid-frame}
near the puncture $z=0$. For $q=z/5^5$ the tube formula gives
\[
 \tau\int_{\delta(z)}\Omega=\tau^4 F(z),\qquad F(0)=1.
\]
Thus $\delta$ is nonzero, and remains so under parallel transport along every path in
$\mathbf P^1(\C)\setminus\{0,1,\infty\}$ to $z_\psi=\psi^{-5}$. The Gauss--Manin connection
\cite[Theorem~1]{CyKatzOda} differentiates the pairing against a flat cycle, so
\[
 \tau^3(\theta^j F)(z_\psi)
 =\int_{\delta(z_\psi)}\nabla_\theta^j\Omega,\qquad
 \theta=z\,d/dz=q\,d/dq,\qquad 0\le j\le3 .
\]
Let $\lambda_\psi^{\rm cyc}$ be the rational row of this cycle in the dual homology basis.
By Lemma~\ref{lem:rigid-frame} the matrix $C_\psi^{\rm Eul}$ of the four displayed de Rham
classes in the symplectic basis lies in $\mathrm{GL}_4(\qb)$. Hence
\[
 \begin{aligned}
 ((\theta^j F)(z_\psi))_{j=0}^3
   &=\tau^{-3}\lambda_\psi^{\rm cyc}P_\psi C_\psi^{\rm Eul},\\
 B\big((\theta^j F)(z_\psi):0\le j\le3,\ \psi\in S\big)
   &=B\big((\lambda_\psi^{\rm cyc}P_\psi)_{\psi\in S}\big).
 \end{aligned}
\]
Theorem~\ref{th:frame} with $k_\psi=1$ gives transcendence degree $4r$ for these $4r$ entries.
An algebraic relation for the infinite family would involve only finitely many parameters.
\end{proof}

\begin{proof}[\hypertarget{proof.factorial-values}{Proof of Corollary}~\ref{cor:factorial-values}]
For $m\ge2$ the argument $m^{-5}$ lies in the open unit disk. The
ratio of consecutive nonzero terms in each series tends to $m^{-5}<1$.
The branch defined by the Taylor series can therefore be evaluated
there. Applying $\theta^j$ term by term gives
\[
 (\theta^j F)(m^{-5})
 =\sum_{n=0}^{\infty}\frac{n^j(5n)!}{(n!)^5(5m)^{5n}},
 \qquad 0\le j\le3,\qquad 0^0=1 .
\]
For $S=\{2,\ldots,N\}$, Theorem~\ref{th:values} gives joint algebraic
independence over $B$ of these $4(N-1)$ values. Choosing $N=10^6$
and retaining $j=0$ proves the assertion about the unweighted values.
For the claim involving $\pi$, write a polynomial over $\qb$ in the
unweighted values with coefficients in $\qb[T]$. Since
$\pi=\tau/(2i)\in B$, vanishing at $T=\pi$ forces every coefficient
polynomial to vanish there by the independence over $B$. Lindemann's
theorem \cite{LindemannPi} says that $\pi$ is transcendental over $\Q$,
hence also over $\qb$. Each coefficient polynomial is therefore zero.
\end{proof}

\begin{remark}[Sharpness for a single solution]
For $\psi=2$ the four entries take the form
\[
 \sum_{n\ge0}\frac{n^j(5n)!}{(n!)^5\,10^{5n}},\qquad 0\le j\le3,\qquad 0^0=1.
\]
Indeed $z_2/5^5=10^{-5}$ and $\theta^j$ multiplies the coefficient of $z^n$ by $n^j$. For general $z$ the coefficient recurrence of Lemma~\ref{lem:rigid-frame} is $\theta^4F=z\prod_{a=1}^4(\theta+a/5)F$. Pairing the factors with indices $(1,4)$ and $(2,3)$ gives $(\theta^2+\theta+4/25)(\theta^2+\theta+6/25)$. Expanding and moving $z\theta^4F$ to the left gives
\[
 (1-z)\theta^4F=z\big(\tfrac{24}{625}F+\tfrac25\theta F+
                  \tfrac75\theta^2F+2\theta^3F\big).
\]
At each ordinary algebraic argument $z_\psi$ this expresses the fourth Euler derivative as an algebraic linear combination of the four listed entries. Repeated application of $\theta$, using the product rule and the same substitution, proves the same for every higher order. The four-entry result is sharp.
\end{remark}

\subsection{Staircase projections and ten values from four branches}\label{sub:stair}

The rectangular formula extends to nested selections of columns. In particular, four continuations of the \emph{same} germ give an explicit transcendence basis of the entire mirror period field over $B$. We first give the linear algebra in arbitrary even dimension.

\begin{theorem}[Nested projections of a symplectic orbit]\label{th:stairs}
Let $N$ be even and positive, $J_0$ a nonsingular alternating matrix over an algebraically closed field $B\subset\C$, and $m\in B^\times$. Suppose the algebraic locus over $B$ of $P\in\mathrm{GL}_N(\C)$ is the entire variety $Z^{\mathsf t}J_0Z=mJ_0$. Take $L,C\in\mathrm{GL}_N(B)$ and
$N\ge\lambda_1\ge\cdots\ge\lambda_N\ge0$ integers. Then
\[
 \td_B B\big((LPC)_{ij}:1\le i\le N,\ 1\le j\le\lambda_i\big)
   =\sum_{i=1}^N \min(\lambda_i,N+1-i).
\]
The entries in the staircase $i+j\le N+1$ are algebraically independent and generate $B(P)$ as a field. For a joint locus which is a product of such varieties the dimensions add, even with separate choices of $N,m,L,C$ and profile in each factor.
\end{theorem}

\begin{proof}
Write $E=\C^N$, $\langle u,v\rangle=u^{\mathsf t}J_0v$, and $G=\Sp(E)$. Parametrize the orbit by $gP$ and let row $i$ of $L$ act as $\langle u_i,-\rangle$. Write $v_j$ for column $j$ of $PC$, and $U_i,V_j$ for the respective spans of the first $i,j$ vectors, starting with $U_0=V_0=0$.

For general $g$ one has $U_i\cap gV_{N-i}=0$ simultaneously for all $i$. Indeed for $0<i<N$ the incidence of a line of $V_{N-i}$ carried to a line of $U_i$ has dimension
\[
 \dim G-(N-1)+(N-i-1)+(i-1)=\dim G-1
\]
by transitivity on lines. Its projection is closed by projectivity of the two spaces of lines. The finitely many complementary open sets meet because $G$ is irreducible. Now $U_i\cap gV_{N+1-i}$ has dimension exactly one, by the dimension inequality and $U_{i-1}\cap gV_{N+1-i}=0$. Choose a generator $e_i$ there. Then $U_i$ has basis $e_1,\ldots,e_i$ and $gV_j$ has basis $e_N,\ldots,e_{N+1-j}$.

At such a $g$, the derivative of entry $(i,j)$ on the tangent vector $Xg$ is $S_X(u_i,gv_j)$, where $S_X(u,v)=\langle u,Xv\rangle$. These forms range over all symmetric bilinear forms. Replacing the two lists by their adapted bases preserves the span of the selected coordinate functionals. Indeed each replacement and its inverse mixes a vector only with earlier vectors, and every selected pair includes the whole rectangle of earlier pairs. The resulting functionals are
\[
                  S\longmapsto S(e_a,e_b),\qquad b\ge N+1-\lambda_a .
\]
When $a>b$, the inequality $b\ge N+1-\lambda_a$ and $\lambda_b\ge\lambda_a$ imply $a\ge N+1-\lambda_b$. Thus the transposed pair is also selected. The functionals with $a\le b$ are independent, being distinct upper triangular coordinates on symmetric forms. For fixed $a$ their number is
\[
 N+1-\max(a,N+1-\lambda_a)=\min(N+1-a,\lambda_a).
\]
The sum is the generic differential rank. In characteristic zero the span of the differentials of coordinate functions has dimension equal to the transcendence degree of the subfield they generate. Indeed the differentials of a transcendence basis remain independent by separability, and implicit differentiation of the separable minimal polynomial of each other generator expresses its differential in that span. The assumed full locus says exactly that evaluating at $P$ introduces no additional polynomial relation over $B$. Hence the generic differential rank is the required transcendence degree. On a product, the differential is block diagonal, so the ranks add. This argument uses only the stipulated locus.

Put $Z=LgPC$ and $D=C^{-1}J_0^{-1}C^{-\mathsf t}$. The identities $PJ_0^{-1}P^{\mathsf t}=mJ_0^{-1}$ and $gJ_0^{-1}g^{\mathsf t}=J_0^{-1}$ give
\[
 ZDZ^{\mathsf t}=mLJ_0^{-1}L^{\mathsf t}.
\]
Write $z_a$ for row $a$ of $Z$. In row $i$ the first $N+1-i$ entries are given. Suppose rows $a<i$ have been recovered. The equations
\[
 \sum_{b=N+2-i}^{N} Z_{ib}(Dz_a^{\mathsf t})_b
 =m(LJ_0^{-1}L^{\mathsf t})_{ia}
   -\sum_{b=1}^{N+1-i} Z_{ib}(Dz_a^{\mathsf t})_b
 \qquad (1\le a<i)
\]
have $i-1$ unknowns. Since $z_a=u_a^{\mathsf t}J_0gPC$, their coefficient vectors satisfy
\[
 Dz_a^{\mathsf t}
 =-C^{-1}J_0^{-1}P^{\mathsf t}g^{\mathsf t}J_0u_a
 =-m C^{-1}P^{-1}g^{-1}u_a .
\]
Taking the last $i-1$ coordinates on the right amounts, up to $-m$, to applying the map $E\to\C^{i-1}$ with kernel $gPC\langle\varepsilon_1,\ldots,\varepsilon_{N+1-i}\rangle=gV_{N+1-i}$, where standard columns $\varepsilon_b$ here are numbered from $1$ to $N$. Its restriction to $U_{i-1}$ is an isomorphism exactly when
$U_{i-1}\cap gV_{N+1-i}=0$. Thus the determinants are generically nonzero. They are polynomials over $B$ in the variable orbit matrix $gP$, so the full-locus assumption makes them nonzero at $P$ itself. Starting with the complete first row, solve the displayed systems successively at $g=1$ and obtain $Z=LPC$. Then $P=L^{-1}ZC^{-1}$ over the generated field. The preceding dimension count on the staircase proves algebraic independence.
\end{proof}

\begin{cor}[A basis of continued values under the period hypothesis]\label{cor:tenbranches}
Assume the hypotheses of Proposition~\ref{prop:full}. Fix a base point in the punctured unit disk near zero and standard based positive loops with monodromy operators $T_0,T_1,T_\infty$ on the solution germs of $\theta^4u=z\prod_{a=1}^4(\theta+a/5)u$, ordered so that $T_0T_1T_\infty=1$. Start with the power series branch of $F$ and set
\[
                       F_i=T_\infty^{\,i-1}F,\qquad 1\le i\le5 .
\]
For each $\psi$ continue these germs along a common final path to $z_\psi$. Then the $10r$ values
\[
             (\theta^jF_i)(z_\psi),\qquad
             1\le i\le4,\quad 0\le j\le4-i,\quad \psi\in S
\]
are algebraically independent over $B$ and generate $B((P_\psi)_{\psi\in S})$. This field contains the values of every Euler derivative of every continuation of $F$ at the indicated points. For the five specified branches one has the unconditional identity
$\sum_{i=1}^5 F_i=0$.
\end{cor}

\begin{proof}
The indicial polynomial at zero is $s^4$. At infinity put $t=1/z$ and $\vartheta=t\,d/dt$. The equation becomes
\[
 \left(t\vartheta^4-\prod_{a=1}^4(\vartheta-a/5)\right)u=0.
\]
Both points are regular singular. The corresponding local monodromy eigenvalues are the exponentials of $2\pi i$ times the exponents, with multiplicity \cite[(2.6)--(2.7) and Proposition~3.2]{FroBH}. Thus $T_0$ is unipotent and fixes the holomorphic germ $F$, whereas $T_\infty$ has as eigenvalues all four nontrivial fifth roots of unity. Its characteristic polynomial is $X^4+X^3+X^2+X+1$, so Cayley--Hamilton applied to $F$ gives the asserted sum of five germs.

At $w=1-z$ the identities $\theta=-(1-w)d/dw$ and the expanded equation above give coefficients $w(1-w)^4$ and $2(1-w)^4-6w(1-w)^3$ on the fourth and third ordinary derivatives. For $u=\sum_{n\ge0}c_nw^n$, the coefficient of $c_{k+3}$ in degree $k\ge0$ is consequently
\[
 (k+3)(k+2)(k+1)k+2(k+3)(k+2)(k+1)
   =(k+3)(k+2)^2(k+1).
\]
The other terms only involve $c_n$ with $n\le k+2$, and the coefficients are polynomials in $k$ of degree at most four. The number of terms is uniformly bounded since the differential equation has polynomial coefficients. The recurrence therefore gives $|c_{k+3}|\le M\max_{0\le n\le k+2}|c_n|$ for some $M\ge1$, so each solution converges near $w=0$. The three free initial coefficients give three independent fixed germs. Thus
$\operatorname{rank}(T_1-I)\le1$.

Put $A=T_\infty$, $D_0=T_0^{-1}$ and $U=\sum_{i=0}^3\C A^i F$.
The loop relation yields
\[
 A-D_0=(T_1^{-1}-I)D_0,\qquad
 0\ne(A-I)F=(A-D_0)F,\qquad
 \operatorname{im}(A-D_0)=\C(A-I)F\subseteq U.
\]
By Cayley--Hamilton, $AU\subseteq U$, so $D_0U\subseteq U$.
On the quotient by $U$ the induced operators coincide, whereas
$\operatorname{Spec}(A)\cap\operatorname{Spec}(D_0)=\varnothing$.
Hence the quotient vanishes and the four germs form a basis.

By the tube construction of Lemma~\ref{lem:rigid-frame} and the proof of Theorem~\ref{th:values}, these continuations arise from rational cycles. Their rows are independent. Indeed any linear relation among them pulls back along the final path to the same relation between the corresponding locally constant cycles and hence between their period germs. The matrix with entries $\tau^3(\theta^{j-1}F_i)(z_\psi)$, $1\le i,j\le4$, is consequently $L P_\psi C$ with $L$ invertible rational and $C$ invertible algebraic. The selected initial jets occupy the staircase $i+j\le5$ with the column index $j$ starting at one, and the scalar $\tau^3$ is invertible in $B$. Apply Theorem~\ref{th:stairs} to Proposition~\ref{prop:full} with $m=\tau^3$. Transport along any other path again gives a rational cycle, and the differential equation reduces all higher derivatives to the first four. This proves the field assertion.
\end{proof}

More generally, for any finite list of branches with prescribed initial jet lengths, cap those lengths at four by the equation, sort by decreasing length and keep each cycle row only when it increases the preceding rank. Discarded jets are rational linear combinations of retained jets of at least the same length. Completing the retained rows to a basis with zero lengths for the added rows reduces the dimension computation to Theorem~\ref{th:stairs}.

\subsection{All relations among derivatives of one branch at each argument}

Fix a finite nonempty $S\subset\mathcal X_\Q$. At $z_\psi=\psi^{-5}$
use the branch chosen for $\psi$ in Theorem~\ref{th:values}. Let
$X_{\psi,j}$ be an indeterminate for the value of $\theta^jF$ on this
branch. Set
\[
 L=\theta^4-z\prod_{a=1}^4(\theta+a/5),\qquad
 \theta^k L=\sum_{i=0}^{k+4}c_{k,i}(z)\theta^i\quad(k\ge0).
\]
The second expression denotes composition of differential operators,
with coefficients on the left. All $c_{k,i}$ belong to $\Q[z]$.

\begin{cor}[The ideal of relations of the specialized derivatives]\label{cor:jet-ideal}
Assume Hypothesis~\ref{hyp:mp} as in Theorem~\ref{th:values}. For each
$\psi\in S$ choose an integer $h_\psi\ge0$. In
$B[X_{\psi,j}:\psi\in S,\ 0\le j\le h_\psi]$ the ideal of all polynomial
relations among the indicated values is generated by the linear forms
\[
 \sum_{i=0}^{k+4}c_{k,i}(z_\psi)X_{\psi,i},
 \qquad \psi\in S,\quad 0\le k\le h_\psi-4 .
\]
For $h_\psi<4$ the list for that parameter is empty. The field of these
values over $B$ is purely transcendental of degree
$\sum_{\psi\in S}\min(h_\psi+1,4)$. The same degree holds for the
ordinary derivatives $F^{(j)}(z_\psi)$, taken for the same orders.
\end{cor}
\begin{proof}
The equation $LF=0$ and its derivatives give the displayed relations.
In the expansion for $k=0$ the leading coefficient is $1-z$. Applying
$\theta$ to $c(z)\theta^i$ on the left yields
$zc'(z)\theta^i+c(z)\theta^{i+1}$. Induction gives
$c_{k,k+4}(z)=1-z$ for every $k$. Since $z_\psi\ne1$, each form solves
for $X_{\psi,k+4}$ over $B$ in terms of variables with smaller index
at the same parameter. Eliminating these variables in increasing order
identifies the quotient by the displayed forms with the polynomial ring
on $X_{\psi,j}$ for $j\le\min(3,h_\psi)$. Evaluation on these remaining
variables is injective by Theorem~\ref{th:values}. This proves equality
of ideals and gives the asserted fraction field. Finally
$\theta^j=z^j(d/dz)^j+\sum_{i<j}a_{j,i}(z)(d/dz)^i$ with
$a_{j,i}\in\Q[z]$, by the same product rule. At $z_\psi\ne0$ this
triangular change of coordinates is invertible over $B$ in every order.
\end{proof}

There is also an exact count of the periods needed beyond a single
branch. With the branches $F_i$ and the hypotheses of
Corollary~\ref{cor:tenbranches}, let $J_S$ be the field generated over
$B$ by the four entries of the first branch at each of the $r$ arguments.
The full period field is purely transcendental of degree $6r$ over
$J_S$. Indeed the basis in that corollary starts with the $4r$ generators
of $J_S$. Its remaining entries come from $F_2,F_3,F_4$, with three,
two and one entries per argument, respectively. A polynomial relation
over $J_S$ among those entries would, after clearing denominators,
give a relation over $B$ among members of the full basis.

\section{Algebraic cycles on products and auxiliary factors}\label{sec:tate}

Let $K\subset\qb$ be a number field, $\ell$ a prime and $Z$ a smooth projective variety over $K$. Write
\[
 H_\ell^i(Z)=H^i_{\et}(Z_{\qb},\Q_\ell),\qquad
 \mathcal T^a_{K,\ell}(Z)=\big(H_\ell^{2a}(Z)(a)\big)^{\Ga_K}.
\]
The rational cycle surjectivity assertion for this fixed subspace is Tate's conjecture \cite[Conjecture~1]{CyTate}. Write $\mathrm{CH}^a(Z)$ for the group of codimension-$a$ algebraic cycles over $K$ modulo rational equivalence. We use cup product on a single variety. Write $\boxtimes$ for exterior product on distinct factors, $[D]$ for the twisted cycle class of a cycle $D$, and $\operatorname{Tr}_Z$ for the trace on top cohomology with twist $\dim Z$. We use comparison, K\"unneth, Poincar\'e duality and the compatibility of cycle classes with products, pullbacks and proper pushforwards as in \cite[\S1]{CyDeligne} and \cite[\S\S21--24]{MilEt}. Fix a nonempty finite set $S\subset\Q\setminus\{0,1\}$ and put
\[
 X=\prod_{\psi\in S} W_\psi^{m_\psi},\qquad m_\psi\ge1.
\]
We use the same letter for a variety and its base change to $K$ when the base is clear. In this section $V_\psi,G_S,M_S,D_S$ in an \'etale calculation denote the groups or spaces at the prime $\ell$. Theorem~\ref{th:all-ell} makes the third cohomologies of distinct fibres independent under
the derived group. The diagonal between two copies of a single fibre supplies the inverse
of its alternating form. Together with the boundary classes these facts determine the algebra generated by cycle classes,
including its behaviour over finite extensions of $K$.

\begin{proof}[Proof of Theorem~\ref{th:tate}]
By Theorem~\ref{th:all-ell} the joint closure over $K$ is $M_S$.
Fix $W=W_\psi$ and let $i_D:D\hookrightarrow W$ run through its boundary surfaces.
In the proof of Lemma~\ref{lem:bd} the restriction
$H_\ell^4(W)(2)\to\bigoplus_D H_\ell^4(D)(2)$ is injective.
For each $D$ the trace on $H_\ell^4(D)(2)$ is an isomorphism since $D$ is smooth,
projective and geometrically connected. The projection formula now gives
\[
 \operatorname{Tr}_W(v\cup[D])=\operatorname{Tr}_D(i_D^*v),\qquad
 \operatorname{span}\{[D]\}^{\perp}=\bigcap_D\ker i_D^*=0 .
\]
Thus the boundary classes span $H_\ell^2(W)(1)$ by duality. For an ample class
$h$ over $\Q$, hard Lefschetz applied to a very ample multiple
\cite[Theorem~4.1.1]{CyWeilII} gives
\[
 h\cup-:H_\ell^2(W)(1)\xrightarrow{\ \sim\ }H_\ell^4(W)(2).
\]
The unit and $h^3$ span degrees zero and six with their respective twists, since $\operatorname{Tr}_W(h^3)=\deg(h^3)>0$. Choose bases $\alpha_{u,i}$ from these cycles in degree $2u$ with twist $u$, for $0\le u\le3$. For each $u$ form the intersection matrix $M^{(u)}_{ij}=\operatorname{Tr}_W(\alpha_{u,i}\cup\alpha_{3-u,j})$. It has integer entries and is invertible by duality. Thus
\[
 \beta_{u,i}=\sum_j ((M^{(u)})^{-1})_{ji}\alpha_{3-u,j},
 \qquad
 \operatorname{Tr}_W(\alpha_{u,k}\cup\beta_{u,i})=\delta_{ki}
\]
give complementary bases made of rational combinations of cycles over $\Q$. The same matrices and bases work in rational Betti cohomology by comparison. The Hodge numbers and duality give the vanishing in odd degrees other than three.

Write $p_1,p_2$ for the projections of $W\times W$. To a class
$\Theta\in H_\ell^6(W\times W)(3)$ associate
$\Theta_*v=(p_2)_*(p_1^*v\cup\Theta)$. By the projection formula and integration along the first factor,
\[
 \begin{aligned}
 [\Delta_W]_*v&=v,\\
 (\beta_{u,i}\boxtimes\alpha_{u,i})_*v
 &=\begin{cases}
 \operatorname{Tr}_W(v\cup\beta_{u,i})\alpha_{u,i}&\deg v=2u,\\
 0&\deg v\ne2u .
 \end{cases}
 \end{aligned}
\]
Consequently the correspondence
\[
 \Pi_{3,\psi}=[\Delta_W]-\sum_{u=0}^3\sum_i\beta_{u,i}\boxtimes\alpha_{u,i}
\]
acts by the identity on $V_\psi$ and by zero on all other degrees. By duality its component in
$(H_\ell^{6-d}(W)\otimes H_\ell^d(W))(3)$ is determined by this action on $H_\ell^d(W)$.
Trivialize the Tate line temporarily and take a basis $(e_a)$ of $V_\psi$ with
$J'_{ab}=\operatorname{Tr}_W(e_a\cup e_b)$. Then
\[
 \Pi_{3,\psi}=\sum_{a,b}c_{ab}e_a\boxtimes e_b,\qquad
 \sum_{a,b}J'_{sa}c_{ab}e_b=e_s,\qquad (c_{ab})=(J')^{-1}.
\]
Here $p_1^*e_s$ occurs on the left, fixing the sign in odd degree.
Thus $\Pi_{3,\psi}$ realizes the inverse pairing in $(V_\psi\otimes V_\psi)(3)$.

Decompose $H_\ell^d(X)$ by K\"unneth and the even bases above. For a summand with
total even degree $2u$ and $n_\psi$ middle positions of type $\psi$, set
$n=\sum_\psi n_\psi$. The summand $R$ and its invariants are
\[
 \begin{aligned}
 R&=\Q_\ell(-u)\otimes\bigotimes_{\psi\in S} V_\psi^{\otimes n_\psi},
       & d&=2u+3n,\\
 R^{D_S}&=\Q_\ell(-u)\otimes\bigotimes_{\psi\in S}
      (V_\psi^{\otimes n_\psi})^{\Sp(V_\psi)} .
 \end{aligned}
\]
Indeed each factor acts on its own tensor positions and fixes the remaining ones.
An odd $n_\psi$ gives zero by $-I\in\Sp(V_\psi)$, in particular whenever $d$ is odd.

For $n_\psi$ even, the first fundamental theorem for the symplectic group
\cite[Theorem~6.1A]{CyWeyl}, in the diagram form of Brauer \cite{CyBrauer}
and Rubey--Westbury \cite[Theorem~2.2]{RW}, spans the fixed space by complete
pairings. This statement passes from a rational symplectic basis to $\Q_\ell$. Indeed, for a representation $U$ with coaction $\delta$, the kernel
$\ker(u\mapsto\delta(u)-u\otimes1)$ commutes with field extension.
For each perfect matching $\mathcal M_\psi$ on the positions of type $\psi$, let
$p_{st}$ be projection to positions $s<t$ in a matched pair. With $p_e$ the projection
to an even position carrying a class $\alpha_e$, the classes
\[
 \prod_{e}p_e^*\alpha_e\ \cup\
 \prod_{\psi\in S}\prod_{\{s,t\}\in\mathcal M_\psi}p_{st}^*\Pi_{3,\psi},
 \qquad
 \sum_e\operatorname{codim}\alpha_e+3\sum_\psi|\mathcal M_\psi|
 =u+\tfrac32 n
\]
give the pairing tensors up to the sign of the permutation of odd factors.
All are defined over $\Q$.

If $d=2a$, then $n$ is even and the twist on the middle factors is
\[
 \chi_\ell^{a-u}=\chi_\ell^{3n/2}=(\chi_\ell^{-3})^{-n/2}
                =\nu^{-n/2}.
\]
Thus the action on $R(a)$ extends algebraically to $M_S$.
By density its Galois invariants are $D_S$-invariant. Conversely each
$D_S$-invariant is a linear combination of the displayed algebraic classes of
codimension $a$. Hence
\begin{equation}\label{eq:cycleinvariants}
 H_\ell^{2a+1}(X)^{D_S}=0,\qquad
 \big(H_\ell^{2a}(X)(a)\big)^{D_S}=\mathcal T^a_{K,\ell}(X).
\end{equation}
The expression for $\Pi_{3,\psi}$ gives the stated generators.
\end{proof}

\begin{cor}[Dimension in each codimension]\label{cor:tatecount}
Set $b_0=1$ and $b_n=0$ for odd $n$. For even $n>0$ let $b_n$ count the perfect matchings of $n$ labelled cyclically ordered points in which no three chords cross pairwise in their interiors. Then
\[
 \sum_a\dim_{\Q_\ell}\mathcal T^a_{K,\ell}(X)\,T^a=
 \prod_{\psi\in S}
 \left(\sum_{i=0}^{\lfloor m_\psi/2\rfloor}
 \binom{m_\psi}{2i}\, b_{2i}\,T^{3i}
 (1+101T+101T^2+T^3)^{m_\psi-2i}\right).
\]
\end{cor}
\begin{proof}
By Theorem~\ref{th:tate}, we can compute the dimension in each degree by counting the corresponding invariant tensors.
For the defining representation of $\Sp_4$ these matchings give a basis by \cite[Theorems~2.13 and 2.18]{RW}. In their definition of a three-crossing the endpoints in order are $i_1<i_2<i_3<j_1<j_2<j_3$, paired as $(i_s,j_s)$. This is equivalent to pairwise interior crossing on the circle, since the endpoints of any two chords must alternate. For each $\psi$, choose the $2i$ middle positions in $\binom{m_\psi}{2i}$ ways. They contribute $b_{2i}$ basis vectors in codimension $3i$. Each remaining position contributes the even Betti numbers $1,101,101,1$ in codimensions $0,1,2,3$. Different choices of middle positions lie in distinct K\"unneth summands. Summing over $i$ and multiplying over $\psi$ gives the formula by \eqref{eq:cycleinvariants}.
\end{proof}

If each fibre occurs once, Theorem~\ref{th:tate} gives generation by
pullbacks of divisors alone. In Corollary~\ref{cor:tatecount}, setting
each $m_\psi=1$ leaves only $i=0$ in every factor. Thus the polynomial
of Tate dimensions is $(1+101T+101T^2+T^3)^r$. Evaluating at $T=1$
gives total dimension $204^r$ over $\Q_\ell$, over every number field
and for every coefficient prime.

For $W_x\times W_y$ with $x\ne y$, the coefficient of $T^3$ is $2+2\cdot101^2=20\,404$. For $W_x^2$ one adds $b_2=1$ from the middle diagonal. For six middle positions of one fibre there are $5\cdot3\cdot1=15$ perfect matchings. Exactly one has three pairwise crossing chords, since each point must be paired with its opposite. Thus $b_6=14$ and the complete pairings have exactly one independent relation. These counts require no period input.

\begin{theorem}[Tate classes with auxiliary factors]\label{th:relative-tate}
Suppose $Y$ is smooth projective over $K$ and each $H_\ell^i(Y)$ is an allowed auxiliary of Theorem~\ref{th:rel}. Exterior product induces, in every codimension $j$, an isomorphism
\[
 \bigoplus_{a+b=j}\mathcal T^a_{K,\ell}(X)\otimes_{\Q_\ell}
                  \mathcal T^b_{K,\ell}(Y)
     \xrightarrow{\ \sim\ }\mathcal T^j_{K,\ell}(X\times Y).
\]
The rational $\ell$-adic cycle map is surjective in all codimensions on $X\times Y$ if and only if it is so on $Y$.
\end{theorem}
\begin{proof}
For the K\"unneth summand
$R_d=(H_\ell^d(X)\otimes H_\ell^{2j-d}(Y))(j)$, adjoin all $H_\ell^i(Y)$
and $\Q_\ell(-1)$ to the mirror systems. By Theorem~\ref{th:tate} the even terms of each
fibre are sums of Tate lines. Thus the action on every $R_d$ extends to this joint
algebraic group. Theorem~\ref{th:rel} puts $D_S$ in the group acting trivially on
$Y$ and $\Q_\ell(-1)$, whence by \eqref{eq:cycleinvariants}
\[
 R_d^{\Ga_K}\subseteq R_d^{D_S}
 =\begin{cases}
 0 & d\ \text{odd},\\
 \mathcal T^a_{K,\ell}(X)\otimes H_\ell^{2b}(Y)(b)
     & d=2a,\ b=j-a.
 \end{cases}
\]
On the last line $\Ga_K$ acts trivially on the first factor. Taking its fixed
vectors replaces the second factor by $\mathcal T^b_{K,\ell}(Y)$, giving the
asserted isomorphism by direct sum.

Exterior products and Theorem~\ref{th:tate} give surjectivity on $X\times Y$
from surjectivity on $Y$. Conversely let $h_X$ be ample over $K$, $d_X=\dim X$,
$z_X=h_X^{d_X}/\deg(h_X^{d_X})$, and $p_X,p_Y$ the projections.
For $\eta\in\mathcal T^b_{K,\ell}(Y)$ take a cycle $Z_\eta$ with
$\Q_\ell$-coefficients representing $1\boxtimes\eta$. The projection formula gives
\[
 \big[(p_Y)_*(p_X^*z_X\cdot Z_\eta)\big]
  =(p_Y)_*\big([z_X]\boxtimes\eta\big)
  =\operatorname{Tr}_X([z_X])\,\eta=\eta .
\]
\end{proof}

\subsection{Rational Hodge classes under the period input}

Write $H_{\mathrm B}^i(Z)=H^i(Z(\C),\Q)$ and let $H^{p,q}(Z)$ denote its complex Hodge component in degree $p+q$. Set
\[
 \mathcal H^a(Z)=H_{\mathrm B}^{2a}(Z)\cap H^{a,a}(Z)
\]
inside complex cohomology. We use the rational Hodge conjecture in the form stated in \cite{CyHodge}. For a product of the mirror fibres let $D_{\mathrm B}$ be the product of the rational symplectic groups of their third Betti cohomologies, one per distinct parameter. It acts on all copies of each middle term and trivially on even terms of the individual fibres. Let $\mathcal C^a(X)$ be the rational span in $H_{\mathrm B}^{2a}(X)$ of the products of the generators in Theorem~\ref{th:tate} of total codimension $a$. The correspondence and invariant tensor calculations in its proof over $\Q$ give
\begin{equation}\label{eq:bettiinvariants}
 H_{\mathrm B}^{2a+1}(X)^{D_{\mathrm B}}=0,\qquad
 H_{\mathrm B}^{2a}(X)^{D_{\mathrm B}}=\mathcal C^a(X)
          \subseteq\mathcal H^a(X).
\end{equation}
The inclusion follows from the Hodge type $(a,a)$ of a codimension-$a$ cycle \cite[Example~2.1(a)]{CyDeligne}. Its converse requires an additional argument.

\begin{theorem}[Hodge classes with auxiliary factors]\label{th:relative-hodge}
Let $Y$ be as in Theorem~\ref{th:relative-tate} at $\ell=2$. Assume Hypothesis~\ref{hyp:mp} for the joint sum of the mirror systems, the Tate line and the cohomologies of $Y$. Then exterior product gives
\[
 \mathcal H^j(X\times Y)
   =\bigoplus_{a+b=j}\mathcal C^a(X)\otimes_{\Q}\mathcal H^b(Y).
\]
In particular the rational Hodge conjecture for $X_\C\times Y_\C$ is equivalent to that for $Y_\C$.
\end{theorem}
\begin{proof}
Write $X=\prod_{i=1}^{k}W_{\psi_i}$ allowing repetitions. In rational Betti and
algebraic de Rham bases let $P_Y^a$ be comparison in degree $a$ on $Y$.
By the even cycle bases of Theorem~\ref{th:tate} and Section~\ref{sec:period},
comparison in degree $2j$ on the product is
\[
 P_{\rm tot}=\bigoplus_{\sum_i d_i+a=2j}
 \left(\bigotimes_{i=1}^k P_{\psi_i}^{d_i}\right)\otimes P_Y^a,\qquad
 P_{\psi}^{d}=
 \begin{cases}
 \tau^{d/2}I&d=0,2,4,6,\\
 P_\psi&d=3.
 \end{cases}
\]
The superscript denotes cohomological degree. Zero summands are omitted.
Every entry is a polynomial over $\qb$ in the entries of the joint comparison of the hypothesis.

Take $\xi\in\mathcal H^j(X\times Y)$.
Write $F^\bullet_{\dR}$ for the decreasing algebraic de Rham filtration and $F^\bullet$ for its image under comparison with complex coefficients. This is the Hodge filtration \cite[\S1]{CyDeligne}. Since $\xi$ has type $(j,j)$,
\[
              P_{\rm tot}^{-1}\xi\in F_{\dR}^j\otimes_{\qb}\C .
\]
Choose a matrix $Q_j$ whose rows are a $\qb$-basis of the annihilator of $F_{\dR}^j$. Because the coordinates of $\xi$ are rational, the equations
\[
 Q_j\operatorname{adj}(P_{\rm tot})\xi=0
 \qquad\big(\operatorname{adj}(P_{\rm tot})=(\det P_{\rm tot})P_{\rm tot}^{-1}\big)
\]
are polynomial over $\qb$ in the required entries. The determinant is nonzero, so these equations are equivalent to the displayed filtration condition.

By Theorem~\ref{th:rel}, the symplectic product acts with identity on $Y$ and the Tate line. In Betti bases the pairing identifies this product with $D_{\mathrm B}$ as in \eqref{eq:polar}. Let $\rho_{\rm tot}$ be its rational representation on degree $2j$ of the product. If $P_\psi$ is replaced by $g_\psi P_\psi$ for $g=(g_\psi)\in D_{\mathrm B}(\C)$, the tensor description of $P_{\rm tot}$ replaces $P_{\rm tot}$ by $\rho_{\rm tot}(g)P_{\rm tot}$. This matrix remains invertible. Hypothesis~\ref{hyp:mp} preserves the polynomial equations, hence
\[
 Q_jP_{\rm tot}^{-1}\rho_{\rm tot}(g)^{-1}\xi=0.
\]
Applying $P_{\rm tot}$ to the filtration condition for each such $g$ gives
\[
 L=\operatorname{span}_{\C}\{\rho_{\rm tot}(g)^{-1}\xi:
                         g\in D_{\mathrm B}(\C)\}\subseteq F^j .
\]
The subspace $L$ is stable under the group because left multiplication permutes the orbit. It is also stable under complex conjugation on Betti coordinates, because $\overline{\rho_{\rm tot}(g)^{-1}\xi}=\rho_{\rm tot}(\bar g)^{-1}\xi$ and the group is defined over $\Q$. Hence $L\subseteq\overline{F^j}$ as well. By purity,
\[
 L\subset F^j\cap\overline{F^j}
       =\bigoplus_{\substack{p+q=2j\\p,q\ge j}}H^{p,q}(X\times Y)
       =H^{j,j}(X\times Y).
\]

For $|\lambda|=1$ let $h(\lambda)$ act on type $(p,q)$ by $\lambda^{p-q}$. It fixes $L$ pointwise since $L\subseteq H^{j,j}$. On K\"unneth tensors the exponents add. The action on $X$ comes from $h_X(\lambda)\in D_{\mathrm B}(\C)$, since every even class on each fibre has equal Hodge indices and its middle pairing is zero unless the two types sum to $(3,3)$. Write $h_Y(\lambda)$ for the action on the $Y$ positions, extended by the identity on $X$. Then
\[
 h(\lambda)=\rho_{\rm tot}(h_X(\lambda))h_Y(\lambda),\qquad
 h_Y(\lambda)\rho_{\rm tot}(g)=\rho_{\rm tot}(g)h_Y(\lambda).
\]

Let $N$ be the kernel of the action of $D_{\mathrm B,\C}$ on $L$, a closed normal subgroup. For any $g$, the commutator $h(\lambda)\rho_{\rm tot}(g)h(\lambda)^{-1}\rho_{\rm tot}(g)^{-1}$ restricts to the identity on $L$, since $\rho_{\rm tot}(g)$ preserves $L$. Using the preceding identities on the ambient space cancels $h_Y(\lambda)$ and gives
\[
 h_X(\lambda)g h_X(\lambda)^{-1}g^{-1}\in N .
\]
This cancellation requires no separate stability assumption on $L$ for the action of $Y$. Differentiating in $g$ at the identity, using $g=1+\epsilon T$ with $\epsilon^2=0$, gives
\[
  \big(\operatorname{Ad}(h_X(\lambda))-1\big)
     \Lie(D_{\mathrm B,\C})\subseteq\Lie(N).
\]
Choose $\lambda$ of infinite order. In each defining space the eigenvalues of $h_X(\lambda)$ are $\lambda^3,\lambda,\lambda^{-1},\lambda^{-3}$ by the Hodge numbers. For a nonzero vector $v$ in the first eigenline, the rank-one operator $N_v$ of Section~\ref{sec:rel} satisfies $\operatorname{Ad}(h_X(\lambda))N_v=N_{\lambda^3v}=\lambda^6N_v$. Taking this tangent in a single factor shows $\Lie(N)$ contains a nonzero element supported just there. Normality and the adjoint calculation of Section~\ref{sec:rel} give the whole Lie algebra of this factor. Repeating for every factor gives $\Lie(N)=\Lie(D_{\mathrm B,\C})$. Smoothness and connectedness of the ambient group imply $N=D_{\mathrm B,\C}$. In particular $\xi\in L$ is fixed.

The K\"unneth projections are rational, preserve Hodge types and commute with $D_{\mathrm B}$. The rational fixed spaces in \eqref{eq:bettiinvariants} commute with scalar extension by the coaction argument in Theorem~\ref{th:tate}. Hence only even degrees on $X$ occur. In a summand of bidegree $(2a,2b)$ with $a+b=j$ write the projected class as $\sum_i c_i\boxtimes\eta_i$ in a rational basis $c_i$ of $\mathcal C^a(X)$, with $\eta_i\in H_{\mathrm B}^{2b}(Y)$. Each $c_i$ has type $(a,a)$. For every $p+q=2b$ with $p\ne q$, the component of type $(a+p,a+q)$ must vanish, so
\[
 \sum_i c_i\boxtimes\eta_i^{p,q}=0 .
\]
Independence over $\C$ gives $\eta_i^{p,q}=0$ for every $i$, hence $\eta_i\in\mathcal H^b(Y)$. Conversely every indicated product has type $(j,j)$. Directness follows from K\"unneth. If the classes on $Y_\C$ are algebraic, the formula expresses all classes on the product by rational exterior products of cycles. In the reverse direction apply the degree-one zero-cycle construction of Theorem~\ref{th:relative-tate} to a rational cycle representing $1\boxtimes\eta$ over $\C$, now using Betti comparison and rational coefficients throughout.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:hodge}]
Take $Y=\operatorname{Spec}K$ in Theorem~\ref{th:relative-hodge}. Its only cohomology is the unit in degree zero, for which comparison is the identity. Adjoining the constant block $1$ changes neither the algebraic group nor the orbit implication, since that entry can be replaced by $1$ in any polynomial. The formula reduces to $\mathcal H^j(X)=\mathcal C^j(X)$.
\end{proof}

The two product formulas identify classes from $Y$ with the summands of degree zero in $X$. For instance they apply to a product of curves, surfaces and abelian varieties by Corollary~\ref{cor:aux}. The surjectivity conclusions for such a product still require the corresponding algebraicity assertion on the auxiliary factor. In the proof of Theorem~\ref{th:relative-hodge}, Hypothesis~\ref{hyp:mp} enters precisely in extending the filtration identity to the symplectic orbit.

\appendix
\renewcommand{\thesubsection}{\thesection.\roman{subsection}}

\section{Complete separation when one parameter is even}\label{sec:even}

We give an arithmetic test valid on the entire even residue class, without a height restriction. Its main ingredient is a scalar attached to the Hodge plane and crystalline Frobenius. It is unchanged by a sign twist, including the possible unramified quadratic twist at two.

\begin{theorem}[The even residue class]\label{th:even}
Let $x,y\ge2$ be distinct integers. If at least one of them is even, then
$G_{\{x,y\}}=M_{\{x,y\}}$. Consequently any nonempty finite family of integers at least two with full joint group can be enlarged by any finite set of positive even parameters. In particular, every nonempty finite set of positive even parameters has full joint group over every number field.
\end{theorem}

\subsection{Opposite parity via the residual quintic}

\begin{lemma}\label{lem:opposite}
For integers $x,y\ge2$ of opposite parity one has $G_{\{x,y\}}=M_{\{x,y\}}$.
\end{lemma}
\begin{proof}
\emph{Step 1.} \emph{Inertia actions.}

Suppose $x$ is even and $y$ is odd. The individual groups are full by Propositions~\ref{prop:generic} and~\ref{prop:51}. If $y=51$, then $[L_y:\Q]\le24$ by Lemma~\ref{lem:girr}, whereas $\Gal(L_x/\Q)=S_5$ by Lemma~\ref{lem:g}. The second test in Proposition~\ref{prop:joint} applies. Otherwise a proper joint group would imply $L_x=L_y$ by that proposition and $d_x=d_y$ by Lemma~\ref{lem:g}. Both quintics have group $S_5$. Their permutation actions on roots agree up to relabeling because every automorphism of $S_5$ is inner. In this case one can see the latter fact directly. Transpositions form the unique class of involutions of size ten. Among them the five stars of four edges at a vertex are precisely the sets of four pairwise noncommuting transpositions. Indeed, after choosing two intersecting edges, a third avoiding their common endpoint must complete the triangle. No fourth distinct edge meets all three sides. Permuting these stars determines every edge by its endpoints. Hence the two actions have the same inertia orbit sizes at two.

\emph{Step 2.} \emph{The even parameter.} Use $v_2(2)=1$ also in an algebraic closure. Work over the maximal unramified extension of $\Q_2$. A root of valuation $c/d$ in lowest terms has inertia orbit of size divisible by $d$. Its orbit size is its degree over this henselian field, and the norm has integral valuation equal to the degree times $c/d$. The Newton polygon gives one valuation per unit of horizontal length, equal to the negative slope. For the Newton polygon criterion see \cite{RobAr}. Order the five root valuations increasingly. The coefficient of degree $5-j$ is, up to sign, the sum of products of $j$ roots, so its valuation is at least the sum of the first $j$ valuations. Equality holds at $j=0,5$ and at each strict break, because the least term there is unique. This proves the polygon rule. The coefficient points of $g_x$ are $(0,2),(1,v_2(x)),(5,0)$. For $v_2(x)\ge2$ the Newton polygon of $g_x$ has one segment of slope $-2/5$, forcing a single inertia orbit of size five. For $v_2(x)=1$ there are four roots of valuation $1/4$ and one of valuation one, forcing an orbit of size four. In each case the roots of a given valuation are stable as a set under inertia, which forces the stated orbit size.

\emph{Step 3.} \emph{The odd parameter.} The representative $5(1-x^5)$ is a unit. For $y$ odd, $\Phi_5(y)\equiv1\bmod2$, so
\[
 e:=v_2(y-1)=v_2(5(1-y^5))\equiv v_2(5(1-x^5))=0\pmod2.
\]
In particular $e\ge2$. In the coordinate $T=X-1$ we have
\[
 g_y(1+T)=T^5+5T^4+10T^3+10T^2+5(1-y)T+5(1-y).
\]
The coefficient valuations in increasing order of degree are $e,e,1,1,0,0$. The lower hull has vertices $(0,e),(2,1),(4,0),(5,0)$ when $e\ge4$. At $e=2$ the first three points become collinear. For $e\ge4$ the root valuations are zero once, $1/2$ twice and $(e-1)/2$ twice. For $e=2$ there is one unit root and four roots of valuation $1/2$. In the latter case choose $\varpi^2=2$. Putting $c=5(1-y)/4$, an odd integer, gives
\begin{align*}
 \tfrac14g_y(1+\varpi Z)&=\varpi Z^5+5Z^4+5\varpi Z^3+5Z^2+c\varpi Z+c\\
 &\equiv Z^4+Z^2+1=(Z^2+Z+1)^2\pmod{\varpi}.
\end{align*}
The two residue roots occur twice each among the four integral roots after this rescaling. Indeed, for the single nonintegral root $Z_0$ the factor $\varpi(Z-Z_0)$ reduces to a nonzero constant since $v_2(\varpi Z_0)=0$. The other four factors are monic and integral. To avoid a choice of sign for $\varpi$, use $T^2/2=Z^2$ on these four roots. Squaring is injective in the residue field, so the two residue classes still have multiplicity two. Inertia fixes the residues of these rational expressions. All its orbits thus have size at most two in either case, a contradiction.
\end{proof}

\subsection{A scalar of the filtered Frobenius module}

For a four-dimensional symplectic $\Q_2$-space with linear Frobenius $\varphi$ and a plane $P$ with ordered basis $v_0,v_1$, define the matrix $M=(M_{ij})_{0\le i,j\le1}$ and the scalar
\[
 M_{ij}=\langle v_i,\varphi v_j\rangle,\qquad
 \mathcal J(P,\varphi)=\frac{\det M}{(M_{01}-M_{10})^2}
 \quad\text{when }M_{01}\ne M_{10}.
\]
A basis change by $C$ sends $M$ to $C^{\mathsf t}MC$, multiplying $M_{01}-M_{10}$ by $\det C$, since $C^{\mathsf t}(M-M^{\mathsf t})C=(\det C)(M-M^{\mathsf t})$. The determinant of $M$ is multiplied by $(\det C)^2$, so the condition of definition and the quotient are basis independent. Rescaling the form or $\varphi$ multiplies every entry by the same scalar. Thus $\mathcal J$ is intrinsic and survives both operations.

For an even integer parameter $\xi$ the model in Section~\ref{sec:toric} has good reduction at two since $\xi^5-1$ is a unit. A proper joint group for two even parameters gives a sign twist by Lemma~\ref{lem:pair}. As explained after Proposition~\ref{pr:transfer}, this local sign line embeds into the crystalline Hom of the two good fibres, hence is crystalline and unramified. Its filtration has its sole jump at zero and its Frobenius is $\pm1$. Crystalline comparison therefore gives, after extending coefficients if needed, a filtered isomorphism preserving the pairing up to scalar and identifying Frobenius up to sign. Hence it identifies $\mathcal J$ on the Hodge planes whenever defined. By Lemma~\ref{lem:fermat-quot} the calculation may be made on the invariant summand of $X_\xi$.

\subsection{Horizontal coordinates at two}

We use $\omega(\xi)$, $f_j(\xi)$, $h_j$ and $\varepsilon_j$ from Lemma~\ref{lem:fermat-series}.
Let $\Z_2\langle z\rangle$ denote the ring of power series with integral coefficients tending to zero $2$-adically. Let $s_2(n)$ count binary ones. Legendre's formula gives $v_2(n!)=n-s_2(n)$. After pulling $\xi^j$ out of $f_j$ and setting $\xi=2z$, the coefficient of $z^{5m}$ in $h_j(2^5z^5)$ has valuation
\begin{align*}
 &5m+v_2(j!)-v_2((j+5m)!)+5\sum_{a=0}^{m-1}v_2(j+1+5a)\\
 &\quad=s_2(j+5m)-s_2(j)+5\sum_{a=0}^{m-1}v_2(j+1+5a).
\end{align*}
It tends to infinity because the factors alternate in parity. For $m=1$ the four valuations are $2,6,2,9$, respectively. For $m\ge2$ the sum contains at least one even factor and $s_2(j)\le2$, so all are at least two. Thus
\begin{equation}\label{eq:even-unit}
 f_j(2z)=(2z)^j(1+4C_j(z)),\qquad C_j\in\Z_2\langle z\rangle .
\end{equation}
The identity is one of series, so removing the factor $\xi^j$ involves no division at a point of the disc.

\subsection{The exact valuations of Frobenius}

Specialize Lemma~\ref{lem:fermat-frob} to $p=2$. For $\sigma_2$ with successive images $(1,3,0,2)$ we have
\begin{equation}\label{eq:even-frob}
 \varphi\varepsilon_j=\lambda_j\varepsilon_{\sigma_2(j)},\qquad
 (v_2(\lambda_0),v_2(\lambda_1),v_2(\lambda_2),v_2(\lambda_3))=(3,3,0,0).
\end{equation}
In fact $v_2(j!)$ for $j=0,1,2,3$ is $0,0,1,1$, so adding $v_2(\sigma_2(j)!)-v_2(j!)$ to $3-j$ gives the displayed list. Apply the multiplier $2^3$ to the pairs $(0,3)$ and $(1,2)$. Since the images are $(1,2)$ and $(3,0)$, respectively, we get
\[
 -3\lambda_0\lambda_3=8,\qquad -\lambda_1\lambda_2=-24.
\]
\subsection{Two isometries on the even disc}

Set $v_0=\omega(\xi)$, $v_1=\nabla_{\partial_\xi}\omega(\xi)$, so in the horizontal trivialization $v_1$ has coefficients $f_j'(\xi)$. Put $W_{ij}=f_i f_j'-f_i'f_j$ for $i<j$. From \eqref{eq:even-unit}, for $k=1,2$,
\[
 W_{ij}(2^kz)=(2^kz)^{i+j-1}
       \big(j-i+4B_{ij,k}(z)\big),\qquad B_{ij,k}\in\Z_2\langle z\rangle.
\]
Indeed put $U_j=1+4C_j(2^{k-1}z)$ and write $\partial=z\,d/dz$. This operator corresponds to $\xi\,d/d\xi$ and preserves the integral restricted ring, since it multiplies the coefficient of $z^n$ by $n$. The parenthesis in the formula for $W_{ij}$ is
\[
 (j-i)U_iU_j+U_i\partial U_j-(\partial U_i)U_j\equiv j-i\pmod4 .
\] In particular the minor $W_{01}$ is a unit. The vectors $v_0,v_1$ are independent and belong to $\operatorname{Fil}^2$ by Griffiths transversality \cite{GriffDiscs}. This filtration step has dimension two, so they form a basis.

In the expression $\langle v,\varphi w\rangle$ for arbitrary vectors the coefficient at $(i,j)$ is $\lambda_j\langle\varepsilon_i,\varepsilon_{\sigma_2(j)}\rangle$. By Lemma~\ref{lem:fermat-frob} the nonzero entries are
\[
 (0,1):\lambda_1,\qquad (1,3):-3\lambda_3,\qquad
 (2,0):3\lambda_0,\qquad (3,2):-\lambda_2 .
\]
Write $b_i$ for these coefficients in row order $0,1,2,3$, and let $r$ send the respective rows to columns $1,3,0,2$. Let $A$ have columns $v_0,v_1$ in the residue basis, and let $B$ have entries $B_{i,r(i)}=b_i$ and zeros elsewhere. Then $M=A^{\mathsf t}BA$. Extend $W_{ij}$ by $W_{ji}=-W_{ij}$ for $i<j$. Expanding the alternating part and applying Cauchy--Binet to the determinant give
\[
 M_{01}-M_{10}=\sum_i b_iW_{i,r(i)},\qquad
 \det M=\sum_{i<j} b_i b_j W_{ij} W_{r(i),r(j)} .
\]
Consequently $D=M_{01}-M_{10}$ and $\det M$ are given by
\begin{align*}
 D&=\lambda_1 W_{01}-3\lambda_3 W_{13}-3\lambda_0 W_{02}+\lambda_2 W_{23},\\
 \det M&=-3\lambda_1\lambda_3 W_{01}W_{13}-3\lambda_1\lambda_0 W_{02}W_{01}
          -48 W_{03}W_{12}\\
       &\hspace{8mm}{}-3\lambda_3\lambda_2 W_{13}W_{23}-3\lambda_0\lambda_2 W_{23}W_{02}.
\end{align*}
The middle coefficient is $-\lambda_1\lambda_2+9\lambda_3\lambda_0=-48$. Its extra factor of two is useful at the edge of the disc.

By the coefficient valuation of a restricted series we mean the minimum of the valuations of its coefficients, with $+\infty$ for the zero series. For $W_{ij}(2^kz)$ it is $k(i+j-1)+v_2(j-i)$, since $j-i$ takes only the values one, two or three and the correction is divisible by four. At $\xi=2^kz$ the four terms of $D$ have coefficient valuations at least $3,1+3k,4+k,4k$, respectively, with $D/8\equiv1\bmod2$ in the restricted ring. For the five terms of the determinant the corresponding lower bounds are
\[
 4+3k,\quad 7+k,\quad 4+4k,\quad 1+7k,\quad 4+5k .
\]
For $k=1$ only the first can attain seven, and its reduction after division by $2^7$ is $z^3$. For $k=2$ only the second can attain nine, and its reduction after division by $2^9$ is $z$. Since $D/8=1+2E$ for $E\in\Z_2\langle z\rangle$, the inverse $\sum_{n\ge0}(-2E)^n$ converges in this ring and also reduces to one. Write $\mathcal J(\xi)$ for $\mathcal J(\operatorname{Fil}^2,\varphi)$ at $\xi$. For $a=7,9$ the identity
\[
 \mathcal J(2^kz)/2^{a-6}=(\det M/2^a)(D/8)^{-2}
\]
holds with $M,D$ evaluated at $2^kz$, where the left side denotes the scalar on the Hodge plane at that parameter. The unit $D/8$ shows that $\mathcal J(\xi)$ is defined everywhere on the even disc and
\begin{equation}\label{eq:even-isometry}
 \frac{\mathcal J(2z)}2\equiv z^3\bmod2,\qquad
 \frac{\mathcal J(4z)}8\equiv z\bmod2
 \quad\text{in }\Z_2\langle z\rangle.
\end{equation}
These are coefficientwise congruences, stronger than congruences of values.

\begin{proof}[Proof of Theorem~\ref{th:even}]
Apply \eqref{eq:fd-diff}. For the first normalized series in \eqref{eq:even-isometry}, at two distinct odd inputs $z,w$ the divided difference is congruent to $z^2+zw+w^2=1\bmod2$. For the second series all divided differences are congruent to one on the whole of $\Z_2$. In particular,
\[
 v_2(\mathcal J(x)-\mathcal J(y))=
 \begin{cases}
 v_2(x-y),&x,y\in 2\Z_2^\times,\\
 1+v_2(x-y),&x,y\in4\Z_2.
 \end{cases}
\]
Indeed the normalization on the first disc divides the scalar and argument by two, and that on the second divides the scalar by eight and the argument by four. The unnormalized $\mathcal J$ has valuation one on $2\Z_2^\times$ and valuation at least three on $4\Z_2$, making the two images disjoint. Thus $\mathcal J$ is injective on $2\Z_2$. This rules out the pair obstruction for distinct even integers. Lemma~\ref{lem:opposite} treats opposite parity. The pairwise-to-joint argument of Proposition~\ref{prop:joint} completes the proof.
\end{proof}

\section{Separation by finitely many quadratic characters}\label{sec:finite}
Let $\mathcal P$ be the set of primes $p$ for which $5\nmid p(p-1)$,
as in Section~\ref{sec:joint}. For an odd prime $p$ and $d\in\Q^\times$ put
\[
 u_p(d)=d\,p^{-v_p(d)},\qquad
 \lambda_p(d)=\left(\frac{u_p(d)\bmod p}{p}\right).
\]
Since $u_p(dz^2)=u_p(d)u_p(z)^2$ for $z\ne0$, this is a character
of $\Q^\times/\Q^{\times2}$. Write $p_1<\cdots<p_{64}$ for the first
$64$ odd primes in $\mathcal P$. For $1\le h\le64$ define
\[
 \Lambda_h(d)=(\lambda_{p_j}(d))_{1\le j\le h},\qquad
 I=([2,10^7]\cap\Z)\setminus\{51\}.
\]
\begin{prop}[Finite separation]\label{prop:finite}
The map $x\mapsto\Lambda_{64}(d_x)$ is injective on $I$.
\end{prop}
\begin{proof}
For $p\in\mathcal P$, fifth powering permutes $\F_p^\times$. Thus
$\Phi_5(x)$ is a unit when $x\not\equiv1\bmod p$, and at $1$ its
reduction is $5$. For $x\in I$ this gives the identity
\[
 \lambda_p(d_x)=\left(\frac{-5u_p(x-1)\Phi_5(x)\bmod p}{p}\right)
 \qquad (p\in\mathcal P,\ p>2).
\]
For a sign vector $\eta$ let $m_\eta$ count its preimages in $I$.
The finite evaluation in \hyperref[sec:code]{Code and reproducibility}, Table~\ref{tab:finitechecks},
gives
\[
 \sum_\eta m_\eta=9\,999\,998,\qquad
 \sum_\eta m_\eta^2=9\,999\,998.
\]
Hence $\sum_\eta m_\eta(m_\eta-1)=0$, forcing $m_\eta\le1$ for all $\eta$.
\end{proof}
\begin{cor}\label{cor:indepinterval}
For $S=[2,10^7]\cap\Z$ we have $G_S=M_S$ and $\dim G_S=99\,999\,991$.
\end{cor}
\begin{proof}
The single groups follow from Propositions~\ref{prop:generic} and \ref{prop:51}. Proposition~\ref{prop:finite} distinguishes the discriminant classes for all pairs avoiding $51$, so Lemma~\ref{lem:g} distinguishes their splitting fields. The second test in Proposition~\ref{prop:joint} applies. Reinstating $51$ by its smaller splitting field gives $r=9\,999\,999$, hence $\dim G_S=99\,999\,991$.
\end{proof}

\section{Positive density of least representatives}\label{sec:density}

Equality of classes forces $A(n)=A(m)$ for the shifted parameters
$n,m$ of Section~\ref{sec:joint}. Writing $n=at$ and $m=au$ with this
common divisor $a$ reduces the problem to a square-value estimate in $a$.
The large sieve controls the pairs with $a>X^{2/3+\varepsilon}$.

\begin{theorem}\label{th:density}
Let $\mathcal S$ consist of $51$ and the least integer $\psi\ge2$, $\psi\ne51$, in each square class $d_\psi$ occurring among these nonexceptional integers. Every nonempty finite subset $S$ of $\mathcal S$ has full joint group $M_S$. Moreover
\[
 \liminf_{X\to\infty}\frac{\#(\mathcal S\cap[2,X+1])}{X}
 \ \ge\ \frac{\displaystyle\int_{2/3}^1 t^{-1/4}(1-t)^{-3/4}\,dt}
                 {\displaystyle\int_0^1 t^{-1/4}(1-t)^{-3/4}\,dt}
 \ >\ 0.697 .
\]
\end{theorem}

\begin{lemma}[Uniform square-value estimate]\label{lem:sieve}
Fix $\alpha>2/3$ with $\alpha<1$. For sufficiently large $X$, $X^\alpha/2\le Q\le X$ and distinct positive integers $t,u\le X/Q$, there are $O_\alpha(\sqrt Q\log Q)$ positive integers $a\le2Q$ for which
\[
 f_{t,u}(a)=tu\Phi_5(1+ta)\Phi_5(1+ua)
\]
is a square.
\end{lemma}
\begin{proof}
Consider the degree-eight polynomial $f_{t,u}$ over $\C$. Its eight roots are simple. The roots from a fixed factor are $(\zeta-1)/t$ for nonidentity fifth roots of unity $\zeta$, and similarly for $u$. A ray from $1$ intersects the unit circle in at most one further point. A common root would thus force $t=u$. The nonzero product of the leading coefficient and discriminant is bounded in absolute value by $O(X^C)$ for an absolute $C$, since it is an integer polynomial in $t,u$. Hence at most $O_\alpha(1)$ primes in $[\sqrt Q,2\sqrt Q]$ divide it. In fact $h$ such primes force $Q^{h/2}\ll X^C$, and $\log Q\ge\alpha\log X-\log2$.

At each remaining odd prime $p$ the reduction has eight distinct geometric roots and hence cannot be a scalar times a square. The quadratic character bound of Weil \cite{Weil}, in the polynomial form of \cite[Thm.~5.41]{LNInt} after extracting the leading coefficient, bounds $\left|\sum_{x\in\F_p}(\frac{f_{t,u}(x)}p)\right|$ by $7\sqrt p$. Let $\mathcal A$ be the set of integers $1\le a\le2Q$ passing the integer square test. Extend the Legendre symbol by zero at zero. If $z_p$ is the number of zeros of $f_{t,u}$ modulo $p$, then $z_p\le8$. At a nonzero value the indicator of a square equals half of one plus half of the character. At a zero it requires an additional half. The resulting number of residues is
\[
 \tfrac12\left(p+z_p+\sum_{x\in\F_p}\left(\tfrac{f_{t,u}(x)}p\right)\right)
 \le\tfrac12(p+7\sqrt p+8).
\]
Write $\nu_p$ for the number of occupied classes of $\mathcal A$, at most this upper bound, and $n_c$ for the number in class $c$. We can assume $\mathcal A\ne\varnothing$. For $\mathcal E(\xi)=\sum_{a\in\mathcal A}\exp(2\pi i a\xi)$, orthogonality and Cauchy--Schwarz give
\[
 \sum_{b=1}^{p-1}|\mathcal E(b/p)|^2=p\sum_c n_c^2-|\mathcal A|^2\ge|\mathcal A|^2(p/\nu_p-1).
\]
Indeed adding the frequency zero counts pairs in the same class with weight $p$, and $(\sum_c n_c)^2\le\nu_p\sum_c n_c^2$. The reduced fractions $b/p$ have pairwise circular distances at least $1/(4Q)$, since a nonzero difference modulo one has denominator at most $4Q$. Apply the additive large sieve \cite[Thm.~1, (1.4)]{MV} to the indicator of $\mathcal A$ on $[1,\lfloor2Q\rfloor]$. Writing $\mathcal L$ for the retained primes, we obtain
\[
 |\mathcal A|^2\sum_{p\in\mathcal L}(p/\nu_p-1)
 \le\sum_{p\in\mathcal L}\sum_{b=1}^{p-1}|\mathcal E(b/p)|^2
 \le(\lfloor2Q\rfloor+4Q)|\mathcal A|.
\]
The prime number theorem \cite{DavInt} gives $\gg\sqrt Q/\log Q$ usable primes, each with $p/\nu_p-1\ge1/2$ for $Q$ large. Dividing by $|\mathcal A|\,|\mathcal L|/2$ gives $|\mathcal A|\ll Q/|\mathcal L|\ll_\alpha\sqrt Q\log Q$.
\end{proof}

\begin{lemma}[Distribution of $A(n)$]\label{lem:beta}
For $n$ uniform among $1,\ldots,\lfloor X\rfloor$, $\log A(n)/\log X$ converges in distribution to the beta law of parameters $3/4,1/4$.
\end{lemma}
\begin{proof}
We can take $X$ integral since $\log\lfloor X\rfloor/\log X\to1$. Put $\delta=3/4$, the proportion of reduced residue classes modulo five occurring in $\mathcal P$. Define
\[
 Y_X(n)=\sum_{\substack{p\mid n\\p\in\mathcal P}}\frac{\log p}{\log X}.
\]
The squarefree product of the primes in this sum divides $n$, so $0\le Y_X\le1$. A prime counted by $Y_X$ and absent from $A(n)$ has positive even exponent and must satisfy $p^2\mid n$, whence
\[
 0\le\mathbb E\left[Y_X(n)-\frac{\log A(n)}{\log X}\right]
 \le \frac{1}{\log X}\sum_p\frac{\log p}{p^2}=o(1).
\]

For a fixed integer $k\ge1$ expand $Y_X^k$ and group the $k$ positions by the partition $\Pi$ identifying equal primes. Order its blocks by their least position and write $e_1,\ldots,e_b$ for the sizes. The contribution of this partition to the expectation is
\[
 \sum_{\substack{p_i\in\mathcal P\ {\rm distinct}\\ d=\prod p_i\le X}}
 \frac{\lfloor X/d\rfloor}{X}\prod_{i=1}^b
        \left(\frac{\log p_i}{\log X}\right)^{e_i}.
\]
Here $d\mid n$ has probability $\lfloor X/d\rfloor/X$ and no block factorial occurs, since the positions in each block are prescribed. By the prime number theorem in arithmetic progressions \cite[Chs.~20, 22]{DavInt} and partial summation the finite measures
\[
 \sum_{\substack{p\le X\\p\in\mathcal P}}
       \frac{\log p}{p\log X}\,\delta_{\log p/\log X}
 \quad\text{on }[0,1]
\]
converge weakly to $\delta\,dt$, with $\delta_s$ a point mass at $s$. Indeed put $\vartheta_{\mathcal P}(z)=\sum_{p\le z,\ p\in\mathcal P}\log p$. Then $\vartheta_{\mathcal P}(z)=\delta z+o(z)$, so
\[
 \sum_{\substack{p\le z\\p\in\mathcal P}}\frac{\log p}{p}
 =\frac{\vartheta_{\mathcal P}(z)}z+
    \int_2^z\frac{\vartheta_{\mathcal P}(w)}{w^2}\,dw
 =\delta\log z+o(\log z).
\]
Putting $z=X^v$ gives limiting mass $\delta v$ on $[0,v]$ for $0<v\le1$. The product measures converge by approximation of continuous functions on the cube by polynomials. In the partition sum with weight $1/d$, each measure contributes one power of $\log p_i/\log X$, leaving the bounded continuous factor $\prod_i t_i^{e_i-1}$ at $t_i=\log p_i/\log X$. The diagonals and simplex boundary have limiting measure zero. Replacing $\lfloor X/d\rfloor/X$ by $1/d$ has relative error at most $X^{-\epsilon}$ for $d\le X^{1-\epsilon}$. For $X^{1-\epsilon}<d\le X$ the absolute error is at most $1/d$. Thus the remaining weighted error is bounded by the product measure of a strip $1-\epsilon\le\sum t_i\le1$ whose limiting mass tends to zero with $\epsilon$.

The contribution therefore tends to
\[
 \delta^b\int_{\substack{t_i\ge0\\\sum t_i\le1}}
           \prod t_i^{e_i-1}\,dt_1\cdots dt_b
 =\frac{\delta^b\prod(e_i-1)!}{k!}.
\]
Indeed, for fixed first $b-1$ variables the last integral contributes $(1-\sum_{i<b}t_i)^{e_b}/e_b$. In general if the remaining length is $R$ and the current power of the unused length is $h\ge0$, the next integral equals
\[
 \int_0^R t^{e-1}(R-t)^h\,dt
 =R^{e+h}\frac{(e-1)!\,h!}{(e+h)!}
\]
by \cite[(5.12.1)]{BetaInt}. Successive factorials cancel and $\sum_i e_i=k$. Writing $M_k$ for the limiting moment and $M_0=1$, this gives
\[
 k!M_k=\sum_{\Pi}\delta^{|\Pi|}\prod_{B'\in\Pi}(|B'|-1)!
      =\sum_{\sigma\in S_k}\delta^{c(\sigma)},\qquad
 (k+1)M_{k+1}=(k+\delta)M_k ,
\]
where $c(\sigma)$ is the number of cycles.
A block of size $e_i$ admits $(e_i-1)!$ cyclic orderings. Thus summing over partitions counts permutations with weight $\delta$ per cycle and divides by $k!$. Inserting the next letter either creates a singleton cycle or inserts it after any existing letter, giving moments
$\delta(\delta+1)\cdots(\delta+k-1)/k!$. These are the moments of $\operatorname{Beta}(\delta,1-\delta)$, whose density is proportional to $t^{\delta-1}(1-t)^{-\delta}$ on $(0,1)$. Indeed successive moment ratios are $(\delta+k)/(k+1)$ by the beta integral. Polynomials are dense in the continuous functions on the unit interval, so the moments determine weak convergence. For $s,t\in[0,1]$ one has $|s^k-t^k|\le k|s-t|$. The expected difference estimate thus transfers every moment, and hence the weak limit, to $\log A(n)/\log X$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:density}]
For a collision $d_{1+n}=d_{1+m}$ with $n,m\le X$, $n\ne m$, we have $a=A(n)=A(m)$. Write $n=at$, $m=au$. Since $D(n)D(m)=25a^2 f_{t,u}(a)$, a collision makes $f_{t,u}(a)$ a rational square. It is an integer and hence an integer square by unique factorization. For $a>X^\alpha$ sum Lemma~\ref{lem:sieve} over dyadic intervals $Q<a\le2Q$, starting at $Q=X^\alpha/2$, and the at most $(X/Q)^2$ ordered pairs $t,u$. Let $R_\alpha(X)$ count these ordered pairs. The dyadic sum is bounded by
\[
 R_\alpha(X)\ll_\alpha \sum_Q (X/Q)^2\sqrt Q\log(2Q)
 \ll_\alpha X^2\log X\sum_Q Q^{-3/2}\ll_\alpha X^{2-3\alpha/2}\log X=o(X).
\]
Thus all but $o(X)$ of the integers with $A(n)>X^\alpha$ are unique in their class up to $X$, and consequently are the least representatives globally. Removing the one exceptional index does not affect the density. For each fixed $\alpha\in(2/3,1)$, Lemma~\ref{lem:beta} gives the limiting proportion with $A(n)>X^\alpha$ because the beta law has no atom at $\alpha$. Taking the lower limit for the representatives first and then letting $\alpha\downarrow2/3$ gives the integral. The denominator equals $\pi\sqrt2$ by the beta integral and Euler's reflection formula \cite[(5.12.1), (5.5.3)]{BetaInt}. For a numerical lower bound expand $(1-x)^{-1/4}$ on $[0,1/3]$ after $x=1-t$. Writing $(b)_j=b(b+1)\cdots(b+j-1)$ and $(b)_0=1$, the terms through degree six give
\[
 \frac{1}{\pi\sqrt2}\sum_{j=0}^6
      \frac{(1/4)_j\,3^{-j-1/4}}{j!(j+1/4)}>0.697 .
\]
All omitted terms are positive. The strict inequality follows by replacing $\pi,\sqrt2,3^{1/4}$ in the denominator by $3.14160,1.41422,1.31608$ respectively. The resulting rational lower bound is
\[
 51076057393310546875/73269880794744746112>697/1000 .
\]
The radical bounds follow by raising to powers two and four. For the bound on $\pi$, the tangent addition formula gives $\pi=16\arctan(1/5)-4\arctan(1/239)$, and the first five and two terms, respectively, of the alternating arctangent series give an upper bound less than $3.14160$. For the group assertion, the selected parameters other than $51$ have distinct square classes. Lemma~\ref{lem:g} then gives different splitting fields for any two ordinary representatives. The field of $51$ has degree at most $24$ by Lemma~\ref{lem:girr} and hence differs from each field of degree $120$. Individual fullness follows from Propositions~\ref{prop:generic} and~\ref{prop:51}, so Proposition~\ref{prop:joint} applies.
\end{proof}

\begin{cor}[The opposite half-line]\label{cor:neg-density}
Selecting the negative integer of smallest absolute value for each class $d_x$ on $x\le-2$ gives the same lower bound for the lower density measured by absolute value as in Theorem~\ref{th:density}. Any nonempty finite subset of the union of these representatives with $\mathcal S$ has full joint group.
\end{cor}
\begin{proof}
Write $x=1-n$ for $n\ge3$. Then $5(1-x^5)=5n\Phi_5(1-n)$, so the class again determines $A(n)$ by the same unit test at primes of $\mathcal P$. For a collision $n=at$, $m=au$ the new square test is $f_{t,u}(-a)$. Substitution of $-a$ preserves the leading-coefficient and discriminant bounds as well as the bound for occupied residues in Lemma~\ref{lem:sieve}. The argument of Theorem~\ref{th:density} therefore applies, deleting just the first two indices and shifting the endpoint by one. For the group assertion the signs distinguish classes across the two half-lines. Among the negative representatives all groups contain $A_5$ by Proposition~\ref{prop:negative}. If a group is $A_5$ the class is trivial, and otherwise the quadratic field determines the class. Thus equality of splitting fields would force equality of classes. Handle $51$ separately by its smaller degree and apply Proposition~\ref{prop:joint}.
\end{proof}

\section{A density-one family from projective ramification}\label{sec:full-density}

\subsection{The signature at level eight}

For any integer $x$ with $|x|\ge2$, put
\[
 n_x=|x^5-1|,\qquad
 \mathbf e(x)=\big(v_p(n_x)\bmod8\big)_{p>7\ {\rm prime}},
 \qquad \Sigma_8(x)=\big(d_x,[\mathbf e(x)]\big).
\]
Here $d_x$ is the square class of $5(1-x^5)$. The vector has finite support, and the brackets denote its orbit under multiplication of \emph{all} coordinates by a single unit of $\Z/8\Z$. These are data of integer factorization.

Call $\Sigma_8(x)$ the signature of $x$. Let $\mathcal T_8$ consist of $51$ and the smallest positive representative of each signature on the integers $x\ge2$, $x\ne51$. Let $\mathcal T_{8,-}$ consist of the representative of smallest absolute value for every signature on $x\le-2$. These minima are unique. Distinct signs already give distinct signatures because $d_x$ determines the sign of $1-x^5$. Write $\mathcal T_{8,\pm}=\mathcal T_8\cup\mathcal T_{8,-}$, $I_X=[2,X]\cap\Z$ and $I_X^\pm=\{x\in\Z:2\le |x|\le X\}$.

\begin{theorem}[Density one with a power saving]\label{th:one}
For every nonempty finite $S\subset\mathcal T_{8,\pm}$ the $2$-adic joint group is $M_S$, also after finite base extension. For every $\varepsilon>0$,
\[
 \#(I_X\setminus\mathcal T_8)\le\#(I_X^\pm\setminus\mathcal T_{8,\pm})
 \ll_\varepsilon X^{4/5+\varepsilon}.
\]
Using only the fixed-level separation argument and the individual groups one obtains, for $X\ge2$ integral,
\[
 0\le10(X-1)+1-\dim G_{I_X}\ll_\varepsilon X^{4/5+\varepsilon}.
\]
\end{theorem}

Theorem~\ref{th:all-ell} gives $\dim G_{I_X}=10(X-1)+1$.
The additional assertion here concerns the information retained by
projectivization modulo eight. The proof uses a common multiplier at all
primes and an estimate for a quartic on a fixed arithmetic progression.

\subsection{The unit relating two fibres is global}

Use the Galois-stable symplectic lattices $\Lambda_x$ of Lemma~\ref{lem:order}. Write $\bar\rho_{x,8}^{\,\mathrm{pr}}$ for the representation modulo eight in the group of symplectic similitudes modulo scalar matrices. Fix once and for all the same generator of the rank-one Tate target $\Z_2(-3)$ of the pairings. A projective conjugacy below is induced by a symplectic similitude of the two free modules modulo eight.

\begin{prop}[Separation by local transvections]\label{prop:fields}
For distinct integers $x,y$ with $|x|,|y|\ge2$ and $x,y\ne51$ one has
\[
 G_{\{x,y\}}\ne M_{\{x,y\}}
 \ \Longrightarrow\
 \bar\rho_{x,8}^{\,\mathrm{pr}}\simeq\bar\rho_{y,8}^{\,\mathrm{pr}}
 \ \Longrightarrow\ \Sigma_8(x)=\Sigma_8(y).
\]
\end{prop}
\begin{proof}
By Propositions~\ref{prop:generic} and~\ref{prop:negative} both individual groups are full. If the pair group is proper, Lemma~\ref{lem:pair} supplies a sign character $\epsilon$. For $\gamma\in\Ga_\Q$ put
\[
 L_\gamma(T)=T\rho_x(\gamma)-\epsilon(\gamma)\rho_y(\gamma)T,
 \qquad \mathcal H=\bigcap_{\gamma\in\Ga_\Q}\ker L_\gamma .
\]
The intersection is a finite subintersection by finite dimensionality.
It commutes with scalar extension, so $\dim_{\Q_2}\mathcal H=1$ by
absolute irreducibility. Each $0\ne T\in\mathcal H$ is invertible and
takes one alternating form to a scalar multiple of the other, by Schur's
lemma and $\epsilon^2=1$. In lattice bases put
$C=2^{-\min_{ij}v_2(T_{ij})}T$. Then
\[
 0\ne\bar C\in\operatorname{Hom}_{\Ga_\Q}
       (\Lambda_x/2\Lambda_x,\Lambda_y/2\Lambda_y).
\]
The residual groups contain $A_5$ by Lemma~\ref{lem:g} and
Proposition~\ref{prop:negative}, so $\bar C$ is invertible by
Lemma~\ref{lem:res}. With Gram matrices $J_x,J_y$ and multiplier $m$,
\[
 C^{\rm t}J_yC=mJ_x,\qquad
 m^4=\det(C)^2\det(J_y)/\det(J_x)\in\Z_2^\times.
\]
Thus $C$ induces a projective conjugacy modulo eight.

For the second implication suppose given a projective conjugacy modulo eight, with multiplier $m$ for a chosen similitude inducing it. Reduction
modulo two kills the scalars. The faithful permutation representations
in Lemma~\ref{lem:res} have the same kernel, whence $L_x=L_y$.
The common group contains $A_5$. For $A_5$ both sign characters are
trivial, and for $S_5$ they cut out the unique quadratic subfield.
Hence $d_x=d_y$.

Fix $p>7$ and put $e=v_p(x^5-1)$, $h=v_p(y^5-1)$. By
Lemma~\ref{lem:order}, $8\mid e$ if and only if $8\mid h$. Otherwise
$x,y$ are units at $p$, both fifth powers are $1\bmod p$ and
Hensel's lemma gives $\zeta\in\Q_p$ with $\zeta^5=1$,
$\zeta\equiv x/y\bmod p$. On the torus of Section~\ref{sec:toric},
\[
 (x_1,\dots,x_4)\longmapsto(\zeta x_1,\dots,\zeta x_4),
 \qquad (\zeta^4x_1\cdots x_4)^{-1}=\zeta(x_1\cdots x_4)^{-1}.
\]
This translation extends to the toric compactification. It identifies
the fibres at $y,\zeta y$, preserves cup product and fixes the parameter
$u=\lambda^5-1$ on the base. Now $x$ and $\zeta y$ specialize to the same
point, with the same Kummer cover in the strict henselization of
Lemma~\ref{lem:order}. For $k$ prime to $p$ write $u(x)=p^ee_0$,
$u(\zeta y)=p^hh_0$ with $e_0,h_0$ units. Both units have $k$th roots
over the maximal unramified extension. For an inertia element $\gamma$
with $\gamma(p^{1/k})/p^{1/k}=\zeta_k$ a primitive $k$th root,
\[
 \frac{\gamma(u(x)^{1/k})}{u(x)^{1/k}}=\zeta_k^e,\qquad
 \frac{\gamma(u(\zeta y)^{1/k})}{u(\zeta y)^{1/k}}=\zeta_k^h .
\]
Taking the $2$-power quotient in the lemma gives $1+eN,1+hN$ modulo
eight for the same primitive rank-one operator $N$. Transport on the
strict henselian base preserves the common Tate target since all
$2$-power roots of unity are present there. Thus the local matrix $C$
of the given conjugacy has the same multiplier $m\bmod8$ at every $p$.

Write $R=\Z/8\Z$ and denote the alternating pairing by $\langle\ ,\ \rangle$. A primitive symplectic transvection on the lattice has
\[
 N(w)=c\langle w,v\rangle v
\]
for a primitive vector $v$ and a unit $c$. Indeed a rank-one integral matrix with a unit entry has just one nonzero Smith invariant, a unit. Its image is therefore a saturated line, so $N(w)=f(w)v$ for a primitive linear functional $f$. Invariance under $1+N$ gives
\[
 f(w)\langle v,z\rangle+f(z)\langle w,v\rangle=0.
\]
Choosing $z$ with $\langle z,v\rangle=1$ gives $f(w)=f(z)\langle w,v\rangle$. Perfection and primitivity make the multiple a unit. For the local matrix $C$ of the similitude, conjugation sends $N$ to $c m^{-1}\langle\,\cdot\,,Cv\rangle Cv$ over $R$. Projective conjugacy supplies a scalar $\iota\in R^\times$ with
\[
 C(1+eN)C^{-1}=\iota(1+hN).
\]
Lift the forms $\langle\,\cdot\,,v\rangle,\langle\,\cdot\,,Cv\rangle$ to $\Z_2$. Their common kernel is saturated of rank at least two. Reduction of a primitive vector in it gives $w_0$ with
\[
 Nw_0=CNC^{-1}w_0=0,\qquad (1-\iota)w_0=0.
\]
A unit coordinate of $w_0$ gives $\iota=1$.

By Lemma~\ref{lem:order} we have $s=v_2(e)=v_2(h)<3$. Divide the equality of nilpotent terms by $2^s$ and work modulo $2^{3-s}$. Both divided coefficients are units in this ring. The images are therefore the full free lines generated by $Cv$ and $v$. The two image lines agree, so $Cv=a v$ there for a unit $a$. Substitution in the operator identity and cancellation of $c$ give
\[
 (e/2^s)m^{-1}a^2\equiv h/2^s\pmod{2^{3-s}},
\]
since $w\mapsto\langle w,v\rangle v$ has a unit matrix entry. Multiplying by $2^s$ gives $h\equiv m^{-1}a^2e\bmod8$ for any odd lift of $a$. Every odd square is one modulo eight. We obtain
\[
 h\equiv m^{-1} e\pmod8
\]
at every $p>7$, including those where both exponents vanish modulo eight. The same global multiplier $m$ works at every prime, so the two signature vectors are in the same orbit.
\end{proof}

The exponent vector is recovered up to multiplication by one global unit. This step uses the conjugating similitude in addition to the common residual field.

\subsection{Counting repeated signatures}

Write the unique decomposition
\[
 n_x=b_xr_x^2,\qquad b_x>0\text{ squarefree},\qquad r_x>0 .
\]
For equal signs the ratio of the two discriminant representatives is $n_x/n_y=(b_x/b_y)(r_x/r_y)^2$. By squarefreeness it is a square precisely when $b_x=b_y$. For the rest of this count let
\[
 H=X^{1/3},\qquad Y=2X^{4/5}.
\]
We use the notation $\omega(m)$ for the number of distinct prime factors of $m$ and $\pi_{\rm pr}(z)$ for the number of primes at most $z$. For every positive $m$ there are at most $5^{\omega(m)}$ roots of $t^5=1$ modulo $m$. Indeed at every prime except five each root lifts uniquely by the derivative test. At powers of five the group of units is cyclic and has at most five elements killed by five. Apply the Chinese remainder theorem. For fixed $\varepsilon>0$, bounding $5$ by $p^\varepsilon$ for $p>5^{1/\varepsilon}$ gives $5^{\omega(m)}\ll_\varepsilon m^\varepsilon$. In particular among signed integers $|x|\le X$ the divisibility $m\mid x^5-1$ has at most $5^{\omega(m)}(2X/m+1)$ solutions.

\begin{lemma}[Small and intermediate factors]\label{lem:small}
Among $2\le |x|\le X$ the following sets have the indicated sizes.
\begin{enumerate}
\item Those with $r_x\le H$ and $d_y=d_x$ for some $2\le|y|<|x|$ number $O(X^{2/3})$.
\item Those with $r_x>H$ and every prime factor of $r_x$ at most $H$ number $O_\varepsilon(X^{2/3+\varepsilon})$.
\item For $H<Z\le X$, those with a prime $H<p\le Z$ dividing $r_x$ number $O(X/H+\pi_{\rm pr}(Z))$.
\end{enumerate}
\end{lemma}
\begin{proof}
For the first set discard $|x|\le X^{2/3}$ at the asserted cost. For each witness $y$ the signs agree, so $b_y=b_x$ and $n_y<n_x$ gives $r_y<r_x$. The identity $(y^5-1)/(x^5-1)=(r_y/r_x)^2$ yields
\[
 \lambda=(r_y/r_x)^2\in[X^{-2/3},1),\qquad
 (y/x)^5=\lambda+(1-\lambda)x^{-5}.
\]
The perturbation has absolute value at most $X^{-10/3}<\lambda/2$ for large $X$. Applying the mean value theorem to $s^{1/5}$ on the interval between the two fifth powers gives
\[
 \left|y/x-\lambda^{1/5}\right|
 \le \tfrac15(\lambda/2)^{-4/5}|x|^{-5}
 \ll X^{8/15-10/3}=X^{-14/5}.
\]
Distinct reduced fractions with denominators at most $X$ are at least $X^{-2}$ apart by cross multiplication. For each fixed $r_x,r_y$ there is thus at most one ratio $y/x$ when $X$ is large. The formula above then recovers $x^{-5}$ uniquely because $1-\lambda>0$. There are at most $H^2$ pairs of square parts.

For the second set multiply the prime factors of $r_x$ with multiplicity, stopping when the product $k$ first exceeds $H$. Then $H<k\le H^2$ and $k^2\mid n_x$. Since $k^2\le X^{4/3}$, we may apply the preceding bound to $5^{\omega(k^2)}$ with exponent $3\varepsilon/4$. The root count gives
\[
 \ll_\varepsilon X^\varepsilon
       \sum_{H<k\le H^2}(X/k^2+1)
 \ll_\varepsilon X^\varepsilon(X/H+H^2).
\]
For the third set take $m=p^2$ in the same count. The sum over $H<p\le Z$ costs at most $5\sum_{j>H}2X/j^2+5\pi_{\rm pr}(Z)$ as required.
\end{proof}

\begin{lemma}[Two values divisible by a common large prime square]\label{lem:conics}
The number of ordered pairs of the same sign with $2\le|y|<|x|\le X$ for which some prime $p>Y$ satisfies $p^2\mid\gcd(x^5-1,y^5-1)$ is $O_\varepsilon(X^{4/5+\varepsilon})$.
\end{lemma}
\begin{proof}
We may take $X$ sufficiently large. Since $p^2>X+1$, the two residues are distinct nonidentity fifth roots of unity modulo $p^2$. Indeed neither integer is $1$ and their nonzero difference has absolute value at most $X$. Distinct roots modulo $p^2$ remain distinct modulo $p$ by simple lifting. Since a nonidentity root generates five distinct roots and there are at most five, the two lie in a cyclic group of order five. After a possible relabeling $(a,b)$ of the two integers, either $b\equiv a^2$ or $ab\equiv1\bmod p^2$. Indeed exponents $2$ and $3$ modulo five are mutually inverse, leaving just exponent $4$. Define the following polynomials.
\[
\begin{array}{c|cc}
 i & P_i(a,b)&Q_i(a,b)\\ \hline
 1 & a^2-b & b^2+ab+b+a+1\\
 2 & ab-1 & a^2+b^2+a+b+1
\end{array}
\]
The identities
\[
 \begin{aligned}
  \Phi_5(a)-Q_1(a,b)&=(a^2-b)(a^2+b+a+1),\\
  a^2Q_2(a,b)-\Phi_5(a)&=(ab-1)(ab+a+1)
 \end{aligned}
\]
give the second congruence in each row. Since $a-1$ is a unit modulo $p$ by simple lifting of the root $1$, both $P_i,Q_i$ vanish modulo $p^2$ in the appropriate row. For either sign $Q_1,Q_2>0$, since $a^2+a,b^2+b>0$ and $ab+a=a(b+1)>0$. In row one $a^2-b$ cannot be negative because its absolute value would then be smaller than $p^2$. Equality $a^2=b$ costs at most $\sqrt X$ pairs. Otherwise we have positive integers
\[
 u=P_i(a,b)/p^2,\qquad v=Q_i(a,b)/p^2,\qquad
 u,v\ll X^2/Y^2=X^{2/5}.
\]
We count points of $vP_i-uQ_i=0$ for fixed $i,u,v$, forgetting the prime. In row one $u=v$ would yield $a^2-a(b+1)-(b+1)^2=0$, which would make $a/(b+1)$ a rational root of $T^2-T-1$. In row two
\[
 Q_2-2P_2=(a-b)^2+a+b+3 .
\]
The right side is odd, since $(a-b)^2\equiv a+b\bmod2$. Hence $v=2u$ is impossible. The signed case allows $v<2u$.

Write $vP_i-uQ_i=-ub^2+L_i b+R_i$. Direct collection gives
\[
 \begin{array}{c|cc}
 i&L_i&R_i\\ \hline
 1&-v-u(a+1)&va^2-u(a+1)\\
 2&va-u&-v-u(a^2+a+1)
 \end{array}
\]
At an integral zero, $w=2ub-L_i$ satisfies $w^2=L_i^2+4uR_i$. Write this last polynomial as $A_\ast a^2+B_\ast a+C_\ast$. Expanding gives
\[
\begin{array}{c|ccc}
 i & A_\ast & B_\ast & C_\ast\\ \hline
 1 & u^2+4uv & 2u(v-u)& (u+v)^2-4u^2\\
 2 & v^2-4u^2&-2uv-4u^2& u^2-4u(u+v)
\end{array}
\]
and
\[
 \Delta_\ast=B_\ast^2-4A_\ast C_\ast=
 \begin{cases}
 16u(u-v)(u^2+3uv+v^2),&i=1,\\
 -16u(2u+v)(u^2+uv-v^2),&i=2.
 \end{cases}
\]
In both rows $A_\ast\ne0$ and $\Delta_\ast\ne0$ by the exclusions just proved and the irrationality of the roots of $T^2-T-1$. The change from $(a,b)$ to $(a,w)$ is invertible over $\Q$. In projective coordinates $(a,w,c)$ the equation is $w^2-A_\ast a^2-B_\ast ac-C_\ast c^2=0$, whose symmetric matrix has determinant $A_\ast C_\ast-B_\ast^2/4=-\Delta_\ast/4$. Thus the conic is nonsingular even at infinity. Multiplying the affine equation by $4A_\ast$ and completing the square reduces it to
\[
 (2A_\ast a+B_\ast)^2-A_\ast(2w)^2=\Delta_\ast.
\]
All integers in this equation have size at most a fixed power of $X$. If $A_\ast$ is a square, factoring the difference of squares bounds the number of solutions by twice the divisor function of $|\Delta_\ast|$. Otherwise put $K=\Q(\sqrt{A_\ast})$ and associate to each solution the algebraic integer
$\alpha=2A_\ast a+B_\ast+2w\sqrt{A_\ast}$ in the full ring of integers of $K$. Its principal ideal has norm $|\Delta_\ast|$. There are at most $\prod_{\ell^h\parallel|\Delta_\ast|}(h+1)$ ideals of that norm, by unique factorization of ideals \cite[Ch.~I]{NeuAr}. A split prime allows the two exponents to sum to $h$, a ramified prime requires exponent $h$, and an inert prime requires exponent $h/2$, possible only for even $h$. For every $\tau>0$, $h+1\le2^h\le\ell^{\tau h}$ once $\ell\ge2^{1/\tau}$. For each smaller prime $\ell$ the supremum of $(h+1)\ell^{-\tau h}$ is finite. This proves a bound $\ll_\tau|\Delta_\ast|^\tau$ for the product. Since $|\Delta_\ast|\ll X^{8/5}$, this is $O_\varepsilon(X^\varepsilon)$ uniformly in $A_\ast$ on taking $\tau$ sufficiently small.

For a fixed ideal the generators differ by units. For $A_\ast<0$ each unit has absolute value one. Its trace is an integer in $[-2,2]$ and its norm is one, giving at most ten possible units. For $A_\ast>0$ both real conjugates of $\alpha$ have absolute value at most $X^{C_0}$ for some absolute $C_0$, and hence at least $X^{-C_0}$ by the nonzero integral norm. Distinct logarithms of absolute values of units in a fixed real embedding are spaced by at least $\log((1+\sqrt5)/2)$. Indeed the ratio of two units is a unit, and a unit of absolute value $t>1$ has absolute trace $t+t^{-1}\ge3$ or $t-t^{-1}\ge1$. There are at most two choices of sign at each logarithm. This gives $O(\log X)$ generators per ideal, independently of the field. Each determines $a$ and there are at most two possible $b$. Absorbing the logarithm by reducing the preliminary exponent $\varepsilon$, the cost per conic is $O_\varepsilon(X^\varepsilon)$. Summing over $O(X^{4/5})$ pairs $(u,v)$ proves the lemma.
\end{proof}

\subsection{A determinant estimate after restricting the abscissa}

A valuation can decrease from three to one when signatures agree. We will obtain equations $\Phi_5(x)=kp^3$ with a positive integer $k$ much smaller than $X$. We use the rank criterion and divided-difference estimate of Bombieri and Pila \cite[Lemma~1 and (1)]{BP}, here with a rectangular set of monomials. We include the proof to track uniformity as $k$ varies.

\begin{lemma}[A quartic in progression]\label{lem:progression5}
For $X\ge4$ and any integer $1\le k\le X$, the number of pairs $(x,z)\in\Z^2$ with
\[
 X/2<|x|\le X,\qquad \Phi_5(x)=kz^3
\]
is $O_\varepsilon(X^\varepsilon(X/k)^{1/3})$, uniformly in $k$.
\end{lemma}
\begin{proof}
\emph{Step 1.} \emph{Normalize a residue class.}
There are at most $5^{\omega(k)}$ possible residues $r$ of $x$ modulo $k$ because $k\mid\Phi_5(x)$ implies $x^5\equiv1\bmod k$. Fix one such $0\le r<k$ and write
\[
 u=(x-r)/k\in\Z,\quad U=X/k,\quad
 s=u/U,\quad t=x/X=s+r/X,\quad
 V=(X^4/k)^{1/3}.
\]
Treat $1/2<t\le1$ and $-1\le t<-1/2$ separately. On each interval $|s|\le2$ and
\[
 z=V f(s),\qquad
 f(s)=\left(t^4+X^{-1}t^3+X^{-2}t^2+X^{-3}t+X^{-4}\right)^{1/3}.
\]
The expression inside the cube root equals $t^4\sum_{i=0}^4(1/(Xt))^i$. Here $|1/(Xt)|\le1/2$. The sum is bounded below by $1/2$, by grouping its first two and next two terms. Thus all derivatives of each fixed order of $f$ are uniformly bounded, by compactness with $X^{-1}\in[0,1/4]$.

\emph{Step 2.} \emph{Make an integer determinant small.}
Fix $\eta>0$ and let $L\ge2$ be a sufficiently large integer in terms of $\eta$. Set $D=3L$ and $J=D(D-1)/2$. Take $D$ distinct solutions in an interval of length $\theta$ in $s$. Their $u$ are distinct since each $u$ determines $z$. Form the $D$ by $D$ evaluation matrix with columns
\[
 u^i z^j,\qquad 0\le i<L,\quad 0\le j\le2 .
\]
For the set $\mathcal I$ of these indices, the column factors have product
\[
 \prod_{(i,j)\in\mathcal I} U^i V^j=
 U^{3\sum_{i=0}^{L-1}i}V^{L(0+1+2)}
 = U^{3L(L-1)/2}V^{3L}.
\] After taking $U^iV^j$ out of each column, its entries are values of $s^i f(s)^j$. Their derivatives through order $D-1$ are $O_L(1)$. For abscissae $s_1,\ldots,s_D$ replace row $a$ by the divided difference on the first $a$ abscissae, applied to each column. For a column function $g$, the new entry in row $a$ is the leading coefficient of its interpolation polynomial of degree at most $a-1$ on those points, namely
\[
 \sum_{i=1}^a\frac{g(s_i)}{\prod_{1\le b\le a,\ b\ne i}(s_i-s_b)} .
\]
This lower triangular row operation has diagonal entry $\prod_{b<a}(s_a-s_b)^{-1}$. Each new entry is bounded by the supremum of the derivative of order $a-1$ divided by $(a-1)!$, by repeated Rolle's theorem. Restoring the Vandermonde and column factors gives the integer determinant $\mathcal D$ the bound
\[
 |\mathcal D|\le C_L U^{3L(L-1)/2}V^{3L}\theta^J .
\]
Take $\theta=c_L U^{-1/3}X^{-\eta}$ with $0<c_L\le1$. Since $V\le X^{4/3}$ and $3L(L-1)/2-J/3=-L$, we obtain
\[
 |\mathcal D|\le C_L c_L^J U^{-L}X^{4L-\eta J}.
\]
Choose $L$ so that $\eta J\ge4L$ and then $c_L$ so that $C_L c_L^J<1$. The determinant vanishes.

\emph{Step 3.} \emph{Bound the number of points per interval.}
The matrix of all solutions in this interval has rank less than $D$, also if fewer than $D$ solutions occur. Hence some nonzero polynomial $P(u,z)$ of total degree at most $L+1$ and $z$-degree at most two vanishes on all these points. The quartic $kz^3-\Phi_5(r+ku)$ is irreducible over $\C$ by Eisenstein in $z$ at the linear factor $u-(\zeta-r)/k$, where $\zeta$ is a primitive fifth root of unity. Indeed the constant coefficient has a simple zero there. The quartic cannot divide $P$ by $z$-degree. Their projective closures have no common component, since neither homogenization has the line at infinity as a component. B\'ezout's theorem \cite[\S5.3]{FulInt} gives at most $4(L+1)$ points in this interval.

There are $O_\eta(U^{1/3}X^\eta)$ such intervals per residue class for the two signs together. Multiplying by $5^{\omega(k)}\ll_\eta X^\eta$ and taking $\eta=\varepsilon/2$ proves the claim.
\end{proof}

\subsection{The exceptional valuation drop}

\begin{lemma}[A cube on the larger side]\label{lem:cube}
There are $O_\varepsilon(X^{4/5+\varepsilon})$ integers $X/2<|x|\le X$ admitting a witness $2\le |y|<|x|$ with $\Sigma_8(x)=\Sigma_8(y)$ and a prime $p>Y$ with $v_p(n_x)=3$, $v_p(n_y)=1$.
\end{lemma}
\begin{proof}
\emph{Step 1.} \emph{Force a common unit.}
Put $e_q=v_q(n_x)$ for each prime $q$. The unit sending $\mathbf e(x)$ to $\mathbf e(y)$ is $3$ because $3^{-1}=3\bmod8$. Thus
\[
 v_q(n_y)\ge3e_q\qquad(q>7,\ e_q\in\{1,2\}).
\]
Indeed the least nonnegative residues of $3$ and $6$ modulo eight are $3$ and $6$. For large $X$ we have $p^2>X+1$, and $\gcd(x-1,\Phi_5(x))\mid5$. Indeed $\Phi_5(x)\equiv5\pmod{x-1}$. If $p$ divided $x-1$, its whole cube would divide $x-1$, impossible since $0<|x-1|<p^2$. The prime $p$ therefore satisfies $p^3\mid\Phi_5(x)$. Two distinct primes above $Y$ occurring to exponent at least three would give a divisor larger than $Y^6>2X^4\ge\Phi_5(x)$, an impossibility. Here the upper bound follows from $\Phi_5(x)\le X^4\sum_{j=0}^4 X^{-j}<2X^4$ for $X\ge2$.

\emph{Step 2.} \emph{Discard large contributions from smaller primes.}
Set $\delta=3/10$ and define
\[
 W=\prod_{q\le7}q^{e_q}
     \prod_{\substack{7<q\le Y\\e_q\ge3}}q^{e_q},
\]
where the products run over primes. First discard the parameters with $q^3\mid n_x$ for some $X^{2/3}<q\le Y$. Their number is at most
\[
 5\left(2X\sum_{j>X^{2/3}}j^{-3}+\pi_{\rm pr}(Y)\right)=O(X^{4/5}).
\]
For each remaining $x$ with $W>X^\delta$ construct a divisor $D$ by inserting the factors of $W$ until the product first exceeds $X^\delta$. For $q\le7$ insert single factors $q$. For $q>7$ insert $q^3$ first, then the remaining copies of $q$ singly. For $q>7$ with $e_q\ge3$ and $q\le Y$ the preceding exclusion gives $q\le X^{2/3}$. Each step therefore multiplies by at most $X^2$, so
\[
 X^\delta<D\le X^{2+\delta}.
\]
Every prime above seven dividing $D$ has exponent at least three.

There are $O(Z^{1/3})$ positive integers of the latter kind up to $Z$. Indeed write each as $d_0 a^3b^4c^5$ where $d_0$ is supported on primes at most seven. Every exponent at least three is either a multiple of three or has the form $4+3j$ or $5+3j$ with $j\ge0$. Counting choices for $a$ gives the upper bound
\[
 Z^{1/3}\prod_{q\le7}(1-q^{-1/3})^{-1}
         \sum_{b,c\ge1} b^{-4/3}c^{-5/3}\ll Z^{1/3}.
\]
On a dyadic interval $Z<D\le2Z$ the root count for $D\mid n_x$ therefore costs $O_\varepsilon(X^\varepsilon(XZ^{-2/3}+Z^{1/3}))$, taking the exponent in the divisor bound sufficiently small. Summing the two geometric series from $X^\delta$ to $X^{2+\delta}$ gives
\[
 \ll_\varepsilon X^\varepsilon
       \big(X^{1-2\delta/3}+X^{(2+\delta)/3}\big)
 =X^\varepsilon O(X^{4/5}+X^{23/30}).
\]
We may now assume $W\le X^\delta$.

\emph{Step 3.} \emph{Use the quartic estimate.}
Put $R_x=n_x/(p^3 W)$. Every prime in $R_x$ is above seven, distinct from $p$, with exponent one or two, by the uniqueness of the large cubed prime in Step~1. For each of them Step~1 gives $3v_q(R_x)\le v_q(n_y)$. The prime $p$ is coprime to $R_x$ and has exponent one in $n_y$, so $pR_x^3\mid n_y$. Since $n_x\gg X^5$ and $n_y\le X^5+1$,
\[
 X^5+1\ge n_y\ge p\left(\frac{n_x}{p^3W}\right)^3,
 \qquad p^8\gg X^{10}W^{-3}.
\]
In detail, $n_y p^8 W^3\ge n_x^3$ and $n_x\ge(X/2)^5-1$ give the second bound. Taking the power $-3/8$ gives $p^{-3}\ll X^{-30/8}W^{9/8}$. Consequently the positive integer $k=\Phi_5(x)/p^3$ satisfies
\[
 k\ll X^{4-30/8}W^{9/8}\le X^{1/4+9\delta/8}=X^{47/80}.
\]
Choose an absolute constant $C_1$ so that $k\le K=C_1 X^{47/80}$. We have $K\le X$ for large $X$. Ignoring the primality of $p$ and using Lemma~\ref{lem:progression5} gives a total
\[
 \ll_\varepsilon X^{1/3+\varepsilon}\sum_{k\le K} k^{-1/3}
 \ll_\varepsilon X^{1/3+\varepsilon}K^{2/3}
 \ll_\varepsilon X^{29/40+\varepsilon}.
\]
Here $\sum_{k\le K}k^{-1/3}\le1+\int_1^K t^{-1/3}\,dt$ and $1/3+(2/3)(47/80)=29/40$. The largest exponent among the three steps is $4/5$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:one}]
The individual groups are full by Propositions~\ref{prop:negative}, \ref{prop:generic} and~\ref{prop:51}. For pairs avoiding $51$, distinct signatures give full pair groups by Proposition~\ref{prop:fields}. For a pair containing $51$, one splitting field has degree at most $24$ by Lemma~\ref{lem:girr} and the other has group containing $A_5$. Proposition~\ref{prop:joint} gives fullness for these pairs, then for all finite subsets of $\mathcal T_{8,\pm}$, with stability over finite extensions.

Work on $X/2<|x|\le X$ for large $X$. Any omitted parameter $x$ has a witness $2\le |y|<|x|$ of the same signature, hence of the same sign. For large $X$ one has $H<Y\le X$. The three parts of Lemma~\ref{lem:small} with $Z=Y$ cost $O_\varepsilon(X^{4/5+\varepsilon})$ in total, since $X/H=X^{2/3}$ and $\pi_{\rm pr}(Y)\le Y$. For every remaining $x$ some prime $p>Y$ divides $r_x$. As $p^2>X+1$ and $p\ne5$, the full $p$-part divides $\Phi_5(x)\le2X^4$. Since $p^5>2X^4$, we have $v_p(n_x)\in\{2,3,4\}$. Thus $v_p(n_y)$ is positive by the signature.
\begin{enumerate}
\item If $v_p(n_y)\ge2$, count the witness pairs by Lemma~\ref{lem:conics}.
\item If $v_p(n_y)=1$, equality of parities forces $v_p(n_x)=3$. Apply Lemma~\ref{lem:cube}.
\end{enumerate}
Both contributions are $O_\varepsilon(X^{4/5+\varepsilon})$. The same estimate holds on all smaller dyadic intervals with their own upper endpoint. Their sum is bounded by a convergent geometric series times $X^{4/5+\varepsilon}$, proving the count for the single globally defined set $\mathcal T_{8,\pm}$.

For $J=I_X\cap\mathcal T_8$ projection sends $G_{I_X}$ onto $G_J$, so
\[
 0\le\dim M_{I_X}-\dim G_{I_X}
 \le 10(X-1)+1-(10|J|+1)=10\#(I_X\setminus\mathcal T_8).
\]
\end{proof}

\briefhead{A separate conditional consequence.}
Under Hypothesis~\ref{hyp:mp}, the four values in Theorem~\ref{th:values} for all $x\in\mathcal T_8$ are jointly algebraically independent over $B$. Indeed a polynomial relation involves only a finite subset, to which that theorem applies. This uses no estimate for the size of the complement of $\mathcal T_8$.

\begin{cor}[Sparse restrictions and short intervals]\label{cor:sparse}
Fix $\eta>0$. For every family $J_X\subset I_X^\pm$ with $|J_X|\ge X^{4/5+\eta}$ the proportion of $J_X$ lying in $\mathcal T_{8,\pm}$ tends to one uniformly. This includes positive primes up to $X$ and intervals in $I_X$ of length at least $X^{4/5+\eta}$, up to rounding endpoints.
\end{cor}
\begin{proof}
Take $\varepsilon=\eta/2$ in Theorem~\ref{th:one} and divide by $|J_X|$. The omitted proportion is $O_\eta(X^{-\eta/2})$. For primes take any fixed $0<\eta<1/5$ and use $\pi_{\rm pr}(X)\sim X/\log X$ \cite{DavInt}.
\end{proof}

\subsection{A separate connection with diversity of number fields}

Projective conjugacy is stronger than equality of fixed fields. For field diversity in the sense discussed by Bilu and Luca \cite{BL}, an independent input on large square divisors gives a conclusion directly about the fields.

\begin{prop}[Discriminant classes assuming a large-prime estimate]\label{prop:quartic}
Fix $\sigma\in\{1,-1\}$ and assume that for some $\delta>0$ one has
\[
 \#\{N<t\le2N:\ p^2\mid\Phi_5(\sigma t)\text{ for some prime }p>N\}
      \ll N^{1-\delta}
\]
with integer $t$. Among $x=\sigma t$, $2\le t\le X$, all but $O(X/\log X)$ are the representatives of smallest absolute value of their classes $d_x$ on this half-line. The counts of distinct quadratic fields, distinct $S_5$ splitting fields and isomorphism classes of degree-five root fields from these parameters are each $X-O(X/\log X)$.
\end{prop}
\begin{proof}
The displayed estimate is the specialization of the claim in \cite[Proposition~1.4]{OSQ} to $f(T)=\Phi_5(\sigma T)$. We take the estimate as a hypothesis here. The polynomial is primitive with positive leading coefficient, and the power in that proposition is $\deg f-2=2$. Both signs are irreducible over $\Q$, since $\Phi_5(T+1)=T^4+5T^3+10T^2+10T+5$ is Eisenstein at five and invertible affine changes preserve irreducibility.

For a repeated class take the witness of smaller absolute value. Lemma~\ref{lem:small} with $Z=X$ accounts for $O(X/\log X)$ parameters by the prime number theorem \cite{DavInt}. The remaining ones require a prime $p>X$ with $p^2\mid x^5-1$. For large $X$ we have $|x-1|\le X+1<p^2$ and $p\ne5$. The two factors $x-1$ and $\Phi_5(x)$ have gcd dividing five, so $p^2\mid\Phi_5(x)$. Apply the assumed estimate on dyadic intervals $N<t\le2N$ below $X$, where $p>X$ implies $p>N$. Decreasing $\delta$ if necessary to ensure $0<\delta<1$, the sum is $O(X^{1-\delta})$.

Discard $51$ and the at most one least representative of the trivial square class. By Lemma~\ref{lem:g} and Proposition~\ref{prop:negative}, every remaining group contains $A_5$ and the nontrivial discriminant makes it $S_5$. Different classes give different quadratic fields $\Q(\sqrt{d_x})$, hence different splitting fields by uniqueness of the quadratic subfield. The five roots are conjugate by transitivity, so adjoining any one of them gives a degree-five field with normal closure the indicated splitting field. Isomorphic root fields would have conjugate normal closures in $\qb$, which would be equal since the closures are normal.
\end{proof}

The large-prime hypothesis is used only for the range $p>X$ in
Proposition~\ref{prop:quartic}. Theorem~\ref{th:one} treats this range
by comparing valuations at a pair of arguments.

\section{Discriminant collisions under the classical abc hypothesis}\label{sec:abcplus}

Write $[w]$ for the image of $w\in\Q^\times$ in
$\Q^\times/\Q^{\times2}$. We ask when $d_x=[5(1-x^5)]$ alone
distinguishes two parameters. We use the $abc$ conjecture of Masser
and Oesterl\'e in its classical form. See \cite{Oesterle} and
Granville's applications to power divisors \cite{GranP}. The proofs
of Theorems~\ref{th:all-ell} and~\ref{th:one} are independent of this
hypothesis.

\begin{hyp}[Classical abc over the rationals]\label{hyp:abcplus}
For each $\beta>1$ there is $K_\beta\ge1$ such that for coprime
positive integers $a+b=c$ one has
\[
 c\le K_\beta\operatorname{rad}(abc)^\beta,\qquad
 \operatorname{rad}(h)=\prod_{\ell\mid h,\ \ell\ {\rm prime}}\ell
 \quad(0\ne h\in\Z).
\]
\end{hyp}

For a reduced fraction $x=a/b$ with $b>0$ put
$H(x)=\max(|a|,b)$ and $\operatorname{den}(x)=b$.
Define
\[
 \xi_*=\frac{17-\sqrt{281}}{4}=0.05923634\ldots .
\]
\begin{theorem}[The quintic discriminant]\label{th:abcquintic}
Assume Hypothesis~\ref{hyp:abcplus}. Fix $0\le\xi<\xi_*$.
There are only finitely many distinct unordered pairs $x,y\in\mathcal X_\Q$
with $x\ne y$, $d_x=d_y$ and
\[
 \operatorname{den}(x)\le H(x)^\xi,\qquad
 \operatorname{den}(y)\le H(y)^\xi .
\]
In particular, for each $\sigma\in\{1,-1\}$ there is a nonnegative
integer $c_\sigma$ such that for all sufficiently large $T$,
\[
 \#\{d_{\sigma n}:2\le n\le T,\ n\in\Z\}
     =\lfloor T\rfloor-1-c_\sigma .
\]
\end{theorem}

In this appendix $A,B$ are nonzero integer coefficients, independent of the auxiliary period field. The integral case for the quintic also follows from Granville's corrected
Theorem~8.1 \cite{GranCorr}. For $f(t)=A+Bt^k$, $AB\ne0$, take $h=A$.
Then $f$ is separable, $h$ is constant, and $f-h$ has one distinct root.
The degree condition is $k>(5+\sqrt{17})/2$. Equality of the two
ratios $h/f$ forces equality of the two positive arguments.
For negative values replace $f,h$ simultaneously by $-f,-h$. To account for the qualification on the twist in the corrected theorem, write a nonzero integral value as $d v^2$ with $d$ signed squarefree. That theorem handles all sufficiently large $|d|$ after the choice of sign. For the finitely many remaining $d$, the smooth completion of $d v^2=f(t)$ has genus $\lfloor(k-1)/2\rfloor\ge2$ when $k\ge5$, so Faltings \cite{Falt1983} gives finitely many arguments for each fixed $d$. For negative inputs replace $B$ by $(-1)^kB$. The two integer ranges for the quintic in Theorem~\ref{th:abcquintic} have opposite signs of $d_x$.
The radical criterion below permits different exponents at the two
arguments. The extension to growing denominators follows by applying
$abc$ a second time after clearing the square in the quotient.

\subsection{A radical criterion}

We record how we apply abc to signed, possibly nonprimitive triples.
Suppose $U-V=W\ne0$, $UV\ne0$, and $g=\gcd(U,V)>0$.
After division by $g$ and rearrangement by sign, the largest absolute
value is the sum of the other two. Thus
\begin{equation}\label{eq:abc-cross}
 |U|^{1/\beta}\le K_\beta^{1/\beta}
       g^{1/\beta-1}\operatorname{rad}(UV)|W|
 \le K_\beta^{1/\beta}\operatorname{rad}(UV)|W|.
\end{equation}
In full, $g\mid W$ and the coprime triple of absolute values gives
\[
 (|U|/g)^{1/\beta}\le K_\beta^{1/\beta}
 \operatorname{rad}\big((U/g)(V/g)(W/g)\big)
 \le K_\beta^{1/\beta}\operatorname{rad}(UV)\,|W|/g .
\]
Multiply by $g^{1/\beta}$ and use $1/\beta-1<0$.
We also use
$\operatorname{rad}(F)\le |F|/v^{r-1}$ when $v^r\mid F\ne0$,
as follows by bounding the radical of $v^r$ by $v$.
In estimates with an arbitrary $\varepsilon>0$ we choose $\beta$
sufficiently close to $1$ and decrease intermediate error exponents
as needed. For example, if $|U|\ll X^C$, then
$|U|^{1-1/\beta}\ll X^\varepsilon$ for $C(1-1/\beta)<\varepsilon$.

\begin{theorem}[Inputs with small radicals]\label{th:abcrad}
Assume Hypothesis~\ref{hyp:abcplus}. Fix nonzero integers $A,B$,
an integer $r\ge2$ and a real number $0\le\delta\le 1-1/r$ such that
\[
 E_r(\delta)=2\delta+\frac{\delta(r+1-r\delta)}{r-1}<1 .
\]
Only finitely many positive integers $X>Y$ satisfy
\[
 \operatorname{rad}(X)\le X^\delta,\qquad
 \operatorname{rad}(Y)\le Y^\delta,\qquad
 \frac{A+BX}{A+BY}\in\Q^{\times r}.
\]
For $r=2$ this holds for $\delta<(5-\sqrt{17})/4$. In particular,
one may take \emph{all} distinct perfect powers $X=n^k$, $Y=m^j$
with $k,j\ge5$ simultaneously. The finiteness concerns the values
$X,Y$, so identities such as $2^{10}=4^5$ are excluded.
\end{theorem}
\begin{proof}
Write $f(X)=A+BX$. Along a putative infinite sequence with $X\to\infty$
take $|f(X)/f(Y)|=(v/u)^r$ with $u,v$ coprime positive integers.
Then $v^r\mid f(X)$. The common divisor of $A,BX,f(X)$ divides $|A|$.
Applying abc to $A+BX=f(X)$ gives
\[
 X^{1/\beta}\ll_\beta \operatorname{rad}(X)\operatorname{rad}(f(X))
       \ll X^{1+\delta}/v^{r-1},
 \qquad v^{r-1}\ll_\varepsilon X^{\delta+\varepsilon}.
\]
The strict inequality $E_r(\delta)<1$ implies
$r\delta/(r-1)<1$. Hence $|f(Y)|\ge |f(X)|/v^r\to\infty$.
More precisely $|f(Y)|\gg X^{1-r(\delta+\varepsilon)/(r-1)}$ for a sufficiently small $\varepsilon$, so $Y\to\infty$. Both values now have the sign of $B$, $v>u$, and
$Y\asymp X(u/v)^r$. In
\[
 B X u^r-B Y v^r=A(v^r-u^r)
\]
the right side is nonzero. Equation~\eqref{eq:abc-cross} gives
\[
 X u^r\ll_\varepsilon X^\varepsilon
     X^\delta Y^\delta u v^{r+1}
 \ll X^{2\delta+\varepsilon}u^{1+r\delta}v^{r+1-r\delta}.
\]
Since $r-1-r\delta\ge0$, we may drop $u^{r-1-r\delta}\ge1$
from the left after division. With an intermediate loss $\eta>0$ the resulting bound is
\[
 X\ll_\eta X^{2\delta+\eta}
   \left(X^{(\delta+\eta)/(r-1)}\right)^{r+1-r\delta}
 =X^{E_r(\delta)+\eta(1+(r+1-r\delta)/(r-1))}.
\]
Choose $\eta$ so that the exponent is below one. This contradicts $X\to\infty$.
For perfect powers use $\operatorname{rad}(n^k)\le n$ and
$E_2(1/5)=23/25$.
\end{proof}

\begin{prop}[An explicit dependence on the abc constant]\label{prop:abcconstant}
Suppose that the inequality $c\le K_\beta\operatorname{rad}(abc)^\beta$ for coprime positive integers $a+b=c$ holds for a single exponent
$1<\beta<45/44$ with $K_\beta\ge1$. Then every collision
$d_m=d_n$, $2\le m<n$ integral, satisfies
\[
 n^{90-88\beta}\le (32/31)^\beta K_\beta^{18}.
\]
\end{prop}
\begin{proof}
Take $(n^5-1)/(m^5-1)=(v/u)^2$ in lowest terms with $v>u>0$.
Since $v^2\mid n^5-1$ and $n^5u^2-m^5v^2=v^2-u^2>0$,
the applications of $abc$ to $1+(n^5-1)=n^5$ and
\eqref{eq:abc-cross} to the latter difference give
\[
 \begin{aligned}
 n^{5/\beta}&\le K_\beta^{1/\beta}n\operatorname{rad}(n^5-1)
       \le K_\beta^{1/\beta}n^6/v,\\
 n^{5/\beta}u^{2/\beta}&\le
 K_\beta^{1/\beta}nmuv(v^2-u^2)\le K_\beta^{1/\beta}nmuv^3.
 \end{aligned}
\]
Also $(31/32)m^5\le m^5-1=(n^5-1)(u/v)^2$, so
\[
 \begin{aligned}
  m&\le(32/31)^{1/5}n(u/v)^{2/5},\\
  n^{5/\beta-2}u^{2/\beta-7/5}
  &\le (32/31)^{1/5}K_\beta^{1/\beta}v^{13/5}.
 \end{aligned}
\]
The exponent on $u$ is positive. Insert the upper bound for $v$ and
raise to the power $5\beta$. The left exponent becomes
\[
 5\beta\left(\frac5\beta-2-\frac{13}{5}\left(6-\frac5\beta\right)\right)
 =90-88\beta ,
\]
and the exponent on $K_\beta$ becomes $5(1+13/5)=18$.
\end{proof}
For instance $\beta=51/50$ gives $n\le(32/31)^{17/4}K_\beta^{75}$.
A numerical cutoff requires an explicit $K_\beta$. This calculation
alone gives no certificate that the exceptional set is empty.

\begin{cor}[A cutoff from a maximum-form abc estimate]\label{cor:tower}
Suppose that for every coprime positive triple $a+b=c$ one has
$c\le\max(T,\operatorname{rad}(abc)^{46/45})$ with fixed $T\ge1$.
Then each positive integral collision $2\le m<n$ satisfies
\[
                     n\le T^{23/64}.
\]
\end{cor}
\begin{proof}
Set $\beta=46/45$ and suppose $n>T^{23/64}$. Then $n^5>T$
and the first application in Proposition~\ref{prop:abcconstant} gives
$v\le n^{6-5/\beta}$ with no multiplicative constant. In the second
application the common divisor $g$ divides $v^2-u^2>0$, so the
largest primitive term satisfies
\[
  n^5u^2/g\ge n^5/v^2\ge n^{10/\beta-7}=n^{64/23}>T .
\]
Thus both applications use the radical alternative. The same argument
gives $n^{2/45}\le(32/31)^{46/45}$, hence $n\le(32/31)^{23}<3$, contradicting $n>m\ge2$.
\end{proof}
For example, the proposed effective abc estimate in \cite{ABCext}, with $\epsilon=1/45$ and $1+\lceil1/\epsilon\rceil=46$, if accepted, gives
$T=\operatorname{tow}_6(46\cdot10^{15})$ with
$\operatorname{tow}_0(t)=t$, $\operatorname{tow}_{i+1}(t)=2^{\operatorname{tow}_i(t)}$.
In this application the bound on $n$ depends only on the threshold $T$ in the stated maximum-form estimate.

\subsection{Square inputs and the fourth power}

\begin{prop}[A separate threshold for squares]\label{prop:abcsquares}
Assume Hypothesis~\ref{hyp:abcplus} and fix $A,B\in\Z\setminus\{0\}$.
For $0\le\delta<1/3$ there are only finitely many pairs of distinct positive squares $X>Y$ with $\operatorname{rad}(X)\le X^\delta$, $\operatorname{rad}(Y)\le Y^\delta$ and $(A+BX)/(A+BY)\in\Q^{\times2}$.
In particular take $X=n^k$, $Y=m^j$ with positive integral bases and even exponents $k,j\ge4$. Both radicals are bounded by the fourth root of the corresponding input, so $\delta=1/4$ works simultaneously for all these exponents.
\end{prop}
\begin{proof}
Suppose there is an infinite sequence of such pairs with $X\to\infty$. Write $X=s^2$, $Y=t^2$, $s>t>0$ and $f(Z)=A+BZ$. Define the coprime positive integers $u,v$ by $f(X)/f(Y)=(v/u)^2$. The first estimate in the proof of Theorem~\ref{th:abcrad} uses only $\operatorname{rad}(X)\le X^\delta$ and $v^2\mid f(X)$. It gives $v\ll_\varepsilon X^{\delta+\varepsilon}$ even when the final condition on $E_2(\delta)$ there fails. Thus $|f(Y)|\ge|f(X)|/v^2\gg_\varepsilon X^{1-2\delta-2\varepsilon}\to\infty$ for sufficiently small $\varepsilon$. Eventually both values have the sign of $B$ and $v>u$.
Set $a=su-tv$. The relation
\[
 B a(2su-a)=A(v^2-u^2)
\]
implies $a\ne0$ and $|a|u\ll v^2/s$, since $2su-a=su+tv\ge su$.
Reduction modulo $v$ gives $v\mid B a^2+A u^2$. If this last
integer is nonzero, then
\[
 v\le |B a^2+A u^2|\ll (|a|u)^2\ll v^4/X .
\]
This contradicts $\delta<1/3$ for $X$ large.

Otherwise $-A/B=c^2$ for a fixed positive rational $c$, and
$a=\pm cu$. The sign is negative since $v>u$.
The displayed relation gives $v^2=2u^2(1+s/c)$ and $tv=(s+c)u$,
whence
\[
 Y=t^2=(s+c)^2u^2/v^2=\frac{(s+c)^2}{2(1+s/c)}=\frac{c(s+c)}2.
\] For $c=c_1/c_2$ in lowest terms the relation becomes $2c_2^2Y=c_1 c_2 s+c_1^2$, so the gcd of the three terms divides $c_1^2$. Also $\operatorname{rad}(s)=\operatorname{rad}(X)\le X^\delta$ and $\operatorname{rad}(Y)\le Y^\delta\ll X^{\delta/2}$.
Thus $s\ll_\beta(\operatorname{rad}(s)\operatorname{rad}(Y))^\beta
\ll X^{3\delta\beta/2}$ by abc. Choosing $\beta>1$ with
$3\delta\beta<1$ contradicts $s=X^{1/2}$.
\end{proof}

For degree two there is an unconditional obstruction. For every
integer $m\ge2$, $n=2m^2-1>m$ satisfies
$n^2-1=4m^2(m^2-1)$. For degree three the distinct arguments
$2,4,22$ give $7,7\cdot3^2,7\cdot39^2$ for $t^3-1$.
The radical estimates above do not decide finiteness in the cubic case.

\subsection{Growing denominators}

\begin{theorem}[Rational binomials]\label{th:abcden}
Assume Hypothesis~\ref{hyp:abcplus}. Fix $A,B\in\Z\setminus\{0\}$, an integer
$k\ge4$ and $0\le\xi<1$. For odd $k$ assume
\begin{equation}\label{eq:abcodd}
 k-2>(2k+3)\xi,\qquad
 k^2-5k+2-(k^2+2k-1)\xi+(k-1)\xi^2>0 .
\end{equation}
For even $k$ assume $\xi<(k-3)/(3k+3)$.
There are only finitely many pairs $x,y\in\Q$ satisfying
\[
 x^k\ne y^k,\quad
 \frac{A+Bx^k}{A+By^k}\in\Q^{\times2},\quad
 \operatorname{den}(w)\le H(w)^\xi\quad(w=x,y).
\]
In particular every fixed $k\ge4$ admits the common range
$0\le\xi<\xi_*$.
\end{theorem}
\begin{proof}
Suppose there are infinitely many pairs. Order them by $|x|\ge |y|$.
For each $w$ in the stated range,
\[
 H(w)^{1-\xi}\le H(w)/\operatorname{den}(w)=\max(1,|w|).
\]
Bounded height allows only finitely many reduced fractions. We can
therefore pass to a sequence with $|x|\to\infty$. Write $|x|=n/p$
in lowest terms. Here $p,q$ denote positive denominators. Eventually
$H(x)=n$ and $p\le n^\xi$. Let $e\in\{0,1\}$ be the parity of $k$.
For a reduced $w=a/b$ put
\[
 F_w=b^e(Ab^k+Ba^k),\qquad [F_w]=[A+Bw^k].
\]
Write $F_x/F_y=(v/u)^2$ with coprime positive $u,v$.
Since $u^2F_x=v^2F_y$ and $(u,v)=1$, we have $v^2\mid F_x$ and $u^2\mid F_y$. Apply abc to the two terms of $Ap^k+B(\pm n)^k$ and their sum. Their gcd divides $|AB|$ prime by prime because $(n,p)=1$. The radical of the product divides the product of the radicals of $AB,n,p$ and the sum. If $e=1$ the primes of $p$ are already included in $\operatorname{rad}(F_x)$. If $e=0$ we bound their contribution by $p$. Since $|F_x|\asymp p^e n^k$ and $\operatorname{rad}(F_x)\le |F_x|/v$, this gives
\[
 n^{k/\beta}\ll_\beta
        n p^{1-e}\operatorname{rad}(F_x)
        \ll p n^{k+1}/v,\qquad
 v\ll_\varepsilon p n^{1+\varepsilon}.
\]
Here $k(1-1/\beta)<\varepsilon$ suffices. Now $|F_y|=|F_x|u^2/v^2\ge |F_x|/v^2$. Decreasing the preceding $\varepsilon$ by a factor of two shows that $|F_y|\gg_\varepsilon n^{k-2-\varepsilon}p^{e-2}$
tends to infinity in the stated ranges. Hence $|y|\to\infty$.
Write $|y|=m/q$ in lowest terms, $q>0$, $q\le m^\xi$.
For odd $k$, the signs of $x,y$ agree eventually because $F_x,F_y$
have equal signs. Absorb their common sign into $B$ if needed.
For even $k$ both signs have already disappeared.
We have $n/p>m/q$ and
\begin{equation}\label{eq:abcdenprep}
 \frac vu\asymp\left(\frac{p^e n^k}{q^e m^k}\right)^{1/2},
 \qquad q^e m^k\gg_\varepsilon n^{k-2-\varepsilon}p^{e-2}.
\end{equation}
All variables are polynomially bounded in $n$ since
$m^{1-\xi}\le m/q\le n$ and $u^2\mid F_y$. Cross multiplication gives
\begin{equation}\label{eq:abcdenx}
 Bp^e n^k u^2-Bq^e m^k v^2=A(q^{k+e}v^2-p^{k+e}u^2).
\end{equation}
The right side is nonzero, since vanishing on both sides implies
$(n/p)^k=(m/q)^k$. Its absolute value is $\ll q^{k+e}v^2$ by
\eqref{eq:abcdenprep} and $n/p>m/q$.

\emph{Odd degree.} Applying \eqref{eq:abc-cross} to \eqref{eq:abcdenx} gives
\[
 p n^k u^2\ll_\varepsilon n^\varepsilon p n q m u v\,q^{k+1}v^2 .
\]
Divide by $p n u^2$, use \eqref{eq:abcdenprep} on $v/u$ and
$v\ll_\varepsilon pn^{1+\varepsilon}$ on the remaining two factors.
Before squaring the inequality reads
\[
 n^{k-1}\ll_\varepsilon n^\varepsilon q^{k+2}m(v/u)v^2
 \ll_\varepsilon n^{k/2+2+\varepsilon}p^{5/2}q^{k+3/2}m^{1-k/2},
\]
where the initial losses were chosen with sum at most $\varepsilon$. After rearranging, squaring and renaming that loss, we obtain
\[
 n^{k-6}m^{k-2}\ll_\varepsilon n^\varepsilon p^5 q^{2k+3}.
\]
Thus
\[
 m^{k+\xi}\gg_\varepsilon n^{k-2-\xi-\varepsilon},
 \qquad
 m^{k-2-(2k+3)\xi}\ll_\varepsilon n^{6-k+5\xi+\varepsilon}.
\]
The lower exponent for $m$ exceeds the upper one for small
$\varepsilon$, because
\[
 \begin{aligned}
 &(k-2-\xi)(k-2-(2k+3)\xi)-(k+\xi)(6-k+5\xi)\\
 &\hspace{12mm}=2\big(k^2-5k+2-(k^2+2k-1)\xi+(k-1)\xi^2\big)>0 .
 \end{aligned}
\]
This is the desired contradiction.

\emph{Even degree.} Write $h=k/2$ and $a=n^h u-m^h v$.
By \eqref{eq:abcdenx}, $a\ne0$,
$|a|u\ll q^k v^2/n^h$ and $v\mid B a^2+A p^k u^2$.
Indeed $(n^hu+m^hv)a$ is the difference of squares on the left after division by $B$, and $a\equiv n^hu\bmod v$. If the divisible integer is nonzero, then
\[
 v\le |B a^2+A p^k u^2|\ll p^k(|a|u)^2
 \ll p^k q^{2k}v^4/n^k ,
\]
using $|a|,u\ge1$. This yields
\[
 n^{k-3}\ll_\varepsilon n^\varepsilon p^{k+3}q^{2k}
                 \le n^{(3k+3)\xi+\varepsilon}.
\]
Indeed $m^{1-\xi}\le m/q<n/p$ gives $q\le(n/p)^{\xi/(1-\xi)}$.
Putting $\lambda=2k\xi/(1-\xi)<k$, we have
\[
 p^{k+3}q^{2k}\le n^\lambda p^{k+3-\lambda}
 \le n^{\lambda+(k+3-\lambda)\xi}=n^{(3k+3)\xi}.
\]
Taking $0<\varepsilon<k-3-(3k+3)\xi$ excludes this case.

If the integer vanishes, $-A/B=c^2$ for a fixed rational $c>0$,
and $a=\pm cp^h u$. Substituting into \eqref{eq:abcdenx} gives
$q^k v^2=2p^k u^2(1\mp (n/p)^h/c)$. Hence $a=-cp^h u$
for $n/p$ large, and $m^h v=(n^h+cp^h)u$. Divide the square of the last identity by $q^k v^2$ and cancel $p^k u^2$. This gives
\[
 (m/q)^k=\frac{((n/p)^h+c)^2}{2(1+(n/p)^h/c)}=\frac{c}{2}\big((n/p)^h+c\big).
\]
Apply abc to $(n/p)^h+c=(2/c)(m/q)^k$ after clearing denominators.
The primitive triple has maximum at least $n^h$ up to a fixed factor,
since for $c=c_1/c_2$ in lowest terms the ratio of its first
two terms is $c_2n^h/(c_1p^h)$ with
$\gcd(c_2n^h,c_1p^h)\mid c_1c_2$. Its prime support lies among the primes
of $nmpq$ and the fixed constants. Thus
\[
 n^h\ll_\beta (nmpq)^\beta
       \ll n^{\beta(1+\xi)(1+1/(2(1-\xi)))} ,
\]
using $m^{1-\xi}\le m/q\ll \sqrt{n/p}$.
For $k=4$ the exponent at $\beta=1$ is at most $172/105<2$
since $\xi<1/15$. For $k\ge6$ it is at most $7/3< h$
since $\xi<1/3$. Taking $\beta$ close to $1$ gives a contradiction.

Finally, for $k=5$ the quadratic in \eqref{eq:abcodd} is
$2-34\xi+4\xi^2$, with smaller root $\xi_*$. The first difference in $k$ of the two left sides after transposition is respectively $1-2\xi$ and $2k-4-(2k+3)\xi+\xi^2$. Both are positive for $k\ge5$ and $0\le\xi<\xi_*<1/15$. At $k=5$ the first condition holds since $3-13/15>0$. The even bound is at least
$1/15>\xi_*$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:abcquintic}]
Take $A=-1$, $B=1$ and $k=5$ in Theorem~\ref{th:abcden}.
Multiplication by $-5$ preserves equality of square classes.
On each integral half-line the total loss in the number of classes
is the sum of the multiplicities minus one over repeated classes.
It stabilizes once the interval contains all entries of all repeated
pairs on that half-line.
\end{proof}

As a consequence, under Hypothesis~\ref{hyp:abcplus} each of the three
field counts in Proposition~\ref{prop:quartic} is $T-O(1)$ on each
half-line. Indeed one discards $51$, the trivial square class and
the finitely many repetitions, then uses the same argument with the
unique quadratic subfield of an $S_5$ splitting field. No separate
large-prime estimate is required for this conditional deduction.

\begin{remark}[Unrestricted rational parameters]\label{rem:abcnegative}
For $t\in\Q^\times\setminus\{\pm1\}$ let $x=-t^2$ and $y=-t^{-2}$.
For every odd $k$,
\[
 \frac{1-y^k}{1-x^k}=-x^{-k}=t^{-2k}.
\]
Thus $d_{-4}=d_{-1/4}=[205]$ is one of infinitely many rational
collisions. At least one of $x,y$ has denominator equal to its
height, which explains why this family escapes the preceding bound.
Equality of discriminant classes does not imply a quadratic twist
of the two representations. The unrestricted separation argument
in the body of the paper uses additional local information.
\end{remark}

\section{Rational collisions of the discriminant class}\label{sec:ratplus}

Here $l\ge5$ is an odd prime exponent independent of the coefficient prime $\ell$. Put $g=(l-1)/2$ and $f(X)=1-X^l$. Let $C$ be the smooth projective model of $u^2=f(x)$.
The branch set of $C\to\mathbf P^1$ is $\mathcal B=\mu_l\cup\{\infty\}$,
where $\mu_l$ denotes the geometric $l$th roots of unity. Each zero is simple and the pole has odd order $l$. Riemann--Hurwitz gives $2g(C)-2=-4+(l+1)=l-3$. For $l=5$ the class of $f(x)$ differs from $d_x$
by the fixed factor $5$, which preserves equality of classes.
In the counts $x,y$ belong to $\mathcal X_\Q$. In geometric arguments they are coordinate functions.
For a reduced fraction $a/b$ with $b>0$, write $H(a/b)=\max(|a|,b)$.
Fix a real height bound $B_*\ge1$. Let $N(B_*)$ count the allowed parameters of height at most $B_*$,
$D_l(B_*)$ the number of distinct square classes $[f(x)]$, and $P_l(B_*)$ the number of
\emph{ordered} pairs $x\ne y$ in this range with $[f(x)]=[f(y)]$.

The surface
\[
 S_l:\qquad z^2=f(x)f(y)
\]
encodes these collisions. Each ordered pair lifts to exactly two points,
since neither factor vanishes. We work on the open set where both
abscissae are finite, nonzero and outside the branch set. The two
components over $x=y$ are excluded from the collision count.

\begin{theorem}[Low-degree rational curves]\label{th:rat-low}
Let $\Gamma$ be a geometrically integral curve over $\Q$ in this open
surface whose smooth projective model is $\mathbf P^1_\Q$. Suppose
$x\ne y$ generically. Both projections, extended to the smooth projective model as maps to $\mathbf P^1$, have degree at least two.
If one has degree two, then $xy=1$, and $\Gamma$ is the reciprocal curve
with birational parametrization
\[
 x=-t^2,\qquad y=-t^{-2},\qquad z=(1+t^{2l})t^{-l}.
\]
Conversely this curve has both projection degrees equal to two.
\end{theorem}

\begin{proof}
Both projections are nonconstant. A constant coordinate would give a
nonconstant map from $\mathbf P^1$ to a quadratic twist of $C$, which
Riemann--Hurwitz forbids. Indeed for $x=x_0$ the map $(y,z/\sqrt{f(x_0)})$ to $C$ over $\qb$ extends across the missing points by properness. Its degree $a>0$ would give $-2\ge a(2g-2)>0$. The argument is symmetric. For the curve theorems used here see \cite[Ch.~IV, \S\S1--2]{Hart}.

For the rigidity of the two projections we use the branch set of $C$
and the action of the deck involution on the Jacobian.

\emph{Rational fractional linear transformations.}
If $M\in\mathrm{PGL}_2(\Q)$ sends a primitive $l$th root $\zeta$
to a primitive $l$th root, then $M(X)=X$ or $1/X$.
Write $M=(aX+b)/(cX+d)$ and $M(\zeta)=\zeta^j$ with $1\le j<l$.
The polynomial $(cX+d)X^j-(aX+b)$ vanishes modulo $\Phi_l$.
For $2\le j\le l-2$ its degree is at most $l-1$ and it has at most four
terms, so it cannot be a nonzero multiple of the $l$-term polynomial
$\Phi_l$. The identity is impossible in that range as well.
For $j=1$ the relation is $c\zeta^2+(d-a)\zeta-b=0$. For $j=l-1$ it is $a\zeta^2+(b-c)\zeta-d=0$. Both have degree below $l-1$, so their coefficients vanish in their respective cases. They give $M(X)=X$ and $M(X)=1/X$, respectively.
A rational fractional linear transformation has a rational inverse and cannot send a nonrational point to a rational one. Thus a permutation of $\mathcal B$ must send a primitive root to a primitive root. Only the identity preserves the whole branch set, since
$1/X$ sends $\infty$ to $0$.

\emph{Rational endomorphisms.}
Write $O$ for the unique point above infinity and put
$J=\operatorname{Jac}(C)=\operatorname{Pic}^0(C)$, $j(p)=[p-O]$.
The map $j$ identifies invariant differentials on $J$ with regular differentials on $C$ \cite[\S2]{Jac}. We claim that $\End_\Q(J)=\Z$.
Indeed the automorphism $\alpha:(x,u)\mapsto(\zeta x,u)$ acts by
characters $1,\ldots,g$ on the forms $\omega_h=x^{h-1}dx/u$ for $1\le h\le g$ (pullback eigenvalue $\zeta^h$). These form a basis since $dx/u$ is regular and nonzero at finite branch points and the orders at $O$ are $2g-2h$. The same operator acts by the remaining nonzero characters modulo $l$ on their conjugates.
Its rational Betti action therefore has characteristic polynomial
$\Phi_l$, with one-dimensional eigenspaces over $\Q(\zeta)$.
Every complex algebraic endomorphism induces a rational Hodge
endomorphism $D$ of $H^1(J(\C),\Q)$. For the rational Betti matrix $A_\alpha$ of $\alpha^*$ its projectors satisfy
\[
 e_h=\frac1l\sum_{k=0}^{l-1}\zeta^{-hk}A_\alpha^k,\qquad
 \sigma_a(e_h D e_i)=e_{ah}D e_{ai},\qquad \sigma_a(\zeta)=\zeta^a .
\]
Here we conjugate matrix entries, without assuming that $\sigma_a$ preserves a Hodge filtration. A nonzero block from character $i$ to character
$j$ gives nonzero blocks from $ai$ to $aj$ for every
$a\in(\Z/l\Z)^\times$ by applying the automorphisms of the splitting
field to the rational linear data. For $i\ne j$ at least one of these
blocks crosses Hodge types. Indeed a unit preserving $\{1,\ldots,g\}$
fixes the sum $g(g+1)/2\not\equiv0\pmod l$, and is thus $1$.
Consequently every such endomorphism commutes with $\alpha$.
The centralizer on rational cohomology is $\Q[\alpha]$, as this
cohomology is one-dimensional over that field. Faithfulness of the
Betti action (a homomorphism of complex tori is determined by its action on the lattice) and the presence of $\alpha$ identify
$\End_\C(J)\otimes\Q$ with $\Q(\zeta)$. Now conjugate algebraic morphisms. Each rational polynomial in $\alpha$ as a quasi-endomorphism is defined over $\Q(\zeta)$, and conjugation sends $\alpha$ to all its primitive powers, so the rationally defined
endomorphisms are rational scalars. Their action on integral homology
makes them integers.

\emph{The degree-one case.}
If $x$ has degree one, the function $y$ is rational in $x$, as is $z$.
The rule $(x,u)\mapsto(y,z/u)$ induces a nonconstant self-map of $C$,
hence an automorphism by Riemann--Hurwitz. Writing $\pi:C\to\mathbf P^1$ for the hyperelliptic map and $A_C$ for this automorphism, we have $\pi A_C=y\pi$. Degrees give $2=2\deg y$. The two sides have the same branch values, hence $y(\mathcal B)=\mathcal B$, so $y=x$. This is the
degree-one obstruction in the method of \cite[\S7]{Granville}.

\emph{The lifted maps.}
Choose a rational coordinate $t$ on the normalization. By symmetry we may now assume $x=R(t)$ has degree two on the normalization and write
$y=S(t)$ with $b=\deg S\ge2$. Let $X$ be the smooth projective model
of $u^2=f(R(t))$. This double cover is geometrically connected,
since otherwise there would be a nonconstant map from $\mathbf P^1$
to $C$ over $\qb$. The two maps
\[
 P=(R,u):X\longrightarrow C,\qquad Q=(S,z/u):X\longrightarrow C
\]
have respective degrees $2,b$, by comparison with the maps to the
abscissa lines. Indeed $\pi P=R\pi_X$ and $\pi Q=S\pi_X$ for the double cover $\pi_X:X\to\mathbf P^1_t$, so $2\deg P=4$ and $2\deg Q=2b$. Branching is possible only over $R^{-1}\mathcal B$. There are at most $2(2g+2)$ branch points of
$X\to\mathbf P^1_t$. Thus $2g_X-2\le-4+2(2g+2)=4g$ and Riemann--Hurwitz for
$Q$ gives
\begin{equation}\label{eq:rat-b}
 b(g-1)\le g_X-1\le2g.
\end{equation}
Let $i$ be the deck involution of $P$. It fixes $u$ and on $t$ acts by
the involution of $\Q(t)/\Q(R)$. It commutes with the involution
$u\mapsto-u$.

\emph{Descent of the second abscissa.}
Since $P$ is a double cover, the $i$-invariant morphism
$w\mapsto jQ(w)+jQ(iw)$ descends to a morphism $A:C\to J$ over $\Q$.
Indeed the invariant map factors rationally through the fixed field
$\Q(X)^i=P^*\Q(C)$ and extends on $C$ by properness. Set $T=A(O)$.
The universal property of the Jacobian \cite[Proposition~6.1]{Jac}
and $\End_\Q(J)=\Z$ imply $A-T=[n]\circ j$ for an integer $n$.
In particular
\begin{equation}\label{eq:rat-trace}
 jQ(w)+jQ(iw)=n jP(w)+T,\qquad T\in J(\Q)[2].
\end{equation}
For the torsion assertion write $\iota_X,\iota_C$ for the involutions
negating the ordinate. Since $p+\iota_C p\sim2O$,
\[
 j\iota_C=-j,\qquad P\iota_X=\iota_C P,\qquad Q\iota_X=\iota_C Q,
 \qquad i\iota_X=\iota_X i .
\]
Adding \eqref{eq:rat-trace} at $w$ and $\iota_Xw$ gives $2T=0$.

Assume for contradiction that $S\circ i\ne S$. The three abscissae
of $P,Q,Q\circ i$ are then distinct at the generic point. For $g\ge3$,
differentiate \eqref{eq:rat-trace} against the first three invariant
forms of $J$, identified on $C$ with $dx/u,x\,dx/u,x^2dx/u$.
The resulting three columns are nonzero scalar multiples of
$(1,x,x^2)^{\rm t}$ evaluated at the three abscissae, using a local
parameter on $X$ and separability. Write $R_0=R$, $R_1=S$, $R_2=S\circ i$ and $u_j$ for the corresponding ordinates. In a separating parameter $\lambda$ put $b_j=(dR_j/d\lambda)/u_j$. Pullback of an invariant form by addition is the sum of its pullbacks. Hence
\[
 \begin{pmatrix}1&1&1\\R_0&R_1&R_2\\R_0^2&R_1^2&R_2^2\end{pmatrix}
 \begin{pmatrix}-nb_0\\b_1\\b_2\end{pmatrix}=0.
\]
The determinant $\prod_{j<k}(R_k-R_j)$ is nonzero, whereas $b_1 b_2\ne0$. This includes the case $n=0$.

\emph{Genus two and the bound on the trace.}
Here $b\le4$ by \eqref{eq:rat-b}. For any nonzero holomorphic
differential $\omega$ on $C$, the pullbacks $P^*\omega,Q^*\omega$
have squared norms $2\|\omega\|^2,b\|\omega\|^2$ in the integral
Hermitian pairing $\langle\eta,\xi\rangle=(\sqrt{-1}/2)\int\eta\wedge\bar\xi$ on the applicable curve, by change of variables outside the branch sets. Equation~\eqref{eq:rat-trace} gives $Q^*\omega+i^*Q^*\omega=nP^*\omega$. Since $i^*$ is unitary and fixes $P^*\omega$,
\[
 2\langle Q^*\omega,P^*\omega\rangle=n\|P^*\omega\|^2=2n\|\omega\|^2.
\]
Cauchy--Schwarz gives $n^2\le2b\le8$. Composing $Q$ with the
hyperelliptic involution if necessary, we may assume $0\le n\le2$. This changes $n$ to $-n$, fixes $T=-T$ and leaves $S$ unchanged.

\emph{Rational two-torsion and the short trace cases.}
The only possible values of $T$ are $0$ and $j(W)$ with $W=(1,0)$.
Indeed the geometric two-torsion is represented by even subsets of
the six branch points modulo complements. To see this, the five
classes of finite Weierstrass points minus $O$ have order two and
sum to zero by the divisors of $x-a$ and $u$. No further relation
occurs, since a relation reduces by complementation to a singleton
or pair, and the only moving degree-two linear system is the
hyperelliptic pencil $|2O|$. Indeed the divisor of $dx/u$ is $2O$, and Riemann--Roch gives
\[
 h^0(C,\mathcal O(D))=1+h^0(C,\mathcal O(2O-D))
\]
for every divisor $D$ of degree two. The last term is nonzero exactly when $D\sim2O$. The pencil has basis $1,x$, so its members are hyperelliptic fibres. Two distinct branch points never form such a fibre, including the pair of a finite point and $O$. This gives $2^{5-1}=16$ classes, all the geometric two-torsion by the complex torus description.
Each nonzero class thus has a unique representative of size two,
and the four primitive fifth roots form a single Galois orbit. The only stable pair consists of $O$ and $W$.

Put $\Theta=j(C)$, a symmetric theta divisor on this genus-two
Jacobian. If $n=0$, surjectivity of $Q$ gives $T-\Theta=\Theta$.
For $a\in J$ let $t_a$ denote translation by $a$. The translation stabilizer is trivial since $\Theta$ defines a
principal polarization \cite[\S6]{Jac}. A stabilizing translation belongs to the kernel of $a\mapsto t_a^*\mathcal O(\Theta)\otimes\mathcal O(-\Theta)$, which is an isomorphism. Thus $T=0$ and $jQ(iw)=-jQ(w)$ implies $Q(iw)=\iota_C Q(w)$ by injectivity of $j$, contradicting $S\circ i\ne S$.
If $n=1$, the divisor $Q(w)+Q(iw)$ on $C$ is linearly equivalent
to $P(w)+O$ or $P(w)+W$. Each latter divisor is generically
nonspecial and so is the unique effective divisor in its class by
Riemann--Roch. This would make one of the two nonconstant maps
constant, since the generic unordered pair would contain $O$ or $W$. An irreducible curve cannot be the union of the two proper closed fibres of these maps. If $n=2,T=0$, the same uniqueness for $2P(w)$ forces
both abscissae to equal $R$.

\emph{The incidence divisor in the last case.}
Finally let $n=2,T=j(W)$. Pull back $\Theta$ under $(p,q)\mapsto2j(p)+T-j(q)$ on $C\times C$ and denote the resulting incidence locus, with multiplicities, by
\[
 E=\{(p,q):2j(p)+T-j(q)\in\Theta\}.
\]
There is no fibre $\{p\}\times C$ contained in $E$. Otherwise the
trivial translation stabilizer gives $2j(p)=-T=T$, impossible since
$W+O$ is the unique effective divisor in its class and is not twice a
point. Indeed $2j(p)=j(W)$ would say $2p\sim W+O$. This also proves that the pullback is a proper effective Cartier divisor.

On $\{p\}\times C$, the defining map is $-j$ followed by translation. Translation preserves the numerical class and inversion fixes $\Theta$. Adjunction on $J$, whose canonical bundle is trivial, gives
$\Theta^2=2g(C)-2=2$. On $C\times\{q\}$, the map is $[2]\circ j$ followed by translation. By the symmetric line bundle formula \cite[Corollary~6.6]{AV},
\[
 E\cdot(\{p\}\times C)=\deg j^*\mathcal O(\Theta)=2,\qquad
 E\cdot(C\times\{q\})=4\deg j^*\mathcal O(\Theta)=8 .
\]
These are the degrees over the two projections, computed on general fibres before assuming irreducibility.
By \eqref{eq:rat-trace} the image of $(P,Q)$ lies on $E$. This map
is birational onto its image since $P$ has degree two and $Q$ is not
invariant under $i$. Its image therefore accounts for the entire
degree two over the first factor. Indeed a proper intermediate function field is impossible in a quadratic extension and $Q$ does not factor through $P$. Thus the image has multiplicity one and any additional component would map to a point in the first factor. There are no such components,
so the degree over the second factor must be $b=8$, contradicting
\eqref{eq:rat-b}. This finishes the descent in all genera.

\emph{Branch comparison.}
The fixed field of the nontrivial involution on $\Q(t)/\Q(R)$ is exactly $\Q(R)$. As $S$ was defined over $\Q$, write $S=M(R)$ with $M\in\Q(x)$. By \eqref{eq:rat-b},
$2\deg M=b\le 2g/(g-1)$, so $M$ is fractional linear unless
$g=2$ and $\deg M=2$. Since $x,y,z$ generate the function field of
$\Gamma$, we have $\Q(t)=\Q(x,z)$. This is precisely the quadratic
extension defined by $z^2=f(x)f(M(x))$. If $\mathcal B'$ is the
set of points of odd multiplicity in $M^*\mathcal B$, the branch locus of this extension is $\mathcal B\mathbin{\triangle}\mathcal B'$. At every geometric point the two orders add modulo two, including poles. Hence
\[
 |\mathcal B\mathbin{\triangle}\mathcal B'|=2
\]
by Riemann--Hurwitz for a double cover between rational curves.
For $g=2$ and $\deg M=2$ we have $|\mathcal B'|=12-2k$, where $k\le2$
counts critical values in $\mathcal B$. Each critical value in the set removes two odd preimages. Since $|\mathcal B|=6$, the symmetric difference has size at least $12-2k-6\ge2$. Equality forces $k=2$
and $\mathcal B\subset\mathcal B'$. Both critical values together
are Galois stable, hence must be $1,\infty$. But then every point
of $\mathcal B$ maps unramified to a primitive fifth root, impossible
at $1$. Thus $M$ has degree one. It sends all but one point of
$\mathcal B$ into $\mathcal B$, so it sends a primitive root to a
primitive root. Only inversion remains.

On $xy=1$ we have $(z/f(x))^2=-x^{-l}$. This function of $x$ has odd
valuation at zero, so the resulting curve is geometrically integral.
The indicated parametrization is birational since
$t=(-x)^{(l+1)/2}z/f(x)$. The substitution $t\mapsto-t$ reverses
the sign of $z$, and $t\mapsto1/t$ interchanges $x,y$.
\end{proof}

\subsection{The height count under non-density}
\begin{hyp}[Surface non-density]\label{hyp:rat-bl}
The rational points of a smooth projective model of $S_l$ are not
Zariski dense.
\end{hyp}
This is a case of the weak Bombieri--Lang conjecture
\cite[Conjecture~1(1)]{Abr}. Let $Y=\mathbf P^1\times\mathbf P^1$.
The compact double cover $\pi:\bar S_l\to Y$ is branched along the
reduced divisor $D$ of $2g+2$ fibres of each ruling. Its $(2g+2)^2$ crossings give ordinary double points
with crepant resolution. Locally the equation at a crossing is $w^2=uv$ after absorbing a unit, an $A_1$ singularity. In the blowup of the ambient smooth threefold the canonical class acquires twice the exceptional divisor and the strict transform subtracts twice that divisor, so adjunction gives discrepancy zero. For the resulting resolution $\rho:\widetilde S_l\to\bar S_l$,
the double-cover ramification formula in codimension one gives
\[
 K_{\widetilde S_l}
 \sim_{\Q}(\pi\rho)^*(K_Y+\tfrac12D)
 \sim_{\Q}(\pi\rho)^*\mathcal O_Y(g-1,g-1).
\]
The bundle on $Y$ is ample, and pullback by a generically finite
dominant morphism preserves bigness. This is the
construction attributed to Kani in \cite[\S7]{Granville}.

\begin{cor}[Main term of the rational deficit under non-density]\label{cor:rat-deficit}
Under Hypothesis~\ref{hyp:rat-bl},
\[
 P_l(B_*)=\frac{6}{\pi^2}B_*+O_l(B_*^{2/3}),\qquad
 N(B_*)-D_l(B_*)=\frac{3}{\pi^2}B_*+O_l(B_*^{2/3}).
\]
The number of ordered nonreciprocal collisions with $H(x)\le B_*$,
even with $H(y)$ unrestricted, is $O_l(B_*^{2/3})$. In particular this
bound applies to distinct positive parameters.
\end{cor}
\begin{proof}
On the open surface the hypothesis leaves finitely many curves and
points. A geometric component not defined over $\Q$ contributes
only finitely many rational points by intersection with a distinct
conjugate. Normalization changes the count at finitely many points.
A vertical or horizontal curve meeting this open set is geometrically a twist of $C$ after completion, and thus has genus $g\ge2$. Curves of genus at least two contribute finitely many points by
Faltings \cite{Falt1983}. On a genus-one curve with a rational point
a nonconstant projection $x$ has a positive-degree height divisor.
Consequently $H(x)\le B_*$ bounds the canonical height by
$O(1+\log B_*)$ by comparison of ample heights. More explicitly, choose an origin $O_E$, let $D=x^*(\infty)$ and take $m$ with $m\deg D>2$. Then $mD-2O_E$ has positive degree and its height is bounded below, while $h_D=\log H(x)+O(1)$ and $h_{2O_E}=2\widehat h+O(1)$, for the canonical height $\widehat h$ \cite[Chs.~B and C]{HS}. Thus $2\widehat h\le m\log B_*+O(1)$. The Mordell--Weil
lattice of rank $r_E$ gives $O((1+\log B_*)^{r_E/2})$ points, by bounding each free coordinate by $O(\sqrt{1+\log B_*})$ using positive definiteness and including the finite torsion.
A genus-zero curve with a rational point has a parameter $t$ over
$\Q$. If $x$ has degree $d$, then $H(x)\asymp H(t)^d$ by
functoriality of heights, since $x^*\mathcal O(1)=\mathcal O(d)$ on the parameter line. Counting the two primitive coordinates of $t$ gives $O(B_*^{2/d})$. Outside the diagonal and reciprocal curve,
Theorem~\ref{th:rat-low} gives $d\ge3$, so each such curve contributes
$O(B_*^{2/3})$ points.

On the reciprocal curve an ordered pair corresponds to one
\emph{positive} rational $t\ne1$ with $H(t)\le\sqrt{B_*}$. This convention
counts the two lifts only once. The number of such fractions is
$6B_*/\pi^2+O(\sqrt{B_*}\log(2B_*))$ by M\"obius inversion for coprime pairs
in a square. In detail, for $Y=\lfloor\sqrt{B_*}\rfloor$ and the M\"obius function $\mu_{\rm ar}$ the count is
\[
 \sum_{j=1}^{Y}\mu_{\rm ar}(j)\lfloor Y/j\rfloor^2-1
 =Y^2\sum_{j\ge1}\frac{\mu_{\rm ar}(j)}{j^2}+O(Y\log(2Y))
 =\frac{6B_*}{\pi^2}+O(\sqrt{B_*}\log(2B_*)).
\]
The subtraction omits $t=1$. The tail costs $O(Y)$, and the sum is $1/\zeta(2)$ by the Euler product. Unordered reciprocal pairs form a matching, hence
identifying them first reduces the number of parameters by exactly half
this count. Each further unordered collision reduces the number of
classes by at most one. This proves both formulas, including the case
of classes containing several pairs.
\end{proof}

The reference count is $N(B_*)=12B_*^2/\pi^2+O(B_*\log(2B_*))$.
The linear term above concerns the deficit from the \emph{exact}
count $N(B_*)$, since the elementary error for $N(B_*)$ itself is larger.
Neither the classification nor the counting argument identifies the
cohomology of two fibres from a collision of their discriminants.

\subsection{An unconditional power saving for the quintic}\label{sec:rat-uncond}
Stewart and Top \cite[\S7, Theorem~2]{ST} count values of binary
forms modulo powers with the power-free part bounded. For exact
representations and $k$-free values, see Stewart and Xiao
\cite[\S2]{SXa} and \cite[Theorems~1.1--1.3]{SXb}.
Here the bound is on the height of the primitive input. The ratio of the
square parts of two values determines a surface on which we count
representations outside the lines.

For a locally closed $Y\subset\mathbf P^3$ let $N_Y(T)$ count its rational
points of primitive projective height at most $T$. We use the uniform estimates
of Salberger \cite[Theorem~0.5, second assertion, and Theorem~1.17]{Sal},
in the forms
\[
 \begin{aligned}
 N_{X^\circ}(T)&\ll_d T^{3/\sqrt d}(\log(2T))^4+T,\\
 N_{C_4}(T)&\ll T^{1/2}\log(2T)+1 .
 \end{aligned}
\]
Here $X^\circ$ is the complement of the lines in a smooth surface $X$
of degree $d$ over $\Q$, and $C_4$ is an integral quartic curve over $\Q$.
Both estimates hold for $T\ge1$, uniformly in the coefficients.

\begin{prop}[Loss of classes at bounded height]\label{prop:rat-density}
For each $\varepsilon>0$, unconditionally,
\[
 0\le N(B_*)-D_5(B_*)\ll_\varepsilon B_*^{4/3+1/\sqrt6+\varepsilon}.
\]
The same upper bound holds for the number of parameters of height at
most $B_*$ having a distinct partner of height at most $B_*$.
\end{prop}
\begin{proof}
For primitive $(a,b)$ with $b>0$, the class of $1-(a/b)^5$ is that of
\[
 F_6(a,b)=b(b^5-a^5)=b(b-a)G_4(a,b),\qquad
 G_4(a,b)=a^4+a^3b+a^2b^2+ab^3+b^4.
\]
Write $F_6(a,b)=D r^2$ with $D$ signed squarefree and $r>0$.
Let $2\le K\le B_*^{1/3}$ and $L=B_*^{5/3}$.

Let $A_m$ count parameters in the height range with $m^2\mid F_6(a,b)$.
For $p^e\parallel m$, primitivity gives the alternatives
\[
 \begin{array}{ll}
 p\mid b & [a:b]\equiv[1:0]\pmod {p^{2e}},\\
 p\nmid b & [a:b]\equiv[t:1]\pmod {p^{2e}},\quad t^5\equiv1\pmod {p^{2e}}.
 \end{array}
\]
In the first row $b^5-a^5$ is a unit. In the second row simple lifting
for $p\ne5$ and cyclicity of the unit group for $p=5$ give at most five
roots. There are therefore at most $6^{\omega(m)}$ projective classes
modulo $m^2$. Two distinct inputs $a/b,c/d$ in one such class satisfy
$m^2\mid ad-bc$ and $ad-bc\ne0$. On $|a|\le b$, $|c|\le d$ this gives
\[
 \left|\frac ab-\frac cd\right|\ge\frac{m^2}{bd}\ge\frac{m^2}{B_*^2}.
\]
Inverting the fractions gives the same spacing on the other chart
$|a|>b$, $|c|>d$. Both charts have length at most two. Hence
\[
 \begin{aligned}
 A_m&\le 2\cdot6^{\omega(m)}(1+2B_*^2/m^2),\\
 \sum_{K<m\le L}A_m
 &\ll_\varepsilon B_*^\varepsilon(L+B_*^2/K).
 \end{aligned}
\]
Here $6^{\omega(m)}\ll_\eta m^\eta$ by separating the primes below
$6^{1/\eta}$, and $\eta=3\varepsilon/5$ suffices. If $r>K$ has no
divisor in $(K,L]$, it has a prime factor $p>L$. Otherwise all its
prime factors would be at most $K$ and the first partial product
exceeding $K$ would be at most $K^2\le L$.

If $p>L$ divides $r$, then $p^2\mid G_4(a,b)$ since the nonzero
linear factors have size at most $2B_*<L$ for large $B_*$. The quartic $G_4$ is positive since the fifth-power function is strictly increasing. Hence
$G_4(a,b)=h p^2$ for some $1\le h\le 5B_*^4/L^2=5B_*^{2/3}$.
For each $h$, the points $[a^2:ab:b^2:p]$ have height $O(B_*^2)$
and lie on the curve in $\mathbf P^3$ given by
\[
 U W=V^2,\qquad U^2+UV+V^2+VW+W^2=hZ^2.
\]
This intersection of quadrics avoids the vertex of the quadric cone
and is a geometrically integral curve of degree four. Indeed projection
to the conic gives a double cover branched at the four simple roots
of $G_4$, which also proves smoothness. On $W=1$ this is $hZ^2=G_4(V,1)$, with simple zeros, and on $U=1$ the same argument uses $G_4(1,V)$. A function with a simple zero cannot be a geometric square. The point recovers $a/b=V/W$.
Denote this curve by $C_{4,h}$. Since $p^2\le 5B_*^4$, the number
of parameters arising in this range is at most
\[
 \sum_{1\le h\le5B_*^{2/3}}N_{C_{4,h}}(\sqrt5 B_*^2)
 \ll B_*^{5/3}\log(2B_*)
\]
by \cite[Theorem~1.17]{Sal}. Thus the total number discarded is
$O_\varepsilon(B_*^\varepsilon(B_*^2/K+B_*^{5/3}))$.

For $1\le r,s\le K$ the two equations
$F_6(a,b)=Dr^2$, $F_6(c,d)=Ds^2$ give a point $[a:b:c:d]$ of
height at most $B_*$ on
\[
 X_{r,s}:\quad s^2 F_6(a,b)-r^2 F_6(c,d)=0 .
\]
The surface is smooth. Indeed $F_6$ has six distinct projective
roots, and Euler's formula gives
$6F_6(v)=v^{\rm t}\nabla F_6(v)$. Thus $\nabla F_6(v)=0$ at
$v\ne0$ would give a multiple root.
Simultaneous vanishing of both gradients would therefore require
$a=b=c=d=0$.

A geometric line on $X_{r,s}$ is parametrized by $[Av:Bv]$ for two
two-by-two matrices $A,B$ over $\qb$ with
$\ker A\cap\ker B=0$. The identity
\[
 s^2F_6(Av)=r^2F_6(Bv)
\]
forces both matrices to have rank two or both to have rank one.
Indeed a rank-two pullback has six distinct roots and a singular
pullback is either zero or a scalar multiple of a sixth power.
In rank one the two linear factors are independent by the kernel
condition, so both forms vanish on the line. Such lines come from
pairs of roots and give no admissible points.

In rank two the line is the graph of $M=BA^{-1}$, with
\[
 F_6(Mv)=(s/r)^2F_6(v),\qquad [M](\mathcal B)=\mathcal B .
\]
Images of three distinct roots determine $[M]$, and each such class
has at most six lifts satisfying the identity. Thus there are at most
$6\cdot6\cdot5\cdot4$ graph lines. A line with two distinct rational
points is defined over $\Q$ and its graph matrix is rational, by
projection to the first two coordinates. The fractional linear
calculation in Theorem~\ref{th:rat-low} gives $[M]=1$ in this case.
It follows that only $O(1)$ rational points on the lines can
represent distinct parameters, uniformly in $r,s$.

The point on the surface recovers both fractions. By
\cite[Theorem~0.5, second assertion]{Sal} the number of ordered
collisions with $r,s\le K$ is at most
\[
 \sum_{r,s\le K}\big(N_{X_{r,s}^\circ}(B_*)+O(1)\big)
 \ll K^2\big(B_*^{3/\sqrt6}(\log(2B_*))^4+B_*\big).
\]
For a finite set $\mathcal A$ write $\Delta(\mathcal A)$ for its size
minus the number of represented square classes and $m_D$ for its
multiplicities. For $\mathcal A'\subseteq\mathcal A$,
\[
 \begin{aligned}
  \Delta(\mathcal A)
     &\le |\mathcal A\setminus\mathcal A'|+\Delta(\mathcal A'),\\
  2\Delta(\mathcal A')&\le\sum_{D}m_D(\mathcal A')
                 \big(m_D(\mathcal A')-1\big).
 \end{aligned}
\]
Apply this with $\mathcal A$ the full height range and $\mathcal A'$
the parameters with square part at most $K$. We obtain
\[
 N(B_*)-D_5(B_*)\ll_\varepsilon B_*^\varepsilon
 \big(B_*^2/K+B_*^{5/3}+K^2 B_*^{3/\sqrt6}\big).
\]
For $\kappa=2/3-1/\sqrt6\in(0,1/3)$ and $K=B_*^\kappa$,
\[
 2-\kappa=2\kappa+3/\sqrt6=4/3+1/\sqrt6>5/3.
\]
The finitely many small height levels are absorbed in the constant.
Finally $\sum_{D:\,m_D\ge2}m_D\le2\sum_{D:\,m_D\ge2}(m_D-1)
=2\Delta(\mathcal A)$, which gives the assertion on participating parameters.
\end{proof}

\begin{cor}[Separable forms with factors of degree at most four]\label{cor:forms}
Let $F$ be a fixed separable integral binary form of even degree $d\ge6$, with every irreducible factor of degree at most four. Evaluate it on primitive pairs representing rational points of height at most $B_*$, omitting its zeros. Let $G_F\subset\mathrm{PGL}_2(\Q)$ be the group preserving its geometric zero set, and let $G_F^+$ consist of its elements for which $F(Mv)/F(v)$ is a rational square. The ratio is constant and its square class is independent of the lift $M$. The number of represented $G_F^+$-orbits minus the number of distinct square classes is
\[
 O_{F,\varepsilon}\!\left(B_*^{\rho_d+\varepsilon}\right),
 \qquad \rho_d=\frac{4+\max(1,3/\sqrt d)}3 .
\]
Here an orbit is counted if it meets the height range. In particular a trivial $G_F^+$ gives an estimate on the original parameters.
\end{cor}
\begin{proof}
Use the proof of Proposition~\ref{prop:rat-density} with
$\gamma=\max(1,3/\sqrt d)$, $K=B_*^{(2-\gamma)/3}$ and $L=B_*^{5/3}$.
Outside the primes dividing the content or discriminant, there are at most $d$ projective roots modulo every prime power, by simple lifting. At a remaining fixed prime, in either affine chart write
$Uf+Vf'=R$ with $U,V\in\Z[T]$, $0\ne R\in\Z$, where
$f(T)=F(T,1)$ or $F(1,T)$. For $c=v_p(R)$ and $j>2c$,
\[
 f(t)\equiv0\pmod{p^j}
 \ \Longrightarrow\ v_p(f'(t))\le c
 \ \Longrightarrow\ t\equiv\alpha\pmod{p^{j-c}}
\]
for some $\alpha\in\Z_p$ with $f(\alpha)=0$, by Hensel's lemma \cite{RobAr}. Each chart gives at most $d p^c$
classes modulo $p^j$ in this range. For $j\le 2c$ the trivial bound
$p^{2c}$ suffices. Thus $A_m\ll_{F,\eta} m^\eta(1+B_*^2/m^2)$.
The point at infinity contributes at most one to the count.

For $p>L$ with $p^2\mid F(a,b)$, coprimality away from the fixed resultants puts $p^2$ in a single factor. A factor of degree at most three is too small for large $B_*$. For a quartic $G$ we get $G(a,b)=h p^2$ with $0<|h|\ll_F B_*^{2/3}$. Write $G$ as a quadratic in $U=a^2,V=ab,W=b^2$. The same smooth double cover of the conic applies, using both affine charts. By \cite[Theorem~1.17]{Sal} this costs $O_F(B_*^{5/3}\log(2B_*))$. For the remaining pairs use the smooth degree $d$ surface $s^2F(a,b)=r^2F(c,d')$ with square parts $r,s\le K$. Its rational lines with both projections of rank two can contribute only within one $G_F^+$-orbit, by primitivity and even degree. All other lines are treated as in Proposition~\ref{prop:rat-density}. By \cite[Theorem~0.5]{Sal} the complement of the lines contributes $O_{F,\varepsilon}(K^2 B_*^{\gamma+\varepsilon})$. For a rational graph with lift $M$ mapping the first pair to the second, substitution gives $F(Mv)/F(v)=(s/r)^2$ for that lift. Scaling a primitive representative multiplies its value by a $d$th power, always a square. Thus selecting one point per represented orbit removes all these pairs. Removing one point changes the orbit count by at most one. With $\kappa=(2-\gamma)/3\in(0,1/3]$ both remaining costs have exponent $2-\kappa=2\kappa+\gamma=(4+\gamma)/3\ge5/3$.
\end{proof}

\subsection{A radical inequality with one exceptional set}\label{sub:truncated}
The following deduction uses only a degree-one case of a truncated Vojta inequality. We write the exact input to distinguish it from the period hypothesis and from the classical abc inequality. For separable integral binary forms $F_i$ of degrees $d_i$ on separate copies of $\mathbf P^1$, put
\[
 x_i=a_i/b_i,\quad (a_i,b_i)=1,\quad b_i>0,\quad
 H_i=\max(|a_i|,b_i),\qquad N=\prod_i F_i(a_i,b_i)\ne0 .
\]
\begin{hyp}[Truncated inequality on a product of lines]\label{hyp:trunc}
For each $\epsilon>0$ there is a proper closed subset of the product outside which
\[
        \sum_i(d_i-2-\epsilon)\log H_i\le \log\operatorname{rad}(N)+O_\epsilon(1).
\]
\end{hyp}
This is the rational-point case of Vojta's truncated conjecture
\cite[Conjecture~2.3]{Vojta98}. On the product $Y$ of the lines take
the reduced union $D$ of the root divisors and $A=\mathcal O(1,\ldots,1)$.
Separability gives normal crossings, with
\[
 h_{K_Y+D}=\sum_i(d_i-2)\log H_i+O(1),\quad
 h_A=\sum_i\log H_i+O(1),\quad
 N^{(1)}(D)=\log\operatorname{rad}(N)+O(1).
\]
Indeed truncation counts a good prime of simultaneous contact only
once, and the finitely many bad primes cost $O(1)$.
See \cite{VojScope} for the scope of the proposed external result.

\begin{prop}[Uniformity in the multiplicity cutoff]\label{prop:trunc}
Assume Hypothesis~\ref{hyp:trunc}. Suppose $|F_i(a_i,b_i)|\ll H_i^{k_i}$ on the range of interest, with $0\le k_i\le d_i$. For each $\delta>0$ one proper closed exceptional set works simultaneously for every integer $m\ge2$ in
\[
 \prod_i H_i^{[m(d_i-2)-k_i]/(m-1)-\delta}
 \ll_\delta R_m^*(N):=
 \prod_{0<v_p(N)<m}p^{(m-v_p(N))/(m-1)}
 \le \prod_{m\nmid v_p(N)}p .
\]
The implicit constant is independent of $m$.
\end{prop}
\begin{proof}
For $e\ge1$ we have $1\le e/m+\max(1-e/m,0)$. In fact the upper bound is exact for $1\le e\le m$. Thus
\[
 \log\operatorname{rad}(N)\le\frac{\log|N|}{m}
       +\frac{m-1}m\log R_m^*(N).
\]
Here the weights are $\log p$. Apply the hypothesis with $\epsilon=\delta/2$. Multiply the result by $m/(m-1)\le2$ and use $\log |N|\le\sum k_i\log H_i+O(1)$. Indeed
\[
 \log R_m^*(N)\ge
 \sum_i\left(\frac{m(d_i-2)-k_i}{m-1}-\frac{m\epsilon}{m-1}\right)\log H_i-O_\delta(1).
\]
The error from $\log|N|$ is divided by $m-1$, and $m\epsilon/(m-1)\le\delta$. The exceptional set was fixed when $\epsilon$ was chosen, before specifying $m$. Each factor retained in $R_m^*$ has exponent in $(0,1]$ and $m\nmid e$, proving the last inequality.
\end{proof}

For $F_i=b_i(b_i^5-a_i^5)$ and $m=2$ the right side $R_2^*(N)$ consists only of primes of valuation exactly one. The exponent is $2-\delta$ per rational parameter and $3-\delta$ per integral parameter. This applies to any fixed number of factors. In particular a square product of two such forms has $R_2^*=1$, so outside the exceptional set there are only finitely many collisions. Pulling back the exceptional set along the finite double cover and adjoining those finite points proves Hypothesis~\ref{hyp:rat-bl} for $l=5$. The image of the inverse image of a proper subset has dimension at most one on the finite cover, and the omitted boundary and exceptional divisors on the resolution also have dimension at most one. For other prime $l$ replace $5$ by $l$ and use $d_i=l+1$. The exponent on rational parameters is then $l-3-\delta$.

\begin{cor}[Uniform multiplicities under non-density]\label{cor:uniform}
Hypothesis~\ref{hyp:rat-bl} alone implies a uniform bound in $D\in\Q^\times/\Q^{\times2}$ for the number of distinct rational parameters with $[1-x^l]=D$.
\end{cor}
\begin{proof}
Let $\mathcal A_D$ be the set of abscissae of class $D$.
Every pair in $\mathcal A_D^2$ lifts to a rational point of the open
surface. Project the exceptional locus in Hypothesis~\ref{hyp:rat-bl}
to the two abscissae on the open set and take its closure. This set,
together with the diagonal and any omitted curves or points of the
birational map, has dimension at most one. Choose a nonzero polynomial
$P(X,Y)=\sum_{j=0}^b p_j(X)Y^j$ of bidegree $(a,b)$ vanishing there.
Then
\[
 \begin{array}{ll}
 \exists x\in\mathcal A_D,\ P(x,Y)\ne0
   &\Longrightarrow\quad \#\mathcal A_D\le b,\\
 \forall x\in\mathcal A_D,\ P(x,Y)=0
   &\Longrightarrow\quad \#\mathcal A_D\le a ,
 \end{array}
\]
where the second line uses any nonzero $p_j$. Thus $\max(a,b)$
works for every $D$.
\end{proof}

\subsection{Discriminant classes in two finite ranges}\label{sub:gpuscan}
\begin{prop}[Signed integers and rational points]\label{prop:extendedscan}
On the $199\,999\,999$ integers $0<|x|\le10^8$, $x\ne1$, all $d_x$ are distinct. Among $59\,580\,581$ parameters of $\mathcal X_\Q$ with $H(x)\le7000$ there are $59\,578\,435$ classes. Exactly $2146$ classes are doubletons, all the rest singletons. Of these unordered pairs $2141$ are reciprocal. The other five are listed below. The last column gives the positive square root of $(1-x^5)/(1-y^5)$.
\[
\begin{array}{rrr r}
\toprule
x&y&\text{signed squarefree representative of }d_x&\text{square root}\\
\midrule
-2&-2/3&165&27/5\\
4&26/11&-5115&1331/355\\
4/9&-32/49&11605&84035/89667\\
-9/11&-73/71&121055&1789555/2244066\\
185/71&6341/1686&-630478932870&4792616856/12038336485\\
\bottomrule
\end{array}
\]
\end{prop}
\begin{proof}
For $x=a/b$ in lowest terms with $b>0$ put $D_x=b(b^5-a^5)$.
Then $5(1-x^5)=5D_x/b^6$, whence
\[
 d_x=d_y\ \Longleftrightarrow\ D_xD_y\in(\Z_{>0})^2
 \ \Longrightarrow\ \Lambda_{37}(D_x)=\Lambda_{37}(D_y).
\]
Here $(\Z_{>0})^2$ denotes the set of positive integer squares.
For every $p\in\mathcal P$ the quartic
$G_4(a,b)=(b^5-a^5)/(b-a)$ is a unit at $p$. Indeed it reduces
to $a^4$ if $p\mid b$, to $5b^4$ if $a\equiv b\bmod p$, and is
nonzero otherwise by bijectivity of fifth powering. Consequently
\[
 u_p(D_x)=u_p(b)u_p(b-a)G_4(a,b).
\]
For each of the three domains in the assertion, let
$I_\eta$ be the subset with sign vector $\eta$. The number of
colliding unordered pairs is exactly
\[
 \sum_{\eta}\ \sum_{\substack{x,y\in I_\eta\\x<y}}
 \mathbf1_{(\Z_{>0})^2}(D_xD_y).
\]
The finite evaluation and the multiplicity check in
\hyperref[sec:code]{Code and reproducibility} give the three totals. Opposite integer
half-lines have opposite signs of $D_x$. For the rational box,
let $\varphi_{\rm ar}$ denote Euler's totient, with $\varphi_{\rm ar}(1)=1$.
At height $k\ge2$ there are $\varphi_{\rm ar}(k)$ positive fractions
with numerator $k$ and smaller denominator and as many with the roles
reversed. Taking both signs gives
\[
 N(H)=4\sum_{k=1}^H\varphi_{\rm ar}(k)-3,\qquad
 \#\{\text{reciprocal pairs}\}
 =\sum_{k=2}^{\lfloor\sqrt H\rfloor}\varphi_{\rm ar}(k).
\]
The second identity uses $x=-t^2$, $y=-t^{-2}$ with $t>1$ from
Theorem~\ref{th:rat-low}. At $H=7000$ the sums give $59\,580\,581$
and $2141$, respectively. Squaring each of the five displayed ratios
gives the remaining five pairs. Their endpoints are distinct and
none is a negative rational square, so they are disjoint from all
reciprocal pairs. This accounts for $2146$ disjoint pairs, leaving
$59\,580\,581-2146=59\,578\,435$ classes.
\end{proof}

\section*{Code and reproducibility}\label{sec:code}

The finite assertions in Propositions~\ref{prop:finite}
and~\ref{prop:extendedscan} use two exhaustive evaluations.
The computational supplement~\cite{QuinticSoftware} (version~1.0.0,
\href{https://doi.org/10.5281/zenodo.25202124}{doi:10.5281/zenodo.25202124})
contains the input specifications, independent implementations, exact
outputs and checksums.
Table~\ref{tab:finitechecks} records the quantities entering the proofs.
For a set $I$ partitioned by sign vectors, the third column is
$\sum_\eta\binom{|I_\eta|}{2}$. The fourth column counts pairs
whose product of signed representatives is a positive square.
\begin{table}[!htbp]\centering\small
\caption{Finite character and square tests. The domains overlap.}
\label{tab:finitechecks}
\begin{tabular}{@{}lrrr@{}}
\toprule
Domain & Parameters & Equal vectors & Equal classes\\
\midrule
$2\le x\le10^7$, $x\ne51$ ($64$ primes)&$9\,999\,998$&0&0\\
$2\le x\le10^8$ ($37$ primes)&$99\,999\,999$&$36\,251$&0\\
$-10^8\le x<0$ ($37$ primes)&$100\,000\,000$&$36\,721$&0\\
$H(x)\le7000$ ($37$ primes)&$59\,580\,581$&$15\,246$&$2\,146$\\
\bottomrule
\end{tabular}
\end{table}

The first row uses the primes from $3$ through $443$ prescribed
in Appendix~\ref{sec:finite}. The last three use the first $37$ of
these, ending at $229$. Within a common sign vector every remaining
pair is tested by exact integer arithmetic. In the rational box
exactly $4292$ distinct endpoints occur among the $2146$ pairs.
The archive includes an independent run at height $250$. The
integer and rational counts were reproduced on a CPU and compared
with the archived GPU calculations.

The proofs of Theorems~\ref{th:all-ell}--\ref{th:hodge} are independent
of this table. The auxiliary computations for the fibre at $51$,
the local comparisons and the projections of symplectic frames
provide independent checks of the formulas in the text.
Details of computational provenance and instructions for reproducing
the calculations accompany the archive.

\end{document}